\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage[american]{babel}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=14cm,vmargin=2.5cm]{geometry}
\usepackage{microtype}
\usepackage[prevent-all]{widows-and-orphans}
\usepackage{needspace}
\AddToHook{cmd/section/before}{\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{6\baselineskip}}
\AddToHook{cmd/paragraph/before}{\Needspace{4\baselineskip}}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage[section]{placeins}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Who is born first? Limit shapes for uniform linear extensions of sprinkled causal sets},pdfauthor={Benoit Vignali},pdfsubject={MSC2020: 06A07, 60F10, 60D05, 60G55, 83C45},pdfkeywords={linear extensions, causal sets, limit shapes, large deviations, variational principle, Poisson sprinkling, Lorentzian geometry},pdflang={en-US},pdfdisplaydoctitle=true,bookmarksnumbered=true}
\usepackage[capitalise,nameinlink]{cleveref}
\usepackage{etoolbox}
\makeatletter
\newif\ifvig@anchor
\def\vig@silentstep#1{\let\vig@rl\Hy@raisedlink\let\Hy@raisedlink\@gobble#1\let\Hy@raisedlink\vig@rl\global\vig@anchortrue}
\patchcmd{\cref@thmnoarg}{\refstepcounter{#2}}{\vig@silentstep{\refstepcounter{#2}}}{}{\PackageError{main}{anchor patch failed}{}}
\patchcmd{\cref@thmoptarg}{\refstepcounter[#1]{#3}}{\vig@silentstep{\refstepcounter[#1]{#3}}}{}{\PackageError{main}{anchor patch failed}{}}
\let\vig@thmhead\thmhead
\def\thmhead{\ifvig@anchor\global\vig@anchorfalse\Hy@raisedlink{\hyper@anchorstart{\@currentHref}\hyper@anchorend}\fi\vig@thmhead}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\NIG}{\mathrm{NIG}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\one}{\mathbf{1}}
\title{Who is born first? Limit shapes for uniform linear extensions of sprinkled causal sets}
\author{Benoit Vignali\\ Independent researcher, France\\ ORCID: \href{https://orcid.org/0009-0007-3541-4077}{0009-0007-3541-4077}\\ \href{mailto:b.vignali.research@gmail.com}{\texttt{b.vignali.research@gmail.com}}}
\date{Version 2, December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove limit shape theorems for uniform linear extensions of sprinkled causal sets. Sample $N$ independent points with a positive density $\rho$, continuous on the closure, in a bounded causally convex region of $D$-dimensional Minkowski space, $D\ge2$, or in a slab with toroidal sections between spacelike $C^1$ graphs with a continuous metric, and order them causally. For almost every sample sequence, the normalized ranks of a uniform linear extension and uniform order-preserving labels in $[0,1]$ obey large deviation principles at speed $N$ and concentrate exponentially on the unique maximizer of an entropy functional on causal functions; with a universal constant, its maximum gives the order-$N$ term of the log-count. For $0<d<\frac12$, the exact cost of a label deviation of size $d$ in $L^1(\rho\,d\mathrm{vol})$ is the Cram\'er transform of the uniform law on $[-\frac12,\frac12]$, at least $6d^2$, for every setting and density; rank deviations cost strictly more. In slabs, smoothed birth fronts converge in probability to the maximizer's fronts without assuming a classical solution, proving the leaf part of Al-Jiddah's conjecture in this form; the maximizer solves a weak Euler--Lagrange equation where regular, and is a classical time function in flat slabs with smooth boundaries and constant density and under small $C^{1,\alpha}$ perturbations of metric and density. For random two-dimensional orders the limit is explicit: the point with null coordinates $(u,v)$ is born at rank about $N\Phi\bigl((\Phi^{-1}(u)+\Phi^{-1}(v))/\sqrt2\bigr)$, $\Phi$ the normal CDF, with polynomial rates. This profile reappears in rescaled diamonds as $D\to\infty$; for $D\ge3$ the maximizer is not of the form $G(a(u)+b(v))$ with smooth $G$, $a$, $b$ of positive derivative. For unit Poisson processes in the quadrant and in future light cones of dimension $D\ge3$, almost surely the law of the first element escapes every bounded set, uniformly over large finite down-sets. So there is no order-invariant measure, and the probability that the oldest point is born first in expanding windows tends to zero, with rates in the quadrant. This answers two quadrant questions of Brightwell and \L{}uczak and excludes an order-invariant process with Poisson output in the four-dimensional future light cone.
\end{abstract}
{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 06A07, 60F10; Secondary 60D05, 60G55, 83C45.\par
\par}
\medskip

\section{Introduction}\label{sec:intro}

\subsection{Foreword}
Sprinkle points at random in a region of spacetime and order them by causality. A causal set grows one element at a time: each new element is born to the future of some of the existing ones and never to their past. The possible histories of this \emph{sprinkled causal set} are therefore its linear extensions, and the uniform measure on them is the basic object of the work of Brightwell and \L{}uczak on the growth of causal sets~\cite{BL11,BL12,BL16}. In a uniform linear extension, the rank of a point records when it is born. We ask at what rank a given point is born, and which point is born first.

The first question has a deterministic answer. After a fraction $h$ of the births, the points already born fill, up to a small error, the region below a deterministic front, the upper boundary of a sub-level set of the unique maximizer of an entropy functional over causal functions; in slabs this holds for merely continuous Lorentzian metrics. In the causal diamond of $1+1$ Minkowski space, which in null coordinates is the unit square, the answer is explicit: the point with null coordinates $(u,v)$ is born at rank about
\[
N\,\Phi\Bigl(\frac{\Phi^{-1}(u)+\Phi^{-1}(v)}{\sqrt2}\Bigr),
\]
with $\Phi$ the standard normal distribution function, so that every limiting front is a straight line in normal quantiles (Figure~\ref{fig:square}).

The second question has no deterministic answer. Keep one Poisson sprinkling of the quadrant, or of a future light cone in dimension at least three, and enlarge the observed set: every bounded set loses all its probability of containing the first born, even when the finite set is chosen after seeing the sprinkling, provided it contains all the predecessors of its points. In particular there is no order-invariant measure. The first born is nevertheless located: for $N$ uniform points of a square or of a diamond with past tip at the origin it sits, at the scale of the window, at the past tip; in the quadrant window $[0,s]^2$, as $s\to\infty$, it lies at distance at least $\exp(\varepsilon\sqrt{\ln s})$ from the origin except with mean probability $C\varepsilon+o(1)$; and in the expanding diamonds of the light cone with past tip at the origin, the velocities of the first few births converge in law, in probability over the sprinkling, to independent uniformly distributed null directions.

Theorem~\ref{mthm:A} gives the logarithmic count through order $N$ and identifies the common limit of ranks and labels. Theorem~\ref{mthm:B} proves escape uniformly over finite ideals (down-sets), which rules out invariant histories.

\subsection{Methodology}\label{sec:method}
\emph{Status of the statements.} Statements not attributed to a reference are proved here, and statements with additional hypotheses are conditional on them. We identify heuristic arguments and open questions where they occur. Status N denotes numerical evidence or a certified numerical enclosure, as specified locally; numerical values are not used in any proof, and the analytic proofs use neither simulations nor numerical optimization. The enclosures of Proposition~\ref{prop:Fbounds} use outward-rounded ball arithmetic. The simulated sample of Figure~\ref{fig:square} is an illustration and enters no proof.

\emph{Computations and deposit.} The computations of the paper are: the certified intervals of Proposition~\ref{prop:Fbounds}, with a second implementation in floating point; the quadratures giving the constants of Theorem~\ref{thm:G}; for the diamond (\S\ref{sec:diamond}), a finite-difference solver and a P1 finite element solver ($D=3,4$) and an independent spectral solver ($D=3,\dots,6$), the extrapolated maximal values of the first agreeing with those of the spectral solver to within $4\cdot10^{-4}$, and the first also serving for the numerical checks of \S\ref{sec:cone}; the symbolic and high-precision checks of the tip formulas (\S\ref{sec:tip}); and the scripts that draw the figures, including the exact sampler of Figure~\ref{fig:square}, checked against full enumeration on small orders. None of them is used in a proof. The code, the exact software versions, the certificates with their rounding modes and expected outputs, and the outputs themselves are archived in a public deposit~\cite{Vig26code}, in which each certificate can be re-run independently.

\emph{Use of AI tools.} The results, the proofs and the text of this paper were produced with an AI system (Claude Opus 5.5, Anthropic) under the direction and responsibility of the author. The proofs were checked by AI reviewers from two providers, ChatGPT and Codex (OpenAI) and separate Claude sessions, section by section and again on the complete text; the cited statements were compared with the cited sources, and the code of the archive~\cite{Vig26code} was re-run in a fresh environment, the long certificate runs by sampling. The proof of the strict inequality of Theorem~\ref{thm:ranks-more} was suggested by one of these reviewers (Codex). Theorem~\ref{thm:shape}, stated on the open square with the convention $\ln0=-\infty$ encoded in the extended reals, is also formalized in Lean~4 (v4.36.0) with Mathlib and proved there with no unproved step and only the standard axioms; the proof is checked by the Lean kernel and by the independent checkers leanchecker and nanoda; this formalization, written with ChatGPT and archived in~\cite{Vig26code}, suggested the short arguments of Steps~4 and~5 of its proof. No human specialist has reviewed the work before its public deposit.

\subsection{Two main results}

\paragraph{Counting and shape.}
Let $X_N$ be $N$ independent points of a region $\cR$ of a Lorentzian manifold $(M,g)$ of dimension $D\ge2$, with density $\rho$ with respect to $d\mathrm{vol}_g$, ordered by causality. We work in three settings, fixed in \S\ref{sec:settings}:
\begin{itemize}
\item[(Slab)] a compact region $\cR=\{F_0(x)\le t\le F_1(x)\}$ of $\R\times\mathbb T^{D-1}$, with toroidal spatial sections, between two graphs $F_0<F_1$ of class $C^1$, with a \emph{continuous} Lorentzian metric $g$ on a neighborhood of $\cR$ for which $\partial_t$ is future timelike, the cones are contained in $\{|dx|\le c_g\,dt\}$ for a constant $c_g$, and the two boundary graphs are spacelike;
\item[(Convex)] a bounded causally convex open region $\cR$ of Minkowski space $\R^{1,D-1}$, such as the causal diamond $\diamond$;
\item[(Square)] the open unit square $Q=(0,1)^2$ with the product order, $(u,v)\preccurlyeq(u',v')$ if and only if $u\le u'$ and $v\le v'$, which is the causal diamond of $1+1$ Minkowski space in light-cone coordinates;
\end{itemize}
with a density $\rho$ that is continuous on $\bar\cR$ and bounded above and below by positive constants (in the square, continuity at almost every point suffices). Let $e(X_N)$ be the number of linear extensions of $X_N$. The \emph{order polytope} of a finite order $P$ is the set of labelings $\lambda\in[0,1]^P$ that are non-decreasing along the order; Stanley's formula $e(P)=|P|!\,\mathrm{vol}$ of the order polytope~\cite[Corollary~4.2]{Sta86} turns counting into a volume. For a uniform linear extension $L$ of $X_N$, $\tau_L(z)$ is the largest normalized rank $\mathrm{rank}_L(x)/N$ of a point $x$ of $X_N$ in the causal past of $z$, and $0$ if there is none; for $\lambda$ uniform in the order polytope of $X_N$, $\tau_\lambda$ is the same with labels in place of normalized ranks (\S\ref{sec:setting}). Let $\cM$ be the set of functions $\tau:\cR\to[0,1]$ that are non-decreasing along causal curves, with no boundary condition, let $\nabla\tau$ be the absolutely continuous part of the distributional gradient, a covector field in the closed future cone, $q(p)=g^{-1}(p,p)$, and
\[
\cS_\rho[\tau]=\int_\cR\rho\Bigl[\tfrac12\ln q(\nabla\tau)-\tfrac1D\ln\rho\Bigr]d\mathrm{vol}_g\in[-\infty,\infty).
\]

\begin{mainthm}[Variational principle and concentration]\label{mthm:A}
In each of the three settings, $\cS_\rho$ has a unique maximizer $\tau^*$ on $\cM$, up to equality almost everywhere, and almost surely
\[
\ln e(X_N)=\ln N!-\frac1DN\ln N+N\bigl(c_D+\cS_\rho[\tau^*]\bigr)+o(N),
\]
with a universal constant $c_D$; for every $\kappa>0$ there is $\theta>0$, depending on $\kappa$ and on the setting, the density included, such that $\P[\|\tau_\lambda-\tau^*\|_{L^1}\ge\kappa\mid X_N]\le e^{-\theta N}$ and $\P[\|\tau_L-\tau^*\|_{L^1}\ge\kappa\mid X_N]\le e^{-\theta N}$ for $N$ large. The maximizer pushes the measure $\rho\,d\mathrm{vol}_g$ forward to the uniform law on $[0,1]$: the sets $\{\tau^*\le h\}$ carry exactly the fraction $h$ of the mass.
\end{mainthm}

Here $L^1$ uses the coordinate Lebesgue measure; the norm of $L^1(\rho\,d\mathrm{vol}_g)$, used in Theorem~\ref{mthm:D}, is equivalent to it. This is Theorems~\ref{thm:BD}, \ref{thm:AD} and~\ref{thm:UD} in (Slab), Theorem~\ref{thm:N} in (Convex), Theorems~\ref{thm:Bprime} and~\ref{thm:conc2} in (Square), with the large deviation principles of Theorem~\ref{mthm:D} for the ranks and Theorem~\ref{thm:rate-split} for the push-forward. In (Square) the normalization is the one of \S\ref{sec:squaresetting}, with $J(\rho)=\sup_{\cM}\int_Q\rho\ln(\tau_u\tau_v/\rho)\,du\,dv$ and $c_\square+\frac12J(\rho)$, $c_\square=c_2+\frac12\ln2$, in place of $c_D+\cS_\rho[\tau^*]$. The metric is only continuous: the proofs of Theorems~\ref{mthm:A} and~\ref{mthm:D} use no geodesics, no curvature and no time function beyond the coordinate $t$.

\paragraph{The first birth.}
Let $\mathbf X$ be a Poisson process of unit intensity, either on the quadrant $\R^2_+$ with the product order or on the open future light cone $\mathcal C=\{t>|x|\}$ of $\R^{1,D-1}$, $D\ge3$, with the causal order. An \emph{ideal} is a finite non-empty down-set of $\mathbf X$, and $p_A$ is the law of the first element of a uniform linear extension of an ideal $A$. An \emph{invariant history} is the law of an infinite sequence of distinct points of $\mathbf X$ whose prefixes are ideals and whose order is uniform given the set of each prefix; points may never appear (\S\ref{sec:firstborn}). An order-invariant measure in the sense of Brightwell and \L{}uczak~\cite{BL12} gives one. Let $x_0$ be the point of the quadrant process with the smallest $u+v$, and $q_s$ the probability that $x_0$ is the first element of a uniform linear extension of $\mathbf X\cap[0,s]^2$. Brightwell and \L{}uczak asked whether the quadrant process carries an order-invariant measure~\cite[\S11, Problem~3]{BL12} and whether $q_s\to0$ almost surely~\cite[\S11, Problem~4]{BL12}; their motivation for Problem~3 is the same question for sprinklings of four-dimensional Minkowski space with an origin, and their survey~\cite[\S4]{BL16} asks, as an open problem, for an order-invariant process whose output has the law of a Poisson process in the future light cone of a point of $M^4$.

\begin{mainthm}[Escape over all ideals]\label{mthm:B}
In the quadrant and in the light cone of every dimension $D\ge3$, almost surely, for every bounded set $B$,
\[
\lim_{k\to\infty}\ \sup\bigl\{p_A(B):A\text{ ideal of }\mathbf X,\ |A|=k\bigr\}=0,
\]
and $\mathbf X$ carries no invariant history; in particular it carries no order-invariant measure.
\end{mainthm}

This is Theorem~\ref{thm:noconc2} and Corollary~\ref{cor:nohistory2} in the quadrant, Theorem~\ref{thm:cone-noconc} and Corollary~\ref{cor:cone-nohistory} in the cone. In the quadrant the explicit square profile controls the effect of a boost; in the cone, barriers for the diamond replace that formula, and the proof first excludes invariant histories and then deduces uniform escape over ideals. The ideals may be chosen after seeing the sprinkling. Theorem~\ref{mthm:B} answers Problem~3 of~\cite{BL12} negatively and, for the light cone with an origin, settles negatively the first alternative of the question behind it, in every dimension $D\ge3$, hence for $D=4$. It also gives the following, which answers Problem~4 positively.

\emph{Quadrant.} Almost surely $q_s\to0$ (Corollary~\ref{cor:qs}). Moreover, for $s$ large, $\E q_s\le C\ln\ln s/\sqrt{\ln s}$ (Theorem~\ref{thm:qs-mean}), and almost surely $q_s=O\bigl((\ln\ln s)^{1+\varepsilon}/\sqrt{\ln s}\bigr)$ as $s\to\infty$, for every $\varepsilon>0$; the same almost sure bound holds for the probability that the first element lies in any fixed bounded set (Theorem~\ref{thm:qs-as}). These are upper bounds; a heuristic suggests $q_s\asymp(\ln s)^{-1/2}$ (Remark~\ref{rem:qs-heuristic}, Problem~\ref{prob:qs}). For a fixed bounded window of the rapidity $\frac12\ln(u/v)$ of the first element, the mass of its law, averaged over the sprinkling, tends to zero (Theorem~\ref{thm:qs-mean}), and the first element lies outside $[0,\exp(\varepsilon\sqrt{\ln s})]^2$ except with mean probability $C\varepsilon+o(1)$ (Corollary~\ref{cor:qs-distance}). For $N$ uniform points of the square or of a diamond of dimension $D\ge3$, the first born tends to the past tip at the scale of the window (Proposition~\ref{prop:sample-tip}).

\emph{Light cone, $D\ge3$.} Let $\diamond_0$ be the causal diamond with past tip at the origin and future tip at $(1,0)$, and call oldest the point of $\mathbf X$ with the smallest time coordinate. Almost surely the probability that the oldest point is the first element of a uniform linear extension of $\mathbf X\cap s\diamond_0$ tends to $0$ (Corollary~\ref{cor:cone-oldest}), and, uniformly over ideals $A$ with $|A|\to\infty$, $p_A\{t\le T\}\to0$ and $p_A\{t-|x|\ge\delta\}\to0$ for all $T,\delta>0$ (Corollary~\ref{cor:cone-escape}): the first born escapes to the null boundary. For the expanding diamonds $s\diamond_0$, the conditional law of its velocity $x/t$ converges, in probability over $\mathbf X$, to the uniform probability on the sphere $S^{D-2}$ (Theorem~\ref{thm:cone-angular}); the velocities of the first $r$ births become independent and uniform, and every initial segment of fixed length escapes every bounded set, uniformly over large ideals (Corollary~\ref{cor:cone-first-r}).

\subsection{The square in normal coordinates}
\begin{mainthm}[Born in Gaussian time]\label{mthm:C}
Let $X_N$ be $N$ independent uniform points of $Q$ with the product order, $L$ a uniformly random linear extension of $X_N$, and
\[
\tau^*(u,v)=\Phi\Bigl(\frac{\Phi^{-1}(u)+\Phi^{-1}(v)}{\sqrt2}\Bigr).
\]
\begin{enumerate}
\item[(a)] Almost surely, for every $\kappa>0$ there is $\theta>0$ such that $\P[\|\tau_L-\tau^*\|_{L^1(Q)}>\kappa\mid X_N]\le e^{-\theta N}$ for $N$ large; more precisely, the conditional law of $\tau_L$ satisfies a large deviation principle with speed $N$ whose rate function vanishes only at $\tau^*$.
\item[(b)] There are absolute constants $c_2$ and $C$ such that, for $N$ large, outside an event of probability at most $\exp(-N^{0.9})$,
\[
\bigl|\ln e(X_N)-\ln N!+\tfrac12N\ln N-c_2N\bigr|\le CN^{49/50}\ln N ,
\]
and the uniform labels $\lambda$ of the order polytope satisfy $\P[\|\tau_\lambda-\tau^*\|_{L^1}>CN^{-1/100}\sqrt{\ln N}\mid X_N]\le\exp(-N^{49/50}\ln N)$.
\end{enumerate}
\end{mainthm}

This is Theorem~\ref{thm:shape} (the maximizer), Theorem~\ref{thm:conc2} and Theorem~\ref{thm:LDP-ranks} in the setting (Square) (concentration and large deviations), and Theorem~\ref{thm:QC} (rates); $c_2$ is the constant of Proposition~\ref{prop:cD} for $D=2$, defined as a limit. The rates pass to the sampled birth ranks: in $L^1$ with the same rate $N^{-1/100}\sqrt{\ln N}$, and uniformly over the points of $[\delta,1-\delta]^2$ with the rate $N^{-1/300}(\ln N)^{1/6}$, with the same exceptional probability for the sample and an additional conditional error of at most $2\exp(-2N^{24/25})$ (Corollary~\ref{cor:QCranks}); no such uniform bound holds near the two corners. Uniform points of the square with the product order form Winkler's random two-dimensional order~\cite{Win85}. In the Gaussian coordinates $\alpha=\Phi^{-1}(u)$, $\beta=\Phi^{-1}(v)$, points are thus born, at the macroscopic scale, in the order of the Gaussian time $(\alpha+\beta)/\sqrt2$ (Figure~\ref{fig:square}); in statistics this normalized sum of two probits is Stouffer's combination of two $p$-values~\cite{Whit05}, and we use this name. The lower bound $\ln e(X_N)\ge\ln N!-\frac12N\ln N-O(N)$, with probability tending to one, is due to Brightwell~\cite[Corollary~4]{Bri92}; the linear term and the shape are new. The profile $\tau^*$ has no limit at the two spacelike corners $(1,0)$ and $(0,1)$ of the diamond (Lemma~\ref{lem:tau-cont}).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig_square.pdf}
\caption{One uniformly random linear extension of $N=3000$ independent uniform points of the square with the product order, sampled exactly by coupling from the past~\cite{PW96} with the bounding chain of Huber~\cite{Hub25} (see also~\cite{Hub06}). (a)~Each point is colored by its rank divided by $N$; the black curves are the level lines $\tau^*=0.1,0.25,0.5,0.75,0.9$ of the limit of Theorem~\ref{mthm:C} (three of them labeled), computed from the formula and not fitted to the sample. (b)~The same points and curves in the probit coordinates $\alpha=\Phi^{-1}(u)$, $\beta=\Phi^{-1}(v)$, where the level line of level $h$ becomes the straight line $\alpha+\beta=\sqrt2\,\Phi^{-1}(h)$. (c)~Rank divided by $N$ against $\tau^*$ at each point, with the same colors; the black line is the diagonal. Pointwise, the ranks converge to $\tau^*$ away from the corners $(0,1)$ and $(1,0)$, where $\tau^*$ has no limit (Proposition~\ref{prop:diamondranks} with $D=2$). In this draw the mean of $|\mathrm{rank}/N-\tau^*|$ is $0.016$; its maximum is $0.096$ at distance at least $0.05$ from the sides and $0.36$ near the corner $(1,0)$. This is one draw, with no error bound; the sample is an illustration and enters no proof.}\label{fig:square}
\end{figure}

\subsection{The cost of changing the profile}
A uniform point of the order polytope is a uniform linear extension together with the order statistics of $N$ independent uniform variables, assigned in the order of the ranks (Lemma~\ref{lem:labels-ranks}). The two profiles are therefore close, but their large deviations differ: with probability $2^{-N}$ all labels are at most $\frac12$, while the ranks always fill the whole scale, so the profile $\tau^*/2$ costs $\ln2$ for the labels and is impossible for the ranks (Theorem~\ref{thm:LDP-ranks}).

\begin{mainthm}[Large deviations and exact stability]\label{mthm:D}
In each setting, almost surely, the conditional laws of $\tau_\lambda$ and of $\tau_L$ given $X_N$ satisfy large deviation principles in $L^1$ with speed $N$ and good rate functions $I$ and $I_{\mathrm{rank}}$, where $I(\sigma)=\cS_\rho[\tau^*]-\cS_\rho[\sigma]$ and $I_{\mathrm{rank}}(U)=I(U)$ if $U$ pushes $\rho\,d\mathrm{vol}_g$ to the uniform law, $+\infty$ otherwise. When $I(V)<\infty$, the label rate splits as $I(V)=I_{\mathrm{rank}}(F_\nu\circ V)+\mathrm{KL}(\nu\,\|\,\mathrm{Leb}_{[0,1]})$, with $\nu$ the push-forward of $\rho\,d\mathrm{vol}_g$ by $V$, $F_\nu$ its distribution function and $\mathrm{KL}$ the relative entropy. The graphs of the upper endpoints of the vertical sections of $\{\tau_L\le h\}$, with the convention of Lemma~\ref{lem:fronts}, satisfy a large deviation principle in the norm uniform in $h$ and in the base point. Moreover, with $c(a)=\ln(\sinh(a/2)/(a/2))$ and $J_0$ its Legendre transform,
\[
I(\sigma)\ge J_0\bigl(\|\sigma-\tau^*\|_{L^1(\rho\,d\mathrm{vol}_g)}\bigr),\qquad J_0(d)\ge6d^2,
\]
where $J_0(d)>6d^2$ for $d>0$ and $J_0(d)/d^2\to6$ as $d\to0$; equality in the first inequality holds along two explicit one-parameter families of profiles, so that $\frac1N\ln\P[\|\tau_\lambda-\tau^*\|_{L^1(\rho\,d\mathrm{vol}_g)}\ge\kappa\mid X_N]\to-J_0(\kappa)$ for every $\kappa\in(0,\frac12)$, and the constant $6$ is optimal. For ranks the inequality is strict for every deviation in $(0,\frac12)$, and for $\rho=1$ in the square the constrained rank cost $R$ of~\eqref{eq:Rkappa} satisfies $R(\kappa)/\kappa^2\to\pi^2/K_\star\approx16.07$ as $\kappa\to0$, with $K_\star=\frac{\pi^2}{12}+\frac{\ln^22}2+\mathrm{Li}_2(-\frac12)$.
\end{mainthm}

This is Theorems~\ref{thm:Cprime}, \ref{thm:LDP-labels-slab} and~\ref{thm:N}(c) (labels), \ref{thm:LDP-ranks} (ranks), \ref{thm:LDP-fronts} (fronts), \ref{thm:rate-split} (splitting), \ref{thm:stab}, Corollary~\ref{cor:stab-exponent} and Theorems~\ref{thm:ranks-more} and~\ref{thm:Rkappa} (stability). The random ordering fixes the ranks; independent uniform order statistics supply the label values (Lemma~\ref{lem:labels-ranks}), and Theorem~\ref{thm:rate-split} separates their two costs. The large deviation principle of the fronts concerns the raw fronts, not the smoothed leaves of Theorem~\ref{mthm:E} (a leaf, as in Al-Jiddah~\cite{AJ26}, is a level set of the birth time: the time slice that separates the points born before and after rank $hN$). The equality $J_0(d)$ is attained by the label profiles; for ranks the inequality is strict, and in the square the small-deviation constant of the ranks is exact: in the uniform square the ratio of the small-deviation constants for ranks and labels is $\pi^2/(6K_\star)\approx2.68$ (Theorem~\ref{thm:Rkappa} and Corollary~\ref{cor:Rkappa-LDP}); for probabilities, $N$ first tends to infinity at fixed $\kappa$, then $\kappa$ decreases to zero through continuity points of $R$. In the limiting quadratic problem for ranks the optimal perturbation is an explicit shear across the diagonal (Proposition~\ref{prop:Bstar}), not a Gaussian rotation. The function $J_0$ is the Cram\'er transform of the uniform law on $[-\frac12,\frac12]$; it is the same in every setting, every dimension and for every density, and it comes from a one-dimensional inequality that follows from Bobkov, Houdr\'e and Tetali~\cite[Prop.~4.1, p.~267]{BHT06} combined with Gozlan and L\'eonard~\cite[Thm.~7.8(a,b)]{GL07} (Lemma~\ref{lem:L1d}). An analogous decomposition, an infimum over preimages plus a uniform-marginal constraint, appears in the large deviation principle for permutons of Borga, Das, Mukherjee and Winkler~\cite[Theorem~1.6]{BDMW22}; the object and the proof are different.

\emph{Reflection in the square.} For a probability density $\rho$ on $Q$ with $\int\rho|\ln\rho|<\infty$, even one vanishing on open sets, let $\bar\rho(u,v)=\rho(u,1-v)$. Then maximizers exist,
\[
J(\rho)+J(\bar\rho)=-2\ln2,
\]
and two maximizers coincide $\rho$-almost everywhere (Theorems~\ref{thm:weakdual} and~\ref{thm:strongdual}, Corollary~\ref{cor:U2}); the proof pairs the problem with a conjugate one for $\bar\rho$, through the reflection $\sigma\mapsto1-\sigma(u,1-v)$.

\subsection{What converges to a leaf?}
Al-Jiddah~\cite[Conjecture~7.1(a)]{AJ26} conjectured, for sprinklings of constant intensity, that the leaves of uniform birth orders converge to the leaves of the solution of his Euler--Lagrange equation with boundary values $0$ and $1$ and his stage constraint; we read ``the solution'' as a classical solution, assumed to exist. The leaves of such a solution satisfy his local volume slicing $\alpha_\mathrm{lap}\sqrt{\det(\mathfrak h_{ij})}=C(x)$ when the multiplier vanishes (Proposition~\ref{prop:mult}), or after the corresponding change of time parameter~\cite[Theorem~3.1]{AJ26}; here $\alpha_\mathrm{lap}$ is the lapse and $\mathfrak h_{ij}\,dx^idx^j$ the induced metric of the leaves, in coordinates adapted to the leaves with zero shift. With a density $\rho$ the relation reads $\rho\,\alpha_\mathrm{lap}\sqrt{\det(\mathfrak h_{ij})}=C(x)$. We compare leaves in the Hausdorff distance $d_H$ of an auxiliary Riemannian metric; the leaves of a birth order are smoothed by a kernel at a scale $\varepsilon$: $\hat L_{h,\varepsilon}$ is the relative boundary of the set where the first $\lfloor hN\rfloor$ born points carry more than half of the local kernel weight (\S\ref{sec:aj}).

\begin{mainthm}[Al-Jiddah's conjecture on the leaves, in slabs]\label{mthm:E}
In (Slab), let $\Lambda_h$ be the front of level $h$ of $\tau^*$, the graph of $G_h(x)=\sup\{t:\tau^*(t,x)\le h\}$, the truncated vertical supremum of the past set $\{\tau^*\le h\}$ (it is the leaf $\{\tau^*=h\}$ where $\tau^*$ is continuous and increasing in time), and $\hat L_{h,\varepsilon}$ the leaves of a uniform birth order smoothed at a scale $\varepsilon=\varepsilon_N\to0$ with $N\varepsilon^D/\ln N\to\infty$. For every $\varepsilon'\in(0,\frac12)$ and $\eta>0$, jointly over the sprinkling and the extension,
\[
\P\Bigl[\sup_{h\in[\varepsilon',1-\varepsilon']}d_H(\hat L_{h,\varepsilon},\Lambda_h)>\eta\Bigr]\to0 .
\]
Almost surely, the ranks converge to $\tau^*$ uniformly on the compact subsets of $\cR^\circ$ where $\tau^*$ is continuous, in conditional probability at exponential rate, and the discontinuities of $\tau^*$ lie on countably many Lipschitz graphs, achronal for locally uniformly timelike curves. In flat space with constant density between smooth spacelike graphs, and for small $C^{1,\alpha}$ perturbations of the metric and the density, $\tau^*$ is a classical time function whose leaves satisfy the local volume slicing; for constant density the conclusion of Conjecture~7.1(a) of~\cite{AJ26} holds in these classical cases, with the relative boundary of \S\ref{sec:ajstatement}, and for a non-constant density a weighted extension of it holds.
\end{mainthm}

This is Theorem~\ref{thm:KD}, Theorem~\ref{thm:BDunif}, Corollary~\ref{cor:jumps} and Corollary~\ref{cor:AJclassical}; for the model with $N$ points the convergence of the leaves also holds almost surely over the sprinkling, with a conditional probability of failure at most $e^{-\theta'N}$ (Corollary~\ref{cor:KDexp}). Figure~\ref{fig:leaf} shows the objects involved. Theorem~\ref{mthm:E} proves the convergence without the existence assumption, for continuous metrics, with the leaves of the maximizer in place of the classical time function. For constant intensity, Corollary~\ref{cor:AJclassical} gives the conclusion of~\cite[Conjecture~7.1(a)]{AJ26} in the classical slab cases stated here, with the relative boundary of \S\ref{sec:ajstatement}; for a non-constant density it gives a weighted extension. Parts (b) and (c) of the conjecture remain open. Some causality assumption on the region is needed for the conjecture to be well posed (\S\ref{sec:aj}).

\emph{The equation and its scope.} In (Slab), on every open set where the distributional gradient of $\tau^*$ has no singular part and its density is bounded and uniformly timelike, $\tau^*$ is locally Lipschitz and solves weakly $\operatorname{div}\bigl(\rho\,\mathbf a(\nabla\tau^*)\bigr)=0$ with the flux $\mathbf a(p)=p^\sharp/q(p)$, $p^\sharp=g^{-1}p$ (Theorem~\ref{thm:EL}). The boundary values $0$ on the lower boundary graph and $1$ on the upper one are attained by themselves, almost everywhere along time lines (Corollary~\ref{cor:Dir}), and, for metrics and densities of class $C^1$, uniformly at a linear rate under the barrier hypotheses of Corollary~\ref{cor:Bar}. A classical solution with these boundary values is the maximizer over the whole class $\cM$ (Proposition~\ref{prop:Cal}). In flat space with constant density and smooth spacelike boundaries the maximizer is smooth and classical, and it remains classical of class $C^{2,\alpha}$ for small $C^{1,\alpha}$ perturbations of the metric and the density (Theorems~\ref{thm:P} and~\ref{thm:Pert}). Formally, the equation is the homogeneous $0$-d'Alembert equation of the effective metric $\rho^{2/D}g$ (\S\ref{sec:conformal}), in the framework of $p$-energies and $p$-d'Alembertians of Braun, Gigli, McCann, Ohanyan and S\"amann~\cite{BGMOS24}; regularity of its weak temporal solutions is proved by Ohanyan~\cite{Oha26} and Braun~\cite{Bra26} under their own hypotheses, which a merely continuous metric does not satisfy, and there is a probable overlap of the classical cases with the announced work of De Philippis, Gigli, McCann, Ohanyan, Picerni and Zanardini~\cite{DPGMOPZ} in Minkowski space (\S\ref{sec:max}). Beyond these cases, the existence of a classical solution was left open in version~1 of this paper. For smooth metrics and smooth positive densities, between two disjoint smooth spacelike Cauchy hypersurfaces with compact sections, it has since been proved in the companion paper~\cite[Theorems~3.6 and~4.1]{ArtC}; nothing here depends on it.

\subsection{The diamond in high dimension}
In the causal diamond $\diamond=\{|x|<1-|t|\}$ of $\R^{1,D-1}$ with uniform density, the maximizer is radial, $\tau^*_\diamond(t,x)=\theta(t-|x|,t+|x|)$, and the problem reduces to a two-dimensional one with weight $(v-u)^{D-2}$; the two null boundaries meet at the corner sphere $\Sigma_c=\{t=0,\ |x|=1\}$.

\begin{mainthm}[The causal diamond in dimension $D$]\label{mthm:F}
For every $D\ge2$, the maximizer $\tau^*_\diamond$ is unique, radial, invariant under time reversal composed with $\tau\mapsto1-\tau$, and takes the values $0$ and $1$ on the past and future null boundaries by itself, locally uniformly away from the corner sphere. As $D\to\infty$, in the rescaled null distances $\hat u=(D-2)(1+u)$ and $\hat v=(D-2)(1-v)$ to the two boundaries, where $u=t-|x|$ and $v=t+|x|$, it converges uniformly on compact sets to the Gaussian profile
\[
\Theta_\infty(\hat u,\hat v)=\Phi\Bigl(\frac{\Phi^{-1}(1-e^{-\hat u/2})+\Phi^{-1}(e^{-\hat v/2})}{\sqrt2}\Bigr),
\]
and in $L^1$ under the uniform law of the diamond. For every $D\ge3$, the maximizer is not of the form $G(a(u)+b(v))$ with $G\in C^3$, $a,b\in C^6$ and $G',a',b'>0$, in particular not of the Stouffer form of dimension two.
\end{mainthm}

This is Theorem~\ref{thm:diamondD}, Corollary~\ref{cor:diamondconc}, Theorem~\ref{thm:G} and Corollary~\ref{cor:NW}. Under the rescaled uniform law the two null distances become, as $D\to\infty$, independent exponential variables of mean two, whose distribution and survival functions give the two uniform coordinates of $\Theta_\infty$ (Figure~\ref{fig:diamond}). Theorem~\ref{thm:G} also gives a rate $O(1/D)$ for a weighted integral of the gradients in probit coordinates and a second-order expansion of the normalized maximal entropy $\max\bar\cS_D$; it concerns the deterministic maximizers and no joint limit in $N$ and $D$. The Gaussian form is thus special to dimension two among smooth separable forms, and it comes back in the limit $D\to\infty$. The last statement assumes no regularity of the maximizer: the separable representation itself supplies it (Corollary~\ref{cor:NW}); the classical regularity of $\tau^*_\diamond$ in the open diamond for $D\ge3$, left open in version~1 of this paper, has since been proved in the companion paper~\cite[Theorem~13.1]{ArtC}. A closed form at finite $D\ge3$ remains open (Problem~\ref{prob:diamondD}). For $D=3,4,5,6$, certified numerical bounds (status N) enclose $\max\bar\cS_D$ in intervals of width at most $10^{-4}$ (Proposition~\ref{prop:Fbounds}, Table~\ref{tab:Fbounds}).

The sampled ranks converge to $\tau^*_\diamond$ on compact sets away from the corner sphere, uniformly up to the jumps of $\tau^*_\diamond$ (which vanish where it is continuous), but not near it: near every point of $\Sigma_c$ uniform concentration at exponential rate fails, and for $D\ge4$ even uniform convergence in probability fails there, with positive probability over the sprinkling (Proposition~\ref{prop:diamondranks}); for $D=2$ and $D=3$ the question is open.

\subsection{Prior work}\label{sec:credits}
The method, a local entropy per point, a variational principle and concentration, is that of Cohn, Kenyon and Propp~\cite{CKP01} for domino tilings and of Sj\"ostrand~\cite{Sjo22} for locally uniform permutations. Our calibrations (Proposition~\ref{prop:Cal} and the conjugate function of \S\ref{sec:sid}) have the form of Sj\"ostrand's certificate~\cite[Theorem~5.5]{Sjo22}. Assuming his function $\Phi$ strictly concave on $[0,\sqrt2]$, Sj\"ostrand shows that two maximizers of his functional have the same partial derivatives almost everywhere on the zone $0<u_xu_y<\rho$~\cite[Proposition~12.4]{Sjo22}, and obtains uniqueness for rhombi with constant density, in the range of slopes specified there~\cite[Proposition~12.7]{Sjo22}, below the end of that range by combining this with a rigidity lemma for an everywhere differentiable map with non-vanishing partial derivatives and rectangular image~\cite[Lemma~12.5]{Sjo22} (through his Lemma~12.6); our uniqueness arguments need no regularity of the maximizer, and in the square they hold for every density of finite entropy (Corollary~\ref{cor:U2}). The limit shape of uniform linear extensions of a product of two chains of equal length, that is of random square Young tableaux, is due to Pittel and Romik~\cite[Theorem~1(i) of the arXiv version]{PR07}. The square with free sides is a degenerate two-corner analogue of the mixed-boundary problem of Abrams and Kenyon~\cite[\S5.3]{AK17}, and the hodograph linearization of \S\ref{sec:tip} is that of Kenyon and Prause~\cite[\S5]{KP22}. Al-Jiddah~\cite{AJ26}, in his work on volume time, derived under three stated assumptions, with many births in every cell, a profile functional $\gamma\rho\int\sqrt{-g}\ln q+c_\mathrm{AJ}N$~\cite[Prop.~6.4, (6.5)]{AJ26}, and estimated $\gamma=0.505\pm0.030$ from the scaling of the birth step and $\gamma=0.500\pm0.005$ (stat) $\pm0.012$ (extrapolation) from ordering fluctuations in $1+1$ dimensions~\cite[(6.11)--(6.12)]{AJ26}. Our local entropy gives the leading coefficient $\gamma=\frac12$ in the settings of Theorem~\ref{mthm:A} (Remark~\ref{rem:flat}) and adds the term in $\ln\rho$; the first-principles calculation of his exponent $\alpha$ and the discreteness corrections to $\gamma$ asked for in~\cite[\S7.3, item~6]{AJ26} remain outside this result. He also stated Conjecture~7.1 and computed a finite-element approximation for the square~\cite[\S4.6]{AJ26}. Brightwell~\cite{Bri92} studied the width and the number of linear extensions of random $k$-dimensional orders, and bounded the number of linear extensions of random two-dimensional orders from below~\cite[Corollary~4]{Bri92}, and Brightwell and \L{}uczak~\cite{BL11,BL12,BL16} studied the uniform measure on linear extensions of causal sets and of sprinklings. Bombelli, Henson and Sorkin~\cite[Theorem~1]{BHS09} showed that there is no measurable equivariant map from sprinklings to the hyperboloid; here, for almost every sprinkling of the future light cone, there is no order-invariant measure at all, with no assumption on a rule that would choose it. The Gaussian sum $\sum_i\Phi^{-1}(x_i)$ also appears in a different model: for $n$ uniform points of $[0,1]^d$ conditioned to form an antichain, Elvey Price and Park prove convergence in probability, in Hausdorff distance, to the closure in $[0,1]^d$ of the hypersurface $\{\sum_i\Phi^{-1}(x_i)=0\}$~\cite[Theorem~1.2]{EPP26}. To our knowledge, the closed form of Theorem~\ref{mthm:C} and its rates, a proof of the variational principle for continuous metrics and for causally convex regions, the large deviation principles and the exact stability profile of Theorem~\ref{mthm:D}, the leaf part of Al-Jiddah's conjecture without existence hypothesis, the diamond results of Theorem~\ref{mthm:F} and the answers of Theorem~\ref{mthm:B} are new. Precise credits for the tools are given where they are used.

\subsection{Ideas of the proofs}
(1) \emph{Local entropy.} Stanley's formula turns counting into a volume. Following the strategy of Cohn, Kenyon and Propp and of Sj\"ostrand, we cut the region into thin slabs; sub-additivity gives the constant $c_D$, and Lorentz boosts and the scaling of labels force the integrand $\frac12\ln q$ and the correction $-\frac1D\ln\rho$ (\S\ref{sec:local}). (2) \emph{Variational principle.} A lower bound by slicing a smooth profile and an upper bound by a local block argument; to pass to a continuous metric we approximate causal profiles on compact sets with widening cones and control the blocks whose gradients approach the null cone (\S\ref{sec:conc}). (3) \emph{Uniqueness without regularity.} The maximizer is identified through its push-forward of the measure and a lattice argument, with no differential equation (\S\ref{sec:max}). (4) \emph{The exact shape.} In probit coordinates the square problem slices into one-dimensional Gaussian problems (\S\ref{sec:shape}), and a conjugate problem certifies the maximizer for every density (\S\ref{sec:sid}). (5) \emph{The first born.} Near the corner the profile $\tau^*$ of Theorem~\ref{mthm:C} is almost invariant under boosts (Figure~\ref{fig:boost}), hence, for fixed boosts, the first-element laws of the original and boosted windows of one sprinkling are close in mean total variation (Theorem~\ref{thm:boost-stability}), and a law on the line that is almost invariant under a translation gives little mass to every window; a special case of a correlation inequality of Chan and Pak~\cite[Theorem~3.4]{ChP23} shows that the mass $|A|\,p_A(\{m\})$ of a minimal point $m$ grows with the ideal $A$ (Lemma~\ref{lem:monotone-mass}), and a mass transport argument handles all ideals at once (\S\ref{sec:firstborn}). In the cone the explicit shape is not available: the proofs combine the profile of the diamond, localized near the null boundary by an explicit barrier, the boost invariance of the Poisson process, made quantitative by a decorrelation estimate in Fock space through the covariance identity of Last and Penrose~\cite[Theorem~1.1, (1.5)]{LP11}, and the counting of the quadrant, carried out on a compact hyperbolic quotient (\S\ref{sec:cone}).

\subsection{Organization}
Section~\ref{sec:setting} fixes the setting and the notation (Table~\ref{tab:scope} summarizes the settings, the hypotheses and the results, and Table~\ref{tab:notation} the notation). Part~I (\S\S\ref{sec:local}--\ref{sec:aj}) proves the general theory: the local entropy and the constant $c_D$ (\S\ref{sec:local}), the variational principle and concentration (\S\ref{sec:conc}), the maximizer and its Euler--Lagrange equation (\S\ref{sec:max}), large deviations (\S\ref{sec:dev}) and Al-Jiddah's conjecture (\S\ref{sec:aj}). Part~II (\S\S\ref{sec:shape}--\ref{sec:tip}) treats exact shapes: the square (\S\ref{sec:shape}), its duality (\S\ref{sec:sid}), the causal diamond in dimension $D$ (\S\ref{sec:diamond}), the exact stability profile (\S\ref{sec:stab}) and the tip (\S\ref{sec:tip}), where a weighted law of the gradient of the deterministic profile near the past tip evolves by a normal-inverse-Gaussian semigroup; this law is not the law of the first born. Part~III (\S\S\ref{sec:firstborn}--\ref{sec:cone}) is about the first born, in the quadrant and in the light cone; its inputs are listed in the guide below. Section~\ref{sec:open} lists open problems, and the appendices contain the insertion cost (Appendix~\ref{app:insertion}), the proof of the rate for cylindrical slabs, Theorem~\ref{thm:rate} (Appendix~\ref{app:rate}), the proof of the quantitative concentration (Appendix~\ref{app:QC}) and tools for the cone (Appendix~\ref{app:cone}). The companion paper~\cite{ArtC}, published after version~1 of this one, builds on it and studies the regularity and the discontinuities of the maximizer. No proof of the present paper uses it.

\emph{Guide to the main proofs.} Theorem~\ref{mthm:A} uses \S\S\ref{sec:local}--\ref{sec:max} and Appendix~\ref{app:insertion}, with \S\ref{sec:dev} for the ranks and the uniform value law. Theorem~\ref{mthm:B} is proved in \S\S\ref{sec:firstborn}--\ref{sec:cone}, with Appendix~\ref{app:cone}; its inputs are Lemma~\ref{lem:Q}, Theorems~\ref{thm:conc2} and~\ref{thm:N}(b), Lemma~\ref{lem:labels-ranks}, Theorem~\ref{thm:shape}, and Theorem~\ref{thm:diamondD} and Corollary~\ref{cor:diamondconc} for the diamond; Proposition~\ref{prop:sample-tip} also uses Lemma~\ref{lem:GC} and Theorem~\ref{thm:LDP-ranks}, and the rates of \S\ref{sec:rates} add Theorem~\ref{thm:QC}. Theorem~\ref{mthm:C} combines \S\S\ref{sec:conc}, \ref{sec:dev} and~\ref{sec:shape}; its quantitative bounds (Theorem~\ref{thm:QC}, proved in Appendix~\ref{app:QC}) also use \S\S\ref{sec:local} and~\ref{sec:stab} and Appendix~\ref{app:rate}. For Theorem~\ref{mthm:D}, \S\ref{sec:dev} gives the large deviation principles, \S\ref{sec:stab} proves the stability using \S\S\ref{sec:max} and~\ref{sec:sid} and Lemma~\ref{lem:L1d}, and \S\ref{sec:Rkappa} gives the sharp constant of the square. Theorem~\ref{mthm:E} uses \S\S\ref{sec:conc}, \ref{sec:max} and~\ref{sec:aj}, and Theorem~\ref{mthm:F} is proved in \S\ref{sec:diamond} from \S\S\ref{sec:conc}, \ref{sec:max} and~\ref{sec:shape}. Section~\ref{sec:tip} studies the deterministic tip separately. Two dependencies are not in the order of the sections: in the square, Theorem~\ref{thm:strongdual} and Lemma~\ref{lem:F3} feed Theorem~\ref{thm:stab}, which in turn gives Corollary~\ref{cor:U2}; and the proof of Theorem~\ref{thm:QC} in Appendix~\ref{app:QC} uses Theorem~\ref{thm:stab}. Proposition~\ref{prop:H} assumes Hypothesis~\ref{hyp:Hloc} and is not used for the six main results. No proof relies on a conjecture or on a numerical optimization; the certified intervals of Proposition~\ref{prop:Fbounds} are separate numerical results.

\clearpage
\tableofcontents
\clearpage
\section{Setting}\label{sec:setting}

\subsection{Sprinklings, linear extensions and the order polytope}
Let $(M,g)$ be a time-oriented Lorentzian manifold of dimension $D\ge2$ and $\cR\subset M$ a region whose causal order $\preccurlyeq_g$ is defined by future causal curves contained in $\cR$; the three settings in which we work are fixed in \S\ref{sec:settings}. Let $\rho$ be a probability density with respect to $d\mathrm{vol}_g$ on $\cR$, and $\mu=\rho\,d\mathrm{vol}_g$. A \emph{sprinkling} is the finite poset $(X_N,\preccurlyeq_g)$, where $X_N$ consists of $N$ independent points with law $\mu$. A \emph{Poisson sprinkling} of intensity $n$ is a Poisson process $\Pi_n$ with intensity measure $n\mu$; we write $N$ for a number of points, fixed or equal to $|\Pi_n|$, and $n$ for an intensity.

A linear extension of a finite poset $S$ is a total order compatible with it; we think of it as the order in which the points of $S$ are born, and write $e(S)$ for the number of linear extensions. Let
\[
\cO(S)=\{\lambda\in[0,1]^S:\ \lambda_a\le\lambda_b\text{ whenever }a\preccurlyeq b\}
\]
be the order polytope. Stanley's formula $e(S)=|S|!\vol\cO(S)$~\cite[Corollary~4.2]{Sta86} has a probabilistic form: a uniform point $\lambda$ of $\cO(S)$ is a uniform linear extension $L$ together with the order statistics of an i.i.d.\ uniform sample, independent of $L$, placed along it (Lemma~\ref{lem:labels-ranks}). Hence, by the Dvoretzky--Kiefer--Wolfowitz inequality with Massart's constant~\cite{Mas90}, the labels $\lambda_x$ and the normalized ranks $\mathrm{rank}_L(x)/N$ differ uniformly by $O_{\P}(N^{-1/2})$, and for a fixed tolerance the probability of a larger deviation is exponentially small in $N$. This decomposition is elementary and probably folklore. For a finite $X\subset\cR$, $\lambda\in\cO(X)$ and a linear extension $L$ of $X$, the \emph{label profile} and the \emph{rank profile} are
\[
\tau_\lambda(z)=\max\{\lambda_x:\ x\in X,\ x\preccurlyeq z\},\qquad \tau_L(z)=\max\{\mathrm{rank}_L(x)/|X|:\ x\in X,\ x\preccurlyeq z\},
\]
with $\max\emptyset=0$; we write $x\prec y$ for $x\preccurlyeq y$, $x\ne y$. Both are defined everywhere and non-decreasing for $\preccurlyeq_g$. We write
\[
F_N=\frac1N\Bigl[\ln\vol\cO(X_N)+\frac1DN\ln N\Bigr],\ \text{so that}\ \ln e(X_N)=\ln N!-\frac1DN\ln N+NF_N .
\]

\subsection{The three settings}\label{sec:settings}
Every statement of this paper names its setting, or its hypotheses, among the following. Table~\ref{tab:scope} lists what is proved in each.

\paragraph{(Slab).} Let $\mathbb T=(\R/L\mathbb Z)^{D-1}$ and
\[
\cR=\{(t,x)\in\R\times\mathbb T:\ F_0(x)\le t\le F_1(x)\},\qquad F_0<F_1\ \text{of class }C^1 .
\]
\begin{itemize}
\item[$(H_g)$] $g$ is a continuous Lorentzian metric on a neighborhood $U$ of $\bar\cR$, for which $\partial_t$ is future timelike, the cones of $g$ are contained in $\{|dx|\le c_g\,dt\}$, and the two boundary pieces $\Sigma_i=\{t=F_i(x)\}$ are spacelike;
\item[$(H_\rho)$] $\rho$ is a probability density with respect to $d\mathrm{vol}_g$ on $\cR$, continuous on $\bar\cR$, with $0<\rho_{\min}\le\rho\le\rho_{\max}$.
\end{itemize}
No regularity of $g$ beyond continuity is assumed. A \emph{future causal curve} is a locally Lipschitz curve whose velocity lies almost everywhere in the closed future cone of $g$, and $z\preccurlyeq_gz'$ means that $z=z'$ or that a future causal curve contained in $\cR$ joins $z$ to $z'$. This is the class of curves used in all the proofs below; for continuous metrics the class matters for chronological notions, which we do not use, and the convention for timelike curves is fixed where it is needed (Corollary~\ref{cor:jumps}). There is a constant cone $K_0=\{|v_x|\le c'v_t\}$ contained in the cones of $g$ on a neighborhood of $\bar\cR$. The measure $\mu$ has the coordinate density $w=\rho\sqrt{|\det g|}$, and $w_{\min}\le w\le w_{\max}$ with positive constants. Tori are used for definiteness.

\begin{remark}[Causal convexity of the slab]\label{rem:slabconvex}
Since $\Sigma_i$ is spacelike and compact, $d(t-F_i)$ is uniformly future timelike on a neighborhood $V_i$ of $\Sigma_i$ (not necessarily on all of $U$), so along a future causal curve, parametrized by $t$ after its pauses are removed, $t-F_i$ is strictly increasing near each of its zeros. Hence each zero is a strict up-crossing, there is at most one, and a future causal curve with both endpoints in $\cR$ cannot leave $\cR$ and re-enter it. So $\cR$ is causally convex in $U$ and $\preccurlyeq_g$ is the restriction of the causal order of $U$.
\end{remark}

\paragraph{(Convex).} Let $\mathbb M=\R^{1,D-1}$, $D\ge2$.
\begin{itemize}
\item[$(H_R)$] $\cR\subset\mathbb M$ is a non-empty bounded open set, causally convex: $x,y\in\cR$ and $x\preccurlyeq y$ imply $J^+(x)\cap J^-(y)\subset\cR$;
\item[$(H_\rho)$] $\rho$ is a continuous probability density on $\bar\cR$ with $0<\rho_{\min}\le\rho\le\rho_{\max}$ (the hypothesis of (Slab), with $g=\eta$).
\end{itemize}
The boundary may be null in places, and the two boundary graphs may meet. The causal diamond $\diamond_D=\{|x|<1-|t|\}$ is such a region; so is its copy $\diamond_0$ with past tip at the origin. By the conformal reduction of \S\ref{sec:conformal}, a continuous density on a region of Minkowski space is the same problem as a uniform density for the conformally flat metric $\rho^{2/D}\eta$.

\begin{lemma}[Structure]\label{lem:L0}
A non-empty bounded open set $\cR\subset\mathbb M$ is causally convex if and only if $\cR=\{(t,x):H(x)<t<G(x)\}$ with $H,G$ $1$-Lipschitz, and then one can take $G(x)=\sup_{y\in \cR}(t_y-|x-x_y|)$, $H(x)=\inf_{y\in \cR}(t_y+|x-x_y|)$. In that case every timelike or null line meets $\cR$ in an interval, the intrinsic causal order of $\cR$ is the restriction of that of $\mathbb M$, and $|N_r(\partial \cR)|\le C_\partial r$ for $r\le1$.
\end{lemma}

\begin{proof}
The chronological past and future of $\cR$ are $I^-(\cR)=\{t<G\}$ and $I^+(\cR)=\{t>H\}$. If $\cR$ is causally convex and $y'\ll z\ll y$ with $y,y'\in \cR$, then $z\in J^+(y')\cap J^-(y)\subset \cR$; with openness this gives $\cR=I^-(\cR)\cap I^+(\cR)$. Conversely, if $x\preccurlyeq z\preccurlyeq y$ with $x,y$ in $\{H<t<G\}$, then, writing $z_x,y_x$ for the spatial coordinates of $z,y$, $t_z\le t_y-|z_x-y_x|<G(y_x)-|z_x-y_x|\le G(z_x)$, and similarly for $H$. The segment between two causally related points of $\cR$ is causal, hence in $\cR$, which gives the statements on lines and on the order. A point at distance at most $r$ from $(G(y),y)$ satisfies $|x-y|\le r$ and $|t-G(x)|\le2r$, so $|N_r(\partial \cR)|\le8r|\pi_x(\cR)+B_1|$.
\end{proof}

A timelike boundary is impossible: a cylinder $\{|x|<1,0<t<2\}$ is not causally convex.

\paragraph{(Square).} In light-cone coordinates $u,v$ a causal diamond of $1+1$ Minkowski space is the unit square $Q=(0,1)^2$ with the product order, and a uniform sprinkling is a random two-dimensional order~\cite{Win85}. Two regimes of densities are used, and each statement names its own:
\begin{itemize}
\item[$(H^\square_\rho)$] $\rho$ is a probability density on $Q$ with $0<\rho_{\min}\le\rho\le\rho_{\max}$, continuous at almost every point;
\item[$(\mathcal D)$] $\rho\in\mathcal D$, the probability densities on $Q$ with $\int\rho|\ln\rho|<\infty$, possibly vanishing on open sets.
\end{itemize}
(Square) is the case $D=2$ of (Convex) after the change of coordinates $t=(u+v)/\sqrt2$, $x=(v-u)/\sqrt2$, for which $\eta=2\,du\,dv$ and $d\mathrm{vol}_\eta=du\,dv$, except that $(H^\square_\rho)$ asks continuity only almost everywhere and $\mathcal D$ allows densities that vanish or are unbounded.

\paragraph{Modes of convergence.} In Parts~I and~II, $X_N$ consists of independent points, the statements hold almost surely in the sequence $(X_N)$ and concern the conditional law of $\lambda$ or $L$ given $X_N$; for a Poisson sprinkling of intensity $n$ one conditions on the number of points, and the almost sure statements as $N\to\infty$ transfer to convergence in probability as $n\to\infty$: for each fixed test, an almost sure limit gives convergence in probability as $N\to\infty$ for the model with $N$ points, and mixing over the number of points, which tends to infinity in probability, preserves it (Lemma~\ref{lem:depois} quantifies this for $\Psi_N$). Theorem~\ref{thm:KD} is itself stated in probability. In Part~III the point process is Poisson of unit intensity on an unbounded domain, and limits are taken as the scale $s\to\infty$ or the size of ideals tends to infinity; the mode (almost sure, in probability, in mean) is stated with each result.

\begin{table}[tbp]\centering\footnotesize\setlength{\abovecaptionskip}{0pt}\setlength{\belowcaptionskip}{6pt}\setlength{\tabcolsep}{4pt}
\caption{Settings and scope. Each statement gives its exact hypotheses; the principles for profiles hold for almost every sampled sequence, conditionally on it, except the smoothed leaves (Theorem~\ref{thm:KD}: in probability, jointly over the sprinkling and the extension). The two rows of the third block (quadrant and light cone) concern one infinite Poisson process; the mode of convergence (almost surely, in mean, in probability) is stated with each result.}\label{tab:scope}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{8.13cm}@{}}
\toprule
Setting & Hypotheses & Results \\
\midrule
\multicolumn{3}{@{}l}{\emph{Independent sampling: $N$ points of law $\mu=\rho\,d\mathrm{vol}_g$}}\\[1pt]
(Slab) & $(H_g)$, $(H_\rho)$ & counting and concentration (Theorems~\ref{thm:BD}, \ref{thm:AD}); uniqueness (Theorem~\ref{thm:UD}); Euler--Lagrange equation and boundary values, under their additional hypotheses (Theorem~\ref{thm:EL}, Corollaries~\ref{cor:Dir}, \ref{cor:Bar}); large deviations of labels, ranks and fronts (Theorems~\ref{thm:LDP-labels-slab}, \ref{thm:LDP-ranks}, \ref{thm:LDP-fronts}, \ref{thm:rate-split}); smoothed leaves (Theorem~\ref{thm:KD}; a conditional version for fixed $N$ in Corollary~\ref{cor:KDexp}); exact stability and exponent (Theorem~\ref{thm:stab}, Corollary~\ref{cor:stab-exponent}); ranks cost strictly more (Theorem~\ref{thm:ranks-more}) \\
(Slab), classical & flat, constant density, smooth spacelike boundaries; small $C^{1,\alpha}$ perturbations & classical maximizer and local volume slicing (Theorems~\ref{thm:P}, \ref{thm:Pert}, Corollary~\ref{cor:AJclassical}) \\
(Convex) & $(H_R)$, $(H_\rho)$ & counting, concentration, uniqueness and label large deviations (Theorem~\ref{thm:N}); ranks and fronts (Theorems~\ref{thm:LDP-ranks}, \ref{thm:LDP-fronts}, \ref{thm:rate-split}); exact stability and exponent (Theorem~\ref{thm:stab}, Corollary~\ref{cor:stab-exponent}); ranks cost strictly more (Theorem~\ref{thm:ranks-more}) \\
(Square) & $(H^\square_\rho)$ & counting and concentration (Theorems~\ref{thm:Bprime}, \ref{thm:conc2}); large deviations of labels, ranks and fronts (Theorems~\ref{thm:Cprime}, \ref{thm:LDP-ranks}, \ref{thm:LDP-fronts}, \ref{thm:rate-split}); exact stability and exponent (Theorem~\ref{thm:stab}, Corollary~\ref{cor:stab-exponent}); ranks cost strictly more (Theorem~\ref{thm:ranks-more}) \\
(Square), truncation & the hypotheses of Theorem~\ref{thm:trunc} & counting (Theorem~\ref{thm:trunc}) \\
(Square), $\rho=1$ & uniform & exact shape and rates (Theorems~\ref{thm:shape}, \ref{thm:QC}, Appendix~\ref{app:QC}); exact rank cost near zero (Theorem~\ref{thm:Rkappa}); the tip (Theorem~\ref{thm:tip}) \\
Diamond $\diamond$, $D\ge2$ & uniform & radial maximizer, concentration, and ranks away from the corner sphere up to the jumps of $\tau^*_\diamond$ (Theorem~\ref{thm:diamondD}, Corollary~\ref{cor:diamondconc}, Proposition~\ref{prop:diamondranks}); limit $D\to\infty$ (Theorem~\ref{thm:G}); exact stability (Theorem~\ref{thm:stab}); ranks cost strictly more (Theorem~\ref{thm:ranks-more}); for $D\ge3$, no form $G(a(u)+b(v))$ with $G\in C^3$, $a,b\in C^6$, $G',a',b'>0$ (Corollary~\ref{cor:NW}) \\
\midrule
\multicolumn{3}{@{}l}{\emph{Deterministic statements, square of finite entropy}}\\[1pt]
(Square), finite entropy & $\rho\in\mathcal D$ & deterministic statements only: duality and uniqueness $\rho$-a.e.\ (Theorems~\ref{thm:weakdual}, \ref{thm:strongdual}, Corollary~\ref{cor:U2}); exact stability (Theorem~\ref{thm:stab}) and ranks cost strictly more (Theorem~\ref{thm:ranks-more}); no sampling principle is claimed in this row \\
\midrule
\multicolumn{3}{@{}l}{\emph{One Poisson process of unit intensity on an unbounded region}}\\[1pt]
Quadrant & Poisson, unit intensity, product order & all ideals and no invariant history (Theorem~\ref{thm:noconc2}, Corollary~\ref{cor:nohistory2}); $q_s\to0$ and rates (Corollary~\ref{cor:qs}, Theorems~\ref{thm:qs-mean}, \ref{thm:qs-as}) \\
Future light cone, $D\ge3$ & Poisson, unit intensity, origin fixed & all ideals and no invariant history (Theorem~\ref{thm:cone-noconc}, Corollary~\ref{cor:cone-nohistory}); oldest point and escape (Corollaries~\ref{cor:cone-oldest}, \ref{cor:cone-escape}); angular law in probability (Theorem~\ref{thm:cone-angular}); tools in Appendix~\ref{app:cone} \\
\midrule
\multicolumn{3}{@{}l}{\emph{Numerical results (status N)}}\\[1pt]
Diamond $\diamond$, $D=3,\dots,6$ & uniform & certified numerical enclosures of $\max\bar\cS_D$ (Proposition~\ref{prop:Fbounds}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The functional}\label{sec:functional}
Let $\cM$ be the set of functions $\tau:\cR\to[0,1]$ that are non-decreasing for $\preccurlyeq_g$ ($\cM_D$ in (Slab), $\cM_R$ in (Convex), $\cA$ in (Square)); in compactness statements they are identified modulo null sets, and any everywhere non-decreasing representative may be used (Proposition~\ref{prop:Rep}). No boundary condition is imposed: the boundary values come by themselves (\S\ref{sec:max}). Such functions are non-decreasing along $D$ independent constant timelike vector fields of a chart, hence of locally bounded variation in $\cR^\circ$, and $D\tau$ is a measure with values in the closed future cone; let $\nabla\tau$ be the density of its absolutely continuous part (by the slicing theory of $BV$ functions~\cite[\S3.11]{AFP00} it agrees almost everywhere with the partial derivatives of Lemma~\ref{lem:meas}, used for the square). We write $\nabla\tau$ for this density, which is a covector field (the differential of $\tau$ where it exists), and $(\nabla\tau)^\sharp$ for the vector obtained with $g^{-1}$ when a vector is needed, as in a divergence or a normal. For a covector $p$ in the closed future cone let $q(p)=g^{-1}(p,p)\ge0$. For a density with $\int\rho|\ln\rho|\,d\mathrm{vol}_g<\infty$ put
\[
\cS_\rho[\tau]=\int_\cR\rho\Bigl[\frac12\ln q(\nabla\tau)-\frac1D\ln\rho\Bigr]d\mathrm{vol}_g\in[-\infty,\infty),\qquad\ln0=-\infty,\quad0\ln0=0,
\]
the integrand being taken as $0$ where $\rho=0$, and $\cS_\rho^*=\sup_\cM\cS_\rho$. In \S\S\ref{sec:conc}--\ref{sec:max} the density is bounded above and below, except in Lemmas~\ref{lem:usc} and~\ref{lem:VF}, the uniqueness part of Theorem~\ref{thm:conc2} and Theorems~\ref{thm:UD}, \ref{thm:Usquare} and~\ref{thm:trunc}, which state their own hypotheses on the density (among them $\rho>0$ almost everywhere or $\int\rho|\ln\rho|<\infty$, according to the statement). The value $+\infty$ is excluded: on the compact region $\cR$, $q(p)\le C|p|^2$, and the Fenchel inequality $\rho y\le e^y+\rho\ln\rho-\rho$ with $y=\ln^+|\nabla\tau|$ gives $\int\rho\ln^+|\nabla\tau|\le|\cR|+|D\tau|(\cR)+\int\rho\ln\rho$ up to constants depending on the chart and on $C$, which is finite since $|D\tau|(\cR)<\infty$ (Lemma~\ref{lem:prof}). Without the entropy condition the functional can be $+\infty$: for $\rho(t)=\one_{0<t<e^{-1}}/(t\ln^2(1/t))$ on a flat slab with $|\mathbb T|=1$ and $\tau=\int_0^t\rho$, one has $q(\nabla\tau)=\rho^2$ and $\cS_\rho[\tau]=(1-\frac1D)\int\rho\ln\rho=+\infty$.

The heuristic behind $\cS_\rho$ is a local entropy count: near a point where the labels are close to an affine function with gradient $p$ and the points have density $N\rho$, the log-volume per point is $\frac12\ln q(p)-\frac1D\ln(N\rho)+c_D$, where $c_D$ is a universal constant. The two symmetries behind this form are the rescaling of labels, which multiplies volumes by a constant per point, and the Lorentz boosts, which preserve the Poisson process and the order. Section~\ref{sec:local} makes this precise, and Section~\ref{sec:conc} shows $F_N\to c_D+\cS_\rho^*$ almost surely under the respective hypotheses of Theorems~\ref{thm:BD}, \ref{thm:Bprime}, \ref{thm:N}(a) and~\ref{thm:trunc}, where the supremum is attained (\S\ref{sec:max}).

\subsection{Conformal reduction}\label{sec:conformal}
Let $\rho>0$ and $\tilde g=\rho^{2/D}g$; for a positive continuous $\rho$ this is a continuous Lorentzian metric, and for a merely measurable $\rho$ the identities below hold almost everywhere as algebraic identities between the integrands. Then $d\mathrm{vol}_{\tilde g}=\rho\,d\mathrm{vol}_g$ and $q_{\tilde g}(p)=\rho^{-2/D}q_g(p)$, so $\frac12\ln q_{\tilde g}=\frac12\ln q_g-\frac1D\ln\rho$ and
\begin{equation}\label{eq:conformal}
\cS_\rho[\tau]=\int_\cR\frac12\ln q_{\tilde g}(\nabla\tau)\,d\mathrm{vol}_{\tilde g}.
\end{equation}
For continuous $\rho$ the causal order is unchanged, since $\tilde g$ and $g$ have the same cones; for measurable $\rho$ only the identity of the integrands is claimed, and it suffices. Thus a sprinkling of density $\rho$ for $g$ and a uniform sprinkling for $\tilde g$ have the same continuum problem, and the term $-\frac1D\rho\ln\rho$ is exactly what makes this true. The functional on the right of~\eqref{eq:conformal} is the opposite of the $0$-energy (logarithmic case) of the $p$-energies of Braun, Gigli, McCann, Ohanyan and S\"amann~\cite{BGMOS24}, whose integrand for $p=0$ is $-\log|v|$ in their convention: maximizing $\cS_\rho$ is minimizing their energy for $\tilde g$. With the flux $\mathbf a(p)=p^\sharp/q(p)$, the Euler--Lagrange equation
\begin{equation}\label{eq:ELD}
\operatorname{div}_g\bigl(\rho\,\mathbf a(\nabla\tau)\bigr)=0
\end{equation}
is, formally, the homogeneous $0$-d'Alembert equation of $\tilde g$. Regularity of its weak temporal solutions is proved by Ohanyan~\cite{Oha26} and Braun~\cite{Bra26} under their own hypotheses (in particular H\"older-regular metrics $C^{k,\alpha}$, $0<\alpha<1$, for the regularity statement of~\cite{Bra26}), which a merely measurable $\rho$ or a merely continuous $g$ does not satisfy; we quote these results only where the hypotheses hold (\S\ref{sec:max}). What the counting problem adds is a maximization over all causal functions, without boundary condition and without regularity. In dimension $2$ every smooth Lorentzian metric is locally conformally flat (for merely continuous metrics this can fail, and only the conformal change by a given positive factor is used here), so for smooth data a density is the same thing as a curved metric.

\subsection{The square}\label{sec:squaresetting}
In the null coordinates $u,v$ of (Square), $q(\nabla\tau)=2\tau_u\tau_v$ and $d\mathrm{vol}=du\,dv$, so that $\rho=1$ is the uniform probability density. Let $\cA$ be the set of functions $\tau:(0,1)^2\to[0,1]$ that are non-decreasing in each variable, and more generally $\cA_d$ for $(0,1)^d$ or $\R^d$. Such functions need not be Borel, but they are Lebesgue measurable, and their partial derivatives exist almost everywhere (Lemma~\ref{lem:meas}). For the square it is convenient to drop the factor $\frac12$ and the constant: we use\[\mathcal J_\rho[\tau]=\int_Q\rho\ln\frac{\tau_u\tau_v}{\rho}\,du\,dv,\qquad \mathcal J_\rho=2\cS_\rho-\ln2,\qquad J(\rho)=\sup_\cA\mathcal J_\rho=2\cS_\rho^*-\ln2,\]and, for $\rho=1$, $\mathcal J=\mathcal J_1$, $\mathcal J[\tau]=\iint\ln(\tau_u\tau_v)\,du\,dv$. Statements about the square (Sections~\ref{sec:shape}--\ref{sec:sid} and the square cases of Sections~\ref{sec:conc}--\ref{sec:dev}) are written with $\mathcal J_\rho$; statements in the other settings use $\cS_\rho$ only. The local constant of the square is $c_\square=c_2+\frac12\ln2$ (see the end of \S\ref{sec:slab}).

\begin{lemma}[Measurability]\label{lem:meas}
Let $U\subset\R^d$ be an up-set for the product order (if $x\in U$ and $y\ge x$ coordinatewise, then $y\in U$). Then $\partial U$ is Lebesgue-null, so $U$ is Lebesgue measurable. The same holds for an up-set $U$ of an open box $B$, since $\uparrow U=\{y\in\R^d:y\ge x\text{ for some }x\in U\}$ is an up-set of $\R^d$ with $\uparrow U\cap B=U$. Consequently every $\tau$ non-decreasing in each variable on an open box is Lebesgue measurable, its partial derivatives $\partial_i\tau$ exist and are finite almost everywhere, and they are Lebesgue measurable.
\end{lemma}

\begin{proof}
Let $e=(1,\dots,1)/\sqrt d$ and, for $s\in e^\perp$, $h(s)=\inf\{t:s+te\in U\}\in[-\infty,\infty]$. If $t>h(s)$, pick $t'\in(h(s),t)$ with $s+t'e\in U$; every point of a small ball around $s+te$ is coordinatewise above $s+t'e$, hence in $U$. If $t<h(s)$, the same argument applied to the complement, which is a down-set, shows that $s+te$ is interior to the complement. So $\partial U$ meets each line $s+\R e$ in at most one point. Since $\partial U$ is closed, Fubini in the orthonormal coordinates $(s,t)$ shows that it is null, and $U=\operatorname{int}U\cup(U\cap\partial U)$ is Lebesgue measurable. The super-level sets of $\tau$ are up-sets, so $\tau$ is Lebesgue measurable. On every line parallel to an axis, $\tau$ is monotone, hence differentiable almost everywhere. For a non-decreasing $f$, the upper and lower Dini quotients over real increments $h\downarrow0$ coincide with those over rational increments: choose rational $h_1<h<h_2$ with $h_2/h_1\le1+\varepsilon$, so that $(f(x+h_1)-f(x))/h_2\le(f(x+h)-f(x))/h\le(f(x+h_2)-f(x))/h_1$. So the four Dini derivatives in direction $i$ are countable limits superior and inferior of Lebesgue measurable functions. The set where they are not equal and finite is therefore measurable, and it is null on every line parallel to the axis (on the box $B_m=\{x:x+\frac1me_i\in B\}$ for increments $h\le\frac1m$; negative increments, that is left Dini derivatives, are treated in the same way), hence null by Fubini for the completed product measure.
\end{proof}

The bound $\tau\le1$ is essential: $\mathcal J[\lambda\tau]=\mathcal J[\tau]+2\ln\lambda$. Formally, that is for a smooth maximizer with $\tau_u,\tau_v>0$ for which the first variation can be taken in all directions compatible with the constraints, the Euler--Lagrange equation and the natural boundary conditions are
\begin{equation}\label{eq:EL}
\partial_u\Bigl(\frac1{\tau_u}\Bigr)+\partial_v\Bigl(\frac1{\tau_v}\Bigr)=0,\qquad \frac1{\tau_u}=0\ \text{on } u\in\{0,1\},\qquad \frac1{\tau_v}=0\ \text{on } v\in\{0,1\}.
\end{equation}
The field $F=(1/\tau_u,1/\tau_v)$ is divergence free and tangent to the open sides. These conditions are not used as hypotheses: \S\ref{sec:max} proves what is needed for the maximizer itself, and Theorem~\ref{thm:shape} gives it explicitly for $\rho=1$.

\paragraph{A heuristic first look at the tip.} Put $\vartheta=-\ln(uv)$, $\zeta=\frac12\ln(u/v)$ and $\tau=uv/Z$. In these variables~\eqref{eq:EL} becomes, exactly,
\[
\partial_a\Bigl[\frac{Z^2}{Z-Z_a}\Bigr]+\partial_b\Bigl[\frac{Z^2}{Z-Z_b}\Bigr]=0,\qquad a=\ln u,\ b=\ln v.
\]
For slowly varying $Z$, the linear part is $Z_{\vartheta\vartheta}-Z_\vartheta+\frac14Z_{\zeta\zeta}=0$. The Fourier modes $e^{ik\zeta+\lambda\vartheta}$ have $\lambda^2-\lambda-k^2/4=0$. The branch $\lambda_+\approx1+k^2/4$ grows towards the tip ($\vartheta\to\infty$) and is excluded there; it describes a boundary layer of width $O(1)$ in $\vartheta$ near the cut where the heuristic starts. The branch $\lambda_-\approx-k^2/4$, valid for $|k|\ll1$, that is for slow variation in $\zeta$, is diffusive. Away from the layer,
\begin{equation}\label{eq:heat}
Z_\vartheta=\tfrac14 Z_{\zeta\zeta}:
\end{equation}
near the past tip, $uv/\tau$ solves a heat equation in rapidity, with $\vartheta=-\ln(uv)$ as time. Section~\ref{sec:tip} replaces this heuristic by exact statements, and Theorem~\ref{thm:shape} makes them explicit.

Table~\ref{tab:notation} collects the notation used across sections.

\begin{table}[tbp]\centering\footnotesize\setlength{\abovecaptionskip}{0pt}\setlength{\belowcaptionskip}{6pt}
\caption{Notation used across sections; local notation is introduced where it is used. The level $h\in[0,1]$ is always a fraction of births; the induced metric of a leaf is written $\mathfrak h_{ij}\,dx^idx^j$, with volume factor $\sqrt{\det(\mathfrak h_{ij})}$. The letters $N$ (number of points), $n$ (intensity) and $s$ (side of $Q_s$) refer to different experiments, and the coefficients $\mathfrak c_1,\mathfrak c_2$ of Theorem~\ref{thm:G} are unrelated to the constants $c_D$. The letter $k$ is $D-2$ in \S\ref{sec:diamond} and the size of an ideal in \S\ref{sec:firstborn}; $G$ with a subscript $h$ is a front, with a subscript $\xi$ a boost.}\label{tab:notation}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{7.9cm}>{\raggedright\arraybackslash}p{2.25cm}@{}}
\toprule
Symbol & Meaning & Where \\
\midrule
\multicolumn{3}{@{}l}{\emph{Samples and orders}}\\[1pt]
$\cR$, $D$, $\preccurlyeq_g$ & region, dimension, causal order of $g$ (equality included) & \S\ref{sec:setting} \\
$\mu=\rho\,d\mathrm{vol}_g$, $w$ & sampling measure; its coordinate density $w=\rho\sqrt{|\det g|}$ (in \S\ref{sec:firstborn}, $w=uv$) & \S\ref{sec:settings} \\
$N$, $X_N$; $n$, $\Pi_n$ & number of points, the sample; intensity, Poisson sprinkling of intensity measure $n\mu$ & \S\ref{sec:setting} \\
$e(P)$, $\cO(P)$ & number of linear extensions, order polytope & \S\ref{sec:setting} \\
$\tau_L$, $\tau_\lambda$ & past maxima of normalized ranks and of uniform labels & \S\ref{sec:setting} \\
$F_N$, $c_D$ & normalized log-volume of $\cO(X_N)$; slab constant & \S\ref{sec:setting}, \S\ref{sec:local} \\
$\mu_N$ & empirical measure of the sample & \S\ref{sec:dev} \\
\midrule
\multicolumn{3}{@{}l}{\emph{Profiles and costs}}\\[1pt]
$\cM$, $\cA$, $\tau^*$ & causal profiles, monotone profiles of the square, the maximizer & \S\ref{sec:functional}, \S\ref{sec:squaresetting} \\
$\nabla\tau$, $q(p)$, $p^\sharp$, $\mathbf a(p)$ & density of the absolutely continuous part of $D\tau$; $g^{-1}(p,p)$; raised covector; flux $p^\sharp/q(p)$ & \S\ref{sec:functional}, \S\ref{sec:conformal} \\
$\cS_\rho$, $\cS_\rho^*$ & the entropy functional and its supremum over $\cM$ & \S\ref{sec:functional} \\
$\mathcal J_\rho$, $J(\rho)$, $c_\square$ & functional of the square, $\mathcal J_\rho=2\cS_\rho-\ln2$, its supremum, $c_\square=c_2+\frac12\ln2$ & \S\ref{sec:squaresetting} \\
$\mathcal D$ & densities of finite entropy & \S\ref{sec:settings}, hypothesis $(\mathcal D)$ \\
$I$, $V_\#\mu$, $\mathcal U$, $I_{\mathrm{rank}}$ & rate of labels; value law of $V$; profiles with uniform value law; rate of ranks ($I$ on $\mathcal U$, $+\infty$ elsewhere) & \S\ref{sec:dev} \\
$J_0$, $R(\kappa)$ & exact stability profile; constrained rank infimum & $J_0$: Theorem~\ref{mthm:D}, \S\ref{sec:stab}; $R(\kappa)$: eq.~\eqref{eq:Rkappa} \\
\midrule
\multicolumn{3}{@{}l}{\emph{Fronts and smoothed leaves}}\\[1pt]
$G^V_h$, $G_{L,h}$, $G^*_h$, $G_h$ & front of $\{V\le h\}$; its value for $V=\tau_L$; fronts of $\tau^*$, defined in the same way ($G^*_h$ in Corollary~\ref{cor:fronts}, $G_h$ from \S\ref{sec:Dir} on) & \S\ref{sec:max}, \S\ref{sec:dev} \\
$\Lambda_h$ & leaf of $\tau^*$: the graph of $G_h$ & \S\ref{sec:max}, \S\ref{sec:aj} \\
$D_h$, $\chi_{h,\varepsilon}$, $\hat L_{h,\varepsilon}$ & first $\lfloor h|P_\nu|\rfloor$ elements ($\lfloor hN\rfloor$ for $X_N$); kernel ratio at scale $\varepsilon$; smoothed leaf $\partial_\cR\{\chi_{h,\varepsilon}>\frac12\}$ & \S\ref{sec:ajstatement} \\
\midrule
\multicolumn{3}{@{}l}{\emph{Coordinates, diamond and first births}}\\[1pt]
$\Phi$, $\alpha$, $\beta$ & standard normal distribution function; probit coordinates $\Phi^{-1}(u)$, $\Phi^{-1}(v)$ of the square & \S\ref{sec:shape} \\
$\zeta$ & three meanings: rapidity of the covector $d\tau$ (\S\ref{sec:tip}); position rapidity $\frac12\ln(u/v)$ (\S\ref{sec:squaresetting}, \S\ref{sec:firstborn}); hyperbolic distance $d(o,y)$ (\S\ref{sec:cone}) & \S\ref{sec:tip}, \S\ref{sec:firstborn}, \S\ref{sec:cone} \\
$\diamond$, $\Sigma_c$, $\theta$, $k$, $\bar\cS_D$, $M_k$ & causal diamond, corner sphere, radial profile, $k=D-2$, normalized entropy with $\sup\bar\cS_D=M_{D-2}+\ln2$ & \S\ref{sec:diamond} \\
$\mathbf X$, ideal, $p_A$, $r_A$, $F_k$ & Poisson process; finite down-set; law of the first element; its mass $|A|p_A$; supremum of $p_A$ over ideals of size $k$ & \S\ref{sec:firstborn} \\
$Q_s$, $q_s$ & the square $[0,s]^2$; probability that the oldest point $x_0$ of $\mathbf X$ (smallest $u+v$) is born first in $\mathbf X\cap Q_s$ & \S\ref{sec:firstborn} \\
$G_\xi$, $E_t$, $\gamma_\xi(t)$ & boost $(u,v)\mapsto(e^\xi u,e^{-\xi}v)$; early region $\{\tau^*\le t\}$; boost defect $|E_t\setminus G_\xi E_t|/t$ & \S\ref{sec:firstborn} \\
$\diamond_0$ & diamond of the future cone with past tip at the origin, $\{0<u\le v<1\}$ & \S\ref{sec:cone} \\
\bottomrule
\end{tabular}
\end{table}

\clearpage\phantomsection\addcontentsline{toc}{part}{Part I. The variational principle}\part*{Part I. The variational principle}
\section{Local entropy}\label{sec:local}

This section isolates the local input of the variational principle. We first collect three elementary facts about order polytopes (\S\ref{sec:tools}). We then show that a slab of Minkowski space sprinkled at unit intensity has a well-defined entropy per point, and that boosts and rescalings determine its dependence on the slope of the labels up to one universal constant $c_D$ (\S\ref{sec:slab}). Finally we explain why the form $\frac12\ln q-\frac1D\ln\rho$ of the integrand of $\cS_\rho$ is forced by symmetry alone, once one assumes that the entropy is local (\S\ref{sec:H}).

Throughout, for a finite poset $P$ and $h>0$,
\[
\cO_h(P)=\{\lambda\in[0,h]^P:\lambda_x\le\lambda_y\text{ if }x\prec y\},\qquad \vol_h(P)=\vol\cO_h(P)=h^{|P|}\,\frac{e(P)}{|P|!}.
\]

\subsection{Three combinatorial tools}\label{sec:tools}

\begin{lemma}[Gluing by compression]\label{lem:G}
Let $P=A\sqcup B$, where $A$ is a down-set of $P$. Let $A'$ be the set of elements of $A$ that precede some element of $B$, and $B'$ the set of elements of $B$ that follow some element of $A$. Then for every $\theta\in(0,1)$,
\[
\vol_h(P)\ \ge\ \theta^{|A'|}(1-\theta)^{|B'|}\,\vol_h(A)\,\vol_h(B).
\]
In particular $\vol_h(P)\ge\vol_{\theta h}(A)\vol_{(1-\theta)h}(B)$. In the other direction, $\vol_h(P)\le\vol_h(A)\vol_h(B)$ for every partition $P=A\sqcup B$.
\end{lemma}
\begin{proof}
The last inequality holds because $\cO_h(P)\subset\cO_h(A)\times\cO_h(B)$: one forgets constraints. For the first one, note that $A'$ is a down-set of $A$ and $B'$ an up-set of $B$, by transitivity. For $\lambda\in\cO_h(A)\times\cO_h(B)$ put $\lambda'_a=\theta\lambda_a$ for $a\in A'$, $\lambda'_b=\theta h+(1-\theta)\lambda_b$ for $b\in B'$, and $\lambda'=\lambda$ elsewhere. We check that $\lambda'\in\cO_h(P)$.
\begin{itemize}
\item If $a_1\prec a_2$ in $A$ and $a_2\in A'$, then $a_1\in A'$ and the map is increasing. If $a_2\notin A'$, then $\lambda'_{a_1}\le\lambda_{a_1}\le\lambda_{a_2}=\lambda'_{a_2}$.
\item The case $b_1\prec b_2$ in $B$ is symmetric, using $\lambda\le\theta h+(1-\theta)\lambda$ for $\lambda\le h$.
\item If $a\prec b$ with $a\in A$, $b\in B$, then $a\in A'$, $b\in B'$, and $\lambda'_a\le\theta h\le\lambda'_b$.
\item No relation $b\prec a$ with $b\in B$, $a\in A$ is possible, since $A$ is a down-set.
\end{itemize}
The map $\lambda\mapsto\lambda'$ is injective and affine in each coordinate, with Jacobian $\theta^{|A'|}(1-\theta)^{|B'|}$. The weak form follows by compressing all of $A$ and all of $B$.
\end{proof}

\begin{lemma}[Slices]\label{lem:S}
Let $g:P\to\R$ satisfy $g(x)<g(y)$ whenever $x\prec y$. Let $-\infty=g_0<g_1<\dots<g_K=+\infty$ be thresholds, $S_k=g^{-1}[g_k,g_{k+1})$, and let $0=s_0<s_1<\dots<s_K=1$ be label cuts, with $h_k=s_{k+1}-s_k$. Then
\[
\vol_1(P)\ \ge\ \prod_{k}\vol_{h_k}(S_k).
\]
\end{lemma}
\begin{proof}
Give the points of $S_k$ labels in $[s_k,s_{k+1}]$, ordered according to $\cO_{h_k}(S_k)$ after translation. If $x\in S_j$, $y\in S_k$ and $x\prec y$, then $j\le k$. For $j<k$ the constraint $\lambda_x\le\lambda_y$ is automatic, and for $j=k$ it is a constraint of $\cO_{h_k}(S_k)$.
\end{proof}

\begin{lemma}[Bounded differences]\label{lem:M}
If $|P|=n$ and $x\in P$, then $e(P-x)\le e(P)\le n\,e(P-x)$. Hence $|\ln\vol_1(P)-\ln\vol_1(P-x)|\le\ln n$, and moving one point changes $\ln\vol_1$ by at most $2\ln n$. Consequently, for $N$ independent points with any common law and any order defined pointwise from them,
\[
\P\bigl(|\ln\vol_1-\E\ln\vol_1|\ge\varepsilon N\bigr)\le2\exp\Bigl(-\frac{\varepsilon^2N}{2\ln^2N}\Bigr),
\]
so that, for $N\ge2$, $(\ln\vol_1-\E\ln\vol_1)/N\to0$ almost surely, by the Borel--Cantelli lemma. Limits, lower limits and upper limits of $\frac1N\E\ln\vol_1$ are therefore also those of $\frac1N\ln\vol_1$, almost surely; rates of convergence do not transfer in general, only up to the fluctuation term of the display.
\end{lemma}
\begin{proof}
Removing $x$ from a linear extension of $P$ gives a linear extension of $P-x$, and each linear extension of $P-x$ arises at least once and at most $n$ times. Since $\vol_1=e/|P|!$, this gives $\ln\vol_1(P)-\ln\vol_1(P-x)\in[-\ln n,0]$. The concentration inequality is McDiarmid's bounded differences inequality~\cite{McD89} with $c_i=2\ln N$.
\end{proof}

\subsection{Slabs and the constant \texorpdfstring{$c_D$}{c\_D}}\label{sec:slab}

\paragraph{Setting.}
Let $D\ge2$ and let $\R^{1,D-1}$ be Minkowski space with coordinates $z=(t,x)$, $x=(x_1,\dots,x_{D-1})$, and $\eta(z,z)=t^2-|x|^2$. We write $z\prec z'$ when $z'-z$ is causal and future directed. Let $\Pi$ be a Poisson process of intensity $1$. We use the \emph{null coordinates} $\alpha_j=t-x_j$, $j=1,\dots,D-1$. The map $(t,x)\mapsto(t,\alpha)$ is linear with determinant $\pm1$, so it preserves volume.

\begin{lemma}\label{lem:null}
\textup{(a)} If $z\prec z'$, then $\Delta\alpha_j\ge\Delta t-|\Delta x|\ge0$ for every $j$. Hence every null half-space $\{\alpha_j<b\}$, and every half-space $\{t<T'\}$, is a down-set of any subset of $\R^{1,D-1}$ with the induced order.

\textup{(b)} If moreover $0\le t,t'<T$, then $0\le\Delta\alpha_j\le2\Delta t<2T$.
\end{lemma}

For a box $R=\prod_j[a_j,b_j)\subset\R^{D-1}$ in the $\alpha$ variables we define the \emph{piece}
\begin{gather*}
M_T(R)=\Pi\cap\{0\le t<T,\ \alpha\in R\},\\
X_T(R)=\ln\vol_1M_T(R)\le0,\qquad f_T(R)=\E X_T(R).
\end{gather*}
The piece has volume $T|R|$, and $|M_T(R)|$ is Poisson with mean $T|R|$. Let $|\partial_jR|=\prod_{k\ne j}(b_k-a_k)$ be the area of the face orthogonal to direction $j$, and $\Sigma(R)=\sum_j|\partial_jR|$. A spatial translation $x\mapsto x+c$ preserves $t$, the order and the law of $\Pi$, and maps $\alpha$ to $\alpha-c$. So the law of $M_T(R)$ depends on $R$ only up to translation.

\begin{lemma}\label{lem:cut}
Cut $R$ by the hyperplane $\{\alpha_j=b\}$ into $R'=R\cap\{\alpha_j<b\}$ and $R''=R\cap\{\alpha_j\ge b\}$. Then:
\begin{itemize}
\item[(a)] $X_T(R)\le X_T(R')+X_T(R'')$;
\item[(b)] $f_T(R)\ge f_T(R')+f_T(R'')-4\ln2\cdot T^2|\partial_jR|$;
\item[(c)] $X_T$ is non-increasing in $R$;
\item[(d)] $-\ln(|M_T(R)|!)\le X_T(R)\le0$, so $X_T(R)$ is integrable.
\end{itemize}
\end{lemma}
\begin{proof}
(a) is the last inequality of Lemma~\ref{lem:G}. For (b), $A=M_T(R')$ is a down-set of $M_T(R)$ by Lemma~\ref{lem:null}(a), and we apply Lemma~\ref{lem:G} with $\theta=\frac12$. If $a\in A$, $b'\in M_T(R'')$ and $a\prec b'$, then $\alpha_j(a)<b\le\alpha_j(b')<\alpha_j(a)+2T$ by Lemma~\ref{lem:null}(b). So $A'$ and $B'$ lie in the two layers $\{b-2T\le\alpha_j<b\}$ and $\{b\le\alpha_j<b+2T\}$ of the piece, each of volume at most $2T\cdot T\cdot|\partial_jR|$, and we take expectations. (c) is Lemma~\ref{lem:M}, and (d) holds since $e\ge1$.
\end{proof}

\begin{proposition}[Limit in space]\label{prop:E1}
For every $T>0$ there is $\psi_D(T)\in(-\infty,0]$ such that, for every box $R$,
\begin{equation}\label{eq:E1D}
\psi_D(T)\,T|R|\ \le\ f_T(R)\ \le\ \psi_D(T)\,T|R|+4\ln2\cdot T^2\,\Sigma(R).
\end{equation}
In particular, $f_T(R)/(T|R|)\to\psi_D(T)$ when $\min_j(b_j-a_j)\to\infty$; and, for the cubes $R_n=[0,n)^{D-1}$, almost surely $X_T(R_n)/(T|R_n|)\to\psi_D(T)$.
\end{proposition}
\begin{proof}
Put $c=4\ln2\cdot T^2$ and $g(R)=f_T(R)-c\,\Sigma(R)$. For a cut in direction $j$, the faces satisfy $|\partial_jR'|=|\partial_jR''|=|\partial_jR|$ and $|\partial_kR|=|\partial_kR'|+|\partial_kR''|$ for $k\ne j$. Lemma~\ref{lem:cut}(b) therefore says that $g$ is super-additive for cuts, while $f_T$ is sub-additive by Lemma~\ref{lem:cut}(a). Both are invariant under translation.

\emph{Limit along dilations.} For an integer $k$, the box $kR$ is tiled by $k^{D-1}$ translates of $R$. Put $a_k=f_T(kR)/|kR|$ and $b_k=g(kR)/|kR|$. Tiling $kmR$ by translates of $mR$ (for $f_T$) or of $kR$ (for $g$) gives $b_k\le b_{km}\le a_{km}\le a_m$ for all $k,m$. Since $a_k-b_k=c\sum_j1/(k(b_j-a_j))\to0$, both sequences converge to a common limit $\Lambda(R)$, and $g(R)/|R|\le\Lambda(R)\le f_T(R)/|R|$.

\emph{The limit does not depend on $R$.} Let $R,S$ be two boxes and $m$ an integer. Let $U^+$ be the smallest box of the grid generated by $R$ that contains $mS$, so that $|U^+|/|mS|\to1$. By monotonicity, $f_T(mS)\ge f_T(U^+)\ge g(U^+)\ge\#(U^+)\,g(R)$, where $\#(U^+)$ is the number of grid cells, by successive cuts. Since $g(R)\le0$, dividing by $|mS|$ and letting $m\to\infty$ gives $\Lambda(S)\ge g(R)/|R|$. Replacing $R$ by $kR$ and letting $k\to\infty$ gives $\Lambda(S)\ge\Lambda(R)$, and by symmetry $\Lambda$ is constant. We put $\psi_D(T)=\Lambda/T$. The sandwich $g(R)/|R|\le\Lambda\le f_T(R)/|R|$ is~\eqref{eq:E1D}, and $\psi_D(T)>-\infty$ since $f_T(R)>-\infty$.

\emph{Almost sure convergence.} Let $X=X_T(R_n)$, $k=|M_T(R_n)|$ and $\mu=T|R_n|=Tn^{D-1}$. Write
\[
X-\E X=\bigl(X-m(k)\bigr)+\bigl(m(k)-m(\lfloor\mu\rfloor)\bigr)+\bigl(m(\lfloor\mu\rfloor)-\E X\bigr),\qquad m(j):=\E[X\mid k=j].
\]
(i) Conditionally on $k$ the points are independent and uniform, so Lemma~\ref{lem:M} gives $\P(|X-\E[X\mid k]|\ge\varepsilon\mu,\ k\le2\mu)\le2\exp(-\varepsilon^2\mu/(8\ln^2(2\mu)))$. (ii) By Lemma~\ref{lem:M} (coupling by adding a point), $k\mapsto\E[X\mid k]$ changes by at most $\ln(k+1)$ per step, so $|m(k)-m(\lfloor\mu\rfloor)|\le(|k-\mu|+1)\ln(k+\mu+1)$. On the event $\{|k-\mu|\le\mu^{2/3}\}$, whose complement has probability at most $2\exp(-c\mu^{1/3})$, this is $o(\mu)$. (iii) Taking expectations in (ii), with $\E X=\E m(k)$, and using the Cauchy--Schwarz inequality for the product, $|\E X-m(\lfloor\mu\rfloor)|\le\E[|k-\mu|\ln(k+\mu+1)]+\ln(2\mu+1)=O(\sqrt\mu\ln\mu)$. All the probabilities above are summable along $\mu_n=Tn^{D-1}$, and the Borel--Cantelli lemma gives $(X-\E X)/\mu\to0$ almost surely; with~\eqref{eq:E1D} this is the claim. (The multiparameter sub-additive ergodic theorem of Akcoglu and Krengel would also do, but is not needed.)
\end{proof}

\begin{lemma}[Super-additivity in the thickness]\label{lem:E2super}
The function $\varphi(T)=T(\psi_D(T)+\ln T)$ is super-additive on $(0,\infty)$.
\end{lemma}
\begin{proof}
In $M_{T_1+T_2}(R)$, the part $\{t<T_1\}$ is a down-set (Lemma~\ref{lem:null}(a)) with the law of $M_{T_1}(R)$. The upper part, translated by $-T_1$ in time, becomes $M_{T_2}(R-T_1\one)$, because $\alpha_j\mapsto\alpha_j-T_1$. It has the same expectation as $M_{T_2}(R)$ and is independent of the lower part. The weak form of Lemma~\ref{lem:G} with $\theta=T_1/(T_1+T_2)$, together with $\ln\vol_\theta(S)=|S|\ln\theta+\ln\vol_1(S)$, gives
\[
f_{T_1+T_2}(R)\ge f_{T_1}(R)+f_{T_2}(R)+T_1|R|\ln\theta+T_2|R|\ln(1-\theta).
\]
Divide by $|R|$ and let $R$ grow, using~\eqref{eq:E1D}. Since $T_1\ln\theta+T_2\ln(1-\theta)=T_1\ln T_1+T_2\ln T_2-(T_1+T_2)\ln(T_1+T_2)$, this is $\varphi(T_1+T_2)\ge\varphi(T_1)+\varphi(T_2)$.
\end{proof}

\begin{lemma}[Width of a cube]\label{lem:width}
Let $T\ge1$, $Q=[0,T)\times[0,T)^{D-1}$ in the coordinates $(t,x)$, and let $w$ be the width of $\Pi\cap Q$. Put $m_0=\lceil T\rceil^{D-1}$ and $r=\sqrt{D-1}/2$. For every $K>e(1+2r)$,
\[
\P(w\ge Km_0)\ \le\ (\lceil T\rceil+1)\exp\Bigl(-m_0\Bigl[K\ln\frac{K}{e(1+2r)}-\ln3\Bigr]\Bigr).
\]
\end{lemma}
\begin{proof}
\emph{An antichain lies on a $1$-Lipschitz graph.} Two points of an antichain $A$ are separated by a spacelike vector, $|\Delta t|<|\Delta x|$. So the spatial projection is injective on $A$ and $t$ is $1$-Lipschitz on it. The McShane extension $F(y)=\min_{a\in A}(t_a+|y-x_a|)$ is $1$-Lipschitz on $\R^{D-1}$ and equals $t_a$ at $x_a$.

\emph{Discretization.} Cut $[0,T)^{D-1}$ into $m_0$ cubic cells $c$ of side $\ell=T/\lceil T\rceil\in[\frac12,1]$ and center $y_c$. For $a\in A$ in cell $c$, $|t_a-F(y_c)|\le|x_a-y_c|\le r$. Put $g_c=\min(\lfloor F(y_c)\rfloor,\lceil T\rceil)\in\{0,\dots,\lceil T\rceil\}$; it is non-negative since $F\ge\min_at_a\ge0$. Then $A\cap(\R\times c)\subset C_c(g_c):=[g_c-r,g_c+1+r)\times c$. The truncation keeps the points of $A$ in their column: if $\lfloor F(y_c)\rfloor>\lceil T\rceil$ and $a$ is in cell $c$, then $\lceil T\rceil-r<t_a<T\le\lceil T\rceil$. For neighboring cells, $|y_c-y_{c'}|=\ell\le1$, so $|g_c-g_{c'}|\le1$.

\emph{Union bound.} Hence $w\le\max_{g\in\mathcal G}N(g)$ with $N(g)=|\Pi\cap Q\cap\bigcup_cC_c(g_c)|$, where $\mathcal G$ is the set of integer functions on the cells, with values in $\{0,\dots,\lceil T\rceil\}$, that change by at most $1$ between neighbors. Following a spanning tree of the grid of cells, $|\mathcal G|\le(\lceil T\rceil+1)3^{m_0-1}$. Each $N(g)$ is Poisson with mean $\mu\le m_0(1+2r)\ell^{D-1}\le m_0(1+2r)$. The Chernoff bound $\P(\mathrm{Poi}(\mu)\ge k)\le(e\mu/k)^k$ for real $k\ge\mu$, at $k=Km_0$, and monotonicity of Poisson tails in $\mu$ conclude.
\end{proof}

\begin{lemma}[Upper bound]\label{lem:E2upper}
There is $C_D<\infty$ such that $\psi_D(T)+\ln T\le C_D$ for all $T>0$.
\end{lemma}
\begin{proof}
For $T<1$, $\psi_D(T)+\ln T<0$ since $\psi_D\le0$, so any $C_D\ge0$ works there. Let $T\ge1$.

\emph{Bound by chains.} Let $P$ be a poset with $m$ points and width $w$ (for $m=0$ we put $w=1$, and both sides below vanish; we write $w$ for $w\vee1$ in all logarithms). By Dilworth's theorem~\cite{Dil50}, $P$ is covered by $w$ disjoint chains of sizes $c_1,\dots,c_w$. A linear extension is determined by the partition of $\{1,\dots,m\}$ into the label sets of the chains, so $e(P)\le m!/\prod_ic_i!$. With $c!\ge(c/e)^c$ and convexity of $c\ln c$,
\[
\ln\vol_1(P)\le-\sum_i\ln c_i!\le-m\ln(m/w)+m.
\]

\emph{Expectation on a cube.} For $Q$ as in Lemma~\ref{lem:width}, $m\sim\mathrm{Poi}(T^D)$, and $\E\ln\vol_1(\Pi\cap Q)\le-\E[m\ln m]+\E[m\ln w]+\E m$. By Jensen's inequality $\E[m\ln m]\ge T^D\ln T^D$. Splitting according to the event $\{w\ge Km_0\}$, on which we use $w\le m$,
\[
\E[m\ln w]\le T^D\ln(Km_0)+\bigl(\E[m^2\ln^2m]\bigr)^{1/2}\P(w\ge Km_0)^{1/2}.
\]
Since $m_0\ge T^{D-1}\ge1$ and $(\E[m^2\ln^2m])^{1/2}=O(T^D\ln(T+1))$, Lemma~\ref{lem:width} bounds the last term by $C(D)\,T^D\ln(T+2)\,(T+2)^{1/2}e^{-KT^{D-1}/2}$ as soon as $K\ln(K/(e(1+2r)))-\ln3\ge K$. We fix $K=K_D$ large enough that this is at most $T^D$ for all $T\ge1$. With $m_0\le(2T)^{D-1}$,
\[
\E\ln\vol_1(\Pi\cap Q)\le-T^D\ln T+T^D\bigl(2+\ln K_D+(D-1)\ln2\bigr).
\]

\emph{Tiling a piece.} The section of $M_T(R)$ at time $t$ is the box $\{x:t-x\in R\}$. For all $t\in[0,T)$ it contains a fixed box with sides $(b_j-a_j-T)_+$. The cubes $[0,T)\times(Tz+[0,T)^{D-1})$, $z\in\mathbb Z^{D-1}$, contained in it cover the piece except for a volume at most $T|R|\sum_j3T/(b_j-a_j)$. By Lemma~\ref{lem:M} (removing the points outside the cubes does not decrease $\ln\vol_1$) and the last inequality of Lemma~\ref{lem:G}, $X_T(R)$ is at most the sum of $\ln\vol_1$ over these cubes. Dividing by $T|R|$ and letting $R$ grow gives $\psi_D(T)\le-\ln T+C_D$ with $C_D=2+\ln K_D+(D-1)\ln2$.
\end{proof}

\begin{lemma}[Thin slabs]\label{lem:thin}
Let $\omega_{D-1}$ be the volume of the unit ball of $\R^{D-1}$. If $\omega_{D-1}T^D\le\frac12$, then $\psi_D(T)\ge-\ln2$.
\end{lemma}
\begin{proof}
Two comparable points of the slab satisfy $|\Delta x|\le\Delta t<T$. So the comparability components of $M_T(R)$ are contained in the clusters of the Gilbert graph of radius $T$ on the spatial projection of $\Pi\cap\{0\le t<T\}$, which is a Poisson process of intensity $T$ in $\R^{D-1}$. Distinct components are unrelated, so $\vol_1$ factorizes over them and $\vol_1(C)\ge1/|C|!\ge|C|^{-|C|}$. Hence
\[
X_T(R)\ \ge\ -\sum_C|C|\ln|C|\ =\ -\sum_{z\in M_T(R)}\ln|C(z)|\ \ge\ -\sum_{z\in M_T(R)}\ln|C_\infty(z)|,
\]
where $C(z)$ is the component of $z$ and $C_\infty(z)$ its cluster in the infinite slab. By the Mecke formula the expectation of the last sum is $T|R|\,\E^0\ln|C_0|\le T|R|\ln\E^0|C_0|$. The exploration of the cluster of the origin is dominated by a Galton--Watson process with Poisson offspring of mean $\lambda=T\cdot\omega_{D-1}T^{D-1}\le\frac12$, so $\E^0|C_0|\le1/(1-\lambda)\le2$. Hence $f_T(R)\ge-T|R|\ln2$ for every box, and the upper bound in~\eqref{eq:E1D}, divided by $T|R|$ with $\Sigma(R)/|R|\to0$, gives $\psi_D(T)\ge-\ln2$.
\end{proof}

For $D=2$ the clusters on a line are always finite; for $D\ge3$ the branching comparison above needs $\lambda\le\frac12$, and Lemma~\ref{lem:thin} is used only on $(0,T_\ast]$ with $\omega_{D-1}T_\ast^D=\frac12$.

\begin{proposition}[The slab constant]\label{prop:cD}
The limit $c_D:=\lim_{T\to\infty}(\psi_D(T)+\ln T)$ exists, and
\[
c_D=\sup_{T>0}\bigl(\psi_D(T)+\ln T\bigr)\in[\ln T_\ast-\ln2,\ C_D].
\]
In particular $\psi_D(T)+\ln T\le c_D$ for every $T$.
\end{proposition}
\begin{proof}
For $T>0$ take an integer $n\ge T/T_\ast$. Lemmas~\ref{lem:E2super} and~\ref{lem:thin} give $\varphi(T)\ge n\varphi(T/n)\ge T(\ln(T/n)-\ln2)$, so $\varphi$ is bounded below on compact subsets of $(0,\infty)$; with $T=T_\ast$ and $n=1$ this gives the lower bound on $c_D$. Let $s=\sup_T\varphi(T)/T$, finite by Lemma~\ref{lem:E2upper}. Given $\varepsilon>0$ choose $T_0$ with $\varphi(T_0)/T_0\ge s-\varepsilon$. For $T\ge2T_0$ write $T=kT_0+u$ with $u\in[T_0,2T_0)$; then $\varphi(T)\ge k\varphi(T_0)+\inf_{[T_0,2T_0]}\varphi$, so $\liminf\varphi(T)/T\ge s-\varepsilon$. Since $\varphi(T)/T\le s$ for all $T$, the limit exists and equals $s$.
\end{proof}

Proposition~\ref{prop:cD} comes without a rate. In $D=2$ we obtain one through a cylindrical version of the slab. Let $P_T$ be a Poisson process of intensity $1$ on $\mathbb T_L\times[0,T]$, where $\mathbb T_L$ is the circle of circumference $L$ with its distance $d_L$, ordered by $q<q'$ if and only if $\tau'-\tau>d_L(z,z')$. Put $G(T)=\E\ln\vol_T(P_T)$, with $\vol_T(P)=T^{|P|}e(P)/|P|!$ and $\vol_T(\emptyset)=1$. Labels from the two sides of a flat cut combine, so $G$ is super-additive, and $\sigma_L:=\lim_TG(T)/(LT)=\sup_TG(T)/(LT)\in(-\infty,\infty]$ exists; it is finite, uniformly in $L\ge1$, by the width bound (U1) of Appendix~\ref{app:rate}.

\begin{theorem}[Rate for the planar slab constant]\label{thm:c2rate}
There is an absolute constant $C$ such that for every $T\ge2$, $0\le c_2-(\psi_2(T)+\ln T)\le C(\ln T)/\sqrt T$.
\end{theorem}
\begin{proof}
We use the notation of Proposition~\ref{prop:E1} for the planar slab ($D=2$, $R$ an interval in $\alpha=t-x$, $\Sigma(R)=1$), so that~\eqref{eq:E1D} reads $\psi_2(T)\,T|R|\le f_T(R)\le\psi_2(T)\,T|R|+4\ln2\cdot T^2$, and put $A(T)=\psi_2(T)+\ln T$; by Proposition~\ref{prop:cD}, $A(T)\le c_2=\lim A=\sup A$. For the cylinder $\mathbb T_L\times[0,T]$ of Appendix~\ref{app:rate} we write $G_L(T)=G(T)$ and $H(T,V)=G_L(T)+LT\ln(V/T)$, and use Lemma~\ref{lem:ratebal}, valid for $L\ge1$, $T\ge2$: for $V>0$,
\begin{gather*}
H(2T,V)\le\sup_{0\le h\le2T}\bigl[H(h,V/2)+H(2T-h,V/2)\bigr]+\mathfrak E(T),\\
\mathfrak E(T)\le C\ln(LT)\sqrt{LT(L+\ln T)}+C(L+\ln T)\ln^2(LT).
\end{gather*}
Throughout this proof, $C$ denotes an absolute constant that may change from line to line. The idea is to combine the concavity inequality of Chan and Pak, which puts the optimal cut of a cylinder of height $2T$ in the middle, with a comparison of the cylinder of circumference $L\approx16T^2$ with the plane, and to sum over dyadic scales.

\emph{Step 1: the optimal cut is in the middle.} Let $0\le h\le T$ and let $P$ be a finite configuration of a cylindrical slab of height $2T-h$. Put $U=P\cap\{\tau<T-h\}$, $M=P\cap\{T-h\le\tau<T\}$ and $W=P\cap\{\tau\ge T\}$. Since the order of the cylinder requires $\Delta\tau>0$, $U$ is a down-set, $W$ an up-set, and $U\cap W=\emptyset$. We claim that, with $f=\vol\cO(\cdot)$,
\begin{equation}\label{eq:CPconcave}
f(U\cup M)\,f(M\cup W)\ \ge\ f(M)\,f(P).
\end{equation}
This is a special case of Theorem~3.4 of Chan and Pak~\cite{ChP23}, inequality~(3-5) of the published version ((3.5) in arXiv:2212.11954), in their notation with $A=U$, $C=W$, $B=D=\emptyset$; we include the short proof. For $\lambda_M\in\cO(M)$ let $\beta_U(\lambda_M)$ be the volume of the labels $\lambda_U\in\cO(U)$ with $\lambda_u\le\lambda_m$ whenever $u\prec m$, and $\beta_W(\lambda_M)$ that of the labels $\lambda_W\in\cO(W)$ with $\lambda_m\le\lambda_w$ whenever $m\prec w$. Then $\beta_U$ is non-decreasing and $\beta_W$ non-increasing in each coordinate. Since $U$ is a down-set and $W$ an up-set, there is no relation $m\prec u$ or $w\prec m$, so $f(U\cup M)=\int_{\cO(M)}\beta_U$ and $f(M\cup W)=\int_{\cO(M)}\beta_W$, while $f(P)\le\int_{\cO(M)}\beta_U\beta_W$, the relations between $U$ and $W$ being dropped. The set $\cO(M)$ is closed under coordinatewise minimum and maximum, so the uniform measure on it satisfies the FKG lattice condition, and the Harris--FKG inequality, for the non-decreasing $\beta_U$ and the non-increasing $\beta_W$, gives $f(M)\int_{\cO(M)}\beta_U\beta_W\le\int_{\cO(M)}\beta_U\int_{\cO(M)}\beta_W$ (for a purely discrete argument, restrict the labels to $\{0,1/K,\dots,1\}$, a finite distributive lattice, and let $K\to\infty$). This proves~\eqref{eq:CPconcave}. Since $|U\cup M|+|M\cup W|=|M|+|P|$, the same inequality holds for label volumes in $[0,V]$, for every $V$. Taking expectations, by stationarity in time ($M\cup W$ has the law of a slab of height $T$ and $M$ that of a slab of height $h$),
\[
H(2T-h,V)+H(h,V)\le2H(T,V).
\]
By the symmetry $h\leftrightarrow2T-h$, the supremum in Lemma~\ref{lem:ratebal} is attained at $h=T$, and with $V=2T$,
\begin{equation}\label{eq:c2rate1}
G_L(2T)\le2G_L(T)+\mathfrak E(T).
\end{equation}
This step replaces the tree and the greedy stacking of Appendix~\ref{app:rate} and compares the scales $T$ and $2T$ directly.

\emph{Step 2: from the cylinder to the plane.} Let $s\in\{T,2T\}$ and $L\ge4T$. Identify $\mathbb T_L\times[0,s)$ with the planar piece $\{0\le t<s,\ \alpha\in[0,L)\}$ by $(\tau,z)\mapsto(t,\alpha)=(\tau,(\tau-z)\bmod L)$. This bijection preserves Lebesgue measure, hence the Poisson law. In the plane, $x\prec y$ if and only if $\Delta\alpha\in[0,2\Delta t]$ (Lemma~\ref{lem:null}); in the cylinder, if and only if $\Delta\alpha-kL\in(0,2\Delta t)$ for some $k\in\mathbb Z$. If both points have $\alpha\in[0,L-2s)$, then $|\Delta\alpha|<L-2s$ and $2\Delta t<2s$, so only $k=0$ is possible and the two orders coincide, up to equalities of probability zero. Let $S$ be the set of points with $\alpha\in[L-2s,L)$; its cardinality $m$ is Poisson with mean $2s^2$, independent of the number $n'$ of the other points, which is Poisson with mean $Ls-2s^2$. By Lemma~\ref{lem:M}, removing $S$ changes $\ln\vol_1$, in the cylinder as in the plane, by at most $m\ln((m+n')\vee1)\le m[\ln(1+n')+\ln(1+m)]$. By independence and Jensen's inequality, $\E[m\ln(1+n')]\le2s^2\ln(1+Ls)$, and by the size-bias identity of the Poisson law, $\E[m\ln(1+m)]=2s^2\,\E\ln(2+m)\le2s^2\ln(2+2s^2)$; so its expectation is at most $2s^2\ln(1+Ls)+2s^2\ln(2+2s^2)\le Cs^2\ln(Ls)$. With~\eqref{eq:E1D} and $\ln\vol_s=\ln\vol_1+|P|\ln s$,
\begin{equation}\label{eq:c2rate2}
\Bigl|\frac{G_L(s)}{Ls}-A(s)\Bigr|\le C\,\frac sL\,\ln(Ls).
\end{equation}

\emph{Step 3: one scale.} Take $L=\lceil16T^2\rceil$. By~\eqref{eq:c2rate1} and~\eqref{eq:c2rate2},
\[
A(2T)-A(T)\le\Bigl[\frac{G_L(2T)}{2LT}-\frac{G_L(T)}{LT}\Bigr]+C\,\frac TL\ln(LT)\le\frac{\mathfrak E(T)}{2LT}+C\,\frac{\ln T}T .
\]
By Lemma~\ref{lem:ratebal},
\begin{align*}
\mathfrak E(T)/(LT)&\le C\ln(LT)\sqrt{(L+\ln T)/(LT)}+C(L+\ln T)\ln^2(LT)/(LT)\\
&\le C(\ln T)/\sqrt T+C(\ln^2T)/T.
\end{align*}
Hence $A(2T)-A(T)\le C(\ln T)/\sqrt T$ for $T\ge2$.

\emph{Step 4: dyadic summation.} Since $A(2^jT)\to c_2$, we have $c_2-A(T)=\sum_{j\ge0}[A(2^{j+1}T)-A(2^jT)]\le C\sum_j\ln(2^jT)/\sqrt{2^jT}\le C'(\ln T)/\sqrt T$. The lower bound $0\le c_2-A(T)$ is Proposition~\ref{prop:cD}.
\end{proof}

For the cylinder itself the rate is the following.

\begin{theorem}[Rate for cylindrical slabs]\label{thm:rate}
There is an absolute constant $C$ such that, for all $L\ge1$ and $T\ge2$,
\[
0\ \le\ \sigma_L-\frac{G(T)}{LT}\ \le\ C\ln(LT)\sqrt{\frac{L+\ln T}{LT}}.
\]
In particular the error is at most $C'\ln(LT)/\sqrt T$ when $L\ge\ln T$, and at most $C'(\ln T)^{3/2}/\sqrt T$ when $1\le L\le\ln T$, with another absolute constant $C'$.
\end{theorem}

The proof is in Appendix~\ref{app:rate}. It follows the paradigm of Alexander for passage times and the longest common subsequence~\cite{Ale94,Ale97}, in the form of the convex-hull approximation property of Auffinger, Damron and Hanson~\cite[Definition~3.28 and Theorem~3.30]{ADH15}; rates of this type for the longest common subsequence are due to Alexander and to Lember, Matzinger and Torres~\cite{Ale94,LMT12}. The new ingredients are an insertion lemma for $\ln e$, a uniform bound on $\sigma_L$ through widths, and a sorting step for cuts, which uses Fishburn's inequality~\cite{Fis84} and the sorting lemma of Pinelis~\cite{Pin19}. We know no earlier convergence rate for the linear coefficient $(\ln e-\ln N!+\frac12N\ln N)/N$ of random or sprinkled orders; Brightwell~\cite[Corollary~4]{Bri92} gives the lower bound $\ln e\ge\ln N!-\frac12N\ln N-O(N)$ for random two-dimensional orders, with probability tending to one. The theorem concerns the cylinder of circumference $L$ in $D=2$; it is not by itself a rate for $c_2$, because the limit $L\to\infty$ is not controlled; Theorem~\ref{thm:c2rate} obtains one by taking $L=\lceil16T^2\rceil$ at each scale; this gives no rate for $\sigma_L$ at fixed $L$.

For $D=2$, in the null coordinates $t=(u+v)/\sqrt2$, $x=(v-u)/\sqrt2$ of \S\ref{sec:squaresetting}, $q(p)=2p_up_v$, while the slabs of this section use $\alpha=t-x$. Since $\psi_D$ is a density per unit area, the slab constant $c_2$ goes with the Lorentzian integrand $\frac12\ln q$, and $c_\square=c_2+\frac12\ln2$ goes with the orthant determinant $p_up_v$, that is, with $\mathcal J_\rho$; it is $c_\square$ that appears in Theorem~\ref{thm:Bprime}.

\begin{corollary}[Boosted slabs]\label{cor:L}
Let $n$ be a unit future timelike vector and $\Lambda$ an orthochronous Lorentz transformation with $\Lambda e_0=n$. Consider the slab $\{0\le\eta(n,z)<W\}$ sprinkled at intensity $\rho$, cut into the pieces $\Lambda(\rho^{-1/D}M)$, where $M$ runs over the pieces of the slab $\{0\le t<W\rho^{1/D}\}$ at unit intensity, and let the labels take values in $[0,h]$. Let $n_\Pi$ be the number of points of a piece (not to be confused with the vector $n$), and $R'$ the base box of the corresponding piece $M$ at unit intensity, with $\Sigma(R')$ as in Proposition~\ref{prop:E1}. Then
\[
\E\ln\vol_h\ \le\ \E n_\Pi\Bigl[\ln\frac hW-\frac1D\ln\rho+c_D\Bigr]+4\ln2\,(W\rho^{1/D})^2\,\Sigma(R'),
\]
and for every $\varepsilon>0$ there is $T_0(\varepsilon)$ such that, if $W\rho^{1/D}\ge T_0(\varepsilon)$, then $\E\ln\vol_h\ge\E n_\Pi[\ln(h/W)-\frac1D\ln\rho+c_D-\varepsilon]$ for every piece.
\end{corollary}
\begin{proof}
The map $\Lambda$ preserves volume, hence the law of $\Pi$, and preserves the causal order. It maps null hyperplanes to null hyperplanes, hence the down-sets of Lemma~\ref{lem:null} to down-sets, so everything above is transported. The dilation $z\mapsto\rho^{1/D}z$ brings the intensity to $1$ and the thickness to $T=W\rho^{1/D}$, and $\ln(h/W)-\frac1D\ln\rho=\ln h-\ln T$. Finally $\ln\vol_h=n_\Pi\ln h+\ln\vol_1$, and we use~\eqref{eq:E1D} and Proposition~\ref{prop:cD}.
\end{proof}

\begin{remark}[Flat profiles]\label{rem:flat}
For an affine profile $\tau(z)=\eta(p,z)$ with $p$ future timelike, the slab $\{0\le\tau<h\}$ has proper thickness $W=h/|p|$, $|p|=\sqrt{q(p)}$; with $T=W\rho^{1/D}$, letting first the lateral size and then $T$ tend to infinity (Corollary~\ref{cor:L}), the entropy per point $\E\ln\vol_h/\E n_\Pi$ of Corollary~\ref{cor:L} (at intensity $N\rho$, after adding $\frac1D\ln N$) tends to
\[
\tfrac12\ln q(p)+c_D-\tfrac1D\ln\rho .
\]
This is the integrand of $\cS_\rho$, up to the additive constant $c_D$. The exponent $\frac12$ of $q$ comes here from Lorentz invariance and the scaling of labels alone. For Al-Jiddah's profile functional $\cS=\gamma\rho\int\sqrt{-g}\ln q+c_\mathrm{AJ}N$~\cite[Prop.~6.4]{AJ26} this is the value $\gamma=\frac12$, which was estimated there, in $1+1$ dimensions, as $0.505\pm0.030$ from the scaling of the birth step and $0.500\pm0.005$ (stat) $\pm0.012$ (extrapolation) from ordering fluctuations, and left open (open problem~6 there). Since all labels in $[0,h]$ are counted, this limit is a theorem (Corollary~\ref{cor:L}, in this order of limits). For general profiles it is part of the variational principle of \S\ref{sec:conc}, in the settings where that principle is proved there.
\end{remark}

\begin{remark}[Cuts that are not adapted to the boost]\label{rem:nonadapted}
Let a boosted slab $\{0\le\eta(n,z)<W\}$ of rapidity $\theta$ be cut by the null hyperplanes of the rest frame instead of their images under $\Lambda$. For two comparable points of the slab, Lemma~\ref{lem:null}(b) becomes $\Delta\alpha_j\le2\Delta t\le2We^{|\theta|}$, since $\eta(n,\Delta z)\ge\Delta t\,e^{-|\theta|}$ for $\Delta z$ future causal; so the crossing layers have thickness $2We^{|\theta|}$. This alone does not control the pieces. Writing $x_j=t-\alpha_j$, one has $\eta(n,z)=(n_0-\sum_jn_j)\,t+\sum_jn_j\alpha_j$, so $(\eta(n,\cdot),\alpha_1,\dots,\alpha_{D-1})$ is a coordinate system if and only if $n_0\ne\sum_jn_j$. For $D\ge3$ this can fail: $n=(\sqrt2,1/\sqrt2,1/\sqrt2)$ gives $\eta(n,z)=(\alpha_1+\alpha_2)/\sqrt2$, and a piece can then be unbounded. We use such cuts only inside a cell whose frame differs from the normal of the slice by a small rapidity, where $n_0-\sum_jn_j\ge\frac12$ and the chart $(\eta(n,\cdot),\alpha)$ is uniformly bi-Lipschitz; in general the cost of the crossing layers, measured in the base coordinates, carries the factor $1/|n_0-\sum_jn_j|$, the Jacobian of the chart, while the cost relative to the volume of the pieces does not; when $n_0=\sum_jn_j$ there is no such chart and these cuts are not used (this is done in Step~4 of the proof of Theorem~\ref{thm:LD} in \S\ref{sec:conc}). The growth $e^{2|\theta|}$ of the boundary constants with the rapidity is the reason why gradients close to the light cone need a separate treatment in \S\ref{sec:conc}.
\end{remark}

\begin{remark}[Prior work]\label{rem:slabcredit}
Sub-additivity in boxes of Minkowski space is classical for the longest chain, and there symmetry and scaling determine the limit up to a constant~\cite{BW88,BB91}. Here sub-additivity is applied to $\ln\vol_1$, the entropy of linear extensions, with the gluing Lemma~\ref{lem:G} in place of the concatenation of chains. Lemma~\ref{lem:width} is a crude bound, width $O(\text{spatial volume})$ with an explicit but not optimal constant $K_D$; the scaling of the width of sprinkled diamonds with the maximal spatial volume has been tested numerically by van den Berg~\cite{vdB26}. Galton--Watson domination of Gilbert graphs is standard~\cite{Pen03}.
\end{remark}

\subsection{Symmetry forces the integrand}\label{sec:H}

Let $d\ge2$ and let $K\subset\R^d$ be either the orthant $\R^d_+$ or the closed future light cone of $\R^{1,d-1}$, with the order defined by $x\preccurlyeq y$ if and only if $y-x\in K$. Let $K^*$ be the dual cone, so that $x\mapsto p\cdot x$ is strictly increasing for $p\in\operatorname{int}K^*$. Let $\det_K$ be the determinant of the Jordan algebra of $K$, of rank $r$: $\det_K(p)=\prod_ip_i$ and $r=d$ for the orthant, $\det_K(p)=q(p)$ and $r=2$ for the light cone~\cite{FK94}. Let $\Pi_n$ be a Poisson process of intensity $n$, $R$ a bounded convex body with non-empty interior, $P=(\Pi_n\cap R,\preccurlyeq)$, and
\[
Z_{n,\varepsilon}(R,p)=\vol\Bigl\{\lambda\in\R^P:\ \lambda\text{ non-decreasing},\ \max_{x\in P}|\lambda_x-p\cdot x|\le\varepsilon\Bigr\}.
\]

\begin{hypothesis}[$H_\mathrm{loc}(K)$, local entropy density]\label{hyp:Hloc}
There are $\nu\in\R$ and $\sigma:\operatorname{int}K^*\to\R$ such that, for every bounded convex body $R$ and every $p\in\operatorname{int}K^*$, the quantity
\[
\frac1{n|R|}\Bigl[\ln Z_{n,\varepsilon}(R,p)+\nu\,n|R|\ln n\Bigr]
\]
lies, with probability tending to $1$ as $n\to\infty$, in an interval $[s(\varepsilon)-o(1),S(\varepsilon)+o(1)]$, where $s(\varepsilon),S(\varepsilon)\to\sigma(p)$ as $\varepsilon\downarrow0$. The point is that $\sigma$ does not depend on $R$.
\end{hypothesis}

\begin{proposition}\label{prop:H}
Under $H_\mathrm{loc}(K)$, $\nu=1/d$ and $\sigma(p)=\frac1r\ln\det_K(p)+c_K$ for a constant $c_K$. For an intensity $n\rho$ normalized by $n$, the density per point becomes $\sigma(p)-\frac1d\ln\rho$. No regularity of $\sigma$ is assumed.
\end{proposition}
\begin{proof}
\emph{Scaling of labels.} For $a>0$, $\lambda\mapsto a\lambda$ maps the non-decreasing labelings $\varepsilon$-close to $p\cdot x$ onto those $a\varepsilon$-close to $(ap)\cdot x$, with Jacobian $a^{|P|}$. Since $|P|/(n|R|)\to1$ and $a\varepsilon\to0$ with $\varepsilon$, $\sigma(ap)=\sigma(p)+\ln a$.

\emph{Dilation of space.} For $s>0$, $x\mapsto sx$ preserves $\preccurlyeq$ and maps $\Pi_n\cap R$ to a Poisson process of intensity $n'=ns^{-d}$ in $sR$, with $p\cdot x=(p/s)\cdot(sx)$. So $Z_{n',\varepsilon}(sR,p/s)$ has the law of $Z_{n,\varepsilon}(R,p)$, and $n'|sR|=n|R|$; the normalizations differ by $\nu n|R|(\ln n'-\ln n)=-d\nu n|R|\ln s$. The limits being deterministic, equality in law suffices: $\sigma(p/s)=\sigma(p)-d\nu\ln s$. Comparing with the first step ($a=1/s$), $d\nu=1$.

\emph{Linear symmetries.} Let $A$ be linear with $|\det A|=1$ and $AK=K$. Then $x\mapsto Ax$ preserves the order and the volume, maps $\Pi_n\cap R$ to $\Pi_n\cap AR$ in law, and $p\cdot x=(A^{-T}p)\cdot(Ax)$. Since $\sigma$ does not depend on the region, $\sigma(A^{-T}p)=\sigma(p)$.

\emph{Orbits.} The dual action is transitive on each level set $\{\det_K=c\}\cap\operatorname{int}K^*$. For the orthant, two positive vectors with the same product differ by a positive diagonal matrix of determinant $1$. For the light cone, $K^*=K$ for the Euclidean pairing, $A^{-T}=\eta A\eta\in SO^+(1,d-1)$ for $A\in SO^+(1,d-1)$, and $SO^+(1,d-1)$ acts transitively on each future sheet $\{q=c\}$. Since $\det_K$ is invariant, $\sigma=f\circ\det_K$.

\emph{Form of $f$.} As $\det_K(ap)=a^r\det_K(p)$, the first step gives $f(a^rc)=f(c)+\ln a$, so $f(c)=f(1)+\frac1r\ln c$. No continuity is used. Finally, for an intensity $n\rho$ normalized by $n$, $\nu n\rho|R|\ln n=\nu n\rho|R|\ln(n\rho)-\nu n\rho|R|\ln\rho$.
\end{proof}

For the light cone, under $H_\mathrm{loc}$, Proposition~\ref{prop:H} gives $\sigma=\frac12\ln q+c_K-\frac1D\ln\rho$ in every dimension, the integrand of $\cS_\rho$ up to the constant. Symmetry does not determine the value of $c_K$. Its identification with the slab constant $c_D$ needs a comparison of the tube with adapted slices: one imposes label windows narrower than the tolerance for the lower bound, and for the upper bound one cuts into slices of fixed width, forgets the relations between slices and enlarges the windows by $2\varepsilon$. For $D=2$ this is part of Lemma~\ref{lem:H1}, which gives $c_K=c_\square$ for the orthant determinant $p_up_v$ of the normalized null coordinates of \S\ref{sec:squaresetting}, that is, $c_K=c_2=c_D$ for the Lorentzian $q=2p_up_v$; for $D\ge3$ we do not need it. In this sense Proposition~\ref{prop:H} explains why the value $\frac12$ is forced: any other value would mean that the entropy of linear extensions depends on the shape of the region. The proof uses the independence of $\sigma$ from $R$ only along the orbits $sR$ and $AR$. For a different question, about changing the shape of the finite window, Bogu\~n\'a and Krioukov~\cite{BK26} show that, in dimension $D\ge3$, normalized statistics of links in sprinkled causal sets depend on how the finite window is cut off (a cut-off in coordinate time induces a rapidity cut-off depending on proper time, unlike an event-centered product window); this concerns the choice of windows, not the identity in law used in Proposition~\ref{prop:H}. The entropy of linear extensions is an extensive free energy rather than a link statistic, and the next lemma shows that it is local for $D=2$. The idea that symmetry and scaling fix a limit functional up to a constant is classical for longest chains~\cite{BB91}; we are not aware of it for linear extensions.

\begin{lemma}[$H_\mathrm{loc}$ for $D=2$]\label{lem:H1}
For the orthant of $\R^2$, equivalently the light cone of $\R^{1,1}$ in null coordinates, $H_\mathrm{loc}$ holds with $\nu=\frac12$ and $\sigma(p)=\frac12\ln(p_up_v)+c_\square$, for every bounded convex body $R$.
\end{lemma}

The proof is given in \S\ref{sec:conc}, after the bounds it uses. It maps the tube around $p\cdot x$ to a tube around the normalized profile $\sigma_\varepsilon=(p\cdot x-a+\varepsilon)/(\ell_R+2\varepsilon)$ on $R$, where $[a,a+\ell_R]=p\cdot R$, and applies the lower bound by slices and the local upper bound to the uniform density on $R$; the dependence on $|R|$ and on $\ell_R$ cancels exactly. For $D\ge3$ the same reduction should give $H_\mathrm{loc}$ for the light cone with $\sigma=\frac12\ln q+c_D$; we have not written it and do not use it. Its content, $\gamma=\frac12$, is already part of the variational principle wherever \S\ref{sec:conc} proves it.

\section{The variational principle and concentration}\label{sec:conc}

\subsection{Setting and statements}\label{sec:concsetting}
We work in the setting (Slab) of \S\ref{sec:settings}, under $(H_g)$ and $(H_\rho)$. Recall that $\cR$ is causally convex in $U$, that $\preccurlyeq_g$ is the restriction of the causal order of $U$, and that the constant cone $K_0=\{|v_x|\le c'v_t\}$ lies in the cones of $g$ on a neighborhood of $\bar\cR$. The square, whose boundary is null, is treated separately in \S\ref{sec:square}.

For a finite set $X\subset\cR$ and $\lambda\in\cO(X)$, the \emph{profile} of $\lambda$ is
\[
\tau_\lambda(z)=\max\{\lambda_x:\ x\in X,\ x\preccurlyeq z\}\quad(0\text{ if there is no such }x),
\]
a function in $\cM_D$. Let $\cS_D^0$ be the set of functions of class $C^2$ on a neighborhood of $\bar\cR$ with values in $[0,1]$ on $\cR$ and with future timelike gradient on $\bar\cR$; no boundary values are prescribed. Recall $F_N=\frac1N[\ln\vol\cO(X_N)+\frac1DN\ln N]$, and for $A\subset\cO(X_N)$ write $F_N(A)=\frac1N[\ln\vol A+\frac1DN\ln N]$.

\begin{theorem}[Variational principle]\label{thm:BD}
Assume $(H_g)$ and $(H_\rho)$. Then, almost surely,
\[
\ln e(X_N)=\ln N!-\frac1DN\ln N+N\Bigl(c_D+\sup_{\cM_D}\cS_\rho\Bigr)+o(N),
\]
and $\sup_{\cM_D}\cS_\rho=\sup_{\cS_D^0}\cS_\rho$ is finite.
\end{theorem}

\begin{theorem}[Concentration]\label{thm:AD}
Under the hypotheses of Theorem~\ref{thm:BD}, the set $\mathcal M^*$ of maximizers of $\cS_\rho$ on $\cM_D$ is non-empty and compact in $L^1(\cR)$, and for every $\kappa>0$ there is $\theta>0$ such that, almost surely, for all $N$ large enough,
\[
\P\bigl[\operatorname{dist}_{L^1}(\tau_\lambda,\mathcal M^*)\ge\kappa\ \big|\ X_N\bigr]\le e^{-\theta N}.
\]
\end{theorem}

We show in \S\ref{sec:max} that $\mathcal M^*$ is a single function $\tau^*$, so the profile of a uniform birth order converges to $\tau^*$. No regularity of $g$ beyond continuity is needed. For continuous metrics, push-up and the identity $J^+=\overline{I^+}$ can fail~\cite{CG12}; the proofs below use neither: the approximation Lemma~\ref{lem:Ap} widens the cones on a Whitney compact set, and the closure argument of Lemma~\ref{lem:prof}(a) takes a pointwise upper limit. The proof occupies \S\S\ref{sec:insertion}--\ref{sec:proofBD}: a lower bound for each smooth profile (Theorem~\ref{thm:LD}), an approximation lemma (Lemma~\ref{lem:Ap}), and a local upper bound (Theorem~\ref{thm:Uloc}).

\subsection{The insertion cost}\label{sec:insertion}
The lower bound needs the entropy of a slab whose density varies slightly, without paying $\ln N$ per point for the variation. This is the role of the following lemma, proved in Appendix~\ref{app:insertion}. A \emph{long piece} is a set $R=\{t_0\le t<t_0+W,\ \alpha_j^-\le\alpha_j<\alpha_j^+\}$ of Minkowski space, or its image under an orthochronous Lorentz transformation, with $L_j=\alpha_j^+-\alpha_j^-\ge2W$.

\begin{lemma}[Variable density]\label{lem:DV}
Let $R$ be a long piece of thickness $W$, labels in $[0,h]$, and $X$ a Poisson process of intensity $N\rho$ on $R$ with $\rho^-\le\rho\le\rho^+=(1+\eta)\rho^-$, $\eta\le1$. Put $T^-=W(N\rho^-)^{1/D}$ and $\bar T=W(N\bar\rho)^{1/D}$ for some $\bar\rho\in[\rho^-,\rho^+]$, and assume $W/L_j\le\eta$ for all $j$ and $T^-\ge2$. Then, with $n=|X|$ and a constant $C=C(D)$,
\[
\E\ln\vol_h(X)\le\E n\,\bigl[\ln(h/\bar T)+c_D+C\eta\bigr],
\]
and for every $\varepsilon>0$, if $T^-\ge T_0(\varepsilon)$,
\[
\E\ln\vol_h(X)\ge\E n\,\bigl[\ln(h/\bar T)+c_D-\varepsilon-C\eta\bigr].
\]
\end{lemma}

The point is that the error is $O(\eta)$ per point and not $O(\eta\ln N)$, which is what a coupling with a homogeneous process would give. The proof bounds from below the mean cost of inserting one point into a slab, $\ln(T/h)-O(1)$, by a dyadic count of the empty causal diamonds around the point.

\subsection{The lower bound}\label{sec:LD}

\begin{theorem}[Lower bound]\label{thm:LD}
Assume $(H_g)$ and $(H_\rho)$. For every $\tau\in\cS_D^0$, almost surely, $\liminf_{N\to\infty}F_N\ge c_D+\cS_\rho[\tau]$.
\end{theorem}
\begin{proof}
We first treat $g=\eta$ and then explain the changes for a continuous metric. The idea is to cut $\cR$ into thin slices of $\tau$, to cut each slice into small cells and boxes adapted to $\nabla\tau$, and to compare each box with an exactly adapted piece of the slabs of \S\ref{sec:slab}; for a continuous metric, the metric is in addition frozen on each cell.

\emph{Step 0: reductions and constants.} By Lemma~\ref{lem:M} it suffices to bound $\E F_N$ from below, and we may replace $X_N$ by a Poisson process $\Pi$ of intensity $N\rho$ on $\cR$, at cost $O(\sqrt N\ln N)$. By compactness there are $q_0>0$ and $\theta_0<\infty$ such that $q(\nabla\tau)\ge q_0$ and the rapidity of $\nabla\tau$ with respect to $\partial_t$ is at most $\theta_0$ on $\bar\cR$; let $K_\tau$ bound $|D^2\tau|$ and $\|\nabla\tau\|$ (Euclidean norm). Put
\[
c_\tau=\inf\{d\tau_z(v):\ z\in\bar\cR,\ v\ \text{future causal for }g(z),\ v_t=1\}>0,
\]
positive by compactness (for $g=\eta$, $c_\tau=\min m(\nabla\tau)\ge\sqrt{q_0}e^{-\theta_0}$). For every future unit timelike vector $n$ let $\Lambda(n)$ be the pure boost with $\Lambda(n)e_0=n$; it depends smoothly on $n$, so $\|\Lambda(n)-\Lambda(n')\|+\|\Lambda(n)^{-1}-\Lambda(n')^{-1}\|\le C_0|n-n'|$ and $\|\Lambda(n)^{\pm1}\|\le C_0$ on the compact set of normals of rapidity at most $\theta_0$. We use the scales
\[
h=1/\lceil(\ln N)^5\rceil,\qquad \ell'=(\ln N)^{-4},\qquad \ell=(\ln N)^{-2},
\]
so that $h/\ell'$, $\ell'\ln N/\ell$, $\ell\ln N$ and $\ell'^2\ln N/h$ tend to $0$ and $hN^{1/D}\to\infty$. Constants $C$ depend on $(\cR,g,\rho,\tau)$ and $D$, not on $N$.

\emph{Removing points.} If $L\subset P$ then $e(P)\ge e(P-L)$, hence $\vol_h(P)\ge\vol_h(P-L)(h/|P|)^{|L|}$. All the sets of points removed below are $\Pi\cap L$ for deterministic regions $L$ of $\rho$-mass $p=o(1/\ln N)$, inside a slice $S$. By the Mecke formula, $\E[|\Pi\cap L|\ln(|\Pi\cap S|/h)]=Np\,\E\ln((|\Pi\cap S|+1)/h)\le Np\ln((N+1)/h)$ (Jensen), so the total cost is $o(N)$.

\emph{Step 1: slices.} Let $S_k=\{kh\le\tau<(k+1)h\}$, $0\le k<1/h$. Lemma~\ref{lem:S} with the function $\tau$ gives $\vol_1(\Pi)\ge\prod_k\vol_h(\Pi\cap S_k)$; the right side is exactly the volume of the labelings with $\lambda_x\in[kh,(k+1)h)$ for $x\in S_k$, since a relation between two slices goes from a lower to a higher slice. If $z'\prec z$ in $S_k$, then $c_\tau\Delta t\le\Delta\tau<h$, so $|\Delta x|\le\Delta t<w:=h/c_\tau$.

\emph{Step 2: seams of the torus.} For each $j$ remove from $S_k$ the points with $x_j\in[0,s_0)$, $s_0=3Kh+3w$ with $K$ as in Step~3; over all slices these sets form the strip $\{x_j\in[0,s_0)\}\cap\cR$, of $\rho$-mass at most $Cs_0=O(h)$, so that the cost of \emph{Removing points}, summed over the slices, is $O(Nh\ln N)=o(N)$. A relation between two remaining points has $|\Delta x|<s_0$, so it does not cross a seam, and the remaining order is the restriction of the Minkowski order of a fundamental domain.

\emph{Step 3: cells.} We use the coordinates $(\tau,x)$, a $C^2$ chart of a neighborhood of $\bar\cR$ since $\partial_t\tau\ge c_\tau$, with Jacobians bounded above and below. Let $K=2/c_\tau$. For $v$ future causal, $d(K\tau-x_j)(v)\ge(Kc_\tau-1)v_t\ge0$, so each $f_j=K\tau-x_j$ is non-decreasing for $\prec$, and $\{f_j<a\}$ is a down-set of every subset of $S_k$. Cut successively by the levels $a\in\ell\mathbb Z$ of $f_1,\dots,f_{D-1}$. In the chart, at fixed $\tau$ the level sets of $f_j$ are the hyperplanes $x_j=K\tau-a$, so the pieces, the \emph{cells}, are sheared boxes $\{kh\le\tau<(k+1)h,\ K\tau-x_j\in[a_j,a_j+\ell)\}$, of diameter $O(\ell)$. Their \emph{lateral faces} are their faces on the levels of the $f_j$, together with the seams of Step~2 and $\partial\cR$; the two level faces $\{\tau=kh\}$, $\{\tau=(k+1)h\}$ are not lateral. A relation that crosses the level $a$ of $f_j$ has $-w<\Delta f_j<Kh+w$, so both of its ends lie in the two-sided layer $\{|f_j-a|<Kh+w\}$; in the chart this layer has $x_j$-width $O(h)$, so the layers have a fraction $O(h/\ell)\to0$ of the points, those on both sides of the cut being charged. Lemma~\ref{lem:G} with $\theta=\frac12$ costs $\ln2$ per point and per layer containing it; a point lies in at most $D-1$ layers of Step~3 (and $D-1$ of Step~4), so the cost is $O(1)$ per point on a fraction $o(1)$ of the points. Finally remove the cells that meet the $C\ell$-neighborhood of $\partial\cR$ or of a seam: a fraction $O(\ell)$ of the points, at cost $O(\ell\ln N)=o(1)$ per point of $\Pi$.

\emph{Step 4: adapted boxes in a cell.} Fix a remaining cell $C$, a point $z_C\in C$, $n_C=\nabla\tau(z_C)^\sharp/|\nabla\tau(z_C)|$ and $\Lambda_C=\Lambda(n_C)$. Let $(t',x')=\Lambda_C^{-1}(z-z_C)$ and $\alpha'_j=t'-x'_j$; these null coordinates define down-sets (Lemma~\ref{lem:null}). In the frame $\Lambda_C$, write $v'=\Lambda_C(1,1,\dots,1)$; then $\partial\tau/\partial t'$ at fixed $\alpha'$ is $d\tau(v')$, which equals $|\nabla\tau(z_C)|\ge\sqrt{q_0}$ at $z_C$ and varies by at most $CK_\tau\ell$ on the convex neighborhood $U_C$ of $C$ of diameter $C\ell$. So $d\tau(v')\ge\frac12\sqrt{q_0}$ on $U_C$ for $N$ large, and $\Phi_C=(\tau,\alpha')$ is injective on $U_C$ (along each line of direction $v'$, $\alpha'$ is constant and $\tau$ strictly increasing) and a $C^2$ diffeomorphism onto its image, with Jacobians bounded above and below uniformly in $C$ and $N$. Cut $C$ by the levels of the $\alpha'_j$ in $\ell'\mathbb Z$. For a box $R_b$ of this grid, of side $\ell'$, let $\hat R_b$ be $R_b$ enlarged by $\ell'$ on each side. The piece $P_b=\Phi_C^{-1}([kh,(k+1)h)\times R_b)$ is a \emph{full box} if $\Phi_C^{-1}([kh,(k+1)h)\times\hat R_b)\subset C$. Since the cell has thickness $O(h)$ in the chart and $h\ll\ell'$, the pieces that are not full boxes lie within chart distance $O(\ell'+h)$ of the lateral faces of $C$, a fraction $O(\ell'/\ell)$ of the mass of the cell; they are removed, at cost $O(\ell'\ln N/\ell)=o(1)$ per point. At $z_C$, $d\tau(\Lambda_Cw)=|p|\,w_0$ for every $w$, so on $U_C$, $d\tau_z(\Lambda_Cw)\ge(\sqrt{q_0}-CK_\tau\ell)w_0\ge\frac12\sqrt{q_0}\,w_0$ for $w$ future causal; integrating along the segment, which stays in the convex set $U_C$, gives, for a relation inside $S_k\cap C$, $\Delta t'\le\Delta\tau/(\frac12\sqrt{q_0})$ and $0\le\Delta\alpha'_j\le2\Delta t'$, so $\Delta\alpha'_j\le4h/\sqrt{q_0}$; the crossing layers of the $\alpha'_j$-cuts have chart width $O(h)$, hence a fraction $O(h/\ell')\to0$ of the points, and cost $\ln2$ per point and per layer (Lemma~\ref{lem:G} with $\theta=\frac12$, applied to the half-space $\{\alpha'_j<b\}$, a down-set by Lemma~\ref{lem:null}). (The chart $\Phi_C$ is used only in a cell, where its frame is close to the normal of the slice; compare Remark~\ref{rem:nonadapted}.)

\emph{Step 5: a full box against exactly adapted slab pieces.} Let $z_b=\Phi_C^{-1}((k+\frac12)h,c_b)$, $c_b$ the center of $R_b$, $p_b=\nabla\tau(z_b)$, $\tau_b(z)=\tau(z_b)+p_b(z-z_b)$, $n_b=p_b^\sharp/|p_b|$ and $\Lambda_b=\Lambda(n_b)$. The full box has diameter at most $C\ell'$ (bi-Lipschitz chart), so $|\tau-\tau_b|\le\zeta:=CK_\tau\ell'^2$ on the ball $B(z_b,C\ell')$, which contains the full box and the pieces $P_b^\pm$ below. We use the null coordinates centered at $z_b$ in the two frames, $\alpha^C(z)=\mathrm N(\Lambda_C^{-1}(z-z_b))$ and $\alpha^b(z)=\mathrm N(\Lambda_b^{-1}(z-z_b))$, with $\mathrm N(t,x)=(t-x_j)_j$. Since $|n_b-n_C|\le CK_\tau\ell$, $|\alpha^C(z)-\alpha^b(z)|\le C\ell\ell'$ for $|z-z_b|\le C\ell'$. The coordinates $\alpha^C$ differ from $\alpha'$ by the constant $\alpha'(z_b)$; let $R_b^0=R_b-\alpha'(z_b)$, a box of side $\ell'$ centered at $0$. Put
\[
P_b^\pm=\{kh\mp\zeta\le\tau_b<(k+1)h\pm\zeta\}\cap\{\alpha^b\in R_b^{0,\pm}\},
\]
where $R_b^{0,+}$ (resp.\ $R_b^{0,-}$) is $R_b^0$ enlarged (resp.\ shrunk) by $C\ell\ell'$ on each side. These are pieces of boosted slabs, exactly adapted to the frame $\Lambda_b$, of proper thickness $(h\pm2\zeta)/|p_b|$ and diameter $O(e^{\theta_0}\ell')$. If $z\in P_b$, then $\tau_b(z)\in[kh-\zeta,(k+1)h+\zeta)$ and $\alpha^b(z)\in R_b^{0,+}$, so $P_b\subset P_b^+$. If $z\in P_b^-$, then $|z-z_b|\le C\ell'$, so $\tau(z)\in[kh,(k+1)h)$ and $\alpha^C(z)\in R_b^0$, and $z\in U_C$; hence $P_b^-\subset P_b$. The null coordinates of a frame have unit Jacobian with the proper time, so $|P_b^\pm|=\frac{h\pm2\zeta}{|p_b|}(\ell'\pm2C\ell\ell')^{D-1}$, and
\[
\varphi_b:=\frac{|P_b^+\setminus P_b|}{|P_b^+|}\le\frac{|P_b^+|-|P_b^-|}{|P_b^+|}=O(\ell+\zeta/h)=O(\ell+\ell'^2/h).
\]

Extend $\rho$ continuously to a neighborhood of $\bar\cR$ and let $\Pi'$ be an independent Poisson process of intensity $N\rho$ on $P_b^+\setminus P_b$. Then $X'=(\Pi\cap P_b)\cup\Pi'$ is a Poisson process of intensity $N\rho$ on $P_b^+$, and removing the points of $\Pi'$ does not decrease $\vol_h$, since $\vol_h(P)\le h\,\vol_h(P-x)$ and $h\le1$. On $P_b^+$ the density varies by a factor at most $1+\eta_N$, with $\eta_N=\max(\omega_\rho(C\ell')/\rho_{\min},\,Ch/\ell')\to0$, and the thickness-to-side ratio of $P_b^+$ is $O(h/\ell')\le\eta_N$. Lemma~\ref{lem:DV}, lower side, applies since $T^-\ge chN^{1/D}\to\infty$:
\[
\E\ln\vol_h(\Pi\cap P_b)\ \ge\ \E|X'|\,\kappa_b,\qquad \kappa_b=\ln\frac{h|p_b|}{h+2\zeta}-\frac1D\ln(N\rho(z_b))+c_D-\varepsilon-C\eta_N .
\]
Since $\kappa_b<0$ with $|\kappa_b|=O(\ln N)$, while $\E|\Pi'|\le C\varphi_b\E|X'|$, we get
\[
\E\ln\vol_h(\Pi\cap P_b)\ge\E|\Pi\cap P_b|\Bigl[\tfrac12\ln q(p_b)-\tfrac1D\ln\rho(z_b)-\tfrac1D\ln N+c_D-\varepsilon-o(1)\Bigr],
\]
where $o(1)$ collects $C\eta_N$, $2\zeta/h$ and $C\varphi_b\ln N=O((\ell+\ell'^2/h)\ln N)$.

\emph{Step 6: summation.} On $P_b$, $|\frac12\ln q(\nabla\tau(z))-\frac12\ln q(p_b)|\le CK_\tau\ell'/q_0$ and $|\ln\rho(z)-\ln\rho(z_b)|\le\omega_\rho(C\ell')/\rho_{\min}$. By the Campbell formula the sum over full boxes is at least
\[
N\int_{\bigcup P_b}\rho\Bigl[\tfrac12\ln q(\nabla\tau)-\tfrac1D\ln\rho\Bigr]-\tfrac1D\,\E|\Pi\cap{\textstyle\bigcup}P_b|\,\ln N+\E|\Pi\cap{\textstyle\bigcup}P_b|\,(c_D-\varepsilon-o(1)).
\]
The points outside the full boxes are a fraction $o(1/\ln N)$ and have already been paid for; their absence from the integral and from the term $\frac1DN\ln N$ costs $O(\ln N)$ each. Letting $\varepsilon\to0$ gives $\liminf\E F_N\ge c_D+\cS_\rho[\tau]$.

\emph{Continuous metrics.} Steps~0--3 hold as written for $g$, with $c_\tau$ as defined in Step~0, $|\Delta x|\le c_g\Delta t$ for $g$-causal curves (so $w=h/c_\tau$ and $s_0=3Kh+3(1+c_g)w$), and $K\ge2(1+c_g)/c_\tau$, so that the cuts of Step~3 remain down-sets for $\prec_g$. For each cell $C$ let $G_C=g(z_C)$ and $\omega=\omega_g(C\ell)$. The flat metric $\eta_C^+=G_C+C_1\omega\,dt^2$ has cones containing those of $g$ on $C^+=\{\operatorname{dist}(\cdot,C)\le(1+c_g)w\}$: for $v$ future causal for $g(z)$, $z\in C^+$, $|v|^2\le Cv_t^2$ and $G_C(v,v)\ge g(z)(v,v)-\omega|v|^2\ge-C\omega v_t^2$. A $g$-causal curve between two points of $C$ that lie in one slice stays in $J^+(z')\cap J^-(z)$, of diameter at most $\sqrt{1+c_g^2}\,w$, hence in $C^+$, and it is $\eta_C^+$-causal. So $\prec_g\subset\prec_{\eta_C^+}$ on $C$, and since more relations give a smaller polytope, $\vol_h(\Pi\cap C,\prec_g)\ge\vol_h(\Pi\cap C,\prec_{\eta_C^+})$. Choose $A_C$ linear with $A_C^*\eta=\eta_C^+$, depending continuously on $\eta_C^+$ (Gram--Schmidt from $\partial_t,\partial_{x_j}$), so that $\|A_C^{\pm1}\|\le C$ and $|\det A_C|=\sqrt{|\det\eta_C^+|}=\sqrt{|\det g(z_C)|}\,(1+O(\omega))$. In the coordinates $y=A_Cz$ the order $\prec_{\eta_C^+}$ is the Minkowski order, $\Pi\cap C$ is a Poisson process of intensity $N\rho_C$ with
\[
\rho_C(y)=\rho(z)\,\frac{\sqrt{|\det g(z)|}}{|\det A_C|}=\rho(z)\bigl(1+O(\omega)\bigr),
\]
the profile $\tau\circ A_C^{-1}$ has $q_\eta=q_{\eta_C^+}(\nabla\tau)=q_g(\nabla\tau)+O(\omega)$, which is at least $q_0/2$ for $N$ large, and the cell is a sheared box of bounded distortion. Steps~4--6 apply in these coordinates with the density $\rho_C$. Since the number of points is unchanged, the coefficient $\frac1D$ of $\ln N$ is exact, and replacing $q_{\eta_C^+}$ and $\rho_C$ by $q_g$ and $\rho$ costs $O(\omega/q_0)$ per point, without a factor $\ln N$, because this is an exact comparison of orders and not a coupling.
\end{proof}

\begin{remark}[Prior work]\label{rem:LDcredit}
Slicing by a smooth profile and gluing along cuts is the scheme of the lower bound in the variational principle for domino tilings of Cohn, Kenyon and Propp~\cite{CKP01}; what is specific here is the gluing Lemma~\ref{lem:G} for order polytopes, the slab constant $c_D$ of \S\ref{sec:slab}, and the boosted boxes of Step~4. The comparison of cones for continuous metrics is standard in low-regularity causality theory~\cite{CG12}.
\end{remark}

\subsection{Smooth approximation of causal functions}\label{sec:Ap}
The lower bound concerns smooth profiles with timelike gradient, whereas the upper bound will concern all of $\cM_D$. The following lemma bridges the two. Write $f_g(p)=\frac12\ln q_g(p)$ on the closed future cone $\bar C^*_g$ of covectors. We use three properties: (f1) $f_g(ap)=f_g(p)+\ln a$; (f2) $f_g(p+p')\ge f_g(p)$ for $p,p'\in\bar C^*_g$ (reverse triangle inequality); (f3) $f_g$ is concave and upper semicontinuous on $\bar C^*_g$.

\begin{lemma}[Approximation]\label{lem:Ap}
Assume $(H_g)$ ($g$ continuous), and let $\rho$ be measurable with $\rho_{\min}\le\rho\le \rho_{\max}$ and $\int_\cR\rho\,d\mathrm{vol}_g=1$. For every $\tau\in\cM_D$ with $\cS_\rho[\tau]>-\infty$ there are $\sigma_k\in\cS_D^0$, $C^\infty$ on a neighborhood of $\overline\cR$, with $\sigma_k\to\tau$ in $L^1(\cR)$ and $\liminf_k\cS_\rho[\sigma_k]\ge\cS_\rho[\tau]$. In particular $\sup_{\cS_D^0}\cS_\rho=\sup_{\cM_D}\cS_\rho$.
\end{lemma}
\begin{proof}
\emph{Plan.} We extend $\tau$ causally to a neighborhood $U$ of $\bar\cR$, tilt it by $\varepsilon T_0$, and restrict it to a compact set $K$ of almost full measure on which it agrees with a $C^1$ function (Whitney). On $K$ it is non-decreasing for slightly wider cones (Lemma~W1, which rests on two facts of $C^0$ causality); its supremum extension from $K$ is non-decreasing for these wider cones, so a mollification at a smaller scale has a $g$-timelike differential; Fatou's lemma recovers the entropy.

\emph{Extension.} Put $\hat\tau(z)=\sup\{\tau(w):w\in\cR,\ w\preccurlyeq_Uz\}$ on $U$ ($0$ if empty). Since $\cR$ is causally convex in $U$, $\hat\tau=\tau$ on $\cR$, and $\hat\tau$ is non-decreasing for $\preccurlyeq_U$ with values in $[0,1]$.

\emph{Integrability.} By compactness there are $c_1>0$ and $C_3$ with $g^{-1}(z)(dt,p)\ge c_1p_t$ and $\|p\|\le C_3p_t$ for $z$ in a compact neighborhood $\bar U$ of $\bar\cR$ and $p\in\bar C^*_{g(z)}$ (elements of $\cM_D$ are functions defined everywhere, so the extension below makes sense). \emph{Structure of $D\hat\tau$.} Here $\hat\tau$ is the causal extension above; it is non-decreasing along $D$ independent constant timelike directions, hence Lebesgue measurable and in $BV_\mathrm{loc}(U)$ by Lemma~\ref{lem:meas}. For each constant vector $v$ of a countable dense set, $\hat\tau$ is non-decreasing along the lines of direction $v$ in the open set where $v$ is $g$-timelike, so $D_v\hat\tau\ge0$ is a measure there for $v$ future timelike (for a past direction the sign is reversed); hence the polar $\nu$ of $D\hat\tau$ satisfies $\nu(v)\ge0$ $|D\hat\tau|$-almost everywhere on that set, and by density $\nu(y)\in\bar C^*_{g(y)}$ for $|D\hat\tau|$-almost every $y$, for the absolutely continuous and for the singular part. Slicing $D\tau$ along the timelike direction $\partial_t$~\cite[\S3.11]{AFP00}, $(D\tau)_t(\cR)$ is the integral over $x$ of the variations of $\tau$ on the vertical segments of $\cR$, each at most $1$; so $|D\tau|(\cR)\le C_3L^{D-1}$. As $f_g(p)\le\ln(C\|p\|)$, $f_g(\nabla\tau)^+$ is integrable, and since $\cS_\rho[\tau]>-\infty$, $F(z):=f_{g(z)}(\nabla\tau(z))$ is in $L^1(\cR)$.

\emph{Two facts of $C^0$ causality.} For a continuous Lorentzian metric $k$ on an open set $V$, a future causal curve is a locally Lipschitz curve whose velocity lies almost everywhere in the closed future cone of $k$, and $\preccurlyeq_{k,V}$ is the relation ``joined by a future causal curve in $V$''. Fix a compact neighborhood $R'\subset U$ of $\bar\cR$, small enough that the cones of $g$ on $R'$ lie in $\{|dx|\le2c_g\,dt\}$ and contain $K_0$. Let $\omega$ be a modulus of continuity of $z\mapsto(g(z),g^{-1}(z))$ on $R'$ (operator norm), and enlarge $C_3$ so that $\|v\|\le C_3v_t$ for every $v\in\{|dx|\le4c_g\,dt\}$ as well. For every $\kappa\ge0$, $g+\kappa\,dt^2$ and $g^{-1}+\kappa\,\partial_t\otimes\partial_t$ are Lorentzian: $g$ is negative definite on $\{v_t=0\}$ and $g(\partial_t,\partial_t)>0$; $g^{-1}$ is negative definite on the annihilator of $\partial_t$, which is timelike, and $q_g(dt)>0$.

\emph{Fact 1 (parametrization by $t$).} If the cones of $k$ on $V$ lie in $\{|dx|\le c\,dt\}$, every future causal curve of $k$ can be parametrized by $t$, and is then $c$-Lipschitz in $x$. The statement is local, and the local reparametrizations glue. Indeed $t\circ\gamma$ is Lipschitz with $(t\circ\gamma)'=\gamma'_t\ge|\gamma'|/(1+c)$ almost everywhere, so it is non-decreasing and $\gamma$ is constant on every interval where $t\circ\gamma$ is constant; the reparametrization by $t$ is well defined, $|dx/dt|\le c$, and since the image of $\{(t\circ\gamma)'=0\}$ is null (area formula in dimension one), the reparametrized curve has its velocity in the cone almost everywhere.

\emph{Fact 2 (limit curves for shrinking cones).} Let $g_j=g+\kappa_j\,dt^2$ with $\kappa_j\downarrow0$, and let $\gamma_j:[a_j,b_j]\to R'$ be future causal curves of $g_j$ parametrized by $t$, with $a_j\to a$, $b_j\to b$ and $\gamma_j\to\gamma$ uniformly (after constant extension). Then $\gamma:[a,b]\to R'$ is a future causal curve of $g$. Indeed, for $j$ large the cones of $g_j$ on $R'$ lie in $\{|dx|\le3c_g\,dt\}$: otherwise a limit argument (compactness of $R'$, normalizing by $\|v_j\|$ if $|v_{j,x}|\to\infty$) produces a non-zero vector of the closed cone of $g$ outside $\{|dx|\le2c_g\,dt\}$, or a non-zero horizontal vector in the cone, which is impossible. So the $\gamma_j$ are uniformly Lipschitz, and so is $\gamma$. Fix $s\in(a,b)$ and $r>0$, and let $G_{r,j}=g(\gamma(s))+(C_3^2\omega(r)+\kappa_j)\,dt^2$, a Lorentzian metric whose closed future cone $\mathcal K_{r,j}$ is convex and lies in $\{|dx|\le4c_g\,dt\}$ for $r$ small and $j$ large. If $|z-\gamma(s)|\le r$ and $v$ is in the closed future cone of $g_j(z)$, then, as $\|v\|\le C_3v_t$,
\begin{align*}
G_{r,j}(v,v)&\ge g(z)(v,v)-\omega(r)\|v\|^2+C_3^2\omega(r)v_t^2+\kappa_jv_t^2\\
&=g_j(z)(v,v)+(C_3^2v_t^2-\|v\|^2)\,\omega(r)\ge0,
\end{align*}
so $v\in\mathcal K_{r,j}$. For $h>0$ small and $j$ large, $\gamma_j([s,s+h])\subset B(\gamma(s),r)$, so the difference quotient $(\gamma_j(s+h)-\gamma_j(s))/h$, an average of velocities in $\mathcal K_{r,j}$, lies in $\mathcal K_{r,j}$. As $j\to\infty$, $\mathcal K_{r,j}$ decreases to the closed future cone $\mathcal K_r$ of $g(\gamma(s))+C_3^2\omega(r)\,dt^2$, which therefore contains the difference quotient of $\gamma$. At a point $s$ of differentiability, $\gamma'(s)\in\bigcap_r\mathcal K_r$, the closed future cone of $g(\gamma(s))$. Fact~2 is a special case of the limit curve theorem of Minguzzi for decreasing cone structures~\cite[Thm.~2.14]{Min19}; we have included the short proof. No deformation of causal into timelike curves, no push-up and no identity $J^+=\overline{I^+}$ is used, here or below.

\emph{The approximation.} Let $t_{\min}=\min_{\bar\cR}t$, $t_{\max}=\max_{\bar\cR}t$, $T_0=(t-t_{\min})/(t_{\max}-t_{\min})$, $c_T=1/(t_{\max}-t_{\min})$ and $c_e=c_T\min_{R'}\sqrt{q_g(dt)}>0$; then $f_{g(z)}(\varepsilon c_T\,dt)\ge\ln(\varepsilon c_e)$. We use the facts established above: $\hat\tau$ is non-decreasing for $\preccurlyeq_{g,U}$ and equal to $\tau$ on $\cR$; it is in $BV_\mathrm{loc}(U)$ and $\nabla\hat\tau(y)\in\bar C^*_{g(y)}$ for almost every $y$; and $F\in L^1(\cR)$.

\emph{Step 1 (tilting and a Whitney compact set).} Let $\varepsilon\in(0,\frac14)$ and $f=(1-\varepsilon)\hat\tau+\varepsilon T_0$ on $U$. (i) If $x\preccurlyeq_{g,U}y$ then $f(y)-f(x)\ge\varepsilon c_T(t_y-t_x)$. (ii) The function $f\in BV_\mathrm{loc}(U^\circ)$ is approximately differentiable almost everywhere, with approximate differential $\nabla f=(1-\varepsilon)\nabla\hat\tau+\varepsilon c_T\,dt$~\cite[Thm.~3.83]{AFP00}. (iii) Cover $\bar\cR$ by finitely many coordinate boxes $V_1,\dots,V_m\subset U^\circ$ and let $(\chi_i)$ be a smooth partition of unity subordinate to them, with $\sum_i\chi_i=1$ near $\bar\cR$. For $\eta_W>0$, Whitney's theorem~\cite[Thm.~1]{Whi51} applied to $f|_{V_i}$ gives $\Phi_i\in C^1(V_i)$ and a measurable $A_{W,i}\subset V_i$ with $|V_i\setminus A_{W,i}|<\eta_W/(2m)$ and $\Phi_i=f$ on $A_{W,i}$. Then $\Phi=\sum_i\chi_i\Phi_i$ is of class $C^1$ near $\bar\cR$, and $\Phi=f$ on $A_W=\{x\in\cR^\circ:x\in A_{W,i}\text{ whenever }x\in\operatorname{supp}\chi_i\}$, with $|\cR\setminus A_W|<\eta_W/2$. By inner regularity there is a compact $K\subset A_W$ with $|\cR\setminus K|<\eta_W$ all of whose points are points of density one of $A_W$, points of approximate differentiability of $f$, and points where $\nabla\hat\tau(x)\in\bar C^*_{g(x)}$. At such a point $d\Phi(x)=\nabla f(x)$, by uniqueness of the approximate differential. Hence, for $x\in K$,
\begin{equation}\label{eq:Wcone}
d\Phi(x)(v)\ge\varepsilon c_Tv_t\qquad\text{for every future causal vector $v$ of $g(x)$.}
\end{equation}
We choose $\eta_W=\eta_W(\varepsilon)\le\varepsilon^2$ so that moreover $\int_{\cR\setminus K}\rho|F|\,d\mathrm{vol}_g\le\varepsilon$.

\emph{Step 2 (widened cones).} For $j\in\mathbb N$ let $g_j=g+j^{-1}dt^2$, whose cones are wider (every non-zero causal vector of $g$ is timelike for $g_j$), and $\preccurlyeq_j=\preccurlyeq_{g_j,R'}$.

\emph{Lemma W1. There is $j_0$ such that, for $j\ge j_0$ (that is, for $j$ large) and $x,y\in K$, $x\preccurlyeq_jy$ implies $f(x)\le f(y)$.} The relation $\preccurlyeq_j$ decreases as $j$ grows. If the claim fails, there are $j\to\infty$, points $x_j,y_j\in K$ with $x_j\preccurlyeq_jy_j$ and $f(x_j)>f(y_j)$, and future causal curves $\gamma_j$ of $g_j$ in $R'$ from $x_j$ to $y_j$, parametrized by $t$ (Fact~1). By Arzel\`a--Ascoli, Fact~2 and the compactness of $K$, after extraction $x_j\to x\in K$, $y_j\to y\in K$ and $\gamma_j\to\gamma$ uniformly, where $\gamma$ is a future causal curve of $g$ in $R'\subset U$ from $x$ to $y$. Hence $x\preccurlyeq_{g,U}y$, and by (i), $f(y)\ge f(x)+\varepsilon c_T(t_y-t_x)$. Since $f=\Phi$ on $K$ and $\Phi$ is continuous, $f(x)=\lim f(x_j)\ge\lim f(y_j)=f(y)$. So $t_y=t_x$, and $\gamma$, parametrized by $t$, is a single point: $x=y$. This case, where the limit points have the same time, is the one in which $f(x_j)>f(y_j)$ cannot be excluded by~(i), and the $C^1$ regularity of $\Phi$ is used. By continuity of $d\Phi$ and $g$ at $x$ and by~\eqref{eq:Wcone}, there are $r>0$ and $j_1$ such that $d\Phi(z)(v)\ge\frac12\varepsilon c_Tv_t$ for $|z-x|<r$, $j\ge j_1$ and $v$ future causal for $g_j(z)$ (otherwise a limit gives $v$ in the closed cone of $g(x)$ with $v_t=1$ and $d\Phi(x)(v)\le\frac12\varepsilon c_T$). For $j$ large, $|\gamma_j(s)-x|\le|x_j-x|+(1+3c_g)(t_{y_j}-t_{x_j})<r$, so
\[
\Phi(y_j)-\Phi(x_j)=\int_{t_{x_j}}^{t_{y_j}}d\Phi(\gamma_j(s))(\gamma_j'(s))\,ds\ge\tfrac12\varepsilon c_T(t_{y_j}-t_{x_j})\ge0,
\]
that is, $f(y_j)\ge f(x_j)$, a contradiction. This is the only place where the regularity of $f$ matters, and it is provided by Whitney's theorem, not by $g$; the lemma says nothing outside $K$, which is why the extension below starts from $K$ only.

\emph{Step 3 (extension by supremum).} Fix $j\ge j_0$ and put, on $R'$, $U_j(z)=\sup\{f(w):w\in K,\ w\preccurlyeq_jz\}$ ($0$ if empty). (i) The function $U_j$ is non-decreasing for $\preccurlyeq_j$, by transitivity of $\preccurlyeq_j$, hence for $\preccurlyeq_{g,R'}\subset\preccurlyeq_j$, with $0\le U_j\le1$ since $0\le f\le1$. (ii) The functions $U_j$ and $f$ agree on $K$, by reflexivity and Lemma~W1. (iii) Segments with direction in $K_0$ are causal for $g$, hence for $g_j$, so $U_j$ is non-decreasing along $D$ independent constant directions, hence measurable and in $BV_\mathrm{loc}(R'^\circ)$ (Lemma~\ref{lem:meas}, and the slicing bound of the integrability paragraph after a linear change of coordinates on small boxes). (iv) For almost every $z\in K$, $\nabla U_j(z)=\nabla f(z)$: at a density point of $K$ where both functions are approximately differentiable, the approximate differentials coincide since $U_j=f$ on $K$.

\emph{Step 4 (smoothing at a smaller scale).} Let $\delta_0>0$ with $\bar\cR+B_{3\delta_0}\subset R'^\circ$. By uniform continuity there is $\delta_j\in(0,\delta_0]$ such that, for $z\in\bar\cR+B_{\delta_0}$, $|w-z|\le2\delta_j$ and $v\ne0$ future causal for $g(z)$,
\[
g_j(w)(v,v)\ge g(z)(v,v)-\omega(2\delta_j)\|v\|^2+j^{-1}v_t^2\ge\bigl(j^{-1}-C_3^2\omega(2\delta_j)\bigr)v_t^2>0,
\]
so $v$ is future timelike for $g_j(w)$. Let $\varphi\ge0$ be smooth, supported in $B_1$, with integral $1$, $\varphi_\delta=\delta^{-D}\varphi(\cdot/\delta)$ with $\delta\le\delta_j$, and $U_\delta=U_j*\varphi_\delta$ (in coordinates, periodic in $x$), smooth on $\bar\cR+B_{\delta_0}$. For $z\in\bar\cR+B_{\delta_0}$, $v$ future causal for $g(z)$, $0<h\le\delta/\|v\|$ and $y\in B_\delta(z)$, the segment $y+[0,h]v$ lies in $B_{2\delta}(z)\subset R'^\circ$ and is a causal curve of $g_j$, so $U_j(y+hv)\ge U_j(y)$; integrating against $\varphi_\delta(z-y)\,dy$ gives $U_\delta(z+hv)\ge U_\delta(z)$. Hence
\begin{equation}\label{eq:Wsmooth}
dU_\delta(z)\in\bar C^*_{g(z)}\qquad\text{for }z\in\bar\cR+B_{\delta_0}.
\end{equation}
Put $\sigma=(1-\varepsilon)U_\delta+\varepsilon T_0$. Then $\sigma$ is smooth on $\bar\cR+B_{\delta_0}$, $0\le\sigma\le1$ on $\cR$, and $d\sigma=(1-\varepsilon)dU_\delta+\varepsilon c_T\,dt$ lies in the open cone, so $\sigma\in\cS_D^0$.

\emph{Step 5 (entropy and $L^1$ convergence).} (a) By (f2) and (f1), $f_{g(z)}(d\sigma(z))\ge f_{g(z)}(\varepsilon c_T\,dt)\ge\ln(\varepsilon c_e)$ for every $z\in\cR$. (b) The derivative $DU_j$ is a Radon measure on $R'^\circ$; by Lebesgue--Besicovitch differentiation~\cite[Thm.~2.22]{AFP00}, $dU_\delta(z)=(DU_j*\varphi_\delta)(z)\to\nabla U_j(z)$ for almost every $z\in\cR$: at a Lebesgue point of $\nabla U_j$ where the singular part of $DU_j$ has zero density, $|DU_j-\nabla U_j\,dz|(B_\delta(z))=o(\delta^D)$, and $\varphi_\delta\le C\delta^{-D}$ on $B_\delta$. For almost every $z\in K$, by Step~3(iv) and Step~1, $\nabla U_j(z)=(1-\varepsilon)\nabla\hat\tau(z)+\varepsilon c_T\,dt$, so $d\sigma(z)\to p_z=(1-\varepsilon)^2\nabla\hat\tau(z)+\varepsilon(2-\varepsilon)c_T\,dt$, which lies in the open cone, where $f_{g(z)}$ is continuous; therefore $f_{g(z)}(d\sigma(z))\to f_{g(z)}(p_z)\ge f_{g(z)}((1-\varepsilon)^2\nabla\hat\tau(z))=2\ln(1-\varepsilon)+F(z)$, by (f2), (f1) and $\hat\tau=\tau$ on $\cR$. (c) By Fatou's lemma, with the integrable minorant $\rho\ln(\varepsilon c_e)$, and with $C_\mathrm{vol}=\sup\sqrt{|\det g|}$,
\begin{align*}
\liminf_{\delta\to0}\int_\cR\rho f_{g(z)}(d\sigma)\,d\mathrm{vol}_g&\ge\int_K\rho\bigl[F+2\ln(1-\varepsilon)\bigr]d\mathrm{vol}_g+\ln(\varepsilon c_e)\int_{\cR\setminus K}\rho\,d\mathrm{vol}_g\\
&\ge\int_\cR\rho F\,d\mathrm{vol}_g-e(\varepsilon),
\end{align*}
where $e(\varepsilon)=\varepsilon-2\ln(1-\varepsilon)+\rho_{\max} C_\mathrm{vol}\varepsilon^2|\ln(\varepsilon c_e)|\to0$; we used $\int_{\cR\setminus K}\rho|F|\le\varepsilon$, $|\cR\setminus K|\le\varepsilon^2$ and $\int_K\rho\,d\mathrm{vol}_g\le1$. The term $-\frac1D\int\rho\ln\rho\,d\mathrm{vol}_g$ does not depend on $\sigma$, so $\liminf_\delta\cS_\rho[\sigma]\ge\cS_\rho[\tau]-e(\varepsilon)$. (d) The mollified functions satisfy $U_\delta\to U_j$ in $L^1(\cR)$. On $K$, $(1-\varepsilon)U_j+\varepsilon T_0-\tau=-\varepsilon(2-\varepsilon)(\tau-T_0)$ has absolute value at most $2\varepsilon$, and off $K$, $|\sigma-\tau|\le1$; so $\limsup_\delta\|\sigma-\tau\|_{L^1(\cR)}\le2\varepsilon|\cR|+\varepsilon^2$. (e) For $\varepsilon=1/k$, $k\ge5$, choose $j=j_0(k)$ and then $\delta=\delta(k)\le\delta_j$ so small that $\cS_\rho[\sigma_k]\ge\cS_\rho[\tau]-e(1/k)-1/k$ and $\|\sigma_k-\tau\|_1\le3|\cR|/k+2/k^2$.
\end{proof}

\begin{remark}[Prior work]\label{rem:Apcredit}
For Lipschitz metrics a natural route is to stretch time before mollifying; for a general modulus of continuity $\omega$ of $g$ this needs an Osgood condition on $\omega$; widening the cones on a Whitney compact set needs none, because $\omega$ enters only through the choice of $\delta_j$ at fixed $j$. In the flat case, convolution of the derivative measure and concavity of the norm are used by Beran et al.~\cite[Thm.~A.2]{BBCGMORS24}, to identify the classical dual norm with the maximal weak subslope; the tilt and Fatou's lemma, which recover the logarithmic energy here, are additional. For globally hyperbolic spacetimes and bounded continuous causal functions, Gigli, Rott and Zanardini~\cite[Lemma~3.11]{GRZ26} obtain smooth causal approximants converging pointwise, with a lower bound in the limit on the norm of the differential at the points of a given compact set. Smoothing a time function into a smooth temporal function is classical under a quantitative hypothesis for wider cones: a local anti-Lipschitz bound for a metric with wider cones on a stably causal spacetime~\cite[Thm.~4.8]{CGM16}, or two-sided bounds on the increments along the timelike curves of a wider cone structure~\cite[Thm.~2.12]{Min20}. Fact~2 is a case of Minguzzi's limit curve theorem~\cite[Thm.~2.14]{Min19}. What Lemma~\ref{lem:Ap} adds is the combination needed here: metrics that are only continuous, causal functions of bounded variation that may jump, convergence in $L^1$, and recovery of the weighted integral $\int\rho\,\frac12\ln q(\nabla\tau)$. Causal Sobolev spaces for negative exponents are developed by Braun, Gigli, McCann and Vincini~\cite{BGMV26}.
\end{remark}

\subsection{The local upper bound}\label{sec:Uloc}

\paragraph{Notation.} For $p$ in the closed future cone of covectors of $\eta$ put $m(p)=p_t-|p_x|\ge0$ and $M(p)=p_t+|p_x|$ (here $|p_x|$ is the Euclidean norm of the spatial part; we write $\|p\|$ for the Euclidean norm of $p$ and reserve $|p|=\sqrt{q(p)}$ for the Lorentzian one), the extreme values of $p(\ell)$ over future null vectors $\ell=(1,n)$, $|n|=1$. Then $q(p)=m(p)M(p)$, and a boost of rapidity $\theta$ in the direction of $p_x$ multiplies $m$ by $e^\theta$ and $M$ by $e^{-\theta}$; for $m(p)>0$ the boost $\Lambda_p$ of rapidity $\theta_p=\frac12\ln(M/m)$ brings $p$ to $(|p|,0)$. Let $f(p)=\frac12\ln q(p)$ and, for $\vartheta\in(0,1)$, $f_\vartheta(p)=\frac12\ln\bigl((m(p)\vee\vartheta)(M(p)\vee\vartheta)\bigr)$, a continuous function on the closed cone with $f_\vartheta\downarrow f$ as $\vartheta\downarrow0$. We write $\cS^\vartheta_\rho$ for $\cS_\rho$ with $f_\vartheta$ in place of $f$. Blocks $Q$ are dyadic cubes of side $\delta$ in the coordinates $(t,x)$; for $\sigma\in\cM_D$ let $p_Q=D\sigma(Q\cap\cR)/|Q|$, $m_Q=m(p_Q)$, $M_Q=M(p_Q)$, and write $\rho(S)=\mu(S\cap\cR)$ for the mass of a set $S$. Let $c_Q=(1+\sqrt{D-1})/2$ and $K_D=4c_Q+2$. For a continuous metric $g$, let $\omega_g$ be a modulus of continuity of $z\mapsto(g(z),g^{-1}(z))$ near $\bar\cR$, fix a continuous field of frames $E(z)$ with $E(z)^*\eta=g(z)$ (Gram--Schmidt from $\partial_t,\partial_{x_j}$), and put $f^{g(z)}_\vartheta(p)=f_\vartheta(E(z)^{-*}p)$; the null components $m,M$ and $\cS^\vartheta_\rho$ are then defined with this frame.

\paragraph{Profiles.} We first treat $g=\eta$; continuous metrics are discussed at the end of the subsection.

\begin{lemma}[Profiles]\label{lem:prof}
\textup{(a)} The set $\cM_D$ is compact in $L^1(\cR)$, and $|D\sigma|(\cR)\le C_\cR$ for all $\sigma\in\cM_D$.

\textup{(b)} Every $\sigma\in\cM_D$ is Fr\'echet differentiable almost everywhere, and its gradient coincides a.e.\ with the density $\nabla\sigma$ of the absolutely continuous part of $D\sigma$.

\textup{(c)} $p_{Q_\delta(z)}\to\nabla\sigma(z)$ for a.e.\ $z$ as $\delta\to0$, where $Q_\delta(z)$ is the dyadic block containing $z$. Let $A_Q^-$ be the frame $E(z_Q)$ followed by a shrinking of the cones by $O(\omega_g(\delta))$, so that the cones of $\eta_Q^-=(A_Q^-)^*\eta$ lie in those of $g$ on $K_DQ$, and $f^{(Q)}_\vartheta(p)=f_\vartheta((A_Q^-)^{-*}p)$; then $p_Q$ lies in the closed dual cone of $\eta_Q^-$ and, for fixed $\vartheta>0$, $\sum_Q\rho(Q)f^{(Q)}_\vartheta(p_Q)\to\int\rho f^{g(z)}_\vartheta(\nabla\sigma)\,d\mathrm{vol}_g$ as $\delta\to0$, and $\cS^\vartheta_\rho[\sigma]\downarrow\cS_\rho[\sigma]$ as $\vartheta\downarrow0$.

\textup{(d)} The functional $\cS_\rho$ is upper semicontinuous on $(\cM_D,L^1)$.
\end{lemma}
\begin{proof}
Monotonicity along $D$ independent timelike directions gives the compactness in $BV$; differentiation of the measure $D\sigma$ gives (b) and (c); for (d), Jensen's inequality on the interior cells is combined with a separate estimate on the boundary layer.

(a) A function of $\cM_D$ is non-decreasing along $D$ linearly independent constant timelike directions, so on each line of such a direction its variation is at most $\sup\sigma-\inf\sigma\le1$; integrating over the transverse sections bounds $|D\sigma|(\cR)$ uniformly, and the compact embedding $BV\hookrightarrow L^1$ gives precompactness. If $\sigma_n\in\cM_D$ (functions defined everywhere and non-decreasing for $\preccurlyeq_g$) converge to $\sigma$ in $L^1(\cR)$, extract $\sigma_{n_k}\to\sigma$ almost everywhere and put $\bar\sigma(z)=\limsup_k\sigma_{n_k}(z)$ at every point $z\in\cR$. If $z\preccurlyeq_gz'$ then $\sigma_{n_k}(z)\le\sigma_{n_k}(z')$ for every $k$, so $\bar\sigma(z)\le\bar\sigma(z')$; moreover $0\le\bar\sigma\le1$, $\bar\sigma$ is measurable and $\bar\sigma=\sigma$ almost everywhere. So $\sigma\in\cM_D$ as a class, and $\cM_D$ is closed (functions being identified almost everywhere). No causal property of $g$ is used here; in particular this representative does not need push-up. Finally the profile $\tau_\lambda$ of any $\lambda\in\cO(X_N)$ belongs to $\cM_D$, by its definition. (b) Differentiability a.e.\ of functions monotone with respect to a closed convex cone with non-empty interior is a theorem of Chabrillac and Crouzeix~\cite{CC87}. The identification with the absolutely continuous part follows by Fubini along $D$ independent timelike lines, on each of which $\sigma$ is monotone. (c) The first statement is Lebesgue differentiation of the measure $D\sigma$, whose singular part has density zero a.e. Since $|f_\vartheta(p)|\le|\ln\vartheta|+\ln^+(2\|p\|)\le|\ln\vartheta|+\ln^+(2\,\mathfrak M|D\sigma|)$, with $\mathfrak M$ the dyadic maximal function, which is in $L^1_\mathrm{weak}$ and makes $\ln^+$ integrable, dominated convergence applies. Monotone convergence gives the last statement, since $f_\vartheta\le|\ln\vartheta|+\ln^+(2\|p\|)$ is integrable and decreases to $f$. The same holds along the translated grids used in (d). For a variable metric, the average $p_Q$ of a field of causal covectors need not lie in the dual cone of $g$ at a given point, which is why (c) is stated with the block frames $A_Q^-$: the dual cones of $g$ on $Q$ lie in the closed dual cone of $\eta_Q^-$, which is convex, so $p_Q$ lies in it. The first statement is Lebesgue differentiation as before; for the second, $(G,p)\mapsto f^G_\vartheta(p)$ is continuous for $\vartheta>0$, $\eta^-_{Q_\delta(z)}\to g(z)$, and the domination by $|\ln\vartheta|+\ln^+(C\,\mathfrak M|D\sigma|)$ is unchanged since the frames $A_Q^-$ are uniformly bounded; the third is monotone convergence.

(d) Let $\sigma_n\to\sigma$ in $L^1$. For every $\tau\in\cM_D$ and every cell $R$ of positive volume, Jensen's inequality for the concave function $f$ and the monotonicity (f2) give
\begin{equation}\label{eq:Jcell}
\int_R\rho f(\nabla\tau)\le\rho(R)\,f\Bigl(\frac1{\rho(R)}\int_R\rho\nabla\tau\Bigr)\le\rho(R)\Bigl[f\Bigl(\frac{D\tau(R)}{|R|}\Bigr)+\ln\frac{\rho^+_R|R|}{\rho(R)}\Bigr],
\end{equation}
with $\rho^+_R=\sup_R\rho$: indeed $\rho^+_RD\tau(R)-\int_R\rho\nabla\tau=\int_R(\rho^+_R-\rho)\nabla\tau+\rho^+_RD^s\tau(R)$ lies in the closed cone, and we use (f2) and (f1). The correction $\ln(\rho^+_R|R|/\rho(R))$ lies in $[0,\ln(\rho_{\max}/\rho_{\min})]$ and tends to $0$ at every point of continuity of $\rho$ as the cell shrinks. A hyperplane $\{t=a\}$ or $\{x_j=a\}$ is \emph{generic} for $\sigma$ if it is not charged by $|D\sigma|$ (so that the masses of cells do not depend on the convention for their faces, and the vague local convergence of $D\sigma_n$, dominated by $C(D\sigma_n)_t$, passes to cells with generic faces); all but countably many are, so for almost every translation vector $w$ every hyperplane of every translated dyadic grid $w+\mathcal P_k$ is generic. Fix such a $w$, let $\mathcal P_k^\circ$ be the cells of $w+\mathcal P_k$ whose closure lies in $\cR^\circ$ and $L_k$ the union of the other cells meeting $\cR$, so that $|L_k|\le C2^{-k}$. By~\eqref{eq:Jcell} applied to every cell, and to $R=L_k$ with $|D\tau|(\cR)\le C_\cR$, for every $\tau\in\cM_D$,
\begin{align*}
\int_\cR\rho f(\nabla\tau)&\le\sum_{R\in\mathcal P_k^\circ}\rho(R)\Bigl[f\Bigl(\frac{D\tau(R)}{|R|}\Bigr)+\ln\frac{\rho^+_R|R|}{\rho(R)}\Bigr]\\
&\quad+\rho_{\max}|L_k\cap\cR|\ln\frac{C}{|L_k\cap\cR|}+C|L_k\cap\cR| .
\end{align*} For an interior cell $R$, $D\sigma_n(R)\to D\sigma(R)$: the component $(D\sigma_n)_t(R)$ is the integral over the spatial face of the jump of $\sigma_n$ between the faces $\{t=a_0\}$ and $\{t=a_1\}$, and the trace of $\sigma_n$ on a spacelike face is squeezed between averages of $\sigma_n$ over thin slabs on either side, by monotonicity in $t$. For a timelike face $\{x_j=a\}$ the same squeeze is obtained by translating along the timelike vectors $\pm(e_0+\frac12e_j)$, which cross the face. The averages converge as $n\to\infty$ by $L^1$ convergence, then, as the slabs shrink, to the two traces of $\sigma$, which agree because the face is generic. Since $\mathcal P_k^\circ$ is finite and $f$ is continuous from the closed cone to $[-\infty,\infty)$, $\limsup_n\int\rho f(\nabla\sigma_n)$ is at most $\sum_{R\in\mathcal P_k^\circ}\rho(R)f(D\sigma(R)/|R|)$ plus the error terms above, which tend to $0$ as $k\to\infty$ (dominated convergence for the correction terms, $\rho$ being continuous a.e.). Replacing $f$ by $f_\vartheta\ge f$, adding the frame cells (each term of which is at least $\ln\vartheta$), letting $k\to\infty$ with (c) applied along the translated grids, and then $\vartheta\downarrow0$, gives $\limsup_n\int\rho f(\nabla\sigma_n)\le\int\rho f(\nabla\sigma)$; adding $-\frac1D\int\rho\ln\rho$, which is finite (under $(H_\rho)$, and by hypothesis in Theorem~\ref{thm:trunc}) and does not depend on $n$, to both sides gives $\limsup_n\cS_\rho[\sigma_n]\le\cS_\rho[\sigma]$.

\emph{Continuous metrics.} The bound on $|D\sigma|$ in (a) and statement (b) use only the constant cone $K_0$, and the closure in (a) uses no causal property; (c) was treated above. For (d) we keep the flat argument with two changes, the weight and a frozen metric. Let $w=\rho\sqrt{|\det g|}$ be the coordinate density of $\mu$, so that $\int_R\rho f\,d\mathrm{vol}_g=\int_Rwf\,dz$ and $\mu(R)=\int_Rw\,dz$; let $\omega$ be a modulus of continuity of $z\mapsto(g(z),g^{-1}(z))$ near $\bar\cR$ and $C_3$ as in the proof of Lemma~\ref{lem:Ap}. On a cell $R_c$ with center $z_c$ put
\[
\bar g_c^{-1}=g^{-1}(z_c)+C_3^2\,\omega(\operatorname{diam}R_c)\,\partial_t\otimes\partial_t ,
\]
a Lorentzian metric. ($\alpha$) For $z\in R_c$ and $p\in\bar C^*_{g(z)}$, $p\ne0$: $q_{\bar g_c}(p)\ge g^{-1}(z)(p,p)-\omega\|p\|^2+C_3^2\omega p_t^2\ge q_{g(z)}(p)\ge0$, and $\bar g_c^{-1}(dt,p)\ge g^{-1}(z)(dt,p)-\omega\|p\|\ge(c_1-C_3\omega)p_t>0$ for small cells. So $\bar C^*_{g(z)}$ lies in the closed future cone $\mathcal K_c$ of $\bar g_c$, and $f_{g(z)}\le f_{\bar g_c}$ there. ($\beta$) $\mathcal K_c$ is convex and $f_{\bar g_c}$ is concave on it and satisfies (f1), (f2). The polar of $D\tau$, absolutely continuous and singular part, lies in $\bar C^*_{g(y)}\subset\mathcal K_c$ for $y\in R_c$. Jensen's inequality for the measure $w\,dz$ on $R_c$, then (f2) and (f1), give, with $w^+_c=\sup_{R_c}w$,
\begin{equation}\label{eq:Jcellg}
\int_{R_c}\rho f_{g(z)}(\nabla\tau)\,d\mathrm{vol}_g\le\int_{R_c}wf_{\bar g_c}(\nabla\tau)\,dz\le\mu(R_c)\Bigl[f_{\bar g_c}\Bigl(\frac{D\tau(R_c)}{|R_c|}\Bigr)+\ln\frac{w^+_c|R_c|}{\mu(R_c)}\Bigr],
\end{equation}
since $w^+_cD\tau(R_c)-\int_{R_c}w\nabla\tau\,dz=\int_{R_c}(w^+_c-w)\nabla\tau\,dz+w^+_cD^s\tau(R_c)\in\mathcal K_c$. The correction lies in $[0,\ln(w_{\max}/w_{\min})]$ and tends to $0$ at points of continuity of $w$ as the cell shrinks. In the flat case $w=\rho$ and~\eqref{eq:Jcellg} is~\eqref{eq:Jcell}. ($\gamma$) For the boundary layer $L_k$ a single frozen metric $\bar g_L^{-1}=g^{-1}(z_0)+C\,\partial_t\otimes\partial_t$, with $C\ge C_3^2\sup\|g^{-1}-g^{-1}(z_0)\|$ enlarged for the time orientation, has a closed future cone that contains all dual cones of $g$ on $\bar\cR$, and the error term becomes $w_{\max}|L_k|\ln(C/|L_k|)+C|L_k|$, which still tends to $0$. ($\delta$) The rest of the argument (generic cells, the convergence $D\sigma_n(R_c)\to D\sigma(R_c)$ by squeezing along the constant vectors $\pm e_0$ and $\pm(e_0+\frac12c'e_j)$, which are timelike for $g$ everywhere, and a finite sum at fixed $k$) uses only $K_0$. As the cells containing $z$ shrink, $\bar g_c\to g(z)$ and $D\sigma(R_c)/|R_c|\to\nabla\sigma(z)$ almost everywhere; since $(G,p)\mapsto\frac12\ln q_G(p)$ is jointly continuous with values in $[-\infty,\infty)$ on $\{p$ future causal for $G\}$, $f_{\bar g_c}(D\sigma(R_c)/|R_c|)\to f_{g(z)}(\nabla\sigma(z))$ almost everywhere. The domination from above by $\ln^+(C\,\mathfrak M|D\sigma|)$ is unchanged, and the reverse Fatou lemma concludes as in the flat case, also when the limit is $-\infty$.
\end{proof}

The separate estimate for the cells touching $\partial\cR$ is needed: without it the convergence $D\sigma_n(R)\to D\sigma(R)$ fails for boundary cells, where mass can accumulate against the boundary and disappear in the limit. For a related interior covering argument see~\cite[Lemma~7.7 and the proof of Proposition~8.1]{Sjo22}.

For an everywhere non-decreasing $\tau$ on $\cR=\{F_0<t<F_1\}$ and $h\in[0,1]$ put $G_h(x)=\sup\{t\in[F_0(x),F_1(x)]:\tau(t,x)\le h\}$ ($=F_0(x)$ if the set is empty), let $\Lambda_h$ be its graph, $K^0_h=\{G_h=F_0\}$, $K^1_h=\{G_h=F_1\}$, $\tau^\pm(z)=\lim_{s\downarrow0}\tau(z\pm se_0)$ and $j=\tau^+-\tau^-$, the jump.

\begin{proposition}[Representatives]\label{prop:Rep}
Wherever a non-decreasing upper semicontinuous representative of $\tau\in\cM_D$ is used below (Corollary~\ref{cor:fronts}, the preamble of \S\ref{sec:Dir} (definition of $G_h$, $K^i_h$), the proofs of Theorem~\ref{thm:Uloc} and Proposition~\ref{prop:arc} (Step~5, slicing along almost every line), the standing hypotheses of \S\ref{sec:EL} and the preamble of \S\ref{sec:leaves}), any everywhere non-decreasing representative may be taken instead. The objects $G_h$, $\Lambda_h$, $K^0_h$, $K^1_h$, $\tau^\pm$ and $j$ depend only on the class of $\tau$ in $L^1$.
\end{proposition}
\begin{proof}
Every class in $\cM_D$ has an everywhere non-decreasing representative, by definition of $\cM_D$ (\S\ref{sec:setting}); fix one, $\tau$. For a continuous metric we do not know how to build a non-decreasing upper semicontinuous representative ($\tau^+(x)=\inf_{z\gg x}\tau(z)$ is upper semicontinuous, but its monotonicity for $\preccurlyeq_g$ requires that $x\preccurlyeq_gy$ and $y\ll_gz$ imply $x\ll_gz$, with $\ll_g$ the chronological relation of $g$, a push-up property), and none is needed. Let $\{|dx|\le c_-dt\}$ be a constant cone contained in the cones of $g$ on $\bar\cR$, with $c_-\le1$, and write $x\ll y$ for $|y_x-x_x|<c_-(t_y-t_x)$; this relation is open, transitive and contained in $\preccurlyeq_g$, since its segments are causal.

\emph{Fronts.} For $h\in[0,1]$ the set $P_h=\{\tau\le h\}$ is a past set for $\preccurlyeq_g$. Let $G_h$, $\Lambda_h$, $K^0_h$, $K^1_h$ be as defined before the proposition. For every $x$, $\{t\in[F_0(x),F_1(x)]:\tau(t,x)\le h\}$ is an interval with upper end $G_h(x)$ (at the points of $\Sigma_i$ the limits $\tau^\pm$ below are one-sided), since $\tau$ is non-decreasing on vertical lines. If $\tau(t,x)\le h$, every $(t',x')\in\cR$ with $(t',x')\ll(t,x)$ lies in $P_h$; hence, for all $x,x'$, $G_h(x')\ge\min\bigl(F_1(x'),G_h(x)-|x-x'|/c_-\bigr)$, and symmetrically, so $G_h$ is Lipschitz with constant $\max(1/c_-,\operatorname{Lip}F_0,\operatorname{Lip}F_1)$. Two non-decreasing representatives that agree almost everywhere have sets $P_h$ that agree almost everywhere, hence the same $G_h$ almost everywhere on $\mathbb T$ by Fubini, hence everywhere by continuity. So $G_h$, $\Lambda_h$, $K^0_h$ and $K^1_h$ (which are closed) do not depend on the representative, and $x\in K^0_h$ if and only if $\tau(t,x)>h$ for every $t\in(F_0(x),F_1(x)]$.

\emph{Jumps.} For $x\in\cR$ the limits $\tau^\pm(x)=\lim_{s\downarrow0}\tau(x\pm se_0)$ exist, vertical lines being causal; at a point of $\Sigma_0$ (resp.\ $\Sigma_1$) only the inner trace $\tau^+$ (resp.\ $\tau^-$) is defined, and no value of the representative is prescribed there. Since $x+se_0\gg x$, $\inf_{z\gg x}\tau(z)\le\tau^+(x)$; since for $z\gg x$ one has $x+se_0\ll z$ for small $s$, $\tau^+(x)\le\inf_{z\gg x}\tau(z)$. So $\tau^+(x)=\inf_{z\gg x}\tau(z)$, and likewise $\tau^-(x)=\sup_{w\ll x}\tau(w)$. Let $B_s$ be the ball $B(x+se_0,c_-s/4)$. Every $w\in B_s$ satisfies $|t_w-t_x-s|<s/4$ and $|w_x-x_x|<c_-s/4$, hence $t_w-t_x-s/2>s/4\ge c_-s/4$ and $t_x+2s-t_w>s/4\ge c_-s/4$, so $x+\frac s2e_0\ll w\ll x+2se_0$ and $\tau(x+\frac s2e_0)\le\operatorname*{ess\,inf}_{B_s}\tau\le\tau(x+2se_0)$. As $s\downarrow0$ both bounds tend to $\tau^+(x)$, so $\tau^+(x)=\lim_{s\downarrow0}\operatorname*{ess\,inf}_{B_s}\tau$ depends only on the class of $\tau$; likewise $\tau^-$, and the jump $j=\tau^+-\tau^-$. Since $\tau^-\le\tau\le\tau^+$ on $\cR$, two non-decreasing representatives agree at every point of $\cR$ where $j=0$.

\emph{The listed proofs.} Each of the proofs listed in the statement uses the representative only through monotonicity along causal curves (in particular along segments of constant causal direction), through the objects above, or through essential suprema and infima on open sets; this is checked, and the wording adapted, where each of them is proved: in the proof of Theorem~\ref{thm:Uloc} below (essential suprema on cubes and monotonicity in $K_0$); for Corollary~\ref{cor:fronts}, \S\ref{sec:Dir} and \S\ref{sec:EL}, which fix an everywhere non-decreasing representative at the start and use only monotonicity along causal curves, the fronts and essential suprema and infima; in \S\ref{sec:leaves}, which uses the jump $j$ and the limits $\tau^\pm$ only; Proposition~\ref{prop:mult} concerns a function of class $C^1$, for which no choice arises.
\end{proof}

\paragraph{Three lemmas.} Lemma~\ref{lem:Q} uses only the transitivity of the order. Lemmas~\ref{lem:Tprime} and~\ref{lem:BD} are stated for the causal order of Minkowski space in the coordinates of \S\ref{sec:settings}, in any frame obtained by an orthochronous Lorentz transformation, the box, the slope and the density being all given in that frame; since such a transformation preserves the order and the Lebesgue measure, the constants do not depend on its rapidity. No uniformity is claimed for a box aligned with other coordinates and seen in a boosted frame. Elsewhere (the constant cone $K_0$ of (Slab), the frozen flat metrics of continuous metrics) they are applied after a linear change of coordinates that maps the flat cone used to the standard one, the box, the slope, the density and its Jacobian being transported together; the constants then depend in addition on the distortion of that map, which is bounded by the aperture $c'$ of $K_0$ in (Slab) and by the bounds of $g$ and $g^{-1}$ on $\bar\cR$ for the frozen metrics.

\begin{lemma}[Monotone sandwich]\label{lem:Q}
Let $X$ be finite, $\lambda\in\cO(X)$, $x\in X$ and $\sigma\in\cM_D$. Let $B^+\subset J^+(x)\cap\cR$ and $B^-\subset J^-(x)\cap\cR$ have volume $v>0$. Then
\[
\operatorname*{ess\,inf}_{B^-}\sigma-\|\tau_\lambda-\sigma\|_1/v\ \le\ \lambda_x\ \le\ \operatorname*{ess\,sup}_{B^+}\sigma+\|\tau_\lambda-\sigma\|_1/v .
\]
Each inequality holds as soon as its own set is given: the upper bound needs only $B^+$, the lower bound only $B^-$, and the two sets may have different volumes, each inequality then using the volume of its own set.
\end{lemma}
\begin{proof}
The profile satisfies $\tau_\lambda\ge\lambda_x$ on $J^+(x)$, so $\lambda_x$ is at most the mean of $\tau_\lambda$ over $B^+$, which is at most $\operatorname*{ess\,sup}_{B^+}\sigma+\|\tau_\lambda-\sigma\|_1/v$. On $J^-(x)$, every $y\preccurlyeq z$ satisfies $y\preccurlyeq x$, hence $\lambda_y\le\lambda_x$; so $\tau_\lambda\le\lambda_x$ there, and $\lambda_x$ is at least the mean of $\tau_\lambda$ over $B^-$, which is at least $\operatorname*{ess\,inf}_{B^-}\sigma-\|\tau_\lambda-\sigma\|_1/v$.
\end{proof}

In practice $B^\pm$ are cubes of side $s$ centered at $x\pm c_Qs\,e_0$, $c_Q=(1+\sqrt{D-1})/2$, so that the cube lies in the cone, and $v=s^D$.

\begin{lemma}[Coarse bound]\label{lem:Tprime}
Let $R$ be a boosted slab box of proper thickness $W$ and lateral sides in $[W,C_0W]$, or a boosted cube ($C_0=1$). Let $Z\subset R\cap\cR$ be measurable with $|Z|\ge\kappa|R|$, $Y=X_N\cap Z$, $n=|Y|$, and let the labels range in an interval of length $r$. Then
\[
\E\ln\vol_r(Y)\le\E n\Bigl[\ln\frac rW-\frac1D\ln(N\rho_{\min})+C+\ln\frac1\kappa\Bigr],\qquad C=C(D,C_0,\rho_{\max}/\rho_{\min}),
\]
independently of the rapidity of the boost.
\end{lemma}
\begin{proof}
\emph{Small boxes.} If $W(N\rho_{\max})^{1/D}<1$, then $-\ln W-\frac1D\ln(N\rho_{\min})>0$, and the trivial bound $\ln\vol_r(Y)\le n\ln r$ suffices for any $C\ge0$. Assume $W(N\rho_{\max})^{1/D}\ge1$.

\emph{Width.} Work in the frame of the boost and in units where $N\rho_{\max}=1$; then $R$ has thickness $T=W(N\rho_{\max})^{1/D}\ge1$ and lateral sides in $[T,C_0T]$, and the proof of Lemma~\ref{lem:width} applies verbatim to this box, with $m_0\asymp(N\rho_{\max})^{(D-1)/D}|R|/W\ge1$ unit cells. The points of $X_N$ are $N$ independent points, and each count $N(g)$ of the union bound is binomial with mean $\mu\le C_Dm_0$; since $\E e^{sN(g)}\le e^{\mu(e^s-1)}$, the Chernoff bound $\P(N(g)\ge k)\le(e\mu/k)^k$ of the Poisson case holds unchanged. Integrating the tail as in the proof of Lemma~\ref{lem:E2upper}, the width $w_R$ of $X_N\cap R$ satisfies $\E w_R\le C\bigl(1+(N\rho_{\max})^{(D-1)/D}|R|/W\bigr)\le2C(N\rho_{\max})^{(D-1)/D}|R|/W$, and the same holds for the width $w_R^{(N-1)}$ of any $N-1$ of the points. These bounds do not depend on the rapidity of the boost.

\emph{Chains.} The bound by chains in the proof of Lemma~\ref{lem:E2upper} gives $\ln\vol_r(Y)\le n\ln r-n\ln n+n\ln(w_Y\vee1)+n$, with $w_Y\le w_R$. Write $n=\sum_i\one\{x_i\in Z\}$. Removing the point $x_i$ decreases the width by at most one, and the other points are independent of $x_i$, so by Jensen's inequality
\[
\E[n\ln(w_Y\vee1)]\le\sum_i\P(x_i\in Z)\,\E\ln\bigl(1+w_R^{(N-1)}\bigr)\le\E n\,\ln\bigl(1+\E w_R^{(N-1)}\bigr).
\]
By convexity $\E[n\ln n]\ge\E n\ln\E n$, and $\E n\ge N\rho_{\min}\kappa|R|$. Hence
\begin{align*}
\E\ln\vol_r(Y)&\le\E n\Bigl[\ln r+1+\ln\frac{1+2C(N\rho_{\max})^{(D-1)/D}|R|/W}{N\rho_{\min}\kappa|R|}\Bigr]\\&\le\E n\Bigl[\ln\frac rW-\frac1D\ln(N\rho_{\min})+C'+\ln\frac1\kappa\Bigr],
\end{align*}
with $C'$ depending on $D$, $C_0$ and $\rho_{\max}/\rho_{\min}$.
\end{proof}

The loss $\ln(1/\kappa)$ weighs on a volume at most $\kappa|R|$: for regions $Z_i\subset R_i$ with $\kappa_i=|Z_i|/|R_i|$ the total is at most $N\rho_{\max}\sum_i|R_i|\kappa_i\ln(1/\kappa_i)\le N\rho_{\max}\sum_i|R_i|/e$, controlled by the volume of the enclosing boxes.

\begin{lemma}[Almost affine block]\label{lem:BD}
Let $Q$ be a cube of side $\delta$ with $3Q\subset\cR$, $A(z)=c+p\cdot z$ with $m=m(p)>0$, $0<\eta\le\eta_0(D)\le\frac12$ and $\varepsilon\le3\eta^5\delta m$, and assume that $\rho$ varies by a factor at most $1+\eta$ on $Q$, with $\bar\rho$ one of its values there. Then, almost surely,
\begin{multline*}
\limsup_N\frac1N\Bigl[\ln\vol\{\lambda\in[0,1]^{X_N\cap Q}\text{ non-decreasing}:|\lambda_x-A(x)|\le\varepsilon\ \forall x\}\Bigr.\\
\Bigl.{}+\frac1D|X_N\cap Q|\ln N\Bigr]\le\rho(Q)\Bigl[f(p)-\frac1D\ln\bar\rho+c_D+C\eta\Bigr],
\end{multline*}
with $C=C(D,\rho_{\max}/\rho_{\min})$ independent of $p$, in particular of the rapidity $\theta_p$.
\end{lemma}
\begin{proof}
In the frame of $\Lambda_p$, $A=c'+|p|t'$ and $Q$ becomes a parallelepiped of diameter at most $Ce^{\theta_p}\delta$. Put $W=\eta^2\delta e^{-\theta_p}$ and $h=|p|W=\eta^2\delta m$ (note $|p|e^{-\theta_p}=m$). The slices $\{kW\le t'-t'_0<(k+1)W\}\cap Q$ are finitely many, the labels of a slice lie in an interval of length $h+2\varepsilon$, with $2\varepsilon/h\le6\eta^3$, and we forget the constraints between slices. Each slice is cut by the null hyperplanes of the frame $\Lambda_p$ at the levels $\ell_b\mathbb Z$, $\ell_b=W/\eta$, forgetting the constraints between pieces. A piece is \emph{full} if its slab box $B$ lies in $Q$; it is then a long piece with $W/\ell_b=\eta$, and Lemma~\ref{lem:DV} (upper side) together with the factor $(h+2\varepsilon)^n$ and $h/W=|p|$ gives the term $f(p)-\frac1D\ln(N\bar\rho)+c_D+C\eta$ per point. The other pieces $Z=B\cap Q$ lie in the layer $\{\operatorname{dist}(\cdot,\partial Q)\le C\eta\delta\}$, of volume $C\eta|Q|$, since the rest-frame diameter of $B$ is at most $Ce^{\theta_p}(\ell_b+W)\le C\eta\delta$. We intersect each $Z$ with a global grid of cubes of side $W$ of the frame $\Lambda_p$ (each cube meets a bounded number of boxes $B$) and apply Lemma~\ref{lem:Tprime} with $C_0=1$ to each $Z\cap$cube: the excess over $f(p)-\frac1D\ln\bar\rho+c_D$ is at most $C+\ln(1/\kappa)$ per point, and by the remark after Lemma~\ref{lem:Tprime} it totals at most $NC\eta|Q|$. Lemma~\ref{lem:DV} concerns Poisson processes, and the tube volume may vanish, so we argue with an auxiliary sum: restricting each label to the deterministic window of its slice and forgetting the constraints between pieces, the tube volume is at most $\prod_\mathrm{pieces}\vol_{h+2\varepsilon}(X_N\cap\text{piece})$, whose logarithm $\Xi_N$ is a sum of unrestricted log-volumes. The pieces are finitely many and fixed before $N\to\infty$; coupling $X_N$ with a Poisson process costs $O(\sqrt N\ln N)$ in $\E\Xi_N$, and moving one point changes $\Xi_N+\frac1D|X_N\cap Q|\ln N$ by $O(\ln N)$, so McDiarmid's inequality (Lemma~\ref{lem:M}), applied to this sum directly, gives $\P(|\Xi_N+\frac1D|X_N\cap Q|\ln N-\E[\cdot]|>\epsilon N)\le2\exp(-c\epsilon^2N/\ln^2N)$, which is summable in $N$; with $(|X_N\cap Q|-N\rho(Q))\ln N/N\to0$ almost surely (Hoeffding's inequality and Borel--Cantelli), this gives the almost sure statement.
\end{proof}

The rapidity $\theta_p$ enters only the size and the number of the regions, which are fixed before $N\to\infty$; the constants do not depend on it, because the partial pieces are treated in the adapted frame, where the label window is $|p|W$.

\paragraph{The local upper bound.}

\begin{theorem}[Local upper bound]\label{thm:Uloc}
Assume $(H_g)$ and $(H_\rho)$. For every $\sigma\in\cM_D$ and $K>0$ there is $\gamma>0$ such that, almost surely,
\[
\limsup_{N\to\infty}F_N\bigl\{\lambda\in\cO(X_N):\|\tau_\lambda-\sigma\|_1<\gamma\bigr\}\ \le\ \max\bigl(c_D+\cS_\rho[\sigma],-K\bigr)+\frac1K .
\]
\end{theorem}
\begin{proof}
We classify the blocks. On almost affine blocks the count is estimated separately according to whether the slope is large (type (B)) or small (type (T)), and the exceptional blocks (type (X)) have negligible mass.

\emph{Classification of blocks.} For $\eta,\vartheta\in(0,1)$ and $\delta$ dyadic, let
\[
\mathrm{dev}_Q=\inf_c\operatorname*{ess\,sup}_{3Q}|\sigma-c-p_Q\cdot z|,
\]
$\sigma$ being an everywhere non-decreasing representative (Proposition~\ref{prop:Rep}). A block $Q$ meeting $\cR$ is of type
\begin{itemize}
\item[(B)] if $3Q\subset\cR$, $m_Q\ge\vartheta$ and $\mathrm{dev}_Q\le\eta^5\delta m_Q$;
\item[(T)] if $3Q\subset\cR$, $m_Q<\vartheta$ and $\mathrm{dev}_Q\le\eta^5\delta\vartheta$;
\item[(X)] otherwise.
\end{itemize}
The $\rho$-mass $A(\delta)$ of the blocks of type (X) tends to $0$ as $\delta\to0$: at a point $z$ of differentiability with $p_{Q_\delta(z)}\to\nabla\sigma(z)$ (Lemma~\ref{lem:prof}), $\mathrm{dev}_{Q_\delta(z)}=o(\delta)$, while $m_{Q_\delta(z)}\vee\vartheta$ stays bounded below; and the blocks with $3Q\not\subset\cR$ have mass $O(\delta)$.

\emph{Choice of parameters}, in this order: $\eta\le\eta_0(D)$ with $C\eta\le1/(10K)$, where $C$ collects the constants of Lemmas~\ref{lem:Tprime}--\ref{lem:BD}, the term $\frac1D\ln(1+\eta)$ from the variation of $\rho$ on a block and the partial cubes of the blocks (T); $\vartheta$ with $c_D+\cS^{\vartheta'}_\rho[\sigma]\le\max(c_D+\cS_\rho[\sigma],-K)+1/(10K)$, where $\vartheta'=\vartheta e^{2(C_2-c_D)^+}$ and $C_2$ is the constant of the (T) step below (Lemma~\ref{lem:prof}(c)); $\delta$ so small that $\rho$ varies by a factor at most $1+\eta$ on each $3Q$ (possible since $\rho$ is uniformly continuous under $(H_\rho)$; densities continuous only almost everywhere are treated in \S\ref{sec:square}), $|\sum_Q\rho(Q)f_{\vartheta'}(p_Q)-\int\rho f_{\vartheta'}(\nabla\sigma)|\le1/(10K)$, $C\delta\le1/(10K)$ for the boundary blocks, and $A(\delta)(\ln(1/\vartheta')+\ln(C/A(\delta))+C)\le1/(10K)$ (constants depending on the fixed domain); finally
\[
\gamma=\min\Bigl(\delta^{D+2},\min_{Q\in(B)\cup(T)}\eta^5\delta\tilde m_Qs_Q^D\Bigr),\qquad\tilde m_Q=\begin{cases}m_Q&(B)\\\vartheta&(T)\end{cases},\quad s_Q=\frac{\eta^5\delta\tilde m_Q}{C_D(M_Q+\vartheta)} .
\]
Let $\lambda\in\cO(X_N)$ with $\|\tau_\lambda-\sigma\|_1<\gamma$. We forget all constraints between blocks, and in each block we bound the volume of the labelings by a quantity that depends only on $(\sigma,\eta,\vartheta,\delta,\gamma)$.

\emph{Blocks (B).} Lemma~\ref{lem:Q} with cubes of side $s_Q$ inside $3Q$ gives $|\lambda_x-A_Q(x)|\le C_DM_Qs_Q+\mathrm{dev}_Q+\gamma/s_Q^D\le3\eta^5\delta m_Q$, and Lemma~\ref{lem:BD} bounds $\ln\vol$ per point, plus $\frac1D\ln N$, by $f(p_Q)-\frac1D\ln\bar\rho_Q+c_D+C\eta$.

\emph{Blocks (T).} Likewise $|\lambda_x-A_Q(x)|\le3\eta^5\delta\vartheta$. Put $\bar m=m_Q\vee\vartheta$, $\bar M=M_Q\vee\vartheta$, and let $\bar\Lambda$ be the boost in the direction of $(p_Q)_x$ of rapidity $\bar\theta=\frac12\ln(\bar M/\bar m)$. In its frame the extreme null components of $p_Q$ are $m_Qe^{\bar\theta}\le\sqrt{\bar m\bar M}$ and $M_Qe^{-\bar\theta}\le\sqrt{\bar m\bar M}$, so $\|p_Q\|_{\bar\Lambda}\le C\sqrt{\bar m\bar M}$ there (Euclidean norm in the frame $\bar\Lambda$, which bounds the oscillation of the labels on a cube). Pave $Q$ by cubes of the frame $\bar\Lambda$ of side $s=\eta\delta\vartheta/\sqrt{\bar m\bar M}$; their rest-frame diameter is at most $Ce^{\bar\theta}s=C\eta\delta\vartheta/\bar m\le C\eta\delta$, so the partial cubes at the boundary of $Q$ lie in a layer of volume $C\eta|Q|$. In each cube the labels lie in a window of length at most $C\eta\delta\vartheta$, and Lemma~\ref{lem:Tprime} gives $\frac12\ln(\bar m\bar M)+C_2$ per point, plus $\ln(1/\kappa)$ on the partial cubes. As $m_Q<\vartheta$, $\frac12\ln(\bar m\bar M)+C_2\le f_{\vartheta'}(p_Q)+c_D$. A block whose gradient is close to the light cone thus never sees the boundary constants of~\eqref{eq:E1D}, which grow like $e^{2\theta}$ (Remark~\ref{rem:nonadapted}).

\emph{Blocks (X).} Let $z_Q$ be the center of $Q$ and $a_Q^\pm=z_Q\pm2c_Q\delta e_0$, two points of the vertical axis of the column of $Q$. Recall $K_D=4c_Q+2$ and let $B_Q^\pm$ be the cubes of side $\delta/2$ centered at $z_Q\pm\frac32c_Q\delta e_0$. For $x\in Q$ and $y\in B_Q^+$ one has $t_y-t_x\ge(\frac32c_Q-\frac34)\delta=\frac34\sqrt{D-1}\,\delta\ge|y_x-x_x|$ and $t(a_Q^+)-t_y\ge(\frac{c_Q}2-\frac14)\delta=\frac{\sqrt{D-1}}4\delta\ge|(a_Q^+)_x-y_x|$, so $x\preccurlyeq y\preccurlyeq a_Q^+$, and symmetrically below; since $\frac32c_Q+\frac14\le2c_Q\le K_D/2$, the cubes $B_Q^\pm$ and the points $a_Q^\pm$ lie in $K_DQ$. If $K_DQ\subset\cR$, Lemma~\ref{lem:Q} with the cubes $B_Q^\pm$ gives, for every everywhere non-decreasing representative (since $a_Q^-\preccurlyeq B_Q^-$ and $B_Q^+\preccurlyeq a_Q^+$ in the cone $K_0$), $\lambda_x\in[\sigma(a_Q^-)-2^D\gamma/\delta^D,\ \sigma(a_Q^+)+2^D\gamma/\delta^D]$ for $x\in Q$, an interval of length $r_Q=\min\bigl(1,\sigma(a_Q^+)-\sigma(a_Q^-)+2^{D+1}\gamma/\delta^D\bigr)$; otherwise put $r_Q=1$. Lemma~\ref{lem:Tprime} (cube, side $\delta$) gives $\ln(r_Q/\delta)+C$ per point. Along each column the axis intervals $[a_Q^-,a_Q^+]$ overlap at most $\lfloor4c_Q\rfloor+1$ times, and $\sigma$ is monotone with values in $[0,1]$ along the axis, so the differences $\sigma(a_Q^+)-\sigma(a_Q^-)$ sum to at most $4c_Q+1$ per column; the errors $2^{D+1}\gamma/\delta^D\le2^{D+1}\delta^2$ (since $\gamma\le\delta^{D+2}$) sum to $O(\delta)$ over the $O(1/\delta)$ blocks of a column. For a variable metric the cubes are taken in the fixed inner cone $K_0$ and the constants depend on $(\cR,g)$. There are $O(\delta^{-(D-1)})$ columns and $O(\delta^{-(D-1)})$ boundary blocks with $r_Q=1$. Hence $\sum_Qr_Q\delta^{D-1}\le C_D$, and by Jensen's inequality $\sum_{Q\in(X)}\rho(Q)\ln(r_Q/\delta)\le A\ln(C\rho_{\max}/A)$. Blocks cut by $\partial\cR$ are treated by Lemma~\ref{lem:Tprime} with $Z=Q\cap\cR$; by the remark after that lemma their extra cost is $O(\delta)$.

\emph{Conclusion.} Lemma~\ref{lem:Tprime} bounds expectations; for the blocks (T), (X) and the blocks cut by $\partial\cR$, the passage to an almost sure bound is the one at the end of the proof of Lemma~\ref{lem:BD}: unrestricted products of volumes over finitely many deterministic regions and windows fixed before $N\to\infty$, bounded differences $O(\ln N)$, McDiarmid's inequality, and $|X_N\cap S|/N\to\rho(S)$. In (T) and (X), Lemma~\ref{lem:Tprime} first gives the term $-\frac1D\ln(N\rho_{\min})$; the difference $\frac1D\ln(\bar\rho_Q/\rho_{\min})$ is absorbed in the constant of the budget before $\vartheta'$ is chosen. Summing, almost surely,
\begin{align*}
\limsup_NF_N&\le\sum_Q\rho(Q)f_{\vartheta'}(p_Q)-\frac1D\sum_Q\rho(Q)\ln\bar\rho_Q+c_D+C\eta\\
&\quad+A\Bigl(\ln\frac1{\vartheta'}+\ln\frac{C\rho_{\max}}A+C+|c_D|\Bigr),
\end{align*}
which is at most $\max(c_D+\cS_\rho[\sigma],-K)+1/K$ by the choice of parameters.

\emph{Continuous metrics.} With the frame field $E(z)$ and the truncations $f^{g(z)}_\vartheta$ of the Notation paragraph, $\cS^\vartheta_\rho\downarrow\cS_\rho$ as in Lemma~\ref{lem:prof}(c). In each block $K_DQ$ the cones of $g$ contain those of the flat metric $\eta_Q^-=(A_Q^-)^*\eta$, where $A_Q^-$ is $E(z_Q)$ followed by a narrowing of the cones by $O(\omega_g(\delta))$, and are $O(\omega_g(\delta))$-close to them. Segments that are $\eta_Q^-$-causal are $g$-causal and stay in the convex block, so $\prec_{\eta_Q^-}\subset\prec_g$ on $Q$ and $\vol(Q,\prec_g)\le\vol(Q,\prec_{\eta_Q^-})$. We run the flat argument in each block in the coordinates $y=A_Q^-z$, where $Q$ becomes a parallelepiped of bounded distortion (Lemma~\ref{lem:BD} holds for such parallelepipeds, with the same proof) and the intensity is $N\rho_Q$, $\rho_Q(y)=\rho(z)\sqrt{|\det g(z)|}/|\det A_Q^-|=\rho(z)(1+O(\omega_g(\delta)))$; we classify blocks with the null components $m^{(Q)},M^{(Q)}$ of this frame; the error is not $O(\omega_g(\delta))$ per point near the light cone, which is why we keep the metric of each block in the bound. The resulting sums $\sum_Q\rho(Q)f^{(Q)}_{\vartheta'}(p_Q)$ converge to $\int\rho f^{g(z)}_{\vartheta'}(\nabla\sigma)\,d\mathrm{vol}_g$ as $\delta\to0$ at fixed $\vartheta$, since $(A,p)\mapsto f_\vartheta(A^{-*}p)$ is continuous for $\vartheta>0$ ($f_\vartheta$ is not Lorentz invariant, so it depends on the frame and not only on the metric), $A^-_{Q_\delta(z)}\to E(z)$ (the frame field is continuous and the narrowing tends to the identity; the error is $O(\omega_g(C\delta))$, since $K_DQ$ has diameter of order $\delta$), $p_{Q_\delta(z)}\to\nabla\sigma(z)$ a.e., and the domination of Lemma~\ref{lem:prof}(c) is unchanged; this is the block form of Lemma~\ref{lem:prof}(c). In each block only segments of the cone of $\eta_Q^-$ are used, so no push-up is needed. The density factor $1+O(\omega_g(\delta))$ costs $O(\omega_g(\delta))$ per point and not $O(\omega_g(\delta)\ln N)$, because Lemma~\ref{lem:DV} bounds the entropy of a slab whose density varies by a factor $1+\eta$ with an error $O(\eta)$ per point.
\end{proof}

\subsection{Proof of Theorems~\ref{thm:BD} and~\ref{thm:AD}}\label{sec:proofBD}
\emph{Theorem~\ref{thm:BD}.} Upper bound: $\cM_D$ is compact and contains every profile $\tau_\lambda$ (Lemma~\ref{lem:prof}(a)), so finitely many balls $\{\|\tau_\lambda-\sigma_i\|_1<\gamma_i\}$, $i\le I$, from Theorem~\ref{thm:Uloc} cover it, and $F_N\le(\ln I)/N+\max_iF_N(B_i)$. Hence $\limsup F_N\le\max(c_D+\sup\cS_\rho,-K)+1/K$ for every $K$. Lower bound: Theorem~\ref{thm:LD} for a countable family of $\tau\in\cS_D^0$, dense in $C^1$, and Lemma~\ref{lem:Ap}. Finiteness: $\cS_\rho[T_0]>-\infty$ for the function $T_0$ of the proof of Lemma~\ref{lem:Ap}, and $\cS_\rho\le C$ on $\cM_D$ by Jensen's inequality~\eqref{eq:Jcellg} on $\cR$, with the enclosing frozen metric of part~($\gamma$) of the proof of Lemma~\ref{lem:prof}, and the bound on $|D\sigma|$. Finally $e(X_N)=N!\vol\cO(X_N)$.

\emph{Theorem~\ref{thm:AD}.} The set $\mathcal M^*$ is non-empty and compact since $\cS_\rho$ is upper semicontinuous on the compact set $\cM_D$ and not identically $-\infty$. The set $K_\mathrm{far}=\{\sigma\in\cM_D:\operatorname{dist}_{L^1}(\sigma,\mathcal M^*)\ge\kappa\}$ is compact; if it is empty there is nothing to prove, and otherwise $\cS_\rho$ attains its maximum on it, which is smaller than $\sup\cS_\rho$; so $\sup_{K_\mathrm{far}}(c_D+\cS_\rho)\le c_D+\sup\cS_\rho-3\theta$ for some $\theta>0$. Cover $K_\mathrm{far}$ by finitely many balls of Theorem~\ref{thm:Uloc} with $1/K\le\theta$ and $-K<c_D+\sup\cS_\rho-3\theta$; on the union $B$ of the corresponding sets of labelings, $\limsup F_N(B)\le c_D+\sup\cS_\rho-2\theta$, while $F_N\ge c_D+\sup\cS_\rho-\theta/2$ eventually. Since $\tau_\lambda\in\cM_D$ for every $\lambda$ (Lemma~\ref{lem:prof}(a)), $\{\operatorname{dist}(\tau_\lambda,\mathcal M^*)\ge\kappa\}\subset\{\tau_\lambda\in K_\mathrm{far}\}\subset B$, and the conditional probability is at most $e^{-N\theta}$ for $N$ large. \qed

\begin{remark}[Prior work]\label{rem:Ucredit}
For domino tilings the corresponding local upper bound is the heart of~\cite{CKP01}; for locally uniform random permutations Sj\"ostrand~\cite{Sjo22} proves a variational principle with a related functional, and Kenyon and Prause~\cite{KP22} treat gradient variational problems in the plane. The new points here are the treatment of gradients close to the light cone by truncated boosts (blocks (T)), which makes the bound uniform in the rapidity, and Lemma~\ref{lem:DV}, which removes the factor $\ln N$ in the variation of the density.
\end{remark}

\subsection{The square: null boundary in dimension two}\label{sec:square}
For a probability density $\rho$ on $Q=(0,1)^2$ let $X_N$ be $N$ independent points with density $\rho$, with the product order, and $\lambda$ uniform on $\cO(X_N)$, with profile $\tau_\lambda$. The hypothesis $(H^\square_\rho)$ is that of \S\ref{sec:settings}. Recall $\mathcal J_\rho[\tau]=\int\rho\ln(\tau_u\tau_v/\rho)$, with $\tau_u,\tau_v$ the densities of the absolutely continuous parts, $J(\rho)=\sup_\cA\mathcal J_\rho$, and $c_\square=c_2+\frac12\ln2$ (\S\ref{sec:squaresetting}).

Two lemmas on functions of $\cA$ are used here and in \S\S\ref{sec:shape}--\ref{sec:sid}; in them $Q=(0,1)^2$ and $\hat\tau$, $N$ are local notations.

\begin{lemma}[Slices of the derivative]\label{lem:bvslice}
For $\tau\in\cA$ let $\hat\tau$ be its extension by $0$ for $u\le0$ and $1$ for $u\ge1$, and $\hat\mu_\tau=\int_0^1d_u\hat\tau(\cdot,v)\,dv$, a positive measure on $[0,1]\times(0,1)$ of mass $1$ whose marginal in $v$ is Lebesgue measure. Its absolutely continuous part with respect to Lebesgue measure has density $\tau_u$, and its singular part $\mu^s_\tau$ is carried by a Lebesgue-null Borel set. Moreover $\int\phi\,d\hat\mu_\tau=\int_0^1\phi(1,v)\,dv-\int_Q\tau\,\partial_u\phi$ for $\phi\in C^1([0,1]^2)$.
\end{lemma}
\begin{proof}
For each $v$, the integration by parts on the line, with the atoms $\tau(0+,v)$ at $u=0$ and $1-\tau(1-,v)$ at $u=1$, gives $\int\phi(\cdot,v)\,d_u\hat\tau(\cdot,v)=\phi(1,v)-\int_0^1\tau(u,v)\partial_u\phi(u,v)\,du$ for $\phi\in C^1$; this is measurable in $v$ by Fubini, so by a monotone class argument $v\mapsto d_u\hat\tau(\cdot,v)(B)$ is measurable for every Borel $B$, $\hat\mu_\tau$ is well defined, and the formula of the lemma follows. On each line, $d_u\hat\tau(\cdot,v)=\tau_u(\cdot,v)\,du+\mu^s_v$ with $\mu^s_v(B)=d_u\hat\tau(\cdot,v)(B)-\int_B\tau_u(\cdot,v)$, again measurable in $v$. By de la Vall\'ee Poussin's theorem, $\mu^s_v$ restricted to $(0,1)$ is carried by the set where the derivative of $\tau(\cdot,v)$ does not exist as a finite number. Let $N$ be the set of $(u,v)\in Q$ where $\tau_u$ does not exist or is infinite; it is measurable and null by Lemma~\ref{lem:meas}. Choosing a Borel null set $B\supset N$, the set $B\cup(\{0,1\}\times(0,1))$ is Borel, null, and carries $\mu^s_\tau=\int\mu^s_v\,dv$. (See also Ambrosio, Fusco and Pallara~\cite{AFP00}, \S3.11, for slicing of $BV$ functions.)
\end{proof}

\begin{lemma}[Upper semicontinuity]\label{lem:usc}
For $\rho\in\mathcal D$, $\tau\mapsto L_\rho[\tau]=\int\rho\ln\tau_u$ is upper semicontinuous on $\cA$ for $L^1$ convergence, with values in $[-\infty,\infty)$; hence so is $\mathcal J_\rho$.
\end{lemma}
\begin{proof}
For $\phi\in C([0,1]^2)$ with $\phi>0$ put $\Theta_\phi(\tau)=\int\phi\,d\hat\mu_\tau-\int\rho\ln\phi-1+\int\rho\ln\rho$. We show $L_\rho[\tau]=\inf_\phi\Theta_\phi(\tau)$. Each $\Theta_\phi$ is continuous on $\cA$ for $L^1$ convergence: by Lemma~\ref{lem:bvslice}, $\int\phi\,d\hat\mu_\tau$ is $L^1$-continuous for $\phi\in C^1$, all the measures have mass $1$, and $C^1$ is dense in $C([0,1]^2)$. An infimum of continuous functionals is upper semicontinuous.

\emph{$L_\rho\le\Theta_\phi$.} Integrate $\rho\ln y\le\phi y-\rho+\rho\ln(\rho/\phi)$ (that is, $\ln x\le x-1$ with $x=y\phi/\rho$) at $y=\tau_u$, and use $\tau_u\,dz\le\hat\mu_\tau$ and $\phi>0$.

\emph{$\inf_\phi\Theta_\phi\le L_\rho$ when $L_\rho[\tau]$ is finite.} Then $\tau_u>0$ a.e.\ on $\{\rho>0\}$. Fix $\varepsilon>0$ and choose, in this order:
(i) $M>1$ such that, with $g_M=\min(M,\max(1/M,\rho/\tau_u))$ on $\{\rho>0\}$ and $g_M=1/M$ on $\{\rho=0\}$, $\int g_M\tau_u-\int\rho\ln g_M-1+\int\rho\ln\rho\le L_\rho[\tau]+\varepsilon$. This is possible: on $\{1/M\le\rho/\tau_u\le M\}$ the integrand equals $\rho\ln\tau_u$ (counting $-1$ as $-\int\rho$); on $\{\rho/\tau_u>M\}$ the excess is at most $\rho\ln(\rho/\tau_u)$, which is integrable and supported on sets decreasing to a null set; on $\{\rho/\tau_u<1/M\}\cup\{\rho=0\}$ the excess is at most $\tau_u/M$.
(ii) By Lusin's theorem and Tietze's extension theorem, $\phi_0\in C([0,1]^2)$ with values in $[1/M,M]$, equal to $g_M$ outside an open set $E$ with $M\int_E\tau_u+2\ln M\int_E\rho\le\varepsilon$.
(iii) A compact null set $K$ with $\mu^s_\tau([0,1]^2\setminus K)\le\varepsilon/M$ (inner regularity and Lemma~\ref{lem:bvslice}), and an open $U\supset K$ with $\int_U(M\tau_u+2\rho\ln M)\le\varepsilon$.
(iv) An Urysohn function $\chi$, equal to $1$ on $K$ and $0$ off $U$, and $\phi=(1-\chi)\phi_0+\chi/M\in[1/M,M]$.
Then $\int\phi\,d\mu^s_\tau\le1/M+M\cdot\varepsilon/M$, and the absolutely continuous terms of $\Theta_\phi$ differ from those of step (i) by at most $2\varepsilon$, so $\Theta_\phi(\tau)\le L_\rho[\tau]+4\varepsilon+1/M$; taking $M\ge1/\varepsilon$ gives $\Theta_\phi(\tau)\le L_\rho[\tau]+5\varepsilon$.

\emph{The case $L_\rho[\tau]=-\infty$.} Define $g_M$ as in step (i), with $\rho/\tau_u=+\infty$ (so $g_M=M$) on $\{\rho>0,\tau_u=0\}$. The integrand $F_M=g_M\tau_u-\rho\ln g_M-\rho+\rho\ln\rho$ is the value at $g=g_M$ of the convex function $g\mapsto g\tau_u-\rho\ln g-\rho+\rho\ln\rho$, whose infimum over $g>0$ is $\rho\ln\tau_u$ (attained at $g=\rho/\tau_u$ when both are positive, approached as $g\to\infty$ when $\rho>0=\tau_u$ and as $g\downarrow0$ when $\rho=0<\tau_u$; every $g$ is a minimizer when $\rho=\tau_u=0$). Since $g_M$ moves monotonically towards the minimizer as $M$ grows, $F_M$ decreases pointwise to $\rho\ln\tau_u$, and $F_1$ is integrable; by monotone convergence $\int F_M\to-\infty$. Steps (ii)--(iv) then produce continuous $\phi$ with $\Theta_\phi(\tau)\le\int F_M+3\varepsilon+1/M$, so the infimum is $-\infty$.
\end{proof}

\begin{theorem}[Log-count in the square]\label{thm:Bprime}
Under $(H^\square_\rho)$, almost surely, $\ln e(X_N)=\ln N!-\frac12N\ln N+N\bigl(c_\square+\frac12J(\rho)\bigr)+o(N)$. The local constant $c_\square$ does not depend on $\rho$.
\end{theorem}

\begin{theorem}[Concentration]\label{thm:conc2}
Under $(H^\square_\rho)$, $\mathcal J_\rho$ has a unique maximizer $\tau_\rho$, and for every $\kappa>0$ there is $\theta>0$ such that, almost surely, for $N$ large, $\P[\|\tau_\lambda-\tau_\rho\|_{L^1}\ge\kappa\mid X_N]\le e^{-\theta N}$. Uniqueness holds for every $\rho>0$ almost everywhere with $\int\rho|\ln\rho|<\infty$, without regularity.
\end{theorem}
\begin{proof}[Proof of Theorems~\ref{thm:Bprime} and~\ref{thm:conc2}]
The proofs of Theorems~\ref{thm:LD}, \ref{thm:Uloc}, \ref{thm:BD} and~\ref{thm:AD} apply with $D=2$, in light-cone coordinates, where the order is the product order, $q(p)=2p_up_v$ and $m(p),M(p)$ are $\sqrt2\min(p_u,p_v)$ and $\sqrt2\max(p_u,p_v)$; with this normalization $c_2+\cS_\rho=c_\square+\frac12\mathcal J_\rho$. We first give the three geometric changes and then treat the weaker continuity assumption on $\rho$.
\begin{itemize}
\item Approximation. The square is causally convex, and (Square) is the case $D=2$ of (Convex) in light-cone coordinates; as in the proof of Theorem~\ref{thm:N}, the proof of Lemma~\ref{lem:Ap} applies with $g=\eta$ and a measurable $\rho$ with $\rho_{\min}\le\rho\le\rho_{\max}$, and gives smooth profiles $\sigma$ with $\sigma_u,\sigma_v>0$ on $\bar Q$, $\sigma\to\tau$ in $L^1$ and $\liminf\mathcal J_\rho[\sigma]\ge\mathcal J_\rho[\tau]$.
\item In the lower bound, the slices of a smooth profile $\sigma$ with $\sigma_u,\sigma_v>0$ meet the null boundary transversally, and the pieces at distance $O(\ell)$ from $\partial Q$ are removed at cost $O(\ln N)$ per point, a mass $O(\ell)$; with $\ell=(\ln N)^{-2}$ this is $o(1)$ per point of the sprinkling.
\item In the upper bound, boundary blocks are blocks (X) with $r_Q=1$, and their number is $O(1/\delta)$, so they enter $\sum_Qr_Q\delta$ with $O(1)$ and their $\rho$-mass is $O(\delta)$; Lemma~\ref{lem:Tprime} applies to $Z=Q\cap(0,1)^2$ inside the cube $R$ of the coordinates $(t,x)$ of side $\sqrt2\delta$ that circumscribes the dyadic square $Q$ of the light-cone coordinates $(u,v)$, with $\kappa=|Z|/|R|$, the loss $\ln(1/\kappa)$ being paid as in the remark after that lemma.
\end{itemize}
Continuity of $\rho$ is used only through the oscillation of $\rho$ on the blocks and boxes. If $\rho$ is only continuous at almost every point, Lemma~\ref{lem:DV} still holds (Remark~\ref{rem:DVbounded}) for a density that varies by an arbitrary bounded factor, with a loss $C(\rho_{\max}/\rho_{\min})$ per point instead of $C\eta$; the blocks where the oscillation exceeds $1+\eta$ have a mass that tends to $0$ with $\delta$, by continuity almost everywhere, and they are paid at this bounded rate. This is used in the upper bound on the blocks of side $\delta$: each box of width at most $W\le\delta$ cut inside a block lies in it, so it suffices to test the oscillation on the blocks. For a mesh $s$, let $B_s$ be the union of the cells of side $s$ on which $\rho$ oscillates by more than the factor $1+\eta$; every continuity point of $\rho$ lies outside $B_s$ for $s$ small, so $|B_s|\to0$ by dominated convergence, and, $\rho\le\rho_{\max}$ being bounded under $(H^\square_\rho)$, $\rho(B_\delta)\to0$ as $\delta\to0$. In the lower bound the same argument is applied to the indicators, on the disjoint pieces $P_b$, of an oscillation larger than $1+\eta$ on the enlarged piece $P_b^+$, whose diameters tend to $0$ uniformly for a fixed smooth profile; the ratio $1+O(\varphi_b)$ is absorbed. The cells and pieces of excessive oscillation are paid at the rate $C(\rho_{\max}/\rho_{\min})$, and the others at the rate $C\eta$. Uniqueness of the maximizer is Theorem~\ref{thm:Usquare} of \S\ref{sec:max}; the lattice argument of Theorem~\ref{thm:UD} also suffices, as explained in \S\ref{sec:Usquare}.
\end{proof}

\subsection{Causally convex regions with null boundary}\label{sec:convex}
Theorems~\ref{thm:BD} and~\ref{thm:AD} assume spacelike boundaries. In Minkowski space the boundary may be any achronal Lipschitz graph, null in places, and the two boundary graphs may meet; this covers the causal diamond. Let $\mathbb M=\R^{1,D-1}$, $D\ge2$.

We work in the setting (Convex) of \S\ref{sec:settings}, under $(H_R)$ and $(H_\rho)$, and write $R$ for the region.
Let $\cM_R$ be the non-decreasing functions $R\to[0,1]$ for the order of $\mathbb M$ restricted to $R$, modulo null sets, and $\cS_\rho[\tau]=\int_R\rho[\frac12\ln q(\nabla\tau)-\frac1D\ln\rho]$.

\begin{theorem}[Concentration in causally convex regions]\label{thm:N}
Under $(H_R)$ and $(H_\rho)$, with $X_N$ independent with density $\rho$:
\begin{enumerate}
\item[(a)] almost surely, $\ln e(X_N)=\ln N!-\frac1DN\ln N+N\bigl(c_D+\sup_{\cM_R}\cS_\rho\bigr)+o(N)$, and the supremum is finite and attained;
\item[(b)] the functional $\cS_\rho$ has a unique maximizer $\tau^*_R$ on $\cM_R$, and for every $\kappa>0$ there is $\theta>0$ such that, almost surely, for $N$ large, $\P[\|\tau_\lambda-\tau^*_R\|_{L^1(R)}\ge\kappa\mid X_N]\le e^{-\theta N}$;
\item[(c)] almost surely, the conditional law of $\tau_\lambda$ given $X_N$ satisfies, in $(\cM_R,L^1)$, a large deviation principle with speed $N$ and good rate function $I(\sigma)=\sup\cS_\rho-\cS_\rho[\sigma]$, which vanishes only at $\tau^*_R$.
\end{enumerate}
The same holds for $g=\Omega^2\eta$ on a region $R\subset\mathbb M$ satisfying $(H_R)$, with $\Omega$ continuous and positive on $\bar R$, since $\cS^g_\rho=\cS^\eta_{\rho\Omega^D}$ exactly.
\end{theorem}

The conformal case covers causal diamonds of a chart that is conformal to a causally convex region of $\mathbb M$, with $\Omega$ continuous and positive on the closure: spatially flat FRW away from the singularity and de~Sitter space in a Poincar\'e patch. The chart hypothesis is needed: in the flat cylinder $\R\times S^1$ a long diamond contains a full circle, hence a non-contractible loop, while every connected region $\{H<t<G\}$ retracts vertically onto a domain of $\R^{D-1}$.

\begin{proof}[Proof of Theorem~\ref{thm:N}]
The proof of \S\S\ref{sec:insertion}--\ref{sec:proofBD} uses the boundary only in the steps below; the lemmas on finite sets and boxes (Lemmas~\ref{lem:G}, \ref{lem:S}, \ref{lem:M}, \ref{lem:cut}, \ref{lem:null}, \ref{lem:DV}, \ref{lem:width}, \ref{lem:E2upper}) are unchanged, and the seams of the torus disappear. Let $T_0=(t-t_{\min})/(t_{\max}-t_{\min})$, with $t_{\min}=\min_{\bar R}t$ and $t_{\max}=\max_{\bar R}t$, which is smooth with timelike gradient and $\cS_\rho[T_0]>-\infty$.

\emph{Profiles (Lemma~\ref{lem:prof}).} The derivative $D\sigma$ takes values in the closed future cone, so $|D\sigma|\le\sqrt2(D\sigma)_t$, and slicing along $\partial_t$ with vertical sections that are intervals gives $|D\sigma|(R)\le\sqrt2|\pi_x(R)|$. Compactness follows in $L^1_\mathrm{loc}$ and then in $L^1$, since $0\le\sigma\le1$ and $|R\setminus R_\delta|\to0$, $R_\delta=\{z:B_\delta(z)\subset R\}$. The closure argument is that of Lemma~\ref{lem:prof}(a), which uses no causal property. Parts (b) and (c) of Lemma~\ref{lem:prof} are local. For the upper semicontinuity, Reshetnyak's theorem (\cite{AFP00}, Theorem~2.38, which allows a continuous dependence on $z$) applied on $\Omega_\varepsilon=\{\operatorname{dist}(\cdot,\partial R)>\varepsilon\}$ to the pair $(dz,D\sigma_n)$ and to the perspective of the convex function $G_\vartheta=-\ln(\sqrt q+\vartheta)+p_t+1\ge0$, weighted by $\rho$ and extended at $s=0$ by its recession function $G_\vartheta^\infty(p)=p_t$, gives $\liminf_n\bigl[\int_{\Omega_\varepsilon}\rho\,(1-\ln(\sqrt q+\vartheta)(\nabla\sigma_n))\,dz+\int_{\Omega_\varepsilon}\rho\,d(D\sigma_n)_t\bigr]\ge$ the same expression for $\sigma$, the singular part of $D\sigma_n$ entering through its full time component. The measures $(D\sigma_n)_t\ge0$ converge weakly-$*$ to $(D\sigma)_t$ and have bounded mass, so $\int_{\Omega_\varepsilon}\rho\,d(D\sigma_n)_t\to\int_{\Omega_\varepsilon}\rho\,d(D\sigma)_t$ for all $\varepsilon$ outside a countable set, and subtracting gives $\limsup\int_{\Omega_\varepsilon}\rho\ln(\sqrt q+\vartheta)(\nabla\sigma_n)\le\int_{\Omega_\varepsilon}\rho\ln(\sqrt q+\vartheta)(\nabla\sigma)$ for these $\varepsilon$; on the layer $R\setminus\Omega_\varepsilon$ Jensen's inequality and $\int\sqrt q(\nabla\sigma_n)\le C$ give a contribution that tends to $0$ uniformly in $n$; then $\vartheta\downarrow0$ and $\varepsilon\downarrow0$.

\emph{Approximation (Lemma~\ref{lem:Ap}).} The causal extension $\hat\tau(z)=\sup\{\tau(w):w\in R,\ w\preccurlyeq z\}$ equals $\tau$ on $R$ by Lemma~\ref{lem:L0}, and the proof of Lemma~\ref{lem:Ap} applies with $g=\eta$, $R'$ a compact neighborhood of $\bar R$ in $\mathbb M$ and $T_0$ as above: it uses only that $\hat\tau=\tau$ on $R$, that $R$ is open, and the bounded variation of $\hat\tau$. The changes are: $U=\mathbb M$ (no torus, so no periodicity in the mollification of Step~4), $c_g=1$ and the inner cone $K_0=\{|dx|\le\frac12dt\}$, the slicing bound $|D\hat\tau|(R)\le\sqrt2|\pi_x(R)|$ in place of the width of the torus, $\hat\tau=\tau$ by $(H_R)$ and Lemma~\ref{lem:L0}, and the bounds $\rho_{\min}\le\rho\le\rho_{\max}$ of $(H_\rho)$; in the conformal case the density is $\rho\Omega^D$. No push-up and no regularity of $g$ beyond continuity are used, so Lemma~\ref{lem:Ap} applies as stated with $g=\eta$.

\emph{Lower bound (Theorem~\ref{thm:LD}).} Let $\sigma$ be smooth near $\bar R$ with values in $[0,1]$ on $R$ and $c_\sigma=\min_{\bar R}(\partial_t\sigma-\|\nabla_x\sigma\|)>0$, so that $d\sigma(v)\ge c_\sigma v_t$ for $v$ future causal. Step~1 holds because the segment between two related points lies in $R$. The map $z\mapsto(\sigma(z),x)$ is injective on $R$, since vertical sections are intervals on which $\partial_t\sigma\ge c_\sigma$, with Jacobian in $[c_\sigma,C]$, and the cells $\{kh\le\sigma<(k+1)h,\ K\sigma-x_j\in[a_j,a_j+\ell)\}\cap R$ have diameter $O(\ell)$ without any convexity of the image. A relation of a slab that crosses a level of $K\sigma-x_j$ has both ends in a two-sided strip of width $O(h)$, and Lemma~\ref{lem:G} with $\theta=\frac12$ applied to the corresponding down-set charges $\ln2$ to a $\rho$-mass $O(h/\ell)$. The cells that meet $N_{C_1\ell}(\partial R)$ are removed, at a total mass $O(\ell)=o(1/\ln N)$ and a cost $o(N)$. The remaining cells are exact preimages of the sheared boxes, with their neighborhoods $U_C$ inside $R$, and Steps~4--6 are unchanged.

\emph{Local upper bound (Theorem~\ref{thm:Uloc}).} Blocks (B) and (T) require $3Q\subset R$ and are unchanged. Interior blocks (X) use $K_DQ\subset R$, $K_D=4c_Q+2$, and the axial intervals along a column, which meets $R$ in an interval; boundary blocks number $O(\delta^{1-D})$ with mass $O(\delta)$ by Lemma~\ref{lem:L0}, and Lemma~\ref{lem:Tprime} applies to $Z=Q\cap R$, its proof using only the upper bound $\rho_{\max}$ on the box and the lower bound $\rho_{\min}$ on $Z$, with a total loss $O(N\delta)$.

\emph{Conclusion.} (a) and (b) follow word for word as in \S\ref{sec:proofBD}; existence by compactness and upper semicontinuity, uniqueness by Theorem~\ref{thm:UD}, whose proof uses only the lattice $\cM_R$, the pointwise dependence on $\nabla\tau$, $\cS_\rho[T_0]>-\infty$ and $\rho>0$. (c) We follow the proof of Theorem~\ref{thm:Cprime} in dimension $D$. Its closed-set part uses only the compactness of $\cM_R$, the upper semicontinuity of $\cS_\rho$ and the local upper bound in the form just proved, with (a) for the normalization. For the lower bound, Lemma~\ref{lem:Psi} uses only the slice construction of the lower bound above, not (c). Moving one sampled point changes $\Psi_N$ by at most $2(|\ln h_N|+\ln N)$, so the concentration step of the proof of Theorem~\ref{thm:Cprime} applies unchanged. We keep $h=h_N$ to the end. For the open sets, on the product $\mathcal K_N$ of the slab polytopes of $\sigma$ one has $\tau_\lambda\le\sigma+h_N$, and $\E\Psi_N$ is bounded below by Lemmas~\ref{lem:Psi} and~\ref{lem:depois}; almost surely every axis-parallel cube of side $s=N^{-1/(2D)}$ in $R$ contains a point, so for $z$ at distance at least $C_0s$ from $\partial R$, with $a=1+\sqrt D$ and $C_0$ as in step~(iv) of the proof of Theorem~\ref{thm:LDP-labels-slab} ($c'=1$) and $L_\sigma=\|\nabla\sigma\|_\infty$, a cube in $J^-(z)\cap R$ gives $\tau_\lambda(z)\ge\sigma(z)-L_\sigma(a+\sqrt D/2)s-h_N$, and the layer $\{\operatorname{dist}(\cdot,\partial R)<C_0s\}$ has measure $O(s)$ by Lemma~\ref{lem:L0}; finally the countable family $\mathcal P_K$ of polynomials $p$ with rational coefficients such that $0\le p\le1$ on $R$ and $\nabla p$ is future timelike on $\bar R$ approximates every finite-energy profile, as in step~(v) of the proof of Theorem~\ref{thm:LDP-labels-slab} with $g=\eta$ (Lemma~\ref{lem:Ap}, then $\sigma_2=(1-2\varepsilon)\sigma_1+\varepsilon$, then a $C^1$ approximation by the Weierstrass theorem on a box containing $\bar R$). In the conformal case, a sprinkling of density $\rho$ for $d\mathrm{vol}_g$ has density $\rho\Omega^D$ for $dz$, and $\cS^g_\rho[\tau]=\cS^\eta_{\rho\Omega^D}[\tau]$.
\end{proof}

Convexity is used to bound the area of the neighborhoods of $\partial R$ and the number of boundary blocks, and to make the sections of $R$ intervals. The lower bound also uses the segment between two related points and the agreement of the ambient and intrinsic orders, which $(H_R)$ provides; we do not claim Theorem~\ref{thm:N} for other regions.

The proof is short because the local upper bound of Theorem~\ref{thm:Uloc} is uniform in the rapidity, so a gradient that approaches the light cone near a null boundary or an edge costs nothing more, and the lower bound concerns only smooth profiles with timelike gradient. Metrics that are not conformally flat are not treated in this setting.

\subsection{Proof of Lemma~\ref{lem:H1}}\label{sec:H1proof}
Let $R$ be a bounded convex body, $p=(p_u,p_v)$ with $p_u,p_v>0$, $[a,b]=p\cdot R$, $\ell_R=b-a$, and $N=|P|$, a Poisson variable of mean $n|R|$.

An affine change of labels converts the tube into a neighborhood of a normalized profile, to which the variational bounds apply.

\emph{Reduction.} The affine change of labels $\lambda=(a-\varepsilon)+(\ell_R+2\varepsilon)\mu$ maps the tube onto $\mathcal T=\{\mu\in[0,1]^P\text{ non-decreasing}:|\mu_x-\sigma_\varepsilon(x)|\le\varepsilon'\}$ with $\sigma_\varepsilon(x)=(p\cdot x-a+\varepsilon)/(\ell_R+2\varepsilon)$ and $\varepsilon'=\varepsilon/(\ell_R+2\varepsilon)$, so $Z_{n,\varepsilon}=(\ell_R+2\varepsilon)^N\vol\mathcal T$. Moreover $(2\varepsilon')^N/N!\le\vol\mathcal T\le1$: if $x\prec y$ then $p\cdot x<p\cdot y$, so the labelings $\mu_x=\sigma_\varepsilon(x)+\delta_x$ with $\delta\in[-\varepsilon',\varepsilon']^P$ non-decreasing in the order of $p\cdot x$ are non-decreasing, take values in $[0,1]$ and lie in $\mathcal T$. Hence, at fixed $\varepsilon$, $|\ln\vol\mathcal T|=O(N\ln(N+1))$, so $F_N(\mathcal T)=O(\ln(N+1))$; since $N/(n|R|)-1=O_P(n^{-1/2})$, the change of normalization below costs $o_P(1)$, without using the estimate to be proved. Given $N$, the points are independent and uniform on $R$, with density $\rho_R=1/|R|$. Since $(N-n|R|)\ln n=o_P(n)$,
\[
\frac1{n|R|}\Bigl[\ln Z_{n,\varepsilon}+\tfrac12n|R|\ln n\Bigr]=\ln(\ell_R+2\varepsilon)+F_N(\mathcal T)-\tfrac12\ln|R|+o_P(1).
\]
On the other hand $\mathcal J_{\rho_R}[\sigma_\varepsilon]=\ln(p_up_v)-2\ln(\ell_R+2\varepsilon)+\ln|R|$, so that $\ln(\ell_R+2\varepsilon)+c_\square+\frac12\mathcal J_{\rho_R}[\sigma_\varepsilon]-\frac12\ln|R|=\frac12\ln(p_up_v)+c_\square=\sigma(p)$: the dependence on $R$ cancels exactly. It remains to show that $F_N(\mathcal T)$ is within $o_\varepsilon(1)$ of $c_\square+\frac12\mathcal J_{\rho_R}[\sigma_\varepsilon]$, in probability.

\emph{Lower bound.} Lemma~\ref{lem:S} with $g=\sigma_\varepsilon$, thresholds and label cuts both equal to $kh$, $h=1/\lceil\ln^5N\rceil$, produces only labelings with $|\mu_x-\sigma_\varepsilon(x)|\le h\le\varepsilon'$, so $\vol\mathcal T\ge\prod_k\vol_h(P\cap S_k)$. Steps~3--6 of the proof of Theorem~\ref{thm:LD} apply with an affine profile, so without linearization error. The pieces at distance $O(\ell+h)$ from $\partial R$ lie in a neighborhood of area $O((\ell+h)\operatorname{Per}(R))$, since $R$ is convex, and are removed at cost $O(\ln N)$ per point, which is $o(1)$ per point of $P$ since $(\ell+h)\ln N\to0$; here $\ell$ is the thickness of the pieces in the proof of Theorem~\ref{thm:LD}, which tends to $0$ faster than $1/\ln N$. Hence $F_N(\mathcal T)\ge c_\square+\frac12\mathcal J_{\rho_R}[\sigma_\varepsilon]-o_P(1)$.

\emph{Upper bound.} For $\mu\in\mathcal T$, $\tau_\mu\le\sigma_\varepsilon+\varepsilon'$, because $\sigma_\varepsilon$ is non-decreasing. Let $r>0$, $R_r=\{z\in R:z-[0,r]^2\subset R\}$ and $G_r$ the event that every square $z-[0,r]^2\subset R$ contains a point of $P$; then $\P(G_r^c)\le Cr^{-2}e^{-cnr^2}$, and on $G_r$, $\tau_\mu\ge\sigma_\varepsilon-C_pr-\varepsilon'$ on $R_r$. Hence on $G_r$, $\mathcal T\subset\{\mu:\|\tau_\mu-\sigma_\varepsilon\|_{L^1(R)}<\gamma\}$ with $\gamma=\gamma(\varepsilon,r)=(\varepsilon'+C_pr)|R|+|R\setminus R_r|\to0$. We use Theorem~\ref{thm:Uloc} in the following version on $R$, with $D=2$, the product order and the uniform density $\rho_R$, whose proof is the one given above; in it, the blocks with $3Q\not\subset R$, not only those cut by $\partial R$, are treated by Lemma~\ref{lem:Tprime} with $Z=Q\cap R$: there are $O(\operatorname{Per}(R)/\delta)$ of them, and the extra term $\ln(1/\kappa_Q)$, $\kappa_Q=|Q\cap R|/|Q|$, contributes $\E n\ln(1/\kappa_Q)\le N\rho_R|Q|/e$ per block, so $O(N\delta\operatorname{Per}(R)/|R|)=o(N)$ in total. Let $\cA(R)$ be the functions on $R$ with values in $[0,1]$ that are non-decreasing for the product order; extending them by $\hat\sigma(z)=\sup\{\sigma(w):w\in R,\ w\le z\}$ ($0$ if empty) to an enclosing box $B$ maps $\cA(R)$ into $\cA(B)$, so $\cA(R)$ is compact in $L^1(R)$ by restriction, and $\mathcal J_{\rho_R}$ is upper semicontinuous on it by Lemma~\ref{lem:prof}(d) applied to the interior cells, the cells meeting $\partial R$ having mass $O(\delta\operatorname{Per}(R))$ and being bounded as the frame cells there. In the upper bound, blocks cut by $\partial R$ are handled by Lemma~\ref{lem:Tprime} with $Z=Q\cap R$; their number is $O(\operatorname{Per}(R)/\delta)$, so their contribution to $\sum_Qr_Q\delta$ is $O(\operatorname{Per}(R))$, which is harmless: in the proof of Theorem~\ref{thm:Uloc} this sum needs only to be bounded, and it enters through $A\ln(C\rho_{\max}/A)$ with $A\to0$, while the $\rho_R$-mass of these blocks is $O(\delta\operatorname{Per}(R))\to0$. The ball $\bar B=\{\sigma\in\cA(R):\|\sigma-\sigma_\varepsilon\|_{L^1(R)}\le\gamma\}$ is compact, so finitely many sets of Theorem~\ref{thm:Uloc} (with a given $K$) cover it, as in the proof of Theorem~\ref{thm:BD}, and with probability tending to one
\[
\limsup_NF_N(\mathcal T)\le\sup_{\sigma\in\bar B}\max\bigl(c_\square+\tfrac12\mathcal J_{\rho_R}[\sigma],-K\bigr)+\tfrac1K .
\]
Let $S(\varepsilon)$ be $\ln(\ell_R+2\varepsilon)-\frac12\ln|R|$ plus the right-hand side, with $r=r(\varepsilon)\to0$ and $K=K(\varepsilon)\to\infty$ chosen so that $\gamma(\varepsilon,r(\varepsilon))\to0$. As $\varepsilon\to0$ the balls $\bar B$ shrink to $\sigma_0=(p\cdot x-a)/\ell_R$, and the upper semicontinuity of $\mathcal J_{\rho_R}$ (Lemma~\ref{lem:prof}(d)) gives $\limsup_{\varepsilon\to0}S(\varepsilon)\le\ln\ell_R-\frac12\ln|R|+c_\square+\frac12\mathcal J_{\rho_R}[\sigma_0]=\sigma(p)$. With $s(\varepsilon)=\sigma(p)$, a valid (not sharp) lower bound, which is all that $H_\mathrm{loc}$ requires, this proves the lemma. \qed

\section{The maximizer}\label{sec:max}
Throughout this section $\cR$, $g$ and $\rho$ are as in \S\ref{sec:concsetting}, except where weaker hypotheses are stated, and $\mu=\rho\,d\mathrm{vol}_g$. We write $f_z(p)=\frac12\ln q_{g(z)}(p)$ for $p$ in the closed future cone at $z$, and $\langle p,k\rangle=g^{-1}(p,k)$. Elements of $\cM_D$ are considered up to equality almost everywhere, except where a pointwise representative is fixed explicitly. Every $\tau\in\cM_D$ has $|D\tau|(\cR)\le C$, with $C$ depending only on $\cR$ and $g$: $D\tau$ takes values in the closed future cone, where $|p|\le C\,p(\partial_t)$, and $D\tau(\partial_t)(\cR)\le|\mathbb T|$ because $\tau$ increases from $0$ to $1$ at most along each vertical line. Since $f_z(p)\le\ln(1+|p|)+C$ and $a\ln b\le a\ln a-a+b$ for $a\ge0$, $b\ge1$, we have $\rho f(\nabla\tau)^+\le\rho|\ln\rho|+1+|\nabla\tau|+C\rho$, so the positive part of $\rho f(\nabla\tau)$ has integral bounded uniformly on $\cM_D$ as soon as $\int\rho|\ln\rho|<\infty$; in particular $\sup_{\cM_D}\cS_\rho<\infty$. Conversely $\sup_{\cM_D}\cS_\rho>-\infty$ whenever some $\tau_0\in\cM_D$ has a gradient in a compact part of the open future cone, since then $\cS_\rho[\tau_0]\ge-C-\frac1D\int\rho|\ln\rho|$; this is the case for $\tau_0=T$ of Lemma~\ref{lem:T} whenever its hypothesis holds (for instance if $dt\in\mathcal C$ on $\bar\cR$), and for the affine time $t$ (rescaled) when the boundaries are levels of $t$. Densities are probability densities, $\int\rho\,d\mathrm{vol}=1$; for another total mass $m$ the constant $1$ in Proposition~\ref{prop:Cal} and Lemma~\ref{lem:E} becomes $m$. For a covector $p$ (or a covector-valued measure) and a vector $V$, $p(V)$ denotes the pairing.

\subsection{The leaves carry the volume, and uniqueness}\label{sec:VF}

\begin{lemma}[Volume of the leaves]\label{lem:VF}
Let $\rho\ge0$ be any probability density with $\int\rho|\ln\rho|<\infty$. If $\tau\in\cM_D$ maximizes $\cS_\rho$ on $\cM_D$ and $\cS_\rho[\tau]>-\infty$, then $\tau_\#\mu$ is Lebesgue measure on $[0,1]$.
\end{lemma}
\begin{proof}
Let $k\ge0$ be continuous on $[0,1]$ with $\int_0^1k=1$, and for $s\in[0,1)$ let $g_s(x)=\int_0^x((1-s)+sk)$, a $C^1$ diffeomorphism of $[0,1]$ with $g_s'\ge1-s>0$. Then $g_s\circ\tau\in\cM_D$, and by Vol'pert's chain rule (\cite{AFP00}, Theorem~3.96) the absolutely continuous part of $D(g_s\circ\tau)$ is $g_s'(\tau)\nabla\tau$. Since $f_z(cp)=\ln c+f_z(p)$ for $c>0$,
\[
\cS_\rho[g_s\circ\tau]-\cS_\rho[\tau]=\int\ln g_s'(\tau)\,d\mu=\int_0^1\ln\bigl((1-s)+sk\bigr)\,d\nu,\qquad\nu=\tau_\#\mu .
\]
This is $\le0$ for all $s$ and vanishes at $s=0$. The integrand is concave in $s$ and vanishes at $s=0$, so the difference quotients $s^{-1}\ln((1-s)+sk)$ increase as $s\downarrow0$; for $s\le\frac12$ they are bounded below by $s^{-1}\ln(1-s)\ge-2$, and monotone convergence (after adding $2$) gives the right derivative $\int(k-1)\,d\nu\le0$. Thus $\int k\,d\nu\le\int_0^1k$ for every continuous $k\ge0$ of integral $1$, hence for every continuous $k\ge0$; so $\nu\le\mathrm{Leb}$, and two probability measures with $\nu\le\mathrm{Leb}$ are equal.
\end{proof}

The lemma says that the sub-level set $\{\tau\le h\}$ of every maximizer carries exactly the fraction $h$ of the mass: the step constraint that Al-Jiddah imposes with a Lagrange multiplier~\cite{AJ26} holds automatically. It is a statement about values, not regularity. It excludes a jump of $\tau$ across a hypersurface that separates $\cR$ with separated values on the two sides, and any Cantor part that would concentrate $\nu$; it does not by itself exclude a singular part of $D\tau$ that leaves $\nu$ uniform. It is a global statement, and it should not be confused with the local volume slicing of Al-Jiddah's Theorem~3.1, which says that every step adds the same volume above every spatial cell. That local statement is the Euler--Lagrange equation, which we obtain only where $\tau^*$ is regular (\S\ref{sec:EL}). The lemma uses the logarithm in an essential way: for an integrand $\sigma(q)$ that is not an affine function of $\ln q$, the reparametrization does not split off $\int\ln g'(\tau)\,d\mu$.

\begin{lemma}\label{lem:posgrad}
If $u\in BV_{\mathrm{loc}}$, then $\nabla u=0$ almost everywhere on $\{u=0\}$. Consequently, for $\tau_1,\tau_2\in\cM_D$, almost everywhere the pair $\{\nabla(\tau_1\vee\tau_2),\nabla(\tau_1\wedge\tau_2)\}$ is the pair $\{\nabla\tau_1,\nabla\tau_2\}$.
\end{lemma}
\begin{proof}
The density $\nabla u$ of the absolutely continuous part of $Du$ is the approximate gradient of $u$ almost everywhere (\cite{AFP00}, Theorem~3.83). Let $x$ be a point of density $1$ of $\{u=0\}$ where $u$ is approximately differentiable with gradient $a\ne0$. The set $\{y:|u(y)-a\cdot(y-x)|\le|a||y-x|/2\}$ has density $1$ at $x$, so its intersection with $\{u=0\}$ has density $1$ too; but this intersection lies in the cone $\{|a\cdot(y-x)|\le|a||y-x|/2\}$, whose density is $<1$. For the second statement write $\tau_1\vee\tau_2=\tau_2+(\tau_1-\tau_2)^+$ and $\tau_1\wedge\tau_2=\tau_1-(\tau_1-\tau_2)^+$; by the chain rule for Lipschitz functions of $BV$ functions (\cite{AFP00}, Theorem~3.99), the approximate gradient of $w^+$ is $\one_{\{w>0\}}\nabla w$ almost everywhere, using the first statement on $\{w=0\}$.
\end{proof}

\begin{theorem}[Uniqueness]\label{thm:UD}
Assume $(H_g)$, and let $\rho$ be a probability density with $\rho>0$ almost everywhere, $\int\rho|\ln\rho|<\infty$ and $-\infty<\sup_{\cM_D}\cS_\rho<\infty$ (the upper bound always holds, see the beginning of this section). Then $\cS_\rho$ has at most one maximizer on $\cM_D$. Under the hypotheses of Theorem~\ref{thm:BD} it has exactly one, $\tau^*$, and the set $\mathcal M^*$ of Theorem~\ref{thm:AD} is $\{\tau^*\}$.
\end{theorem}
\begin{proof}
Let $\tau_1,\tau_2$ be maximizers and $\tau_\vee=\tau_1\vee\tau_2$, $\tau_\wedge=\tau_1\wedge\tau_2$; both lie in $\cM_D$, which is a lattice. By Lemma~\ref{lem:posgrad}, $f(\nabla\tau_\vee)+f(\nabla\tau_\wedge)=f(\nabla\tau_1)+f(\nabla\tau_2)$ almost everywhere, and $\cS_\rho$ depends only on the absolutely continuous part of the gradient, so $\cS_\rho[\tau_\vee]+\cS_\rho[\tau_\wedge]=2\sup\cS_\rho$ (the positive parts are integrable, since pointwise $f(\nabla\tau_{\vee})^+$ and $f(\nabla\tau_{\wedge})^+$ are at most $\max_if(\nabla\tau_i)^+$). Each term is at most $\sup\cS_\rho$, so $\tau_\vee$ is a maximizer. By Lemma~\ref{lem:VF}, $\tau_1$ and $\tau_\vee$ both push $\mu$ forward to Lebesgue measure, so $\int(\tau_\vee-\tau_1)\,d\mu=\int_0^1s\,ds-\int_0^1s\,ds=0$ with a non-negative integrand: $\tau_2\le\tau_1$ $\mu$-almost everywhere. Exchanging the roles gives $\tau_1\le\tau_2$, and $\rho>0$ almost everywhere turns $\mu$-almost everywhere into Lebesgue-almost everywhere. Existence under the hypotheses of Theorem~\ref{thm:BD} is part of Theorem~\ref{thm:AD}.
\end{proof}

Neither strict concavity nor any regularity of $\tau$ or $\rho$ is used. The lattice step is classical: the maximum and minimum of two minimizers of a local gradient functional are again minimizers, as for the ordered minimizers of Moser~\cite{Mos86} and Bangert~\cite{Ban89} and the plane-like minimizers of Caffarelli and de la Llave~\cite{CdlL01}. What the logarithm adds is Lemma~\ref{lem:VF}, which forces two ordered maximizers to coincide. Under strict concavity of his function $\Phi$ on $[0,\sqrt2]$, Sj\"ostrand~\cite[Proposition~12.4]{Sjo22} obtains agreement of the partial derivatives of two maximizers on the region where $0<u_xu_y<\rho$, and proves uniqueness for constant density on the rhombi $a|x|+b|y|<1$ of~\cite[Proposition~12.7]{Sjo22}, in the slope range $0<c\le\sqrt{\rho/(ab)}$, with a rigidity lemma~\cite[Lemma~12.6]{Sjo22}; his functional is not invariant under relabeling, and the argument above does not apply to it.

\begin{corollary}[Fronts]\label{cor:fronts}
Under the hypotheses of Theorem~\ref{thm:BD}, fix an everywhere non-decreasing representative of $\tau^*$ (Proposition~\ref{prop:Rep}), and for $h\in[0,1]$ let $G^*_h$ be the function on $\mathbb T$ whose graph is the future boundary of the past set $\{\tau^*\le h\}$, truncated between $F_0$ and $F_1$. For a uniform linear extension $L$ of $X_N$ let $\tau_L(z)=\max\{\mathrm{rank}_L(x)/N:x\in X_N,\ x\preccurlyeq z\}$ (with $\max\varnothing=0$) and let $G_{L,h}$ be defined in the same way from $\{\tau_L\le h\}$. For every $\eta>0$ there are $\kappa,\theta>0$ such that, almost surely, for all $N$ large enough,
\[
\P\Bigl[\sup_{h\in[0,1]}\|G_{L,h}-G^*_h\|_\infty>\eta\ \Big|\ X_N\Bigr]\le e^{-\theta N}+2e^{-2N\kappa^2}.
\]
\end{corollary}
\begin{proof}
The functions $G^*_h$ and $G_{L,h}$ are the truncations between $F_0$ and $F_1$ of front functions of past sets, which are $C_\Lambda$-Lipschitz with $C_\Lambda$ depending on $g,F_0,F_1$ (paragraph ``Fronts'' of the proof of Proposition~\ref{prop:Rep}). Up to a null set (the graphs), the regions below their graphs differ on $\{\tau_L\le h\}\triangle\{\tau^*\le h\}$, so $\|G_{L,h}-G^*_h\|_{L^1(\mathbb T)}\le C\,\mathrm{Leb}(\{\tau_L\le h\}\triangle\{\tau^*\le h\})$. This symmetric difference lies in $\{|\tau^*-h|<\eta_0\}\cup\{|\tau_L-\tau^*|\ge\eta_0\}$. By Lemma~\ref{lem:VF}, $\mu\{|\tau^*-h|<\eta_0\}\le2\eta_0$ for every $h$, with no regularity of $\tau^*$, so the first set has $\mathrm{vol}_g$-measure at most $2\eta_0/\rho_{\min}$, hence coordinate Lebesgue measure at most $C\eta_0/\rho_{\min}$; the second has measure at most $\kappa'/\eta_0$ with $\kappa'=\|\tau_L-\tau^*\|_{L^1}$. Take $\eta_0=\sqrt{\kappa'}$. For $C_\Lambda$-Lipschitz functions $G$ on $\mathbb T$ with $|G|\le\max(F_1-F_0)$, $\|G\|_\infty\le C\|G\|_{L^1}^{1/D}$ (a difference of height $M$ persists with height $M/2$ on a ball of radius $M/(2C_\Lambda)$), so $\sup_h\|G_{L,h}-G^*_h\|_\infty\le C\kappa'^{1/(2D)}$. Here $\rho_{\min}=\operatorname{ess\,inf}\rho>0$ under the hypotheses of Theorem~\ref{thm:BD}. Choose $\kappa''>0$ with $C\kappa''^{1/(2D)}<\eta$, and put $\kappa=\kappa''/(2\,\mathrm{Leb}(\cR))$. Then
\[
\Bigl\{\sup_h\|G_{L,h}-G^*_h\|_\infty>\eta\Bigr\}\subset\bigl\{\|\tau_L-\tau_\lambda\|_\infty>\kappa\bigr\}\cup\bigl\{\|\tau_\lambda-\tau^*\|_{L^1}>\kappa''/2\bigr\}.
\]
By the decomposition of \S\ref{sec:setting}, under the uniform law the sorted values of $\lambda$ are uniform order statistics independent of $L$, so the Dvoretzky--Kiefer--Wolfowitz inequality bounds the conditional probability of the first event by $2e^{-2N\kappa^2}$. Theorem~\ref{thm:AD}, with Theorem~\ref{thm:UD} ($\mathcal M^*=\{\tau^*\}$), gives $\theta>0$ such that almost surely, for $N$ large, the conditional probability of the second event is at most $e^{-\theta N}$.
\end{proof}

So the birth fronts of a uniform birth order concentrate, uniformly in $h$, on the leaves of a single profile $\tau^*$, and the leaf of level $h$ encloses exactly the fraction $h$ of the mass. Section~\ref{sec:aj} compares this with Conjecture~7.1(a) of~\cite{AJ26}.

\subsection{The square}\label{sec:Usquare}

\begin{theorem}[Uniqueness in the square]\label{thm:Usquare}
For every $\rho\in\mathcal D$ with $\rho>0$ almost everywhere, $\mathcal J_\rho$ has a unique maximizer $\tau_\rho$ in $\cA$, and the conjugate maximizer $\psi_\rho$ is unique as well, both up to Lebesgue-almost everywhere equality. Taking $\psi_\rho$ and $\tau_\rho$ in their pointwise monotone representatives, for every $c$ the level set $L_c=\{\psi_\rho=c\}$ is a chain for the product order, and for almost every $c$,
\[
\tau_\rho(z)=\rho_c\{z'\in L_c:\ z'\le z\}\qquad(z\in L_c),
\]
where $\rho\,dz=\int_0^1\rho_c\,dc$ is the disintegration of $\rho\,dz$ along $\psi_\rho$.
\end{theorem}

The uniqueness of $\tau_\rho$ alone follows from the argument of Theorem~\ref{thm:UD}, which works verbatim on the square (the lattice property and Lemma~\ref{lem:VF} need no boundary condition), and needs only $\rho>0$ a.e., $\int\rho|\ln\rho|<\infty$ and a finite maximal value. The proof below gives more: the rank formula along the level chains of the conjugate maximizer.

\begin{proof}[Proof of Theorem~\ref{thm:Usquare}]
\emph{A common conjugate.} Let $\tau_1$ be a maximizer (Theorem~\ref{thm:strongdual}) and $\psi$ a conjugate maximizer with $(\tau_1,\psi)$ an equality pair, taken in its pointwise monotone representative. For every maximizer $\tau$, $\mathcal J_\rho[\tau]+\bar{\mathcal J}_\rho[\psi]=J(\rho)+J(\bar\rho)=-2\ln2$, so $(\tau,\psi)$ is an equality pair: $\tau_u\psi_v=\tau_v|\psi_u|=\rho/2$ almost everywhere and $(\tau,\psi)_\#(\rho\,dz)$ is Lebesgue measure on $(0,1)^2$ (Theorem~\ref{thm:weakdual}(3)).

\emph{No plateau.} Since $\mathcal J_\rho[\tau_1]$ is finite, $0<(\tau_1)_u<\infty$ almost everywhere on $\{\rho>0\}$, so $\psi_v=\rho/(2(\tau_1)_u)>0$ almost everywhere. Hence $\psi$ is constant on no rectangle with non-empty interior.

\emph{Level sets are chains.} Let $\psi(u,v)=\psi(u',v')=c$ with $u'<u$ and $v'>v$. For $(s,r)\in[u',u]\times[v,v']$, monotonicity ($\psi$ non-increasing in $u$, non-decreasing in $v$) gives $c=\psi(u,v)\le\psi(u,r)\le\psi(s,r)\le\psi(u',r)\le\psi(u',v')=c$, a plateau. So any two points of $L_c$ are comparable for the product order.

\emph{Disintegration.} Fix a Borel version $\hat\psi$ of $\psi$ and disintegrate $\rho\,dz=\int_0^1\rho_c\,dc$ along $\hat\psi$, which is possible because $\psi_\#(\rho\,dz)$ is Lebesgue measure. For two maximizers $\tau_1,\tau_2$ take Borel versions $\hat\tau_i$ and a Borel null set $N_0$ containing $\{\hat\psi\ne\psi\}\cup\bigcup_i\{\hat\tau_i\ne\tau_i\}$. For almost every $c$, $\rho_c(N_0)=0$, so $\rho_c$ is carried by $L_c\setminus N_0$, and $(\hat\tau_i)_\#\rho_c$ is Lebesgue measure on $[0,1]$, because $(\tau_i,\psi)_\#(\rho\,dz)$ is Lebesgue measure on the square.

\emph{Rank formula.} For such $c$ and $z\in L_c$, since $L_c$ is a chain and $\tau_i$ is non-decreasing, $\{z'\in L_c:z'\le z\}$ and $\{z'\in L_c:\tau_i(z')\le\tau_i(z)\}$ differ by a subset of $\{\tau_i=\tau_i(z)\}$, which is $\rho_c$-null because $(\tau_i)_\#\rho_c$ has no atom. So $\tau_i(z)=\rho_c\{z'\in L_c:z'\le z\}$, which depends only on $\rho$ and $\psi$. Hence $\tau_1=\tau_2$ on $\psi^{-1}(G)$ for a set $G$ of full measure, and $\psi^{-1}(G)$ has full $\rho\,dz$-measure, hence full Lebesgue measure. The same argument applied to $\bar\rho$, which is also positive almost everywhere, gives the uniqueness of $\psi_\rho$.
\end{proof}

The rank formula says that $\tau_\rho(z)$ is the rank of $z$ along the level chain of $\psi_\rho$ through $z$, a continuum form of ``rank in $L$ along a chain of $L'$''. It is in the spirit of Sj\"ostrand's rigidity lemma~\cite{Sjo22} (Lemma~12.5, with injectivity Lemma~5.3 and area Theorem~5.4), which concerns an everywhere differentiable function with non-vanishing partial derivatives and rectangular image, and which he applies, with the comparison of derivatives of Proposition~12.4 there (for a strictly concave $\Phi$), in Proposition~12.7; here no regularity is assumed, the conjugate comes from Theorem~\ref{thm:strongdual}, and the rigidity comes from the level chains. If $\rho$ vanishes on an open set, $\psi$ may have plateaus there and uniqueness may fail. For instance, let $\rho$ be uniform on two small disjoint squares, one in the upper left and one in the lower right corner, strictly incomparable for the product order. On each square take the rescaled maximizer; the two prescriptions are compatible, and the extension by the supremum of the values of the predecessors and the extension by the infimum of the values of the successors have the same action, which is maximal by restriction to the two squares, but they differ on an open region between the squares. So uniqueness holds there only $\rho$-almost everywhere, not Lebesgue-almost everywhere.

The counting theorem, Theorem~\ref{thm:Bprime}, extends beyond densities bounded above and below; this covers the Gaussian copulas.

\begin{theorem}[Truncation]\label{thm:trunc}
Theorem~\ref{thm:Bprime} holds for every density $\rho$ with $\int\rho|\ln\rho|<\infty$ that is continuous almost everywhere and satisfies $m\,p_1\otimes q_1\le\rho\le M\,p_2\otimes q_2$ for some probability densities $p_i,q_i$ on $(0,1)$, positive and continuous almost everywhere, with $\int\rho(u,v)(|\ln p_i(u)|+|\ln q_i(v)|)\,du\,dv<\infty$, and constants $0<m\le M$. This includes all Gaussian copulas of correlation $|r|<1$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:trunc}]
A change of the two marginals reduces the theorem to an upper bound for densities bounded below and a lower bound for densities bounded above; each is then obtained by adding or removing Poisson points, with the insertion bound of Lemma~\ref{lem:Ient}.

\emph{Reparametrization.} Let $\varphi,\psi$ be increasing absolutely continuous homeomorphisms of $[0,1]$ with derivatives $p,q>0$ a.e., and $\Psi=\varphi\times\psi$. If $X_N$ has density $\rho$, then $\Psi(X_N)$ has density $\tilde\rho=(\rho/(p\otimes q))\circ\Psi^{-1}$ and the same order, and $\tau\mapsto\tau\circ\Psi^{-1}$ is a bijection of $\cA$ with $\mathcal J_{\tilde\rho}[\tau\circ\Psi^{-1}]=\mathcal J_\rho[\tau]$: on almost every horizontal line $D_u(\tau\circ\Psi^{-1})$ is the image of $D_u\tau$ by $\varphi$, absolutely continuous and singular parts are mapped to each other, and the density is divided by $p$. Hence $J(\tilde\rho)=J(\rho)$, and $\int\tilde\rho\ln\tilde\rho=\int\rho\ln\rho-\int\rho(\ln p+\ln q)$ is finite. With $\Psi_1$ built from $(p_1,q_1)$, $\tilde\rho_1\ge m$; with $\Psi_2$ built from $(p_2,q_2)$, $\tilde\rho_2\le M$. It therefore suffices to prove the upper bound for densities bounded below and the lower bound for densities bounded above, both continuous a.e.\ and in $\mathcal D=\{\int\rho|\ln\rho|<\infty\}$.

\emph{Upper bound, $\rho\ge m$.} Let $k>m$, $b=\min(\rho,k)$, $e=(\rho-k)^+$, $\mu=\int e$, $\hat b=b/(1-\mu)$, and split a Poisson process of intensity $N\rho$ as $\Pi=\Pi_b\cup\Pi_e$. Theorem~\ref{thm:Bprime} for $\hat b$ bounds $\E\ln\vol_1(\Pi_b)$. Inserting the points of $\Pi_e$ one by one in uniform order, each insertion costs at least $\frac12\ln(Nm)-\mathrm{KL}(e/\mu\,\|\,\mathrm{Leb})-C$ in expectation, by the global insertion bound, Lemma~\ref{lem:Ient} (base process $\Pi_b$, of intensity at least $Nm$). The terms in $\ln N$ cancel exactly; the normalization of $\Pi_b$, which has about $N(1-\mu)$ points, leaves the term $-\frac12(1-\mu)\ln(1-\mu)\le\frac12\mu$, and
\[
\limsup\E F_N\le(1-\mu)\bigl(c_\square+\tfrac12J(\hat b)\bigr)+\mu\bigl(C+\tfrac12\ln(1/m)\bigr)+\int e\ln e-\mu\ln\mu+\tfrac12\mu .
\]
Here expectations and almost sure limits are interchangeable: $\ln e(X_N)$ has bounded differences $2\ln N$ (Lemma~\ref{lem:M}), so $\ln e(X_N)-\E\ln e(X_N)=o(N)$ almost surely by McDiarmid and Borel--Cantelli, and the coupling with a Poisson process costs $\E|n-N|\ln N=O(\sqrt N\ln N)$. As $k\to\infty$, $\mu\to0$ and $\int e\ln e\to0$ since $\rho\in\mathcal D$. For $\limsup_kJ(\hat b_k)\le J(\rho)$, fix $\varepsilon\in(0,\frac14)$, let $\tau_k$ be near-maximizers of $\mathcal J_{\hat b_k}$ and $\tau^\varepsilon=(1-2\varepsilon)\tau_k+\varepsilon(u+v)$, whose derivatives are at least $\varepsilon$. Then $\int e\ln(\tau^\varepsilon_u\tau^\varepsilon_v)\ge2\mu\ln\varepsilon$ and $\int b\ln(\tau^\varepsilon_u\tau^\varepsilon_v)\ge(1-\mu)\bigl[\mathcal J_{\hat b_k}[\tau_k]+\int\hat b_k\ln\hat b_k\bigr]+2\ln(1-2\varepsilon)$, so $J(\rho)\ge\mathcal J_\rho[\tau^\varepsilon]\ge(1-\mu)J(\hat b_k)-o_k(1)+2\ln(1-2\varepsilon)+2\mu\ln\varepsilon$, the entropy terms of the normalized densities converging since $\rho\in\mathcal D$. Let $k\to\infty$, then $\varepsilon\to0$.

\emph{Lower bound, $\rho\le M$.} Let $k\ge1$, $f=(1/k-\rho)^+$, $\mu_f=\int f\le1/k$; if $\mu_f=0$ there is nothing to add and the bound is that of Theorem~\ref{thm:Bprime}, so let $\mu_f>0$ and write $\mathrm{KL}=\mathrm{KL}(f/\mu_f\,\|\,\mathrm{Leb})$. Add to $\Pi$ independent Poisson processes $F^{(j)}$ of intensities $N2^{-j}f$, $j\ge1$, so that $Z^+=\Pi\cup\bigcup_jF^{(j)}$ has intensity $N(\rho+f)$, a density bounded above and below after normalization. Removing the added points level by level, from $j=1$ up to $j^*=\max\{j:N2^{-j}/k\ge4\}$, in a uniform order within each level chosen independently of the positions, and conditioning at each step only on the number of points of the current level, each removed point of level $j$ sits on a base $\Pi\cup F^{(>j)}$ of intensity at least $N2^{-j}/k$, so its insertion cost is at least $\frac12\ln N-\frac12j\ln2-\frac12\ln k-\mathrm{KL}-C$ in expectation, by Lemma~\ref{lem:Ient}. Since $\sum_jj2^{-j}\le2$, and the points of levels above $j^*$, $O(1)$ in mean, are not removed (keeping a point costs nothing in this direction, and their contribution to the normalization is $O(\ln N)$), the terms in $\ln N$ cancel again, and letting $k\to\infty$ (with $\mu_f\ln k\to0$, $\mu_f\mathrm{KL}\le1/(ek)$ and $\liminf_kJ(\hat\rho^+_k)\ge J(\rho)$, the last by testing $\mathcal J_{\hat\rho^+_k}$ with $(1-2\varepsilon)\tau+\varepsilon(u+v)$ for a fixed near-maximizer $\tau$ of $\mathcal J_\rho$, then $\varepsilon\to0$) gives the lower bound. The levels provide at each step a base that is dense where $\rho$ is small or zero, which $\Pi$ alone does not.

\emph{Gaussian copulas.} In probit coordinates $\rho_r=f_r(x,y)/(\phi(x)\phi(y))$ with $f_r$ the centered normal density of correlation $r$, whose quadratic form has eigenvalues in $[1/(2(1+|r|)),1/(2(1-|r|))]$. With $g_s$ the density of $N(0,s^2)$, $f_r\ge\sqrt{(1-|r|)/(1+|r|)}\,g_s\otimes g_s$ for $s^2=1-|r|$ and $f_r\le\sqrt{(1+|r|)/(1-|r|)}\,g_S\otimes g_S$ for $S^2=1+|r|$. In copula coordinates this is the product condition with $p_1=q_1=(g_s/\phi)\circ\Phi^{-1}$ and $p_2=q_2=(g_S/\phi)\circ\Phi^{-1}$, which are continuous, positive, and satisfy $\int_0^1|\ln p_i|<\infty$; since the copula has uniform marginals, $\int\rho|\ln p_i(u)|=\int_0^1|\ln p_i|$, which is the integrability required.
\end{proof}

\begin{remark}
Direct and skew sums of two non-empty blocks vanish on two rectangles of positive area, so they do not satisfy the positive product lower bound. At the discrete level, $e(P_1\oplus P_2)=e(P_1)e(P_2)$ for a direct sum (one block below the other) and $e(P_1\sqcup P_2)=\binom{n_1+n_2}{n_1}e(P_1)e(P_2)$ for two incomparable blocks; the corresponding statements for the continuum functional would need a separate variational argument over the amplitudes, which we do not give and do not use.
\end{remark}

\subsection{Calibration}\label{sec:cal}

\begin{lemma}\label{lem:revCS}
Let $p$ be a covector in the closed future cone and $V$ a future timelike vector, with $|V|=g(V,V)^{1/2}$. Then $\frac12\ln q(p)\le p(V)-1-\ln|V|$, with equality if and only if $p=V^\flat/|V|^2$.
\end{lemma}
\begin{proof}
By the reverse Cauchy--Schwarz inequality, $p(V)\ge\sqrt{q(p)}\,|V|$, with equality if and only if $p$ is a non-negative multiple of $V^\flat$; and $\ln x\le x-1$ with equality if and only if $x=1$.
\end{proof}

\begin{proposition}[Calibration]\label{prop:Cal}
Let $\rho$ be continuous and positive on $\bar\cR$, and let $\tau_A\in C^1(\bar\cR)$ satisfy $\tau_A=0$ on $\Sigma_0$, $\tau_A=1$ on $\Sigma_1$, $\nabla\tau_A$ future timelike on $\bar\cR$, and $\operatorname{div}(\rho\nabla^\sharp\tau_A/q(\nabla\tau_A))=0$ in the sense of distributions in $\cR^\circ$. Put $\mathbf a_A=\mathbf a(\nabla\tau_A)=\nabla^\sharp\tau_A/q(\nabla\tau_A)$, the flux of~\eqref{eq:ELD}. Then for every $\sigma\in\cM_D$,
\[
\cS_\rho[\sigma]\le\cS_\rho[\tau_A]=-\int\rho\ln|\mathbf a_A|\,d\mathrm{vol}-\frac1D\int\rho\ln\rho\,d\mathrm{vol},
\]
with equality if and only if $\sigma=\tau_A$ almost everywhere.
\end{proposition}
\begin{proof}
The field $\rho \mathbf a_A$ is continuous on $\bar\cR$, future timelike, and divergence free in the sense of distributions. In coordinates, put $Y=\sqrt{|g|}\,\rho\mathbf a_A$, a continuous field, periodic in $x$, with $\operatorname{div}Y=0$. Its weak normal trace in the sense of Anzellotti is its ordinary normal component. For fields of class $C^1$ up to the boundary this is~\cite[(1.8)]{Anz83}. For $Y$ we approximate. Let $\chi$ be smooth, periodic in $x$, equal to $1$ near $\Sigma_1$ and to $0$ near $\Sigma_0$, and extend $\chi Y$ by $0$ below $\Sigma_0$; then $\operatorname{div}(\chi Y)=Y\cdot\nabla\chi$ is bounded. Translate $\chi Y$ by $\varepsilon e_0$, where $e_0=\partial_t$, and mollify at a scale $\delta<\varepsilon/(1+\operatorname{Lip}F_1)$. The result is smooth near $\bar\cR$, has a divergence bounded uniformly in $\varepsilon$, and converges uniformly to $\chi Y$ on $\bar\cR$ as $\varepsilon\to0$. Since the weak normal trace is linear and bounded by the sup norm of the field~\cite[Theorem~1.2]{Anz83}, the claim holds for $\chi Y$, and in the same way for $(1-\chi)Y$, translated by $-\varepsilon e_0$. So the normal traces on $\Sigma_0$ and $\Sigma_1$ are the flux measures $d\Phi_i$, positive because $\Sigma_i$ is spacelike; they have the same total mass $\Phi$, by the formula below with $\sigma\equiv1$. For $\sigma\in\cM_D\subset BV(\cR)$, the Gauss--Green formula of Anzellotti for a continuous divergence-free field paired with a $BV$ function (\cite{Anz83}, Theorem~1.9, applied in coordinates to the field $Y$ on a fundamental domain, where the periodic boundary terms cancel; $D\sigma(\rho \mathbf a_A)$ denotes the measure $\langle\rho \mathbf a_A,D\sigma\rangle$ with respect to $d\mathrm{vol}_g$, and the trace of $\sigma$ is that of~\cite{AFP00}, Theorem~3.87) gives
\[
\int_\cR D\sigma(\rho \mathbf a_A)=\int_{\Sigma_1}\sigma\,d\Phi_1-\int_{\Sigma_0}\sigma\,d\Phi_0\le\Phi ,
\]
since $0\le\sigma\le1$ and $d\Phi_i\ge0$, with equality if and only if the traces of $\sigma$ are $1$ $d\Phi_1$-a.e.\ and $0$ $d\Phi_0$-a.e. The singular part $D^s\sigma$ takes values in the closed future cone and $\mathbf a_A$ is future timelike, so $D^s\sigma(\rho \mathbf a_A)\ge0$, with equality if and only if $D^s\sigma=0$. Hence $\int\rho\,\nabla\sigma(\mathbf a_A)\le\Phi$. Integrating Lemma~\ref{lem:revCS} against $\rho$,
\[
\cS_\rho[\sigma]\le\int\rho\,\nabla\sigma(\mathbf a_A)-1-\int\rho\ln|\mathbf a_A|-\frac1D\int\rho\ln\rho\le\Phi-1-\int\rho\ln|\mathbf a_A|-\frac1D\int\rho\ln\rho .
\]
For $\tau_A$, $\nabla\tau_A(\mathbf a_A)=1$, there is no singular part and the traces are $0$ and $1$, so $\Phi=\int\rho\,d\mathrm{vol}=1$; and $\nabla\tau_A=\mathbf a_A^\flat/|\mathbf a_A|^2$, so every inequality is an equality. If $\cS_\rho[\sigma]=\cS_\rho[\tau_A]$, then $\nabla\sigma=\nabla\tau_A$ almost everywhere and $D^s\sigma=0$, so $\sigma-\tau_A$ is constant on the connected set $\cR$; since $\Phi_1(\Sigma_1)=1>0$ and the trace of $\sigma$ is $1$ $d\Phi_1$-a.e., the constant is $0$.
\end{proof}

The certificate is the timelike divergence-free field $\rho \mathbf a_A$, the $D$-dimensional analogue of the conjugate function $\psi$ of \S\ref{sec:sid} and of the certificate of Sj\"ostrand~\cite{Sjo22}, Theorem~5.5, with the reverse Cauchy--Schwarz inequality in place of the arithmetic--geometric one; the general idea is that of calibrations~\cite{HL82}. For constant intensity, Al-Jiddah~\cite[(3.4)--(3.5)]{AJ26} introduces a Lagrange multiplier for the step constraint. In our signature, the extension of his equation to a spatially varying density $\rho$ reads $\operatorname{div}(\rho\nabla^\sharp\tau/q)=c\,\rho\,\beta_\mathrm{AJ}(\tau)$, with a multiplier $\beta_\mathrm{AJ}$ and a sign $c=\pm1$ fixed by the signature. The multiplier vanishes:

\begin{proposition}[No multiplier]\label{prop:mult}
Let $\rho$ be continuous and positive on $\bar\cR$, and let $\tau\in C^1(\bar\cR)$, with $\tau=0$ on $\Sigma_0$, $\tau=1$ on $\Sigma_1$ and $\nabla\tau$ future timelike on $\bar\cR$, solve $\operatorname{div}(\rho\nabla^\sharp\tau/q)=c\rho\beta_\mathrm{AJ}(\tau)$ in the sense of distributions, for a continuous $\beta_\mathrm{AJ}$ on $[0,1]$. Then (i) there is a strictly increasing $C^2$ function $F$ such that $\tilde\tau=F(\tau)/F(1)$ satisfies the hypotheses of Proposition~\ref{prop:Cal}, hence is the unique maximizer $\tau_A\in\cM_D$ of $\cS_\rho$, and $\tau=F^{-1}(F(1)\tau_A)$; (ii) if moreover $\tau_\#\mu_\rho$ is Lebesgue measure ($\mu_\rho=\rho\,d\mathrm{vol}$), then $\beta_\mathrm{AJ}\equiv0$ and $\tau=\tau_A$.
\end{proposition}
\begin{proof}
Let $F'(s)=\exp(c\int_0^s\beta_\mathrm{AJ})$, $F(0)=0$, and $\tilde\tau=F(\tau)/F(1)$. Since $\nabla\tau(\nabla^\sharp\tau)=q$, a direct computation gives $\operatorname{div}(\rho\nabla^\sharp\tilde\tau/\tilde q)=(F(1)/F'(\tau))[\operatorname{div}(\rho\nabla^\sharp\tau/q)-(F''/F')(\tau)\rho]=0$. So $\tilde\tau$ satisfies the hypotheses of Proposition~\ref{prop:Cal}, which proves (i). Under the step constraint, Lemma~\ref{lem:VF} for $\tilde\tau=\tau_A$ gives $F(s)/F(1)=\mu_\rho\{\tau_A\le F(s)/F(1)\}=\mu_\rho\{\tau\le s\}=s$, so $F''=0$ and $\beta_\mathrm{AJ}\equiv0$.
\end{proof}

Part (i) is a rigorous form of the last sentence of Al-Jiddah's Theorem~3.1 (the family of leaves does not depend on the multiplier). Finally, the Euler--Lagrange equation is elliptic where $\nabla\tau$ is timelike: the Hessian of $f$ in the covector variable is $D^2f(p)=g^{-1}/q-2p^\sharp\otimes p^\sharp/q^2$, and for a covector $\xi=ap+\omega$ with $g^{-1}(p,\omega)=0$, $D^2f(p)[\xi,\xi]=-a^2+g^{-1}(\omega,\omega)/q<0$ unless $\xi=0$, since $\omega$ is spacelike. The ellipticity ratio degenerates as $\nabla\tau$ approaches the cone, as for the maximal hypersurface equation of Bartnik and Simon~\cite{BS82}.

\subsection{Boundary values come by themselves}\label{sec:Dir}
Fix a maximizer $\tau^*$ with $\cS_\rho[\tau^*]$ finite and an everywhere non-decreasing representative (Proposition~\ref{prop:Rep}); the objects below do not depend on this choice. For $h\in[0,1]$ let $G_h$ be defined from $\{\tau^*\le h\}$ as in Corollary~\ref{cor:fronts}, $\Lambda_h$ its graph, and
\[
K^0_h=\{x\in\mathbb T:G_h(x)=F_0(x)\},\qquad K^1_h=\{x\in\mathbb T:G_h(x)=F_1(x)\},
\]
closed sets; $x\in K^0_h$ if and only if $\tau^*(t,x)>h$ for all $t\in(F_0(x),F_1(x)]$, and $x\in K^1_h$ if and only if $\tau^*(t,x)\le h$ for all $t\in[F_0(x),F_1(x))$.

\begin{proposition}[No contact]\label{prop:arc}
Assume $(H_g)$ and $(H_\rho)$. For every $h\in(0,1)$ the contact sets $K^0_h$ and $K^1_h$ have measure zero.
\end{proposition}
\begin{proof}
We treat $K^0_h$; $K^1_h$ follows by time reversal, since $\tau\mapsto1-\tau$ exchanges $\Sigma_0$ and $\Sigma_1$ and $q(-p)=q(p)$; $1-\tau^*$ is an everywhere non-decreasing representative for the reversed order, the column condition becomes $1-\tau^*\ge1-h$, and Step~5 below uses only $\Phi<h'\le u$ and one-sided limits, so it applies unchanged. Suppose $|K^0_h|>0$ and let $x_0$ be a density point of $K^0_h$. We build $\tau_\eta\in\cM_D$ with $\cS_\rho[\tau_\eta]>\cS_\rho[\tau^*]$.

\emph{Step 1: a relative time function.} Let $T=t-F_0(x)$. There are $d_0,c_1>0$ such that $dT(v)\ge c_1v_t$ for every future causal $v$ on the layer $\mathcal L=\{T\le d_0\}$, and $\mathcal L$ is a past set of $\cR$ (a future causal curve that leaves $\mathcal L$ cannot come back, since $T$ increases along it inside $\mathcal L$).

\emph{Step 2: the competitor.} Let $0<r\le r_0$, $\psi(x)=(|x-x_0|-r)^+$ and $K=c_1/(2c_g)$, and put $S=T+K\psi$ on $\mathcal L$. Along a future causal curve in $\mathcal L$, $S$ increases by at least $(c_1-Kc_g)\Delta t\ge0$. For $0<\eta\le hd_0/2$ let $\phi_\eta=\min(1,(h/\eta)S)$ on $\mathcal L$ and $\phi_\eta=1$ elsewhere. Then $\phi_\eta$ is non-decreasing on $\cR$ (because $\mathcal L$ is a past set), so $\tau_\eta=\min(\tau^*,\phi_\eta)\in\cM_D$. On $W=\{\phi_\eta<\tau^*\}$ we have $\phi_\eta=(h/\eta)S$, and $W\subset\{T<\eta/h\}\cap\{\psi<\eta/(hK)\}$. By Lemma~\ref{lem:posgrad}, $\nabla\tau_\eta=(h/\eta)\nabla S$ a.e.\ on $W$ and $\nabla\tau_\eta=\nabla\tau^*$ a.e.\ off $W$, so
\[
\Delta=\cS_\rho[\tau_\eta]-\cS_\rho[\tau^*]=\int_W\rho\bigl[f_z(\nabla\phi_\eta)-f_z(\nabla\tau^*)\bigr]d\mathrm{vol}.
\]

\emph{Step 3: a slicing direction.} Let
\[
z_0=(F_0(x_0),x_0),\qquad V_0=g(z_0)^{-1}dT(z_0)/q_{z_0}(dT(z_0)),
\]
a constant vector in coordinates. Shrinking $r_0$, on $\mathcal N=\{|x-x_0|<3r_0,\ T<3r_0\}$ the vector $V_0$ is $g(z)$-future timelike and $dT(z)(V_0)\in[1-\varepsilon,1+\varepsilon]$, with $\varepsilon=\varepsilon(r_0)\to0$. Parametrize $\mathcal N$ by $z=z_0+y+sV_0$, $y\in\ker dT(z_0)$, with constant Jacobian; each line $\ell_y$ meets $\Sigma_0$ at one parameter $s_0(y)$, and the base point $x_b(y)$ depends bi-Lipschitz on $y$. For $\eta$ small, $W\subset\mathcal N$.

\emph{Step 4: two pointwise inequalities.} By the reverse Cauchy--Schwarz inequality, $f_z(p)\le\ln p(V_0)-\ln|V_0|_{g(z)}$. Let $m(z)=f_z(dS)-\ln dS(V_0)+\ln|V_0|_{g(z)}\le0$. On the core $\{\psi=0\}$, $S=T$ and $m$ is continuous with $m(z_0)=0$, so $|m|\le\varepsilon$ there after shrinking $r_0$; everywhere on $\mathcal N$, $m\ge-C_m$ because $dS$ is uniformly timelike. Hence, a.e.\ on $W$, with $\partial_s$ the derivative along $V_0$,
\[
f_z(\nabla\phi_\eta)-f_z(\nabla\tau^*)\ge\ln(h/\eta)+\ln\partial_sS+m(z)-\ln\partial_s\tau^* .
\]

\emph{Step 5: slicing.} For a.e.\ $y$, $u(s)=\tau^*(z_0+y+sV_0)$ is non-decreasing, and the density $u'_{ac}$ of the absolutely continuous part of $Du$ is $\partial_s\tau^*$ a.e.\ (\cite{AFP00}, Theorems~3.107--3.108; $u$ may keep jumps or a Cantor part); $\Phi(s)=\phi_\eta(z_0+y+sV_0)$ is continuous and non-decreasing. The set $W_y=\{s:\Phi(s)<u(s)\}$ need not be open, but it is a countable union of intervals with end points $a_i<b_i$, which may or may not belong to it; removing the countably many end points changes no integral, and we work on the open intervals $I_i=(a_i,b_i)$. If $s\in W_y$, then $u(s')\ge u(s)>\Phi(s)$ for $s'>s$ and $\Phi$ is continuous, so $[s,s+\delta)\subset W_y$ for some $\delta>0$; hence every component has non-empty interior, the components are countably many, of the form $[a_i,b_i)$ or $(a_i,b_i)$ (two of them may share an end point). Since $b_i\notin W_y$, $u(b_i-)\le u(b_i)\le\Phi(b_i)$, and $u(a_i+)\ge\Phi(a_i)$ in both cases. Hence $\int_{I_i}u'_{ac}\le u(b_i-)-u(a_i+)\le\Phi(b_i)-\Phi(a_i)$. If $x_b(y)\in K^0_h$ and $y$ is in the core $Y_\mathrm{core}=\{x_b(y)\in B(x_0,r-C_0\eta/h)\}$, where $C_0$ bounds the horizontal displacement along $\ell_y$ on $\{T<\eta/h\}$, then $S=T$ on the useful part of $\ell_y$; every point $z(s)$ with $s>s_0(y)$ is in the future of a point of the column above $x_b(y)$ arbitrarily close to $\Sigma_0$ (by continuity of $g$ and compactness, after shrinking $\mathcal N$, there is $c_V>0$ such that every direction at angular distance at most $c_V$ from $V_0$ is $g$-future timelike on $\mathcal N$; for $s_1\in(s_0,s)$ and $\delta'\le c_V(s_1-s_0)|V_0|/2$ small enough, the segment from $(F_0(x_b)+\delta',x_b)$ to $z(s_1)$ stays in $\mathcal N$ and has direction $(s_1-s_0)V_0-\delta'e_0$, at angular distance at most $c_V$ from $V_0$, so it is a future timelike curve of $g$, contained in $\cR$ by causal convexity of $\cR$ in $U$ (Remark~\ref{rem:slabconvex}), and $z(s_1)\preccurlyeq_gz(s)$ along $\ell_y$), where $\tau^*>h$, so $u>h$ beyond $s_0$; and $\Phi=(h/\eta)T<h<u$ for $0<T<\eta$. So the first interval $I_1=(s_0,b_1)$ has length at least $\eta/(1+\varepsilon)$ and $\int_{I_1}u'_{ac}\le\Phi(b_1)-h\le(1-h)(\Phi(b_1)-\Phi(s_0))$. Lines with $x_b(y)$ outside $B(x_0,r+\eta/(hK)+C_0\eta/h)$ have $W_y=\emptyset$; the remaining lines form the annulus $Y_\mathrm{ann}$.

\emph{Step 6: Jensen on each interval.} Write $\rho\,d\mathrm{vol}=\tilde w\,ds\,dy$, where $\tilde w$ is $\rho\sqrt{|\det g|}$ times the constant Jacobian of $(s,y)\mapsto z$, continuous on $\mathcal N$, with bounds $\tilde w_{\min}\le\tilde w\le\tilde w_{\max}$ on $\mathcal N$ (not the global bounds of \S\ref{sec:settings}), and $\varepsilon_{\tilde w}=\ln(\max_{\mathcal N}\tilde w/\min_{\mathcal N}\tilde w)\to0$ with $r_0$ (this is the only use of the continuity of $\rho$). On an interval $I$ of length $\ell$, Jensen's inequality for the probability $\tilde w\,ds/W_I$, $W_I=\int_I\tilde w\,ds$, gives $\int_I\tilde w\ln u'\,ds\le W_I[\ln((u(b-)-u(a+))/\ell)+\varepsilon_{\tilde w}]$. With $(\Phi(b)-\Phi(a))/\ell=(h/\eta)\,\mathrm{avg}_I\partial_sS$, the gain on $I$ is at least $-W_Ie_I+W_I\ln\frac{\Phi(b)-\Phi(a)}{u(b-)-u(a+)}$, where $e_I=\operatorname{osc}_I\ln\partial_sS+\sup_I|m|+\varepsilon_{\tilde w}$. The logarithm is $\ge0$, and $\ge-\ln(1-h)\ge h$ on the first interval of a core line over $K^0_h$. On the core, for $\varepsilon\le\frac14$, $\operatorname{osc}_I\ln\partial_sS\le\ln\frac{1+\varepsilon}{1-\varepsilon}\le3\varepsilon$, so $e_I\le e_\mathrm{core}=4\varepsilon+\varepsilon_{\tilde w}$; on the annulus $e_I\le C_e$ independent of $\eta$ and $r$.

\emph{Step 7: summation.} On every line, $\int_{W_y}\tilde w\,ds\le2\tilde w_{\max}\eta/h$. A core line over $K^0_h$ gains at least $\tilde w_{\min}\eta h/(1+\varepsilon)-2\tilde w_{\max}\eta e_\mathrm{core}/h\ge \tilde w_{\min}\eta h/6$ once $\varepsilon\le\frac12$ and $e_\mathrm{core}\le h^2\tilde w_{\min}/(24\tilde w_{\max})$; any other core line loses at most $2\tilde w_{\max}\eta e_\mathrm{core}/h$; an annulus line loses at most $2C_e\tilde w_{\max}\eta/h$. Since $x_0$ is a density point of $K^0_h$ and $x_b$ is bi-Lipschitz, for $r$ small at least half of $Y_\mathrm{core}$ lies over $K^0_h$, and $|Y_\mathrm{core}|\ge c(r/2)^{D-1}$ for $\eta\le hr/(2C_0)$, while $|Y_\mathrm{ann}|\le Cr^{D-2}\eta/h$. Hence $\Delta\ge\eta r^{D-2}[crh-C'\eta/h^2]>0$ for $\eta<crh^3/C'$, contradicting maximality.
\end{proof}

\begin{corollary}[Dirichlet conditions]\label{cor:Dir}
Under the hypotheses of Proposition~\ref{prop:arc}, for almost every $x\in\mathbb T$, $\lim_{t\downarrow F_0(x)}\tau^*(t,x)=0$ and $\lim_{t\uparrow F_1(x)}\tau^*(t,x)=1$.
\end{corollary}
\begin{proof}
Off the null set $\bigcup_{h\in\mathbb Q\cap(0,1)}(K^0_h\cup K^1_h)$, $F_0(x)<G_h(x)<F_1(x)$ for all rational $h$, and since $\{\tau^*\le h\}$ is a past set, $\tau^*(t,x)\le h$ for $t<G_h(x)$ and $\tau^*(t,x)>h$ for $t>G_h(x)$.
\end{proof}

Al-Jiddah imposes $\tau=0$ on $\Sigma_0$ and $\tau=1$ on $\Sigma_1$. In $\cM_D$ there is no boundary condition: the maximization produces it, in the sense of traces along vertical lines almost everywhere, as in $1+1$ dimensions, where it can be seen along chains (\S\ref{sec:aj}). Contact at isolated points is not excluded by this argument: the annulus costs $O(r^{D-2}\eta^2/h^2)$, which does not allow $r\ll\eta$. The barriers of \S\ref{sec:comparison} give the boundary values pointwise.

\subsection{The Euler--Lagrange equation}\label{sec:EL}
Standing assumptions in this subsection: $(H_g)$ and $(H_\rho)$, in particular $\rho>0$ almost everywhere, and $\tau^*$ is a maximizer, so $\cS_\rho[\tau^*]$ is finite (the supremum is $>-\infty$, see the beginning of the section); $\tau^*$ is taken in an everywhere non-decreasing representative (Proposition~\ref{prop:Rep}); the lemmas below use only monotonicity along causal curves and essential suprema and infima, so they do not depend on this choice.

\begin{lemma}[Interior values]\label{lem:Int}
The maximizer satisfies $0<\tau^*<1$ on $\cR\setminus(\Sigma_0\cup\Sigma_1)$, and on every compact $K\subset\cR^\circ$, $\inf_K\tau^*>0$ and $\sup_K\tau^*<1$.
\end{lemma}
\begin{proof}
The zero set $\{\tau^*=0\}$ is a past set of $\mu$-measure $0$ by Lemma~\ref{lem:VF}; the past of a point $z\notin\Sigma_0$ contains a narrow cone of positive measure, so $z\notin\{\tau^*=0\}$. For $z\in K$ choose a small ball $B_z\subset\cR^\circ$ in the strict narrow past of $z$; it stays in the strict narrow past of the points of a neighborhood $N_z$ of $z$, on which $\tau^*\ge\operatorname{ess\,sup}_{B_z}\tau^*>0$. Cover $K$ by finitely many $N_z$. The upper bounds are symmetric.
\end{proof}

\begin{lemma}[A priori estimate]\label{lem:E}
For every maximizer $\tau^*$ and every $\zeta\in\cM_D$,
\[
\int\rho\,\frac{\langle\nabla\tau^*,\nabla\zeta\rangle}{q(\nabla\tau^*)}\,d\mathrm{vol}\le1,
\]
with a non-negative integrand and equality for $\zeta=\tau^*$. In particular, if $dt$ is future timelike on $\bar\cR$ (so that $c_t>0$ and $(t-\min t)/H\in\cM_D$), with $c_t=\min_{\bar\cR}\sqrt{q(dt)}$, $H=\max_{\cR}t-\min_{\cR}t$ and $\theta$ the rapidity between $\nabla\tau^*$ and $dt$,
\[
\int\rho\,\frac{\cosh\theta}{\sqrt{q(\nabla\tau^*)}}\,d\mathrm{vol}\le\frac H{c_t}.
\]
\end{lemma}
\begin{proof}
Since $\cS_\rho[\tau^*]$ is finite, $q(\nabla\tau^*)>0$ almost everywhere. For $s>0$, $u_s=(\tau^*+s\zeta)/(1+s)\in\cM_D$, so
\[
0\ge\cS_\rho[u_s]-\cS_\rho[\tau^*]=\int\rho\Bigl[\tfrac12\ln q(\nabla\tau^*+s\nabla\zeta)-\tfrac12\ln q(\nabla\tau^*)\Bigr]-\ln(1+s).
\]
For $p,k$ in the closed future cone, $Q(s)=q(p+sk)=q(p)+2s\langle p,k\rangle+s^2q(k)$ with $\langle p,k\rangle\ge0$, and $\frac12\ln Q$ is concave on $s\ge0$: $Q''Q-Q'^2=2[q(p)q(k)-2\langle p,k\rangle^2]-4sq(k)\langle p,k\rangle-2s^2q(k)^2\le0$ by the reverse Cauchy--Schwarz inequality $\langle p,k\rangle^2\ge q(p)q(k)$. So the difference quotients are non-negative and increase to $\langle p,k\rangle/q(p)$ as $s\downarrow0$, and monotone convergence gives the first inequality. For the second take $\zeta=(t-\min t)/H$ and use $\langle p,dt\rangle=\sqrt{q(p)}\sqrt{q(dt)}\cosh\theta$.
\end{proof}

The lemma is the first-order optimality condition in the cone of admissible directions; it needs neither regularity nor uniqueness. It controls on average both degeneracies of the ellipticity, $q(\nabla\tau^*)\to0$ and $\theta\to\infty$. Physically, $q(\nabla\tau^*)^{-1/2}$ is the proper thickness of the slab between two neighboring leaves per unit of label, and its mass average is at most the coordinate height of $\cR$ divided by $c_t$. It says nothing about the singular part of $D\tau^*$.

\begin{theorem}[Weak Euler--Lagrange equation]\label{thm:EL}
Let $O\subset\cR^\circ$ be open and $\theta>0$, and assume $(S_\theta)$ on $O$: $|D^s\tau^*|(O)=0$, and for almost every $z\in O$, $|\nabla\tau^*(z)|\le1/\theta$ and $\nabla\tau^*(z)(v)\ge\theta|v|$ for every future $g(z)$-causal $v$. Then $\tau^*$ is locally Lipschitz on $O$ and
\[
\int_O\rho\,\frac{\langle\nabla\tau^*,\nabla\zeta\rangle}{q(\nabla\tau^*)}\,d\mathrm{vol}_g=0\qquad(\zeta\in C^\infty_c(O)).
\]
\end{theorem}
\begin{proof}
On $O$, $D\tau^*=\nabla\tau^*d\mathrm{vol}$ with $|\nabla\tau^*|\le1/\theta$, so $\tau^*$ has a locally Lipschitz representative $c$; the monotone representative is squeezed between essential suprema and infima of $c$ over small narrow past and future cones at $z$, both of which tend to $c(z)$, so $\tau^*=c$ on $O$. Let $\zeta\in C^\infty_c(O)$ with support $K$. We claim that $u_s=\tau^*+s\zeta\in\cM_D$ for $|s|\le s_0$. Values in $[0,1]$ follow from Lemma~\ref{lem:Int}. By continuity of $g$ there are an open $O'$ with $K\subset O'\Subset O$ and $r_1>0$ such that $\nabla\tau^*(z+w)(v)\ge(\theta/2)|v|$ for $z\in O'$, $|w|\le r_1$, $z+w$ a point of differentiability of $\tau^*$ (Rademacher) where $(S_\theta)$ holds, and $v$ future $g(z)$-causal (if $p$ has margin $\theta$ for $g(z+w)$, the distance from $v/|v|$ to the cone of $g(z+w)$ is at most the modulus $\omega_g(|w|)$, so $p(v)\ge(\theta(1-\omega_g(|w|))-\omega_g(|w|)/\theta)|v|$). For $|s|\,\|\nabla\zeta\|_\infty\le\theta/4$ this gives $\nabla u_s(z+w)(v)\ge(\theta/4)|v|$. For a future causal curve $\gamma$ in $O'$ within a chart and almost every small translation $w$, Fubini shows that $\gamma(r)+w$ is a point where this holds for almost every $r$, so $u_s\circ(\gamma+w)$ is non-decreasing; letting $w\to0$ and using the continuity of $u_s$ on $O'$, $u_s$ is non-decreasing along $\gamma$. A general causal curve is cut, by the Lebesgue number of the cover $\{O',\cR\setminus K\}$, into finitely many arcs lying in $O'$ or in $\cR\setminus K$, where $u_s=\tau^*$. So $u_s\in\cM_D$ and $\cS_\rho[u_s]\le\cS_\rho[\tau^*]$. On $K$, $q(\nabla\tau^*+s\nabla\zeta)$ is bounded below, so $s\mapsto\cS_\rho[u_s]$ is differentiable at the interior maximum $s=0$, and its derivative is the integral of the theorem.
\end{proof}

This is Al-Jiddah's equation with $\beta_\mathrm{AJ}\equiv0$, written for the metric $\tilde g=\rho^{2/D}g$ of \S\ref{sec:conformal} when $\rho$ is not constant, in weak form and without any existence hypothesis. It is also the weak $0$-harmonicity, with weight $\rho$, for the $p$-d'Alembertian of Braun, Gigli, McCann, Ohanyan and S\"amann~\cite{BGMOS24} in the logarithmic case $p=0$, in the sense of Ohanyan~\cite{Oha26}. Where $(S_\theta)$ holds, interior regularity is known in substance: for smooth $g$ and constant $\rho$, Lipschitz temporal $0$-harmonic functions are smooth by~\cite{Oha26}, Theorem~3.1; for $g$ and $\rho$ of class $C^{0,\alpha}_\mathrm{loc}$, the effective metric $\tilde g=\rho^{2/D}g$ of~\eqref{eq:conformal} is of class $C^{0,\alpha}_\mathrm{loc}$, $\tau^*$ is a $0$-harmonic temporal function of $\tilde g$ on $O$ in the sense of Braun~\cite[Definitions~2.1 and~2.4]{Bra26}, and his regularity theorem~\cite[Proposition~1.1]{Bra26} gives $\tau^*\in C^{1,\alpha}_\mathrm{loc}(O)$. (Interior regularity for minimizers of uniformly convex integrands~\cite{GG83,Giu03}, after a localization, would give only $C^{1,\beta}$ for some $\beta>0$.) None of this is used below. For smooth $g$ and $\rho$, the problem of a classical solution in $\cR^\circ$ is therefore reduced to two a priori statements (for H\"older data they give at most interior $C^{1,\beta}$ regularity: a density $\rho(t)$ that is only H\"older can give a maximizer that is not $C^2$, and the boundary behavior is a separate question): $D\tau^*$ has no singular part in $\cR^\circ$, and on every compact $K\subset\cR^\circ$, $\nabla\tau^*$ has a margin $\theta_K>0$ and a bound $1/\theta_K$. Lemma~\ref{lem:E} is an integrated form of the second. For temporal minimizers of the $p$-energy in Minkowski space, Lipschitz temporality has been announced by De Philippis, Gigli, McCann, Ohanyan, Picerni and Zanardini~\cite{DPGMOPZ}, as reported by Ohanyan~\cite[p.~4]{Oha26}, and Ohanyan, in his reduction of the Bartnik conjecture to the global weak solvability of the $p$-d'Alembert equation, calls ``the major remaining challenge'' the construction of local $p$-harmonic temporal functions whose temporality and local Lipschitz bounds are uniform~\cite[p.~5]{Oha26}. A proof of the Bartnik conjecture, by Busemann functions and horizons rather than $p$-harmonic functions, has since been announced by Minguzzi, Ohanyan and Takahashi~\cite{MOT26}; the existence of a uniformly temporal maximizer $\tau^*$ is a distinct question. Section~\ref{sec:classical} proves it in the flat case and for small perturbations. For smooth data between two disjoint smooth spacelike Cauchy hypersurfaces with compact sections, it was left open in version~1 of this paper and has since been proved in the companion paper~\cite[Theorems~3.6 and~4.1]{ArtC}.

\subsection{Comparison and barriers}\label{sec:comparison}
In this subsection and the next, $g$ and $\rho$ are of class $C^1$ on $\bar\cR$, $\rho>0$, and $\Sigma_0,\Sigma_1$ are $C^2$ and spacelike. Where the maximizer $\tau^*$ enters (Theorem~\ref{thm:comp}, Corollary~\ref{cor:Bar}), we assume in addition $(H_g)$, $(H_\rho)$ and the hypotheses of Theorem~\ref{thm:BD}, with $\partial_t$ future causal; in the applications of \S\ref{sec:classical} the solution is classical and continuous up to $\partial\cR$, so its traces are immediate and Corollary~\ref{cor:Dir} is not needed. Let $\mathcal C$ be the open future cone of covectors and $A(p)=p^\sharp/q(p)=\nabla f(p)$ on $\mathcal C$. For an open $U\subset\cR^\circ$, a function $w\in C^1(\bar U)$ with $dw\in\mathcal C$ on $\bar U$ is a \emph{subsolution} (resp.\ \emph{supersolution}) in $U$ if $\int_U\rho\,d\phi(A(dw))\,d\mathrm{vol}\ge0$ (resp.\ $\le0$) for every Lipschitz $\phi\ge0$ with compact support in $U$; for $w\in C^2$ this means $\operatorname{div}(\rho A(dw))\le0$ (resp.\ $\ge0$). With this convention subsolutions lie below solutions.

The traces of $\tau^*$ are $0$ on $\Sigma_0$ and $1$ on $\Sigma_1$, $\mathcal H^{D-1}$-almost everywhere. Indeed, in the bi-Lipschitz coordinates $(s,x)=(t-F_0(x),x)$, for almost every $s$ (those for which the slice carries no atom of $|D\tau^*|$), $\|\tau^*(s,\cdot)-\mathrm{Tr}\,\tau^*\|_{L^1(\mathbb T)}\le C|D\tau^*|(\{0<s'<s\})\to0$, with $C$ the bi-Lipschitz constant, while $\tau^*(s,x)\to\tau^*(0+,x)$ for every $x$ by monotonicity along verticals, with dominated convergence; so the trace is the vertical limit, which is $0$ almost everywhere by Corollary~\ref{cor:Dir}. The same holds on $\Sigma_1$.

\begin{theorem}[Comparison]\label{thm:comp}
Let $w\in C^2(\bar\cR)$ with $dw\in\mathcal C$ on $\bar\cR$.
\begin{itemize}
\item[$(-)$] If $w$ is a subsolution in $\cR^\circ$, $w\le1$, $w\le0$ on $\Sigma_0$ and $w\le1$ on $\Sigma_1$, then $w\le\tau^*$ on $\cR^\circ$.
\item[$(+)$] If $w$ is a supersolution in $\cR^\circ$, $w\ge0$, $w\ge0$ on $\Sigma_0$ and $w\ge1$ on $\Sigma_1$, then $w\ge\tau^*$ on $\cR^\circ$.
\end{itemize}
\end{theorem}
\begin{proof}
We prove $(-)$; $(+)$ is identical with $\min(\tau^*,w)$ and $(\tau^*-w)^+$. Redefine the monotone representative of $\tau^*$ on the null set $\Sigma_0\cup\Sigma_1$ by $0$ and $1$; monotonicity is preserved, since points of $\Sigma_0$ have no past and points of $\Sigma_1$ no future in $\cR$.

\emph{Step 1.} The function $\zeta=\max(\tau^*,w)$ lies in $\cM_D$. Its values are in $[0,1]$ because $w\le1$. Let $x\preccurlyeq y$ via a future causal curve $\gamma$. If $\gamma$ stays in $\cR^\circ$, $w$ increases along it because $dw\in\mathcal C$. Otherwise $\gamma$ can meet $\partial\cR$ only at $x\in\Sigma_0$, where $\zeta(x)=0$ since $w\le0$ there, or at $y\in\Sigma_1$, where $\zeta(y)=1$. In all cases $\zeta(x)\le\zeta(y)$. Its absolutely continuous gradient is $\nabla w$ a.e.\ on $E=\{w>\tau^*\}$ and $\nabla\tau^*$ elsewhere (first part of Lemma~\ref{lem:posgrad} for $w-\tau^*$, and the chain rule for $u^+$, \cite{AFP00}, Theorem~3.99).

\emph{Step 2.} Lemma~\ref{lem:E} applied to $\zeta$, with equality for $\tau^*$, gives
\begin{equation}\label{eq:comp1}
\int_E\rho\langle A(\nabla\tau^*),\nabla w-\nabla\tau^*\rangle\,d\mathrm{vol}\le0 .
\end{equation}

\emph{Step 3.} Let $\phi=(w-\tau^*)^+\in BV(\cR)$. Its trace on $\Sigma_0\cup\Sigma_1$ vanishes by the boundary hypotheses and the traces of $\tau^*$. By the chain rule (\cite{AFP00}, Theorems~3.96 and~3.99) there is a Borel $\vartheta$ with values in $[0,1]$ such that $D\phi=\one_E(\nabla w-\nabla\tau^*)\,d\mathrm{vol}-\vartheta D^s\tau^*$. The Gauss--Green formula for a $BV$ function with zero trace and the $C^1$ field $X=\rho A(dw)$ (\cite{AFP00}, Theorem~3.87) gives $\int\langle X,dD\phi\rangle=-\int\phi\operatorname{div}X\ge0$, that is,
\begin{equation}\label{eq:comp2}
0\le\int_E\rho\langle A(dw),\nabla w-\nabla\tau^*\rangle\,d\mathrm{vol}-\int\vartheta\rho\langle A(dw),dD^s\tau^*\rangle .
\end{equation}
Since $\tau^*$ is non-decreasing, the polar of $D\tau^*$, hence of $D^s\tau^*$, is a future causal covector $|D\tau^*|$-a.e., and $\langle A(dw),\sigma\rangle=\langle dw,\sigma\rangle/q(dw)>0$ for every non-zero future causal $\sigma$. So the last integral is non-negative.

\emph{Step 4.} Subtracting~\eqref{eq:comp1} from~\eqref{eq:comp2},
\[
\int_E\rho\langle A(dw)-A(\nabla\tau^*),\nabla w-\nabla\tau^*\rangle\,d\mathrm{vol}\ge\int\vartheta\rho\langle A(dw),dD^s\tau^*\rangle\ge0 .
\]
Since $\nabla\tau^*\in\mathcal C$ a.e.\ and $f$ is strictly concave on $\mathcal C$, $\langle A(p)-A(k),p-k\rangle<0$ for $p\ne k$ in $\mathcal C$. Hence $\nabla\tau^*=\nabla w$ a.e.\ on $E$ and $\vartheta=0$ $|D^s\tau^*|$-a.e., so $D\phi=0$. Thus $\phi$ is constant on the connected set $\cR^\circ$ with zero trace on a set of positive $\mathcal H^{D-1}$-measure: $\phi=0$, so $w\le\tau^*$ a.e. Finally, for $z\in\cR^\circ$ and $y\in I^-(z)$, $\tau^*(z)\ge\tau^*(y)\ge w(y)$ for a.e.\ such $y$, and $y\to z$ gives $\tau^*(z)\ge w(z)$. In case $(+)$ the same argument gives $w\ge\tau^*$ a.e., and for $z\in\cR^\circ$ and a.e.\ $y\in I^+(z)$, $\tau^*(z)\le\tau^*(y)\le w(y)$; letting $y\to z$ and using the continuity of $w$ gives $\tau^*(z)\le w(z)$ for every $z$.
\end{proof}

We expect the same proof to work for an open $U\subset\cR^\circ$ and a $C^1$ subsolution that lies below $\tau^*$ near $\partial U\cap\cR^\circ$ and satisfies the boundary conditions of $(-)$ on $\partial U\cap\partial\cR$ (one has to test the weak form against a $BV$ function and check the monotonicity of $\zeta$ across $\partial U$); we do not prove it and only use the global form. The method, first variation in the cone and truncation by $\max$ and $\min$, is the classical comparison for convex variational problems (Stampacchia; Kinderlehrer and Stampacchia~\cite{KS80}). What is particular here is that it applies to a $BV$ maximizer with no boundary condition imposed, through Lemma~\ref{lem:E} and the sign of the singular part.

\begin{lemma}[Adapted time function]\label{lem:T}
Assume that there is $U\in C^2(\bar\cR)$ with $dU\in\mathcal C$ on $\bar\cR$; this holds if $dt\in\mathcal C$ on $\bar\cR$, in particular if $g=dt^2-|dx|^2$ in the coordinates $(t,x)$, and if $g$ is smooth and extends to a globally hyperbolic metric near $\bar\cR$, by Bernal and S\'anchez~\cite{BeSa06}. If moreover $\Sigma_0,\Sigma_1$ are $C^2$, then there is $T\in C^2(\bar\cR)$ with $T=0$ on $\Sigma_0$, $T=1$ on $\Sigma_1$ and $dT\in\mathcal C$ on $\bar\cR$, smooth if $g$, $U$ and $\Sigma_i$ are smooth. In Minkowski space with toric sections one can take $T=(t-F_0)/(F_1-F_0)$.
\end{lemma}
\begin{proof}
In the flat case, $d(t-F_i)\in\mathcal C$ because $|\nabla F_i|<1$, and $dT=[(F_1-t)\,d(t-F_0)+(t-F_0)\,d(t-F_1)]/(F_1-F_0)^2$ is a non-trivial combination with non-negative coefficients of covectors of the convex cone $\mathcal C$. In general, rescale $U$ so that $0<U<1$ on $\bar\cR$. Since $\Sigma_i$ is spacelike, $d(t-F_0)\in\mathcal C$ and $-d(F_1-t)\in\mathcal C$ on two collars $\{0\le t-F_0\le\delta\}$ and $\{0\le F_1-t\le\delta\}$, disjoint for $\delta$ small. Let $\chi\in C^\infty([0,\infty))$ be non-decreasing with $\chi(0)=0$, $\chi'>0$ on $[0,\delta)$ and $\chi=1$ on $[\delta,\infty)$, put $\chi_0=\chi(t-F_0)$, $\chi_1=\chi(F_1-t)$ and
\[
T=\chi_0\bigl(1-\chi_1+\chi_1U\bigr).
\]
Then $T=0$ on $\Sigma_0$, $T=1$ on $\Sigma_1$ and $T=U$ off the collars. On the first collar $\chi_1=1$ and $dT=U\,d\chi_0+\chi_0\,dU$; on the second $\chi_0=1$ and $dT=(1-U)(-d\chi_1)+\chi_1\,dU$. In both cases $dT$ is a combination with non-negative coefficients, not all zero, of covectors of the convex cone $\mathcal C$.
\end{proof}

For $\psi\in C^2([0,1])$ with $\psi'>0$, homogeneity of degree $-1$ of $A$ and $\langle A(dT),dT\rangle=1$ give
\[
\operatorname{div}\bigl(\rho A(d\psi(T))\bigr)=\frac1{\psi'(T)}\Bigl[\operatorname{div}(\rho A(dT))-\rho\frac{\psi''(T)}{\psi'(T)}\Bigr].
\]
Let $b_T=\max_{\bar\cR}|\operatorname{div}(\rho A(dT))|/\rho$ and $K>0$ with $K\ge b_T$, and put $\psi_-(s)=(e^{Ks}-1)/(e^K-1)$ and $\psi_+(s)=(1-e^{-Ks})/(1-e^{-K})$. Then $\psi_-(T)$ is a subsolution and $\psi_+(T)$ a supersolution, with the right boundary values.

\begin{corollary}[Barriers]\label{cor:Bar}
Under the hypotheses of Lemma~\ref{lem:T}, $\psi_-(T)\le\tau^*\le\psi_+(T)$ on $\cR^\circ$. In particular $\tau^*$ tends to $0$ on $\Sigma_0$ and to $1$ on $\Sigma_1$ uniformly, at a linear rate, and the contact sets $K^0_h,K^1_h$ of \S\ref{sec:Dir} are empty for every $h\in(0,1)$. If $\tau^*\in C^1(\bar\cR)$, then $d\tau^*=\lambda\nu_i$ on $\Sigma_i$, with $\nu_i$ the future conormal and $\lambda$ bounded above and below by positive constants depending only on $(g,\rho,\Sigma_0,\Sigma_1)$ and the choice of $T$.
\end{corollary}
\begin{proof}
The first assertion is Theorem~\ref{thm:comp} applied to the barriers of the preceding paragraph. Linear rate: $T\le C(t-F_0)$ and $\psi_+(s)\le Ks/(1-e^{-K})$, and symmetrically at $\Sigma_1$. Contact sets: $\tau^*\le\psi_+(T)<h$ on a collar of $\Sigma_0$ and $\tau^*\ge\psi_-(T)>h$ on a collar of $\Sigma_1$, so no point of $\Sigma_0$ (resp.\ $\Sigma_1$) is a limit of points where $\tau^*\ge h$ (resp.\ $\le h$). Conormal: if $\tau^*\in C^1(\bar\cR)$ and $dT=\mu_i\nu_i$ on $\Sigma_i$ with $\mu_i>0$, the squeeze gives $\lambda\in[\mu_0\psi_-'(0),\mu_0\psi_+'(0)]=[\mu_0K/(e^K-1),\mu_0Ke^K/(e^K-1)]$ on $\Sigma_0$, and the same interval with $\mu_1$ on $\Sigma_1$, since $\psi_+'(1)=K/(e^K-1)$ and $\psi_-'(1)=Ke^K/(e^K-1)$.
\end{proof}

\subsection{Classical solutions}\label{sec:classical}
A \emph{classical temporal solution} is a function $u\in C^{2,\alpha}(\bar\cR)$ with
\begin{equation}\label{eq:ELclassical}
\operatorname{div}(\rho A(du))=0\ \text{in }\cR^\circ,\qquad u=0\ \text{on }\Sigma_0,\qquad u=1\ \text{on }\Sigma_1,\qquad du\in\mathcal C\ \text{on }\bar\cR .
\end{equation}
By Proposition~\ref{prop:Cal} and Theorem~\ref{thm:UD}, a classical temporal solution, if it exists, is $\tau^*$; it is the hypothesis under which Al-Jiddah states Conjecture~7.1(a). The results below prove it in several settings. They all follow one scheme: the boundary gradient is controlled by Corollary~\ref{cor:Bar}; an interior a priori estimate keeps $du$ in a compact subset of the cone bundle; the method of continuity, De Giorgi--Nash--Moser and Schauder estimates then produce the solution.

\begin{theorem}[Flat space]\label{thm:P}
Let $g=dt^2-|dx|^2$ on $\R\times\mathbb T$, $\rho$ constant, and $F_0<F_1$ smooth with $|\nabla F_i|<1$. Then~\eqref{eq:ELclassical} has a solution $u\in C^\infty(\bar\cR)$, and $u=\tau^*$.
\end{theorem}
\begin{proof}
\emph{Boundary gradient.} For a classical temporal solution $u$, $u=\tau^*$ by Proposition~\ref{prop:Cal}, and Corollary~\ref{cor:Bar} with the flat $T$ of Lemma~\ref{lem:T} puts $du(\partial\cR)$ in a compact $K_0\subset\mathcal C$ fixed by $(F_0,F_1)$.

\emph{Interior gradient.} In coordinates the equation is $a^{ij}(du)\partial_{ij}u=0$ with $a^{ij}=D^2f$, negative definite on $\mathcal C$ and independent of $x$. By interior Schauder estimates $u\in C^3(\cR^\circ)$, and for a constant vector $e$, $v_e=\partial_eu$ solves $a^{ij}(du)\partial_{ij}v_e+b^l\partial_lv_e=0$ with $b^l=\partial_{p_l}a^{ij}(du)\partial_{ij}u$: a linear elliptic equation without zero-order term. After multiplying by $-1$, the weak maximum principle (by the proof of~\cite{GT01}, Theorem~3.1, which is stated for bounded domains of $\R^n$ and applies verbatim on the compact $\bar\cR$ with the auxiliary function $e^{\gamma t}$) gives $\max_{\bar\cR}v_e=\max_{\partial\cR}v_e$, so $du(\bar\cR)\subset\operatorname{conv}K_0$, a compact subset of $\mathcal C$. This is the classical gradient maximum principle for equations without $x$-dependence; it needs the constant vectors $e$ to be global parallel fields, which is why the sections are tori.

\emph{Continuity.} Let $F_i^s=(1-s)c_i+sF_i$ with constants $c_0<c_1$, and $S$ the set of $s\in[0,1]$ for which the problem on $\cR_s$ has a classical temporal solution. The affine solution gives $0\in S$. The set $S$ is open by the implicit function theorem on the fixed cylinder $[0,1]\times\mathbb T$, the unknown ranging over the affine space of functions with the prescribed boundary values, with tangent space $C^{2,\alpha}_0$, since the linearized operator $w\mapsto\partial_i(a^{ij}(du)\partial_jw)$ with homogeneous Dirichlet data is an isomorphism $C^{2,\alpha}_0\to C^\alpha$ (\cite{GT01}, Theorems~6.14--6.15, by localization). The inverse is global on the periodic cylinder: with the sign chosen so that the form is coercive, the Dirichlet form of this operator on functions periodic in $x$ and vanishing at both ends is coercive by Poincar\'e's inequality, so the Lax--Milgram theorem gives existence and uniqueness of a weak solution, and interior and boundary Schauder regularity give the stated inverse. The set $S$ is closed: the two previous steps put the gradients in $\bigcup_s\operatorname{conv}K_0(s)$, a compact of $\mathcal C$, because the barrier constant, $\min(F_1^s-F_0^s)$ and $\max|\nabla F_i^s|<1$ are uniform in $s$; the global H\"older estimate of the gradient for quasilinear equations in divergence form whose solutions have bounded gradients (\cite{GT01}, Theorem~13.7, by localization in boundary charts), applied to the original equation $\operatorname{div}(\rho A(du))=0$, whose structure constants are needed only on this compact of gradients and Schauder estimates give uniform $C^{2,\alpha}$ bounds, and Arzel\`a--Ascoli concludes. Bootstrapping gives $C^\infty$, and $u=\tau^*$ by Proposition~\ref{prop:Cal}.
\end{proof}

\begin{remark}[Curved metrics]
For a curved metric the translations are lost. In this remark we assume $g,\rho\in C^{2,\alpha}(\bar\cR)$ and $\Sigma_0,\Sigma_1$ of class $C^{2,\alpha}$: the coordinates below are built from $\nabla T$ and lose one derivative, so for a metric that is only $C^{1,\alpha}$ the scheme does not apply as stated. Let $\tilde g=\rho^{2/D}g$ (\S\ref{sec:setting}); by~\eqref{eq:conformal} we may take $\rho\equiv1$, writing $g$ for $\tilde g$. Let $T$ be as in Lemma~\ref{lem:T}; the flow of $\nabla T/q(dT)$ gives coordinates $(T,y)\in[0,1]\times\Sigma_0$ with $g=\beta\,dT^2-h_T$. For a fixed Riemannian metric $\bar h$ on $\Sigma_0$ and $s\in[0,1]$ put $g_s=((1-s)+s\beta)\,dT^2-((1-s)\bar h+sh_T)$. At $s=0$, $u=T$ solves the problem, since $g_0$ is static. Let (AP) be the statement that the differentials of the classical temporal solutions of~\eqref{eq:ELclassical} for the metrics $g_s$, $s\in[0,1]$, lie in one compact subset of the bundle of open future cones over $\bar\cR$. Under (AP), the method of continuity of the proof of Theorem~\ref{thm:P} would carry the solution from $s=0$ to $s=1$; we do not carry this out.

The boundary part of (AP) holds by Corollary~\ref{cor:Bar}, uniformly in $s$. Heuristically, the existence of a classical solution, that is, Al-Jiddah's hypothesis, would then reduce to an interior gradient estimate uniform in $s$, together with the openness and closedness steps of the continuity method for the family $g_s$; we prove neither, and such an estimate would be sufficient, not necessary. If (AP) failed along this artificial path, the gradients would leave every compact of the cone bundle at interior points, by approaching the light cone or by blowing up; this would not by itself say anything about the maximizer for the true $g$. This question was left open in version~1 of this paper. For smooth data, the companion paper~\cite{ArtC} has since proved the existence of a classical solution by another path, which keeps the metric and the region and deforms only the density (\S3.1, Theorems~3.6 and~4.1 there).
\end{remark}

\begin{theorem}[Perturbative regime]\label{thm:Pert}
Let $\Sigma_0,\Sigma_1$ be as in Theorem~\ref{thm:P}. There is $\varepsilon>0$ such that~\eqref{eq:ELclassical} has a classical temporal solution, equal to $\tau^*$, for every $(g,\rho)$ with $\|g-\eta\|_{C^{1,\alpha}(\bar\cR)}+\|\rho-\bar\rho\|_{C^{1,\alpha}(\bar\cR)}<\varepsilon$, where $\bar\rho$ is the constant probability density (a constant factor in $\rho$ does not change the equation).
\end{theorem}
\begin{proof}
The map $(g,\rho,v)\mapsto\operatorname{div}_g(\rho\,\mathbf a_g(dv))$ is $C^1$ from $(C^{1,\alpha})^2\times C^{2,\alpha}$ to $C^\alpha$ near $(\eta,\bar\rho,u_0)$, where $u_0$ is the solution of Theorem~\ref{thm:P}, and its derivative in $v$ is the isomorphism used there. The implicit function theorem, on the affine space of functions with the boundary values $0$ and $1$, gives a solution close to $u_0$ in $C^{2,\alpha}$, hence temporal, and Proposition~\ref{prop:Cal} identifies it with $\tau^*$.
\end{proof}

The methods are standard (barriers, gradient maximum principle, continuity, Schauder and De Giorgi--Nash--Moser estimates~\cite{GT01}; Bartnik and Simon~\cite{BS82} for maximal hypersurfaces in Minkowski space), and we credit them as such. There is a probable overlap with the announced work of De Philippis, Gigli, McCann, Ohanyan, Picerni and Zanardini~\cite{DPGMOPZ} in Minkowski space. What is particular to the counting problem is the identification of the classical solution with the maximizer over all causal functions, without boundary condition and without regularity, by Proposition~\ref{prop:Cal} and Theorem~\ref{thm:UD}, and the boundary estimate for the $BV$ maximizer (Corollary~\ref{cor:Bar}).

\section{Large deviations of labels, ranks and fronts}\label{sec:dev}
This section proves large deviation principles, with speed $N$, for the conditional laws given $X_N$ of the label profile $\tau_\lambda$, of the rank profile $\tau_L$ and of the fronts of birth, in the three settings of \S\ref{sec:settings}, with $(H_g)$ for an arbitrary continuous metric in (Slab). The rate of the labels is the entropy deficit $I=\sup\cS_\rho-\cS_\rho$; the rate of the ranks is the same deficit restricted to profiles that push $\mu$ to the uniform law, and the label rate splits into the rank rate plus a Sanov term (Theorem~\ref{thm:rate-split}). Throughout, $\mu_N=N^{-1}\sum_{x\in X_N}\delta_x$, $U_{(1)}<\dots<U_{(N)}$ are the sorted labels, $\pi_N=N^{-1}\sum_k\delta_{U_{(k)}}$, $\mathcal U=\{U\in\cM:U_\#\mu=\mathrm{Leb}_{[0,1]}\}$, $\mathrm{KL}$ is the relative entropy with respect to $\mathrm{Leb}_{[0,1]}$, $w_{\min}\le w\le w_{\max}$ are the bounds of the coordinate density of $\mu$ ($w=\rho$ in (Square) and for $g=\eta$ in (Convex), $w=\rho\,\Omega^D$ for $g=\Omega^2\eta$), and $\|\cdot\|_1$ is the $L^1$ norm for the Lebesgue measure of the coordinates, equivalent to that of $L^1(\mu)$. In (Square), $\tau^*$ denotes $\tau_\rho$ and the rate $I$ is the rate $I_\rho=\frac12(J(\rho)-\mathcal J_\rho)=\sup\cS_\rho-\cS_\rho$ of Theorem~\ref{thm:Cprime}, since $\mathcal J_\rho=2\cS_\rho-\ln2$; in (Convex), $\tau^*$ is the maximizer of Theorem~\ref{thm:N}.

\emph{Structure.} Section~\ref{sec:devPsi} extracts from the proof of Theorem~\ref{thm:LD} a lower bound for the expected product of slice volumes, common to the three settings, and de-Poissonizes it. Section~\ref{sec:devsquare} proves the label principle in (Square); the principle in (Convex) is Theorem~\ref{thm:N}(c). Section~\ref{sec:devranks} proves it in (Slab), then derives from the labels the principles for ranks and fronts and the splitting of the rate.

\subsection{The expected slice product}\label{sec:devPsi}
\begin{lemma}[Expected slice product]\label{lem:Psi}
In each setting, for $\sigma\in\cS_D^0$, $h=h_N=1/\lceil(\ln N)^5\rceil$, slices $S_k=\{kh\le\sigma<(k+1)h\}$ for $k<K_N-1$ and $S_{K_N-1}=\{(K_N-1)h\le\sigma\le1\}$ ($K_N=1/h_N$), $\mathrm{vol}_h(P)$ the volume of the non-decreasing $\lambda\in[0,h]^P$, and $\Psi_N(P)=\sum_k\ln\mathrm{vol}_h(P\cap S_k)$: if $\Pi_n$ is a Poisson process of intensity $n\mu$ with $n=N$, then $\liminf_N\bigl(N^{-1}\E\Psi_N(\Pi_n)+D^{-1}\ln N\bigr)\ge c_D+\cS_\rho[\sigma]$. (In (Square), with $\mathcal J_\rho=2\cS_\rho-\ln2$ and $c_\square=c_2+\frac12\ln2$, this is $c_\square+\frac12\mathcal J_\rho[\sigma]$.)
\end{lemma}
\begin{proof}
This is what the proof of Theorem~\ref{thm:LD} proves, read as a lower bound for $\E\Psi_N$ rather than for $\E\ln\vol\cO$ only, with the same scales $h=h_N$, $\ell'=(\ln N)^{-4}$, $\ell=(\ln N)^{-2}$. Step~1 of that proof introduces the product of the $\vol_h$ of the slices, and every later operation (the seams of Step~2, the cells of Step~3, the adapted boxes of Step~4, the comparison with full boxes of Step~5, the summation with the removed points of Step~6, and the paragraph on continuous metrics) bounds each $\ln\vol_h(\Pi\cap S_k)$ from below separately, without ever choosing a label outside its window $[kh,(k+1)h]$. The reinsertion of removed points uses $\vol_h(P)\ge\vol_h(P-L)(h/|P|)^{|L|}$, an inequality inside one slice. Lemma~\ref{lem:DV} is stated for long pieces in null coordinates and their images under orthochronous Lorentz transformations, which are exactly the boxes cut by the null coordinates of the frame of a cell in Step~4 and the pieces of boosted slices of Step~5; no enclosing Cartesian box is needed. For a density that varies by an arbitrary bounded factor, as in (Square) under $(H^\square_\rho)$, Remark~\ref{rem:DVbounded} gives a loss $C(D,\rho_{\max}/\rho_{\min})$ per point, without a factor $\ln N$. In (Convex) one uses the adaptation in the proof of Theorem~\ref{thm:N}, where Step~1 follows from causal convexity and the cells that meet $N_{C_1\ell}(\partial\cR)$ are removed at cost $o(N)$; in (Square), the same reading of the proof of Theorems~\ref{thm:Bprime} and~\ref{thm:conc2}. The closed last slice changes nothing, since $\sigma=1$ only on a $\mu$-null set because $\partial_t\sigma>0$.
\end{proof}

\begin{lemma}[De-Poissonization]\label{lem:depois}
In the notation of Lemma~\ref{lem:Psi}, couple $X_N=\{x_1,\dots,x_N\}$ and $\Pi_n=\{x_1,\dots,x_Z\}$, $n=N$, through one i.i.d.\ sequence $(x_i)$ of law $\mu$ and an independent $Z\sim\mathrm{Poisson}(N)$. Then
\begin{equation}\label{eq:depois}
|\Psi_N(\Pi_n)-\Psi_N(X_N)|\le|Z-N|\,\bigl(|\ln h_N|+\ln(N\vee Z)\bigr),
\end{equation}
$\E|\Psi_N(\Pi_n)-\Psi_N(X_N)|=O(\sqrt N\ln N)$, and $\liminf_N\bigl(N^{-1}\E\Psi_N(X_N)+D^{-1}\ln N\bigr)\ge c_D+\cS_\rho[\sigma]$.
\end{lemma}
\begin{proof}
A point $x$ lies in one slice. Adding it to the poset $P$ of that slice (with $x\in P$) multiplies $\vol_h$ by a factor in $[h/|P|,h]$, since $\vol_h(P)\le h\vol_h(P-x)$ (the new coordinate lies in $[0,h]$) and $\vol_h(P)\ge\vol_h(P-x)\,h/|P|$ (Lemma~\ref{lem:M}, rescaled to $[0,h]$); so $\ln\vol_h$ changes by at most $|\ln h|+\ln|P|$, with $|P|\le N\vee Z$, which gives~\eqref{eq:depois}. Since $\ln(N\vee Z)\le\ln N+Z/N$, the Cauchy--Schwarz inequality gives $\E|\Psi_N(\Pi_n)-\Psi_N(X_N)|\le\sqrt N(|\ln h_N|+\ln N)+N^{-1}\sqrt{\E(Z-N)^2}\sqrt{\E Z^2}=\sqrt N(|\ln h_N|+\ln N)+\sqrt{N+1}$, which is $O(\sqrt N\ln N)$ since $|\ln h_N|=O(\ln\ln N)$; no separate tail estimate is needed. The last assertion follows from Lemma~\ref{lem:Psi}. Only the slices are used, so the lemma holds in each setting.
\end{proof}

\subsection{Labels in the square}\label{sec:devsquare}
\begin{theorem}[Quenched large deviations]\label{thm:Cprime}
Under $(H^\square_\rho)$, almost surely, the conditional law of $\tau_\lambda$ given $X_N$ satisfies, in $(\cA,L^1)$ (functions identified almost everywhere), a large deviation principle with speed $N$ and good rate function $I_\rho(\sigma)=\frac12\bigl(J(\rho)-\mathcal J_\rho[\sigma]\bigr)\in[0,\infty]$: for every closed $F$ and open $G$,
\[
\limsup_N\tfrac1N\ln\P[\tau_\lambda\in F\,|\,X_N]\le-\inf_FI_\rho,\qquad \liminf_N\tfrac1N\ln\P[\tau_\lambda\in G\,|\,X_N]\ge-\inf_GI_\rho .
\]
The rate $I_\rho$ vanishes only at $\tau_\rho$.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:Bprime}, $\frac1N\ln\P[\tau_\lambda\in B\,|\,X_N]=F_N(B)-c_\square-\frac12J(\rho)+o(1)$ almost surely.

\emph{Closed sets.} The space $\cA$ is a compact metric space; fix a dense sequence $(\sigma_j)$. For each $j$, rational $r>0$ and integer $K$, cover the compact ball $\bar B(\sigma_j,r)$ by finitely many balls of Theorem~\ref{thm:Uloc}, in its square form (proof of Theorems~\ref{thm:Bprime} and~\ref{thm:conc2}), centered in it; almost surely $\limsup F_N(B(\sigma_j,r))\le\max(\sup_{\bar B(\sigma_j,r)}(c_\square+\frac12\mathcal J_\rho),-K)+\frac1K$, and the family $(j,r,K)$ is countable. Given a closed $F$, $K$ and $\eta>0$, upper semicontinuity of $\mathcal J_\rho$ (Lemma~\ref{lem:usc}) gives each $\sigma\in F$ a radius $r_\sigma$ with $\sup_{\bar B(\sigma,3r_\sigma)}\frac12\mathcal J_\rho\le\max(\frac12\mathcal J_\rho[\sigma],-K)+\eta$, hence $\max(\sup_{\bar B(\sigma,3r_\sigma)}(c_\square+\frac12\mathcal J_\rho),-K)\le\max(c_\square+\frac12\mathcal J_\rho[\sigma],-K+|c_\square|)+\eta$; choose $j$ with $\|\sigma_j-\sigma\|_1<r_\sigma$ and a rational $r\in(r_\sigma,2r_\sigma)$, so that $\sigma\in B(\sigma_j,r)\subset\bar B(\sigma,3r_\sigma)$. Finitely many of these balls cover the compact set $F$; let $K\to\infty$ and $\eta\to0$.

\emph{Open sets.} Let $\sigma\in\cS_2^0$, $h=h_N=1/\lceil(\ln N)^5\rceil$ and $S_k$ the slices of Lemma~\ref{lem:Psi}; $h_N$ is kept to the end. Let $\mathcal K_N$ be the set of $\lambda\in[0,1]^{X_N}$ with $\lambda_x\in[kh,(k+1)h]$ for $x\in S_k$ and $\lambda$ non-decreasing on each $X_N\cap S_k$. If $x\prec y$ with $x\in S_k$, $y\in S_j$, then $\sigma(x)\le\sigma(y)$, so $k\le j$, and if $k<j$ then $\lambda_x\le(k+1)h\le jh\le\lambda_y$; hence $\mathcal K_N\subset\cO(X_N)$ and $\vol\mathcal K_N=e^{\Psi_N(X_N)}$ (Step~1 of the proof of Theorem~\ref{thm:LD}). Lemmas~\ref{lem:Psi} and~\ref{lem:depois}, in their square form, give $\liminf_N(N^{-1}\E\Psi_N(X_N)+\frac12\ln N)\ge c_\square+\frac12\mathcal J_\rho[\sigma]$.

\emph{Concentration.} Moving one point of $X_N$ changes at most two slices, hence $\Psi_N$ by at most $c_N=2(|\ln h_N|+\ln N)\le3\ln N$ for $N$ large. McDiarmid's inequality gives $\P(|\Psi_N-\E\Psi_N|>tN)\le2\exp(-2t^2N/c_N^2)$, summable for every $t>0$, so $\Psi_N-\E\Psi_N=o(N)$ almost surely by Borel--Cantelli, and almost surely $\liminf_N\frac1N\ln\P[\lambda\in\mathcal K_N\,|\,X_N]\ge-I_\rho(\sigma)$.

\emph{Inclusion.} For $\lambda\in\mathcal K_N$ and $x\in X_N$, $|\lambda_x-\sigma(x)|\le h_N$. If $x\preccurlyeq z$ then $\lambda_x\le\sigma(z)+h_N$, so $\tau_\lambda\le\sigma+h_N$. Let $L_\sigma$ bound $|\nabla\sigma|$ and $s=N^{-1/4}$; almost surely, for $N$ large, every square of side $s$ in $Q$ contains a point of $X_N$, since $\rho\ge\rho_{\min}$; then for $z\in(s,1)^2$ some $x\in z-[0,s]^2$ gives $\tau_\lambda(z)\ge\sigma(x)-h_N\ge\sigma(z)-2L_\sigma s-h_N$, and the remaining band has area at most $2s$. So $\|\tau_\lambda-\sigma\|_1\le2L_\sigma s+2h_N+2s\to0$ uniformly on $\mathcal K_N$, and almost surely
\[
\liminf_NF_N\{\|\tau_\lambda-\sigma\|_1<\gamma\}\ \ge\ c_\square+\tfrac12\mathcal J_\rho[\sigma]\qquad(\sigma\in\cS_2^0,\ \gamma>0).
\]
\emph{A countable family.} Let $\mathcal P$ be the countable set of functions $\pi=(1-2\varepsilon)p+\varepsilon(u+v)$ with $\varepsilon\in(0,\frac14)$ rational and $p$ a polynomial with rational coefficients such that $0\le p\le1$ and $p_u,p_v\ge0$ on $[0,1]^2$. Then $\mathcal P\subset\cS_2^0$, and the event on which the display holds for all $\pi\in\mathcal P$ and all rational $\gamma$ has probability one. Given $\sigma\in\cA$ with $\mathcal J_\rho[\sigma]>-\infty$ and $\varepsilon'>0$, the approximation of the first item of the proof of Theorems~\ref{thm:Bprime} and~\ref{thm:conc2} gives $\sigma_1\in\cS_2^0$ with $\|\sigma_1-\sigma\|_1<\gamma/3$, $\mathcal J_\rho[\sigma_1]\ge\mathcal J_\rho[\sigma]-\varepsilon'$ and $\partial_u\sigma_1,\partial_v\sigma_1\ge\varepsilon_1>0$. By the Weierstrass theorem in $C^1([0,1]^2)$, there are polynomials $p$ with rational coefficients, $C^1$-close to $(\sigma_1-\varepsilon_2(u+v))/(1-2\varepsilon_2)$ for a small rational $\varepsilon_2$, hence with $0\le p\le1$ and $p_u,p_v\ge0$ after an affine rescaling of their values; the corresponding $\pi\in\mathcal P$ is $L^1$-close to $\sigma_1$ with gradients uniformly close to those of $\sigma_1$, in a range bounded away from $0$ and $\infty$, so $\mathcal J_\rho[\pi]\to\mathcal J_\rho[\sigma_1]$ by dominated convergence. Hence $\mathcal P$ contains some $\pi$ with $\|\pi-\sigma\|_1<\gamma$ and $\mathcal J_\rho[\pi]\ge\mathcal J_\rho[\sigma]-2\varepsilon'$. Given $G$ open and $\sigma\in G$ with $\mathcal J_\rho[\sigma]>-\infty$ (if $\mathcal J_\rho\equiv-\infty$ on $G$ there is nothing to prove), choose a rational $\gamma$ with $B(\sigma,2\gamma)\subset G$ and such a $\pi$; then $B(\pi,\gamma)\subset G$ and $\liminf\frac1N\ln\P[\tau_\lambda\in G\,|\,X_N]\ge-I_\rho(\sigma)-\varepsilon'$.

\emph{Rate function.} The rate $I_\rho$ is lower semicontinuous on the compact $\cA$, hence good, and vanishes only at the unique maximizer $\tau_\rho$ of Theorem~\ref{thm:conc2}.
\end{proof}

\begin{remark}
For the uniform density this is the analogue for linear extensions of the variational principle of Cohn--Kenyon--Propp~\cite{CKP01}, whose lower bound scheme (approximation by regular profiles and explicit configurations) we follow, as does Sj\"ostrand~\cite[Lemma~10.1]{Sjo22}. The theorem concerns the profile $\tau_\lambda$ of the labels; the rank profile satisfies a different principle (Theorem~\ref{thm:LDP-ranks}), since the empirical quantile function of the labels has a large deviation cost of its own. For a profile $\sigma$,
\[
\lim_{\gamma\downarrow0}\liminf_N\tfrac1N\ln\P\bigl(B(\sigma,\gamma)\,|\,X_N\bigr)=\lim_{\gamma\downarrow0}\limsup_N\tfrac1N\ln\P\bigl(B(\sigma,\gamma)\,|\,X_N\bigr)=-I_\rho(\sigma)
\]
(for a ball of fixed radius the exponent is the infimum of $I_\rho$ over the ball; the infima over the open and the closed ball agree, since $I_\rho$ is convex and $\{I_\rho<\infty\}$, which contains the profiles $(1-2\varepsilon)\tau+\varepsilon(u+v)$, is dense): an atypical birth profile has a probability given, to first exponential order, by its entropy deficit.
\end{remark}

\subsection{Labels, ranks and fronts}\label{sec:devranks}
\begin{lemma}[Labels and ranks]\label{lem:labels-ranks}
Given $X_N$, the sorted labels $(U_{(k)})_k$ have the law of the order statistics of $N$ i.i.d.\ uniform variables and are independent of the linear extension $L$; $\lambda_x=U_{(\mathrm{rank}_L(x))}$. With $\beta_N(0)=0$, $\beta_N(k/N)=U_{(k)}$: for every $z$, $\tau_\lambda(z)=\beta_N(\tau_L(z))$ and $\tau_L(z)=F_{\pi_N}(\tau_\lambda(z))$; for $x\in X_N$, $\tau_L(x)=\mathrm{rank}_L(x)/N$ and $\tau_\lambda(x)=\lambda_x$; and $\pi_N=(\tau_\lambda)_\#\mu_N$.
\end{lemma}
\begin{proof}
Up to a null set, $\cO(X_N)$ is the disjoint union of the simplices $\{\lambda_{L^{-1}(1)}<\dots<\lambda_{L^{-1}(N)}\}$ over the linear extensions $L$, all of volume $1/N!$. Hence, given $X_N$, the values of $\lambda$ are almost surely distinct and in $(0,1)$, the order $L$ obtained by sorting them is a uniform linear extension, and given $L$ the sorted values are uniform on $\{0<U_{(1)}<\dots<U_{(N)}<1\}$; this is the first assertion, and $\lambda_x=U_{(\mathrm{rank}_L(x))}$ by definition. For $x\in X_N$, both $\mathrm{rank}_L$ and $\lambda$ are non-decreasing along $\preccurlyeq$, so the maxima defining $\tau_L(x)$ and $\tau_\lambda(x)$ are attained at $x$, which gives $\tau_L(x)=\mathrm{rank}_L(x)/N$ and $\tau_\lambda(x)=\lambda_x$. Since $\beta_N$ is non-decreasing, $\max_{x\preccurlyeq z}\beta_N(\mathrm{rank}_L(x)/N)=\beta_N(\max_{x\preccurlyeq z}\mathrm{rank}_L(x)/N)$, that is, $\tau_\lambda(z)=\beta_N(\tau_L(z))$; if no point of $X_N$ precedes $z$, both sides vanish. Since the values are distinct, $F_{\pi_N}(\lambda_x)=\mathrm{rank}_L(x)/N$; $F_{\pi_N}$ is non-decreasing and $F_{\pi_N}(0)=0$ almost surely, so $\tau_L(z)=F_{\pi_N}(\tau_\lambda(z))$. Finally $(\tau_\lambda)_\#\mu_N=N^{-1}\sum_x\delta_{\lambda_x}=\pi_N$.
\end{proof}
In a discrete setting, a decomposition of this kind into ranks and values is used by Pittel and Romik~\cite[\S6 of the arXiv version]{PR07}.

\begin{lemma}[Glivenko--Cantelli for past sets]\label{lem:GC}
In each setting there are measurable $\Delta_N\ge0$ with $\Delta_N\to0$ almost surely such that $|\mu_N(A)-\mu(A)|\le\Delta_N$ for every Lebesgue measurable past set $A\subset\cR$; likewise for future sets.
\end{lemma}
\begin{proof}
\emph{Idea.} A past set is squeezed between two finite unions of cells whose difference has small measure, and the strong law applies to the finitely many unions.

\emph{(Square).} Take the grid of $m\times m$ cells $C_{ij}=([\frac{i-1}m,\frac im)\times[\frac{j-1}m,\frac jm))\cap(0,1)^2$. Let $A$ be a past set. If $C_{ij}$ meets $A$ at a point $p$, every cell $C_{i'j'}$ with $i'<i$ and $j'<j$ is contained in $A$, since its points lie below $p$ in each coordinate. Call a cell \emph{mixed} if it meets $A$ without being contained in it. On each diagonal $\{C_{i+k,j+k}\}_k$ there is at most one mixed cell: if $C_{ij}$ is mixed and $C_{i+k,j+k}$, $k\ge1$, met $A$, then $C_{ij}\subset A$. There are $2m-1$ diagonals, so the union $M_A$ of the mixed cells has $|M_A|\le(2m-1)/m^2<2/m$.

\emph{(Convex), (Slab).} Fix $\varepsilon>0$. Since $\cR^\circ$ is open with null boundary, there are finitely many disjoint open coordinate boxes $B_1,\dots,B_p\subset\cR^\circ$ (of spatial side $<L/2$ in (Slab), so that each lies in a chart) with $|\cR\setminus\bigcup B_i|\le\varepsilon$. In the convex set $B_i$, if $z,w\in B_i$ and $w-z\in K_0$ ($K_0$ the cone of Minkowski space, $c'=1$, in (Convex)), the segment $[z,w]$ is causal and contained in $\cR$, so $z\preccurlyeq w$. For $a>0$ cut $B_i$, up to boundary cells whose union has measure $O(a)$ and is added to the exceptional set, into columns of cells $C=[t_0,t_0+a)\times Q_b$, $Q_b$ a spatial cube of side $b=c'a/\sqrt{D-1}$. If $p\in C$ and $q$ lies in the cell two steps above in the same column, then $t_q-t_p\ge a$ and $|x_q-x_p|\le\sqrt{D-1}\,b=c'a$, so $p\preccurlyeq q$. For a past set $A$, let $C^\ast$ be the highest cell of a column that meets $A$: all cells at least two steps below it are contained in $A$, and the mixed cells of the column are among $C^\ast$ and the cell just below it. The union $M_A$ of the mixed cells therefore has measure at most $2a\sum_i|\pi_xB_i|$. Let $C_\varepsilon a$ bound the sum of this quantity and of the measure of the boundary cells; $C_\varepsilon$ depends only on the boxes chosen for $\varepsilon$.

\emph{Conclusion.} Let $E$ be the exceptional set (of measure at most $\varepsilon$ plus that of the boundary cells; empty in (Square)) and $\mathfrak C$ the finite family of unions of cells and of $E$. For a past set $A$ put $A^-=$ the union of the cells contained in $A$ and $A^+=A^-\cup M_A\cup E$. Both are in $\mathfrak C$, $A^-\subset A\subset A^+$, and $|A^+\setminus A^-|\le\eta(\varepsilon,a):=\varepsilon+C_\varepsilon a$. With $\delta_N=\max_{F\in\mathfrak C}|\mu_N(F)-\mu(F)|$, which tends to $0$ almost surely by the strong law since $\mathfrak C$ is finite, and $\omega_\mu(\eta)=\sup\{\mu(S):|S|\le\eta\}\le w_{\max}\eta$,
\[
\mu_N(A)\le\mu_N(A^+)\le\mu(A^+)+\delta_N\le\mu(A)+\omega_\mu(\eta)+\delta_N,
\]
and likewise $\mu_N(A)\ge\mu(A)-\omega_\mu(\eta)-\delta_N$. Take $\varepsilon_k=2^{-k}$, the boxes of $\varepsilon_k$, then $a_k>0$ with $C_{\varepsilon_k}a_k\le2^{-k}$ ($m_k=2^{k+1}$ in (Square)), so that $\eta_k=\eta(\varepsilon_k,a_k)\le2^{1-k}$, and put $\Delta_N=\inf_k[\delta^{(k)}_N+\omega_\mu(\eta_k)]$, a countable infimum, hence measurable. Almost surely $\delta^{(k)}_N\to0$ for every $k$ (by the strong law, or, if the $X_N$ are not the initial segments of one sequence, by Hoeffding's inequality and the Borel--Cantelli lemma on the finite family $\mathfrak C_k$), so $\limsup_N\Delta_N\le\omega_\mu(\eta_k)$ for every $k$ and $\Delta_N\to0$. Future sets are treated in the same way, or by complementation. Only the absolute continuity of $\mu$ is used.
\end{proof}

For the product order of $\R^d$ the Glivenko--Cantelli property of lower layers is known (Dudley~\cite[Theorem~8.3.2]{Dud99}; Wright~\cite{Wri81}); in particular Lemma~\ref{lem:GC} is known for the product order of the square, that is for (Square). The elementary proof above covers the causal orders of continuous metrics on boxes and avoids the measurability of an uncountable supremum.

\begin{theorem}[Label large deviations on slabs]\label{thm:LDP-labels-slab}
In the setting (Slab), almost surely, the conditional law of $\tau_\lambda$ given $X_N$ satisfies in $(\cM,L^1)$ a large deviation principle with speed $N$ and good rate function $I(\sigma)=\sup_\cM\cS_\rho-\cS_\rho[\sigma]$, which vanishes only at $\tau^*$.
\end{theorem}
\begin{proof}
\emph{Idea.} Closed sets follow from the local upper bound of Theorem~\ref{thm:Uloc} by compactness. For an open set and a smooth profile $\sigma$, the labelings that are non-decreasing inside thin slices of $\sigma$ form a polytope inside $\cO(X_N)$, of volume $e^{\Psi_N}$; its volume concentrates and is bounded below by Lemmas~\ref{lem:Psi} and~\ref{lem:depois}, and every such labeling has a profile $L^1$-close to $\sigma$.

Write $F_N(B)=N^{-1}[\ln\vol(B)+D^{-1}N\ln N]$ for a measurable $B\subset\cO(X_N)$, so that $N^{-1}\ln\P(\lambda\in B\mid X_N)=F_N(B)-F_N$. By Theorem~\ref{thm:BD}, almost surely $F_N\to c_D+\cS^*_\rho$, which is finite.

\emph{Closed sets.} The argument is that of the proof of Theorem~\ref{thm:Cprime}, with Theorem~\ref{thm:Uloc} in place of its square form. The set $\cM_D$ is compact (Lemma~\ref{lem:prof}(a)); fix a dense sequence $(\sigma_j)$. For each $j$, rational $r>0$ and integer $K$, cover the compact ball $\bar B(\sigma_j,r)$ by finitely many balls $\{\|\tau_\lambda-\sigma\|_1<\gamma(\sigma,K)\}$ of Theorem~\ref{thm:Uloc} centered in $\bar B(\sigma_j,r)$, chosen once and for all. On an event of probability one common to the countable family $(j,r,K)$,
\[
\limsup_NF_N(B(\sigma_j,r))\le\max\Bigl(\sup_{\bar B(\sigma_j,r)}(c_D+\cS_\rho),-K\Bigr)+\frac1K .
\]
For $F$ closed, hence compact, and $K,\eta>0$, the upper semicontinuity of $\cS_\rho$ (Lemma~\ref{lem:prof}(d)) gives each $\sigma\in F$ a radius $r_\sigma$ with $\sup_{\bar B(\sigma,3r_\sigma)}\cS_\rho\le\max(\cS_\rho[\sigma],-K)+\eta$. Choose $j$ with $\|\sigma_j-\sigma\|_1<r_\sigma$ and a rational $r\in(r_\sigma,2r_\sigma)$, so that $\sigma\in B(\sigma_j,r)\subset\bar B(\sigma,3r_\sigma)$. Finitely many of these balls cover $F$, whence $\limsup_NN^{-1}\ln\P(\tau_\lambda\in F\mid X_N)\le\max(-\inf_FI,-K+|c_D|+|\cS^*_\rho|)+\eta+1/K$; let $K\to\infty$ and $\eta\to0$.

\emph{Open sets.} Let $\sigma\in\cS_D^0$, $h=h_N$ and $S_k$ the slices of Lemma~\ref{lem:Psi}; $h_N$ is kept to the end.

(i) \emph{Labelings.} Let $\mathcal K_N$ be the set of $\lambda\in[0,1]^{X_N}$ with $\lambda_x\in[kh,(k+1)h]$ for $x\in S_k$ and $\lambda$ non-decreasing on each $X_N\cap S_k$. As in the proof of Theorem~\ref{thm:Cprime}, $\mathcal K_N\subset\cO(X_N)$ and $\vol\mathcal K_N=e^{\Psi_N(X_N)}$.

(ii) \emph{Lower bound.} By Lemmas~\ref{lem:Psi} and~\ref{lem:depois}, $\liminf_N(N^{-1}\E\Psi_N(X_N)+D^{-1}\ln N)\ge c_D+\cS_\rho[\sigma]$.

(iii) \emph{Concentration.} Moving one point of $X_N$ changes $\Psi_N$ by at most $c_N\le3\ln N$, and McDiarmid's inequality with Borel--Cantelli gives $\Psi_N-\E\Psi_N=o(N)$ almost surely, as in the proof of Theorem~\ref{thm:Cprime}. So, almost surely,
\[
\liminf_N\tfrac1N\ln\P(\lambda\in\mathcal K_N\mid X_N)=\liminf_N\bigl[N^{-1}\Psi_N+D^{-1}\ln N-F_N\bigr]\ge-I(\sigma).
\]

(iv) \emph{Inclusion.} For $\lambda\in\mathcal K_N$ and $x\in X_N$, $|\lambda_x-\sigma(x)|\le h$. Upper bound: $\tau_\lambda(z)=\max_{x\preccurlyeq z}\lambda_x\le\max_{x\preccurlyeq z}\sigma(x)+h\le\sigma(z)+h$, and $\tau_\lambda(z)=0\le\sigma(z)+h$ if no point precedes $z$. Lower bound: let $s=s_N=N^{-1/(2D)}$. Almost surely, for $N$ large, every coordinate cube of side $s$ contained in $\cR$ contains a point of $X_N$: cover by a grid of cubes of side $s/2$, at most $Cs^{-D}$ of them, each empty with probability at most $\exp(-w_{\min}N(s/2)^D)=\exp(-w_{\min}\sqrt N/2^D)$, which is summable. Let $a=1+\sqrt D/c'$ and $C_0>a+\sqrt D/2$. For $z$ at coordinate distance at least $C_0s$ from $\partial\cR$, the cube $Q_z$ of side $s$ centered at $z-as\,e_t$ lies in $\bar B(z,(a+\sqrt D/2)s)\subset\cR^\circ$ (its farthest point from $z$ is at distance at most $as+\frac{\sqrt D}2s$), and for $y\in Q_z$, $t_z-t_y\ge(a-\frac12)s$ and $|x_z-x_y|\le\sqrt{D-1}\,s/2\le c'(t_z-t_y)$; so the segment $[y,z]$, which lies in the ball and hence in $\cR$, is directed in $K_0$, and $y\preccurlyeq z$. With $x\in X_N\cap Q_z$, $\tau_\lambda(z)\ge\lambda_x\ge\sigma(x)-h\ge\sigma(z)-\|\nabla\sigma\|_\infty(a+\sqrt D/2)s-h$. Points at time distance less than $C_0s$ from the lower boundary are not guaranteed such a cube in their past, which is why the layer $\{\operatorname{dist}(\cdot,\partial\cR)<C_0s\}$ is excluded; it has measure $O(s)$, since $\partial\cR$ consists of two $C^1$ graphs over the compact $\mathbb T$. Hence $\|\tau_\lambda-\sigma\|_{L^1}\le|\cR|(h+C_\sigma s)+O(s)\to0$ uniformly on $\mathcal K_N$.

(v) \emph{A countable family.} Let $\bar V=[t_a,t_b]\times\mathbb T$ with $t_a<\min F_0$ and $t_b>\max F_1$, and $\mathcal D$ the countable family of finite sums of products of a polynomial in $t$ with rational coefficients and a trigonometric polynomial in $x$ with rational coefficients. The family $\mathcal D$ is dense in $C^1(\bar V)$: Fej\'er means in $x$ commute with $\partial_t$ and $\partial_x$ and converge uniformly, which gives an approximation in $C^1(\bar V)$ by finitely many trigonometric polynomials in $x$ with $C^1$ coefficients in $t$, and each coefficient, in real form, is approximated in $C^1([t_a,t_b])$ by a polynomial with rational coefficients (Weierstrass for the derivative, then integration). Let $\mathcal P=\{p\in\mathcal D:0\le p\le1\text{ on }\cR,\ \nabla p\text{ future timelike on }\bar\cR\}$; its elements are smooth on $\bar V$, hence in $\cS_D^0$. On an event of probability one, (iii) and (iv) hold for every $\pi\in\mathcal P$ and the cubes are filled. Let $G$ be open, $\sigma\in G$ with $I(\sigma)<\infty$, $\gamma>0$ with $B(\sigma,2\gamma)\subset G$, and $\varepsilon'>0$. By Lemma~\ref{lem:Ap} there is $\sigma_1\in\cS_D^0$ with $\|\sigma_1-\sigma\|_1<\gamma/2$ and $\cS_\rho[\sigma_1]\ge\cS_\rho[\sigma]-\varepsilon'$. For $\varepsilon\in(0,\frac14)$, $\sigma_2=(1-2\varepsilon)\sigma_1+\varepsilon\in\cS_D^0$ takes values in $[\varepsilon,1-\varepsilon]$ on $\cR$, and $\cS_\rho[\sigma_2]=\cS_\rho[\sigma_1]+\ln(1-2\varepsilon)$ by the homogeneity $\cS_\rho[c\tau]=\cS_\rho[\tau]+\ln c$. The gradient of $\sigma_2$ lies in a compact subset of the open cone on $\bar\cR$; $\sigma_2$ is $C^2$ on a neighborhood $W$ of $\bar\cR$, and we fix $\chi\in C^\infty(\bar V)$ supported in $W$ and equal to $1$ near $\bar\cR$, so that $\chi\sigma_2\in C^2(\bar V)$ and $\chi\sigma_2=\sigma_2$ near $\bar\cR$. For $p\in\mathcal D$ close enough to $\chi\sigma_2$ in $C^1(\bar V)$, $p$ takes values in $[0,1]$ on $\cR$ and has a timelike gradient on $\bar\cR$, an open condition with a uniform margin on the compact set, so $p\in\mathcal P$; and $\cS_\rho[p]\to\cS_\rho[\sigma_2]$, since $\ln q_g(\nabla p)$ converges uniformly, $q$ being bounded below. For $\varepsilon$ and $\|p-\sigma_2\|_{C^1}$ small, $\|p-\sigma\|_1<\gamma$, so $B(p,\gamma)\subset G$, and (iii)--(iv) applied to $p$ give $\liminf_NN^{-1}\ln\P(\tau_\lambda\in G\mid X_N)\ge-I(p)\ge-I(\sigma)-\varepsilon'-|\ln(1-2\varepsilon)|-o(1)$. This is the bound for open sets.

\emph{Rate function.} The rate $I$ is lower semicontinuous (Lemma~\ref{lem:prof}(d)) on the compact $\cM_D$, hence good, and it vanishes exactly at the maximizers, that is, at $\tau^*$ (Theorems~\ref{thm:AD} and~\ref{thm:UD}).

\emph{Measurability and continuous metrics.} For a continuous $g$, the causal graph $\{(z,z'):z\preccurlyeq_gz'\}$ is closed in $\bar\cR^2$: let $z_n\preccurlyeq_gz'_n$ with $z_n\to z$, $z'_n\to z'$; if $z_n=z'_n$ for infinitely many $n$, then $z=z'$; otherwise, along a subsequence, there are future causal curves of $g$ from $z_n$ to $z'_n$, which, parametrized by $t$, have uniformly $c_g$-Lipschitz spatial components; extended by constants they have a uniformly convergent subsequence, whose limit is a future causal curve of $g$ by Facts~1 and~2 in the proof of Lemma~\ref{lem:Ap} (Fact~2 with $\kappa_j=1/j$, since every causal curve of $g$ is causal for $g_j$), contained in $\cR$ and joining $z$ to $z'$; if the limit times coincide, the spatial displacement tends to $0$ and $z=z'$. Hence the comparisons between random points are Borel, the volumes of the polytopes and of their slices are measurable functions of the configuration, and the profiles $\tau_\lambda,\tau_L$ and their $L^1$ distances are jointly measurable, which is what the expectations, McDiarmid's inequality and the almost sure events above require. No other property of the causal structure is used: in particular neither push-up nor the openness of chronological sets, which can fail for continuous metrics~\cite{CG12,GKSS20}. Every input from Sections~\ref{sec:conc} and~\ref{sec:max} (Theorems~\ref{thm:BD}, \ref{thm:AD}, \ref{thm:UD}, \ref{thm:Uloc}, Lemmas~\ref{lem:prof}, \ref{lem:Ap} and the proof of Theorem~\ref{thm:LD}) holds for every continuous $g$ under $(H_g)$.
\end{proof}

\begin{theorem}[Rank large deviations]\label{thm:LDP-ranks}
In each of the settings (Square), (Convex), (Slab), almost surely, the conditional law of $\tau_L$ given $X_N$ satisfies in $(\cM,L^1)$ a large deviation principle with speed $N$ and good rate function
\[I_{\mathrm{rank}}(U)=I(U)\ \text{if }U_\#\mu=\mathrm{Leb}_{[0,1]},\qquad I_{\mathrm{rank}}(U)=+\infty\ \text{otherwise}.\]
The rate $I_{\mathrm{rank}}$ vanishes only at $\tau^*$; moreover $I_{\mathrm{rank}}\ge I$ and $I_{\mathrm{rank}}\ne I$ (e.g.\ $I(\tau^*/2)=\ln2<\infty=I_{\mathrm{rank}}(\tau^*/2)$).
\end{theorem}
\begin{proof}
We use the Kolmogorov distance and the Wasserstein distance on $[0,1]$,
\begin{gather*}
d_K(\alpha,\beta)=\sup_s\max(|\alpha[0,s]-\beta[0,s]|,|\alpha[0,s)-\beta[0,s)|),\\
W_1(\alpha,\beta)=\int_0^1|F_\alpha-F_\beta|\le d_K(\alpha,\beta).
\end{gather*} We work on the event $\mathcal E_0$ of probability one on which the label large deviation principle holds for all closed and open sets (Theorem~\ref{thm:Cprime} in (Square), Theorem~\ref{thm:N}(c) in (Convex), Theorem~\ref{thm:LDP-labels-slab} in (Slab)) and $\Delta_N\to0$ (Lemma~\ref{lem:GC}); everything below is conditional on $X_N$, for a fixed $\omega\in\mathcal E_0$.

\emph{Step 0: the value distribution of the rank profile is almost uniform, deterministically.} For $s\in[0,1]$, $\{\tau_L\le s\}$ and $\{\tau_L<s\}$ are past sets, and by Lemma~\ref{lem:labels-ranks} $\mu_N\{\tau_L\le s\}=\lfloor Ns\rfloor/N$ and $\mu_N\{\tau_L<s\}=(\lceil Ns\rceil-1)^+/N$. Hence $d_K((\tau_L)_\#\mu,\mathrm{Leb})\le\Delta_N+1/N=:\Delta'_N$, and the same bound holds for $W_1$.

\emph{The class $\mathcal U$ is closed.} For $U,V\in\cM$, $W_1(U_\#\mu,V_\#\mu)\le\int|U-V|\,d\mu\le w_{\max}\|U-V\|_1$, so $\mathcal U_\eta=\{U\in\cM:W_1(U_\#\mu,\mathrm{Leb})\le\eta\}$ is closed, and so is $\mathcal U=\bigcap_{\eta>0}\mathcal U_\eta$.

\emph{Upper bound.} Let $F$ be closed, $\varepsilon,\eta>0$ and $E_\varepsilon=\{\max_k|U_{(k)}-k/N|\le\varepsilon\}$. Since $|U_{(k)}-k/N|=|U_{(k)}-F_{\pi_N}(U_{(k)})|\le\sup_s|F_{\pi_N}(s)-s|$, the Dvoretzky--Kiefer--Wolfowitz inequality with Massart's constant~\cite{Mas90} gives $\P(E_\varepsilon)\ge1-2e^{-2N\varepsilon^2}\to1$. On $E_\varepsilon$, $\tau_\lambda=\beta_N\circ\tau_L$ (Lemma~\ref{lem:labels-ranks}) gives $\|\tau_\lambda-\tau_L\|_\infty\le\varepsilon$, so $\|\tau_\lambda-\tau_L\|_1\le\varepsilon|\cR|$. For $N$ large, $\Delta'_N\le\eta$, so $\tau_L\in\mathcal U_\eta$ always, and by the independence of $L$ and $(U_{(k)})$,
\begin{gather*}
\P(\tau_L\in F)\,\P(E_\varepsilon)=\P(\tau_L\in F\cap\mathcal U_\eta,\ E_\varepsilon)\le\P(\tau_\lambda\in K_{\varepsilon,\eta}),\\
K_{\varepsilon,\eta}=\{V:\operatorname{dist}(V,F\cap\mathcal U_\eta)\le\varepsilon|\cR|\},
\end{gather*}
a closed set. The label principle gives $\limsup_N\frac1N\ln\P(\tau_L\in F)\le-\inf_{K_{\varepsilon,\eta}}I$. We claim that $\inf_{K_{\varepsilon,\eta}}I\to\inf_{F\cap\mathcal U}I$ as $(\varepsilon,\eta)\to0$. Otherwise there are $a<\inf_{F\cap\mathcal U}I$, $\varepsilon_k,\eta_k\to0$ and $V_k\in K_{\varepsilon_k,\eta_k}$ with $I(V_k)\le a$. Since $\{I\le a\}$ is compact, a subsequence converges to some $V$ with $I(V)\le a$. There are $W_k\in F\cap\mathcal U_{\eta_k}$ with $\|W_k-V_k\|_1\le\varepsilon_k|\cR|+1/k$, so $W_k\to V$, $V\in F$, and $W_1(V_\#\mu,\mathrm{Leb})\le\eta_k+w_{\max}\|W_k-V\|_1\to0$, so $V\in\mathcal U$: a contradiction. Finally $\inf_{F\cap\mathcal U}I=\inf_FI_{\mathrm{rank}}$.

\emph{Lower bound.} Let $G$ be open, $U\in G$ with $I_{\mathrm{rank}}(U)<\infty$, hence $U\in\mathcal U$, and $\gamma>0$ with $B(U,\gamma)\subset G$. Let $\delta>0$ and suppose $\|\tau_\lambda-U\|_1<\delta$. For $s\in[0,1]$ and $r>0$,
\[
\{U\le s-r\}\setminus\{|\tau_\lambda-U|\ge r\}\ \subset\ \{\tau_\lambda\le s\}\ \subset\ \{U\le s+r\}\cup\{|\tau_\lambda-U|\ge r\},
\]
where $\mu\{U\le s\pm r\}$ is $s\pm r$ truncated to $[0,1]$ since $U\in\mathcal U$, and $\mu\{|\tau_\lambda-U|\ge r\}\le w_{\max}\delta/r$ by Markov's inequality; so $|\mu\{\tau_\lambda\le s\}-s|\le r+w_{\max}\delta/r$. Since $\{\tau_\lambda\le s\}$ is a past set and $F_{\pi_N}(s)=\mu_N\{\tau_\lambda\le s\}$ (Lemma~\ref{lem:labels-ranks}), the choice $r=\sqrt{w_{\max}\delta}$ gives $\sup_s|F_{\pi_N}(s)-s|\le\Delta_N+2\sqrt{w_{\max}\delta}$. By $\tau_L=F_{\pi_N}(\tau_\lambda)$, $\|\tau_L-\tau_\lambda\|_\infty\le\sup_s|F_{\pi_N}(s)-s|$, so
\[
\|\tau_L-U\|_1\le\delta+|\cR|\bigl(\Delta_N+2\sqrt{w_{\max}\delta}\bigr)<\gamma
\]
for $\delta$ small, depending on $\gamma$ only, and $N$ large. Thus $\{\tau_\lambda\in B(U,\delta)\}\subset\{\tau_L\in G\}$, an inclusion of events for the coupling of Lemma~\ref{lem:labels-ranks}, and $\liminf_N\frac1N\ln\P(\tau_L\in G)\ge-\inf_{B(U,\delta)}I\ge-I(U)=-I_{\mathrm{rank}}(U)$.

\emph{Rate function.} The sublevel set $\{I_{\mathrm{rank}}\le a\}=\{I\le a\}\cap\mathcal U$ is compact. Moreover $I_{\mathrm{rank}}(\tau^*)=I(\tau^*)=0$, since $\tau^*\in\mathcal U$ by Theorem~\ref{thm:rate-split}(a), whose proof uses only the label principle, Lemma~\ref{lem:GC} and Sanov's theorem, and neither the present theorem nor Lemma~\ref{lem:VF}; and $I_{\mathrm{rank}}>0$ elsewhere since $I>0$ away from $\tau^*$. For the example, $\cS_\rho[c\tau]=\cS_\rho[\tau]+\ln c$, so $I(\tau^*/2)=\ln2$, while $(\tau^*/2)_\#\mu$ is uniform on $[0,\frac12]$, so $I_{\mathrm{rank}}(\tau^*/2)=\infty$.
\end{proof}

The value $I(\tau^*/2)=\ln2$ is the cost of the event that all labels are at most $\frac12$, of probability $2^{-N}$; $I_{\mathrm{rank}}(\tau^*/2)=\infty$ expresses that the rank profile always has an almost uniform value distribution (Step~0).

\begin{remark}[No exponential equivalence]\label{rem:noexpeq}
The profiles $\tau_\lambda$ and $\tau_L$ are not exponentially equivalent: almost surely, for every $\varepsilon\in(0,1/(4w_{\max}))$ and $N$ large, $\P(\|\tau_\lambda-\tau_L\|_1>\varepsilon\mid X_N)\ge4^{-N}$. Both bounds of Theorem~\ref{thm:LDP-ranks} therefore go through deterministic inclusions of events.
\end{remark}
\begin{proof}
Let $A_N=\{U_{(N)}\le\frac14\}$, an event on the order statistics alone, of probability $4^{-N}$. On $A_N$, $\tau_\lambda\le\frac14$ everywhere. By Step~0 of the proof of Theorem~\ref{thm:LDP-ranks}, $W_1((\tau_L)_\#\mu,\mathrm{Leb})\le\Delta'_N$, and the mean is $1$-Lipschitz for $W_1$, so $\int\tau_L\,d\mu\ge\frac12-\Delta'_N$ for every linear extension $L$. Hence, on $A_N$, $\int|\tau_L-\tau_\lambda|\,d\mu\ge\frac14-\Delta'_N$, so $\|\tau_\lambda-\tau_L\|_1\ge w_{\max}^{-1}(\frac14-\Delta'_N)$. Almost surely, for $\varepsilon<1/(4w_{\max})$ and $N$ large, $\P(\|\tau_\lambda-\tau_L\|_1>\varepsilon\mid X_N)\ge\P(A_N)=4^{-N}$.
\end{proof}

Non-equivalence alone does not show that the two rates differ; the example $\tau^*/2$ of Theorem~\ref{thm:LDP-ranks} does.

\begin{lemma}[Fronts]\label{lem:fronts}
For a past set $P\subset\cR$ let $G_P$ be its front function ($G_P(x)=F_0(x)+|\{t:(t,x)\in P\}|$ on slabs, $H(x)+|\{t:(t,x)\in P\}|$ on convex regions). Then:
(a) the vertical section of $P$ at $x$ is empty or an interval from the lower boundary to $G_P(x)$, and $G_P$ is Lipschitz ($1/c'$ on slabs, $c'$ the aperture of the constant cone $K_0=\{|v_x|\le c'v_t\}$ inside the cones of $g$; $1$ on convex regions and in (Square) after the change of coordinates $t=(u+v)/\sqrt2$, $x=(v-u)/\sqrt2$ of \S\ref{sec:settings});
(b) the front $G_P$ depends only on the class of $P$ modulo null sets;
(c) $\|G_P-G_{P'}\|_\infty\le C_{\cR,g}|P\,\triangle\,P'|^{1/D}$;
(d) for $U\in\mathcal U$, $V\in\cM$, $\kappa=\|U-V\|_{L^1}$ and $h\in[0,1]$, $|\{U\le h\}\triangle\{V\le h\}|\le(2r+w_{\max}\kappa/r)/w_{\min}$ for every $r>0$; hence $\sup_h\|G^V_h-G^U_h\|_\infty\le C_{\cR,g,w_{\min},w_{\max}}\,\kappa^{1/(2D)}$, where $G^V_h:=G_{\{V\le h\}}$.
The constants in (c), (d) depend on the causal geometry (in (Slab), on $c'$), not only on $w_{\min},w_{\max}$, and cannot be uniform in $g$.
\end{lemma}
\begin{proof}
In (Square) we use the coordinates $t=(u+v)/\sqrt2$, $x=(v-u)/\sqrt2$ of \S\ref{sec:settings}, in which the square is a causal diamond of $\R^{1,1}$ and the argument is that of (Convex); this rotation gives the null directions the slopes $\pm1$, so the Lipschitz constant is $1$ there as well.

\emph{(a) in (Slab).} Let $\ell=\max_i\max_{\mathbb T}|\nabla F_i|$; since no vector of $K_0$ is tangent to the spacelike compact hypersurfaces $\Sigma_i$, $\ell<1/c'$. The vertical line through $x$ is timelike and its part $\{F_0(x)\le t\le F_1(x)\}$ lies in $\cR$; if $(t,x)\in P$ and $F_0(x)\le t'<t$ then $(t',x)\preccurlyeq(t,x)$, so the section is an interval starting at $F_0(x)$, and $G_P(x)$ is its upper end. For the Lipschitz bound let $x,x'\in\mathbb T$ be at distance $d<d_0$, in one chart, $(t,x)\in P$ and $t'=t-d/c'$. If $t'\ge F_0(x')$, the segment from $(t',x')$ to $(t,x)$ has slope $|dx|/dt=c'$, so it is directed in $K_0$. Along it, with parameter $\varsigma\in[0,d]$ the distance traveled in $x$ from $x'$, $t-F_0\ge t'-F_0(x')+(1/c'-\ell)\varsigma\ge0$ and $F_1-t\ge F_1(x)-\ell(d-\varsigma)-t+(d-\varsigma)/c'\ge F_1(x)-t\ge0$. So the segment lies in $\cR$, $(t',x')\preccurlyeq(t,x)$ and $(t',x')\in P$. If $G_P(x)-d/c'>F_0(x')$, applying this to the $t<G_P(x)$ with $t-d/c'>F_0(x')$ and letting $t\uparrow G_P(x)$ gives $G_P(x')\ge G_P(x)-d/c'$; otherwise $G_P(x')\ge F_0(x')\ge G_P(x)-d/c'$, the convention for empty sections included. By symmetry $|G_P(x)-G_P(x')|\le d/c'$, and the local bound gives the global one along the geodesics of $\mathbb T$.

\emph{(a) in (Convex).} Timelike lines meet $\cR=\{H<t<G\}$ in intervals (Lemma~\ref{lem:L0}). If $(t,x)\in P$ and $t'=t-|x-x'|>H(x')$, then $t'<G(x)-|x-x'|\le G(x')$ since $G$ is $1$-Lipschitz, so $(t',x')\in\cR$ and $(t',x')\preccurlyeq(t,x)$. Letting $t\uparrow G_P(x)$ gives $G_P(x')\ge G_P(x)-|x-x'|$, or else $G_P(x')\ge H(x')\ge G_P(x)-|x-x'|$; by symmetry $G_P$ is $1$-Lipschitz on $\Omega=\pi_x(\cR)$.

\emph{(b).} If $|P\triangle P'|=0$, the sections have the same length for almost every $x$ by Fubini, so $G_P=G_{P'}$ almost everywhere, hence everywhere by continuity.

\emph{(c).} Let $\Delta=G_P-G_{P'}$ and $|\Delta(x_0)|=d$. By Fubini $|\Delta(x)|$ is at most the length of the section of $P\triangle P'$ at $x$, so $\int|\Delta|\le|P\triangle P'|$. In (Slab), $\Delta$ is $(2/c')$-Lipschitz, so $|\Delta|\ge d/2$ on the ball of radius $\min(dc'/4,d_0)$ around $x_0$; since $d\le\max(F_1-F_0)$, $\int|\Delta|\ge c\,d^D$. In (Convex), both functions lie in $[H,G]$, so $(G-H)(x_0)\ge d$; for $|x-x_0|<d/4$, $(G-H)(x)\ge d-2|x-x_0|>d/2>0$, so $x\in\Omega$ and $|\Delta(x)|\ge d/2$, whence $\int|\Delta|\ge\frac d2\,\omega_{D-1}(d/4)^{D-1}$. In both cases $d\le C|P\triangle P'|^{1/D}$, with a constant that depends on $c'$ in (Slab).

\emph{(d).} Take $U$ and $V$ in everywhere non-decreasing representatives, so that $\{U\le h\}$ and $\{V\le h\}$ are past sets; another choice changes them by null sets only. If $V(z)\le h<U(z)$, then either $U(z)<h+r$ or $U(z)-V(z)\ge r$, and similarly in the other direction. So $\{U\le h\}\triangle\{V\le h\}\subset\{|U-h|<r\}\cup\{|U-V|\ge r\}$, of $\mu$-measure at most $2r+w_{\max}\kappa/r$ since $U_\#\mu=\mathrm{Leb}$ and by Markov's inequality, hence of Lebesgue measure at most $(2r+w_{\max}\kappa/r)/w_{\min}$. For $\kappa>0$, $r=\sqrt{w_{\max}\kappa}$ and (c) give $\sup_h\|G^V_h-G^U_h\|_\infty\le C_{\cR,g,w_{\min},w_{\max}}\kappa^{1/(2D)}$; for $\kappa=0$, (b) gives equal fronts. The sets $\{U\le h\}$ for two non-decreasing representatives of $U$ differ by a null set, so $\mathfrak G(U)$ is well defined on $\mathcal U$ by (b).
\end{proof}

For $g_c=c\,dt^2-c^{-1}dx^2$ on $[0,1]\times(\R/4\mathbb Z)$ with $w=\frac14$, the fronts $G_0=\frac14$ and $G_1=\frac14+(b-\operatorname{dist}(x,0)/c)_+$, $0<b<\min(\frac12,2/c)$, bound past sets whose symmetric difference has area $cb^2$ while $\|G_1-G_0\|_\infty=b$; so the constant of (c) is at least $c^{-1/2}$, although the region and the bounds of $w$ are fixed. For (d), with $D=2$, $U=t$ (which lies in $\mathcal U$) and $V=(t-B(x))_+$, $B=(b-\operatorname{dist}(x,0)/c)_+$, $V$ is causal for $g_c$ since $|B'|\le1/c$, $\|U-V\|_{L^1}=\int(B-B^2/2)\,dx=cb^2-cb^3/3$, and at the level $h=\frac14$ the fronts are $\frac14$ and $\frac14+B$, at distance $b$; with $b=\frac14$ and $c\to0$, since $b\le C(cb^2)^{1/4}$ forces $C\ge b^{1/2}c^{-1/4}$ (the exponent of (d) being $1/(2D)=\frac14$), the constant of (d) is at least of order $c^{-1/4}$. This is why the constants of (c) and (d) cannot be uniform in $g$.

\begin{theorem}[Large deviations of front trajectories]\label{thm:LDP-fronts}
Let $\mathfrak F$ be the space of bounded families $\Gamma=(\Gamma_h)_{h\in[0,1]}$ of bounded functions on the spatial base, with $\|\Gamma\|=\sup_h\sup_x|\Gamma_h(x)|$, and $\mathfrak G(V)=(G^V_h)_h$. In each setting, almost surely, the conditional law of $\mathfrak G(\tau_L)$ given $X_N$ satisfies in $\mathfrak F$ a large deviation principle with speed $N$ and good rate function $I_{\mathrm{front}}(\Gamma)=I(U)$ if $\Gamma=\mathfrak G(U)$ with $U\in\mathcal U$ ($U$ is then unique), $I_{\mathrm{front}}(\Gamma)=+\infty$ otherwise. The rate $I_{\mathrm{front}}$ vanishes only at $\mathfrak G(\tau^*)$.
\end{theorem}
\begin{proof}
\emph{$\mathfrak G$ is injective on $\mathcal U$.} For rational $h$, $\mathfrak G(U)$ determines the region below the graph of $G^U_h$, which is $\{U\le h\}$ up to a null set, since the section of $\{U\le h\}$ is the interval of length $G^U_h-F_0$ (resp.\ $G^U_h-H$). So $U=\inf\{h\in\mathbb Q:z\in\{U\le h\}\}$ almost everywhere is determined.

\emph{Measurability.} The events $\{\mathfrak G(\tau_L)\in B\}$ are finite unions of events $\{L=\ell\}$, hence measurable for every subset $B$ of $\mathfrak F$, conditionally on $X_N$; this is all a conditional principle uses, and joint measurability in $(X_N,L)$ is not claimed.

\emph{Closed sets.} Let $F\subset\mathfrak F$ be closed, $\mathcal A_F=\{V\text{ non-decreasing}:\mathfrak G(V)\in F\}$ and $\bar{\mathcal A}_F$ its closure in $(\cM,L^1)$. Then $\P(\mathfrak G(\tau_L)\in F)\le\P(\tau_L\in\bar{\mathcal A}_F)$, and Theorem~\ref{thm:LDP-ranks} gives $\limsup\le-\inf_{\bar{\mathcal A}_F}I_{\mathrm{rank}}=-\inf_{\bar{\mathcal A}_F\cap\mathcal U}I$. If $U\in\bar{\mathcal A}_F\cap\mathcal U$, there are $V_n\in\mathcal A_F$ with $\|V_n-U\|_1\to0$, so $\mathfrak G(V_n)\to\mathfrak G(U)$ in $\mathfrak F$ by Lemma~\ref{lem:fronts}(d), and $\mathfrak G(U)\in F$. Hence $\inf_{\bar{\mathcal A}_F\cap\mathcal U}I\ge\inf\{I(U):U\in\mathcal U,\ \mathfrak G(U)\in F\}=\inf_FI_{\mathrm{front}}$.

\emph{Open sets.} Let $G$ be open, $\Gamma=\mathfrak G(U)\in G$ with $U\in\mathcal U$ and $I(U)<\infty$, $r>0$ such that the ball of radius $r$ around $\Gamma$ lies in $G$, and $\delta$ with $C\delta^{1/(2D)}<r$, $C$ the constant of Lemma~\ref{lem:fronts}(d). Then $\{\|\tau_L-U\|_1<\delta\}\subset\{\mathfrak G(\tau_L)\in G\}$, and Theorem~\ref{thm:LDP-ranks} gives $\liminf\ge-I(U)=-I_{\mathrm{front}}(\Gamma)$.

\emph{Rate function.} The sublevel set $\{I_{\mathrm{front}}\le a\}=\mathfrak G(\{I_{\mathrm{rank}}\le a\})$ is the image of a compact subset of $\mathcal U$ under $\mathfrak G|_{\mathcal U}$, which is continuous by Lemma~\ref{lem:fronts}(d) with $V\in\mathcal U$; so it is compact. Finally, $I_{\mathrm{front}}(\Gamma)=0$ if and only if $\Gamma=\mathfrak G(\tau^*)$.
\end{proof}

Nothing is claimed here for the smoothed leaves of Al-Jiddah: the continuity of their definition at atypical trajectories is not checked.

\begin{theorem}[The label rate splits]\label{thm:rate-split}
In each setting, for every $V\in\cM$, with $\nu:=V_\#\mu$:
(a) $I(V)\ge\mathrm{KL}(\nu)$; in particular $I(V)<\infty$ implies $\nu\ll\mathrm{Leb}$;
(b) if $I(V)<\infty$, then $U:=F_\nu\circ V\in\mathcal U$ and $I(V)=I_{\mathrm{rank}}(U)+\mathrm{KL}(\nu)$.
Consequently $\sup\cS_\rho-\cS_\rho[V]\ge\mathrm{KL}(V_\#\mu)\ge2\|V_\#\mu-\mathrm{Leb}\|_{\mathrm{TV}}^2$, and the maximizer satisfies $(\tau^*)_\#\mu=\mathrm{Leb}_{[0,1]}$ in all three settings.
\end{theorem}
\begin{proof}
\emph{Idea.} A label profile is a rank profile composed with an independent empirical quantile; both inequalities come from deterministic inclusions of events and independence.

Two elementary facts are used. \emph{(L1)} If $q:[0,1]\to[0,1]$ is non-decreasing and $\alpha,\beta$ are probability measures on $[0,1]$, then $|\int q\,d\alpha-\int q\,d\beta|\le d_K(\alpha,\beta)$, since $\int q\,d\alpha=\int_0^1\alpha\{q>y\}\,dy$ and $\{q>y\}$ is an interval $[c,1]$ or $(c,1]$; if $\varphi=|q_1-q_2|$ with $q_1,q_2$ non-decreasing with values in $[0,1]$, then $\varphi=q_1\vee q_2-q_1\wedge q_2$ and $|\int\varphi\,d\alpha-\int\varphi\,d\beta|\le2d_K(\alpha,\beta)$. \emph{(L2)} If $\nu$ has a continuous distribution function with modulus $\omega_\nu$, then $d_K(\alpha,\nu)\le\omega_\nu(r)+W_1(\alpha,\nu)/r$ for every $r>0$: for an optimal coupling $(Y,Z)$ of $(\alpha,\nu)$, $\P(Y\le s)\le\P(Z\le s+r)+\P(|Y-Z|>r)\le F_\nu(s)+\omega_\nu(r)+W_1/r$, symmetrically, and likewise for strict inequalities. Recall that, given $X_N$, $\pi_N$ is the empirical measure of $N$ i.i.d.\ uniform variables, independent of $X_N$ and of $\tau_L$, and that it satisfies a large deviation principle in $(\mathrm{Prob}[0,1],W_1)$ with speed $N$ and good rate function $\mathrm{KL}$ (Sanov's theorem~\cite[Theorem~6.2.10]{DZ98}). We work on the event $\mathcal E_0$ of the proof of Theorem~\ref{thm:LDP-ranks}; $Q_\alpha(s)=\inf\{y:F_\alpha(y)\ge s\}$ for $s\in(0,1]$ and $Q_\alpha(0)=0$.

\emph{(a).} Suppose $\|\tau_\lambda-V\|_1<\delta$. Then $W_1(\pi_N,\nu)\le W_1((\tau_\lambda)_\#\mu_N,(\tau_\lambda)_\#\mu)+W_1((\tau_\lambda)_\#\mu,V_\#\mu)\le\Delta_N+w_{\max}\delta$: the first distance is at most $d_K\le\Delta_N$ by Lemma~\ref{lem:GC}, $\{\tau_\lambda\le s\}$ and $\{\tau_\lambda<s\}$ being past sets, and the second is at most $\int|\tau_\lambda-V|\,d\mu$. So $\P(\tau_\lambda\in B(V,\delta))\le\P(W_1(\pi_N,\nu)\le2w_{\max}\delta)$ for $N$ large, and
\begin{align*}
-I(V)\le-\inf_{B(V,\delta)}I&\le\liminf_N\tfrac1N\ln\P(\tau_\lambda\in B(V,\delta))\\
&\le-\inf\{\mathrm{KL}(\pi):W_1(\pi,\nu)\le2w_{\max}\delta\}.
\end{align*}
As $\delta\to0$ the last infimum tends to $\mathrm{KL}(\nu)$, since $\mathrm{KL}$ is lower semicontinuous with compact level sets. So $I(V)\ge\mathrm{KL}(\nu)$. This uses neither Theorem~\ref{thm:LDP-ranks} nor Lemma~\ref{lem:VF}. For $V=\tau^*$, $I(\tau^*)=0$ gives $\mathrm{KL}((\tau^*)_\#\mu)=0$, that is, $(\tau^*)_\#\mu=\mathrm{Leb}_{[0,1]}$.

\emph{(b).} Let $I(V)<\infty$. By (a), $\nu\ll\mathrm{Leb}$ with a density $f$, and $F_\nu$ is continuous; $U=F_\nu\circ V$ is non-decreasing and $U_\#\mu=(F_\nu)_\#\nu=\mathrm{Leb}$, so $U\in\mathcal U$; moreover $Q_\nu(F_\nu(y))=y$ for $\nu$-almost every $y$, so $V=Q_\nu\circ U$ $\mu$-almost everywhere.

\emph{$I(V)\le I(U)+\mathrm{KL}(\nu)$.} By Lemma~\ref{lem:labels-ranks} and $Q_{\pi_N}(k/N)=U_{(k)}$ for $k\ge1$, $\tau_\lambda=Q_{\pi_N}\circ\tau_L$. Hence
\[
\|\tau_\lambda-V\|_{L^1(\mu)}\le\int|Q_{\pi_N}-Q_\nu|(\tau_L)\,d\mu+\int|Q_\nu(\tau_L)-Q_\nu(U)|\,d\mu=:T_1+T_2 .
\]
The first term is $T_1=\int\varphi\,d((\tau_L)_\#\mu)$ with $\varphi=|Q_{\pi_N}-Q_\nu|$, so by (L1) and Step~0 of the proof of Theorem~\ref{thm:LDP-ranks}, $T_1\le\int_0^1\varphi+2\Delta'_N=W_1(\pi_N,\nu)+2\Delta'_N$. For $T_2$: $Q_\nu$ is non-decreasing, its discontinuities are countable, hence Lebesgue-null, so $U(z)$ is a continuity point of $Q_\nu$ for $\mu$-almost every $z$; if $W_n\to U$ in $L^1$, every subsequence has a further subsequence converging almost everywhere, along which $Q_\nu(W_n)\to Q_\nu(U)$ $\mu$-almost everywhere, and $\int|Q_\nu(W_n)-Q_\nu(U)|\,d\mu\to0$ by dominated convergence. So, for fixed $\gamma>0$, there is $\delta_1>0$ such that $\|W-U\|_1<\delta_1$ implies $\int|Q_\nu(W)-Q_\nu(U)|\,d\mu<\gamma/3$. Thus, for $N$ large,
\[
\{\|\tau_L-U\|_1<\delta_1\}\cap\{W_1(\pi_N,\nu)<\gamma/3\}\subset\{\|\tau_\lambda-V\|_{L^1(\mu)}<\gamma\},
\]
and by independence, the lower bound of Theorem~\ref{thm:LDP-ranks}, the lower bound of Sanov's theorem on an open set, and the upper bound of the label principle on the closed ball $\bar B_\mu(V,\gamma)$,
\[
-I(U)-\mathrm{KL}(\nu)\le\liminf_N\tfrac1N\ln\P(\tau_\lambda\in B_\mu(V,\gamma))\le-\inf_{\bar B_\mu(V,\gamma)}I\ \to\ -I(V)\qquad(\gamma\to0),
\]
by lower semicontinuity of $I$.

\emph{$I(V)\ge I(U)+\mathrm{KL}(\nu)$.} Suppose $\|\tau_\lambda-V\|_1<\delta$. Since $\tau_L=F_{\pi_N}\circ\tau_\lambda$,
\[
\|\tau_L-U\|_{L^1(\mu)}\le\sup|F_{\pi_N}-F_\nu|+\int|F_\nu(\tau_\lambda)-F_\nu(V)|\,d\mu .
\]
The second term is at most $\omega_\nu(r)+w_{\max}\delta/r$. For the first, $d_K(\pi_N,\nu)\le d_K((\tau_\lambda)_\#\mu_N,(\tau_\lambda)_\#\mu)+d_K((\tau_\lambda)_\#\mu,\nu)\le\Delta_N+\omega_\nu(r)+w_{\max}\delta/r$, by Lemma~\ref{lem:GC} and then (L2) with $W_1((\tau_\lambda)_\#\mu,\nu)\le w_{\max}\delta$. Given $\gamma$, choose $r$ and then $\delta$ so that, for $N$ large, $\|\tau_L-U\|_{L^1(\mu)}\le\gamma$ and $W_1(\pi_N,\nu)\le d_K(\pi_N,\nu)\le\gamma$. (The choice depends on $V$ through the modulus $\omega_\nu$, and a choice uniform over all $V$ of finite rate would be false; the almost sure event, however, is common to all $V$.) By independence,
\[
\P(\tau_\lambda\in B(V,\delta))\le\P(\tau_L\in\bar B_\mu(U,\gamma))\,\P(W_1(\pi_N,\nu)\le\gamma),
\]
and $-I(V)\le\liminf_N\frac1N\ln\P(\tau_\lambda\in B(V,\delta))\le-\inf_{\bar B_\mu(U,\gamma)}I_{\mathrm{rank}}-\inf_{W_1(\cdot,\nu)\le\gamma}\mathrm{KL}\to-I(U)-\mathrm{KL}(\nu)$.

\emph{Consequences.} With $I=\sup\cS_\rho-\cS_\rho$ and $I_{\mathrm{rank}}(U)=I(U)$, (b) gives $\cS_\rho[F_\nu\circ V]=\cS_\rho[V]+\mathrm{KL}(\nu)$, and $\mathrm{KL}(\nu)=\int_0^1f\ln f=\int\ln f(V)\,d\mu$; so $\sup\cS_\rho-\cS_\rho[V]\ge\cS_\rho[F_\nu\circ V]-\cS_\rho[V]=\mathrm{KL}(V_\#\mu)$, and Pinsker's inequality, with $\|\alpha-\beta\|_{\mathrm{TV}}=\sup_A|\alpha(A)-\beta(A)|$, gives the last inequality. The statement on the maximizer was proved in (a).
\end{proof}

The splitting says that a label is a rank composed with an independent empirical quantile, and that the cost of a label profile is the cost of the rank profile it induces plus the Sanov cost of its value distribution. It is the analogue, for linear extensions, of the form ``infimum over preimages plus a uniform-marginal constraint'' of the large deviation principle for permutons of Borga, Das, Mukherjee and Winkler~\cite[Theorem~1.6]{BDMW22}; the object and the proof are different. The identity $\cS_\rho[F_\nu\circ V]=\cS_\rho[V]+\mathrm{KL}(\nu)$ is an analytic chain rule for a reparametrization that is only absolutely continuous, obtained here by a probabilistic argument; Lemma~\ref{lem:VF} contains it for $C^1$ diffeomorphisms. In (Square), with $\mathcal J_\rho=2\cS_\rho-\ln2$, it reads $\mathcal J_\rho[F_\nu\circ V]=\mathcal J_\rho[V]+2\mathrm{KL}(\nu)$.

\section{Al-Jiddah's conjecture on the leaves}\label{sec:aj}\label{sec:leaves}

\subsection{The conjecture}\label{sec:ajstatement}
Al-Jiddah~\cite{AJ26}, \S7.3, considers a Poisson sprinkling $P_\nu$ of constant intensity $\nu$ (we keep $\rho$ for densities) in a region $\cR$ of a Lorentzian manifold of dimension $D$ bounded by two spacelike hypersurfaces $\Sigma_0,\Sigma_1$, a uniform linear extension $L$ of $P_\nu$, and the set $D_h$ of its first $\lfloor h|P_\nu|\rfloor$ elements. Fix a smooth Riemannian metric on a neighborhood of $\bar\cR$, with distance $\mathrm{dist}$, uniformly comparable with the coordinate distance; $d_H$ below is the Hausdorff distance for $\mathrm{dist}$ (the Lorentzian separation, which vanishes between spacelike separated points, cannot be used). With a kernel $K_\varepsilon(x,y)=\varepsilon^{-D}K(\mathrm{dist}(x,y)/\varepsilon)$, $K$ smooth, non-negative, supported in $[0,R_K]$ and positive on $[0,\frac12)$, put
\[
\chi_{h,\varepsilon}(x)=\frac{\sum_{y\in D_h}K_\varepsilon(x,y)}{\sum_{y\in P_\nu}K_\varepsilon(x,y)},\qquad\hat L_{h,\varepsilon}=\partial_{\cR}\{\chi_{h,\varepsilon}>\tfrac12\},
\]
with $\chi_{h,\varepsilon}=0$ where the denominator vanishes, and $\partial_\cR$ the boundary relative to $\cR$ (the ambient boundary would contain pieces of $\Sigma_0$, where $\chi=1$; this is our reading of Al-Jiddah's definition). Al-Jiddah sets the fields to zero on the event that some ball of radius $\varepsilon/2$ contains no point; these conventions give the same convergence in probability, since the probability of that event tends to zero.
Let $\tau$ solve the Euler--Lagrange equation~(3.5) of~\cite{AJ26}, with the boundary values $0$ on $\Sigma_0$ and $1$ on $\Sigma_1$ and the step constraint, and let $L_h$ be the leaf of $\tau$ that encloses the fraction $h$ of the volume. Conjecture~7.1(a) asserts that $d_H(\hat L_{h,\varepsilon},L_h)\to0$ in probability, jointly over sprinklings and extensions, as $\nu\to\infty$ and $\varepsilon\to0$ with $\nu\varepsilon^D/\ln\nu\to\infty$. Parts (b) and (c) concern the fluctuations of the kernel-smoothed rank profile $\tau_{\nu,\varepsilon}(x)=\sum_yK_\varepsilon(x,y)\,\mathrm{rank}_L(y)/|P_\nu|\big/\sum_yK_\varepsilon(x,y)$, both at the scale $\sqrt\nu$: conditionally on $P_\nu$, $\sqrt\nu(\tau_{\nu,\varepsilon}-\E[\tau_{\nu,\varepsilon}\,|\,P_\nu])$ should converge to a centered Gaussian field with covariance $(-\delta^2\mathcal F[\tau])^{-1}$ on the perturbations compatible with the boundary conditions and the step constraint, and $\sqrt\nu(\E[\tau_{\nu,\varepsilon}|P_\nu]-\tau_\varepsilon)$ should converge in law to the Gaussian field coming from the Poisson fluctuations of the density.

The conjecture presupposes two things: a solution $\tau$ of that equation exists, and the region is causally reasonable. The second is necessary. On $S^1\times[0,1]$ with $g=dt^2+2\,dt\,dx-(t-\frac12)^2dx^2$ (signature $(+,-)$ as everywhere in this paper), the boundaries $\{t=0\}$ and $\{t=1\}$ are spacelike and achronal, but $\{t=\frac12\}$ is a closed future null curve, along which a function with timelike gradient would have to increase strictly: no admissible $\tau$ exists. Our hypothesis $(H_g)$ of \S\ref{sec:settings}, under which the cones lie in $\{|dx|\le c_g\,dt\}$, so that $t$ increases strictly along future causal curves, excludes this; so does the requirement that $\Sigma_0$ and $\Sigma_1$ be Cauchy hypersurfaces of a globally hyperbolic region, since global hyperbolicity excludes closed causal curves~\cite{BeSa06}.

The first presupposition is not needed. By Lemma~\ref{lem:VF}, the leaf of level $h$ of the maximizer $\tau^*$ encloses exactly the fraction $h$ of the mass, which is Al-Jiddah's definition of $L_h$; by Proposition~\ref{prop:mult}, a classical solution of that equation with any multiplier has the same leaves as $\tau^*$; and Theorem~\ref{thm:KD} below proves the convergence of the smoothed leaves to the leaves $\Lambda_h$ of $\tau^*$ without assuming any solution of equation~(3.5) of~\cite{AJ26}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig_leaf.pdf}
\caption{The objects of Conjecture~7.1(a) and Theorem~\ref{thm:KD} in the flat slab $(\R/2\mathbb Z)\times[0,1]$ with the metric $dt^2-dx^2$, $D=2$, at the level $h=\frac12$, with the kernel $K(r)=e^{-r^2/(1-r^2)}$ for $r<1$ and $K(r)=0$ for $r\ge1$; time $t$ is vertical and the position $x$, of period $2$, horizontal. A leaf is a time slice that separates the points born before and after rank $hN$. Blue points have rank at most $hN$ and form $D_h$; orange points have larger rank. The raw front $G_{L,h}$ of Corollary~\ref{cor:fronts} (solid) is the past boundary of the future of the orange points, made of light-cone pieces; the smoothed leaf $\hat L_{h,\varepsilon}=\partial_\cR\{\chi_{h,\varepsilon}>\frac12\}$ (dashed) is a level line of the kernel ratio $\chi_{h,\varepsilon}$, the share of the local kernel weight carried by the first $hN$ births (here the first half), where $\chi_{h,\varepsilon}$ is continuous. (a)~One exact sample: $N=3000$ independent uniform points and a uniform linear extension, sampled by coupling from the past~\cite{PW96} with the bounding chain of Huber~\cite{Hub25} (see also~\cite{Hub06}); $\varepsilon=0.10$. Here $\tau^*(t,x)=t$ by the calibration of Proposition~\ref{prop:Cal}, and its leaf is $\Lambda_h=\{t=h\}$ (thin line). In this draw $\sup_x|G_{L,h}(x)-h|=0.090$, and the smoothed leaf is a single graph within $0.052$ of $\Lambda_h$ (mean distance $0.016$); this is one draw, with no error bound. (b)~Ten points, with their ranks, and $\varepsilon=0.45$. Only the point of rank~4 lies in the past of $P$ (dotted cone), so $\tau_L(P)=0.40\le h$ and $P$ lies below the raw front ($G_{L,h}=0.76$ above $P$); but $\chi_{h,\varepsilon}(P)=0.27<\frac12$, so $P$ lies above the smoothed leaf: at a fixed scale the two rules can disagree. In the two hatched regions no point lies within $\varepsilon$, so $\chi_{h,\varepsilon}=0$ there by convention. It jumps across the boundary of the lower one, near which $\partial_\cR\{\chi_{h,\varepsilon}>\frac12\}$ has a small extra piece along that jump; around the upper one it is already $0$. The sample of (a), the coordinates and ranks of the ten points of (b) and the point $P$ are given by the figure scripts of the deposit (Section~\ref{sec:method}), which also recompute the values quoted here. The figure is an illustration and enters no proof.}\label{fig:leaf}
\end{figure}

\subsection{Pointwise control of the ranks}\label{sec:BD}
Fix an everywhere non-decreasing representative of $\tau^*$ (Proposition~\ref{prop:Rep}); the limits $\tau^\pm$ and the jump below depend only on the class of $\tau^*$ (Proposition~\ref{prop:Rep}), so two such representatives agree wherever the jump vanishes. For $x\in\cR^\circ$ let $j(x)=\tau^+(x)-\tau^-(x)$ be its jump, where $\tau^\pm(x)$ are the limits along $x\pm se_0$, $s\downarrow0$, $e_0=\partial_t$. We write $y\triangleleft z$ for the open relation $|x_z-x_y|<c_-(t_z-t_y)$, where $\{|dx|\le c_-dt\}$ is a cone contained in the cones of $g$ on $\bar\cR$; it implies $y\prec z$. Since $\tau^*$ is non-decreasing, $\tau^+(x)=\inf_{z\triangleright x}\tau^*(z)$ and $\tau^-(x)=\sup_{y\triangleleft x}\tau^*(y)$, and if $|t_y-t_z|<s/4$ and $|x_y-x_z|<c_-s/4$ then $\tau^*(z-se_0)\le\tau^*(y)\le\tau^*(z+se_0)$. Hence $j$ is upper semicontinuous, and $\tau^*$ is continuous at $z$ if and only if $j(z)=0$.

For a continuous metric, whether a set is achronal depends on the class of timelike curves: with curves that are only timelike almost everywhere, the boundary of a past set need not be achronal (\cite{GKSS20}, Example~3.1 and Theorem~2.10). Following~\cite{CG12}, Definition~1.3, and~\cite{GKSS20}, \S2, we call a curve \emph{locally uniformly timelike} if it is Lipschitz and, on every compact subinterval, its velocity lies almost everywhere in a compact subset of the open future cone (a local form equivalent to their definition after parametrization by $t$); \emph{achronal} refers to these curves. For smooth metrics this is the usual notion.

\begin{theorem}[Uniform ranks]\label{thm:BDunif}
Under the hypotheses of Theorem~\ref{thm:BD}, let $K\subset\cR^\circ$ be compact and $\varepsilon>0$. Almost surely, for $N$ large enough,
\[
\P\Bigl[\max_{x\in X_N\cap K}\Bigl|\frac{\mathrm{rank}_L(x)}N-\tau^*(x)\Bigr|>\max_Kj+\varepsilon\ \Big|\ X_N\Bigr]\le e^{-\theta N}
\]
for some $\theta>0$ (a maximum over an empty set is $0$), and the same holds for the labels $\lambda_x$. If $\tau^*$ is continuous at every point of $K$ (as a function on $\cR^\circ$), the ranks converge to $\tau^*$ uniformly on $K$, in conditional probability at exponential rate.
\end{theorem}
\begin{proof}
Let $\omega_K(s)=\sup_{x\in K}[\tau^*(x+se_0)-\tau^*(x-se_0)]$. Then $\omega_K(s)\downarrow\max_Kj$ as $s\downarrow0$: if $x_n\to x$ and $s_n\to0$, then for every $t>0$, eventually $x_n+s_ne_0\triangleleft x+te_0$ and $x_n-s_ne_0\triangleright x-te_0$, since $\triangleleft$ is open. Choose $s<\operatorname{dist}(K,\partial\cR)/2$ with $\omega_K(s)\le\max_Kj+\varepsilon/4$, and let $v(s)\ge cs^D$ be the minimal $\mathrm{vol}_g$-volume of the narrow diamonds $B^\mp(x)$ between $x\mp se_0$ and $x$, $x\in K$. If $z\in B^+(x)$ then $\tau_\lambda(z)\ge\lambda_x$, and if $z\in B^-(x)$ then $\tau_\lambda(z)\le\lambda_x$; averaging over $B^\pm(x)$ and comparing with $\tau^*$,
\[
\tau^*(x-se_0)-\frac{\|\tau_\lambda-\tau^*\|_1}{v(s)}\le\lambda_x\le\tau^*(x+se_0)+\frac{\|\tau_\lambda-\tau^*\|_1}{v(s)} .
\]
with $\|\cdot\|_1$ the $L^1(\mathrm{vol}_g)$ norm. So $|\lambda_x-\tau^*(x)|\le\omega_K(s)+\|\tau_\lambda-\tau^*\|_1/v(s)$ for all $x\in X_N\cap K$, and Theorems~\ref{thm:AD} and~\ref{thm:UD} with $\kappa=\varepsilon v(s)/4$ give the bound $\max_Kj+\varepsilon/2$ for the labels. The ranks follow from the decomposition of \S\ref{sec:setting} and the Dvoretzky--Kiefer--Wolfowitz inequality with tolerance $\varepsilon/2$, whose term $2e^{-N\varepsilon^2/2}$ is absorbed in $e^{-\theta N}$.
\end{proof}

\begin{corollary}[Structure of the jumps]\label{cor:jumps}
For $\delta>0$, the set $\mathrm{Disc}_\delta=\{x\in\cR^\circ:j(x)\ge\delta\}$ is closed in $\cR^\circ$ and contained in the union of the $\lfloor1/\delta\rfloor$ achronal Lipschitz graphs $\Lambda_{i/(k+1)}$ (achronal for locally uniformly timelike curves, as defined above), $1\le i\le k=\lfloor1/\delta\rfloor$, where $\Lambda_h$ is the graph of $G_h$ (\S\ref{sec:Dir}). Hence the discontinuity set of $\tau^*$ is contained in the countably many achronal Lipschitz graphs $\Lambda_h$, $h\in\mathbb Q\cap(0,1)$; it is null and has Hausdorff dimension at most $D-1$.
\end{corollary}
\begin{proof}
If $\tau^-(z)<h<\tau^+(z)$, then $z-se_0\in\{\tau^*\le h\}$ and $z+se_0\notin\{\tau^*\le h\}$ for small $s>0$, so $z$ lies on the future boundary of the past set $\{\tau^*\le h\}$, that is $z\in\Lambda_h$. If $j(z)\ge\delta$, the interval $(\tau^-(z),\tau^+(z))$ has length $\ge\delta>1/(k+1)$ and contains one of the levels $i/(k+1)$. The graphs $\Lambda_h$ are Lipschitz by Corollary~\ref{cor:fronts}. They are achronal: let $z=(G_h(x),x)$ and $z'=(G_h(x'),x')$ be points of $\Lambda_h\cap\cR^\circ$ and $\gamma$ a locally uniformly timelike future curve from $z$ to $z'$, parametrized by $t$ on $[0,\ell]$ (possible since its velocity lies in a compact subset of the open cone), with velocities at distance at least $2c_\gamma>0$ from the boundary of the cone. For $0<s<\ell/2$ with $2s/\ell<c_\gamma$, $\gamma_s(u)=\gamma(u)+s(1-2u/\ell)e_0$ has velocity $\gamma'-(2s/\ell)e_0$ and stays within $s$ of $\gamma$; by uniform continuity of $g$ it is a future timelike curve for $s$ small, from $z+se_0$ to $z'-se_0$, contained in $\cR$ by causal convexity. But $\tau^*(z+se_0)>h$, since $t>G_h(x)$, and $\tau^*(z'-se_0)\le h$, since $t<G_h(x')$ and the section of $\{\tau^*\le h\}$ is an interval (Proposition~\ref{prop:Rep}), which contradicts monotonicity. At the boundary, a non-constant future curve between two points of $\Lambda_h$ neither starts on $\Sigma_1$ nor ends on $\Sigma_0$, since the $\Sigma_i$ are spacelike; if $z\in\Sigma_0$ or $z'\in\Sigma_1$, the points $z+se_0$ and $z'-se_0$ stay in $\cR$ for small $s>0$ and the same argument applies, so $\Lambda_h$ is achronal as a whole. Closedness of $\mathrm{Disc}_\delta$ follows from the upper semicontinuity of $j$. The metric conclusions (Lipschitz graphs, null set, dimension at most $D-1$) do not depend on the convention.
\end{proof}

Lemma~\ref{lem:VF} excludes a jump across a hypersurface that separates $\cR$ with a gap of values; the corollary says that the only possible jumps are partial ones carried by pieces of the achronal graphs $\Lambda_h$, finitely many at each scale. Continuity of $\tau^*$ is part of the regularity problem of \S\ref{sec:max}; it holds wherever $\tau^*$ is classical.

\subsection{The leaves without existence hypothesis}\label{sec:KD}
Let $\Lambda_h$ be the graph of $G_h$ as in \S\ref{sec:Dir}, for the unique maximizer $\tau^*$.

\begin{lemma}[Uniform modulus]\label{lem:Mod}
Under $(H_g)$ and $(H_\rho)$, let $\tau^*$ be a maximizer with $\cS_\rho[\tau^*]$ finite (unique under the hypotheses of Theorem~\ref{thm:BD}), let $\varepsilon'\in(0,\frac12)$, $\mathrm{Good}(r)=\{x:G_{\varepsilon'}(x)-F_0(x)\ge r,\ F_1(x)-G_{1-\varepsilon'}(x)\ge r\}$ and $\ell(r)=\sup_{x\in\mathbb T}\operatorname{dist}(x,\mathrm{Good}(r))$. Then $\ell(r)\to0$ as $r\to0$, and $\mathrm{Good}(r)\subset\{G_h-F_0\ge r,\ F_1-G_h\ge r\}$ for every $h\in[\varepsilon',1-\varepsilon']$.
\end{lemma}
\begin{proof}
The inclusion follows from the monotonicity of $G_h$ in $h$. If $\ell(r_k)\ge\delta_0>0$ along $r_k\downarrow0$, there are $x_k$ with $B(x_k,\delta_0/2)\subset U_k\cup V_k$, $U_k=\{G_{\varepsilon'}-F_0<r_k\}$, $V_k=\{F_1-G_{1-\varepsilon'}<r_k\}$; passing to a limit $x_k\to\bar x$ and using that $U_k,V_k$ decrease, $B(\bar x,\delta_0/4)\subset\bigcap_k(U_k\cup V_k)=K^0_{\varepsilon'}\cup K^1_{1-\varepsilon'}$, a union of two closed sets. A finite union of closed sets with empty interior has empty interior, so one of them has interior, which contradicts Proposition~\ref{prop:arc}.
\end{proof}

\begin{theorem}[Al-Jiddah's Conjecture 7.1(a) without existence hypothesis]\label{thm:KD}
Assume the hypotheses of Theorem~\ref{thm:BD}, so that $\tau^*$ is unique. Let $\varepsilon=\varepsilon_N\to0$ with $N\varepsilon^D/\ln N\to\infty$, and let $\hat L_{h,\varepsilon}$ be the smoothed leaf above, built from $X_N$ and a uniform linear extension $L$. For every $\varepsilon'\in(0,\frac12)$ and $\eta>0$, jointly over the sprinkling and the extension,
\[
\P\Bigl[\sup_{h\in[\varepsilon',1-\varepsilon']}d_H(\hat L_{h,\varepsilon},\Lambda_h)>\eta\Bigr]\to0 .
\]
The same holds for a Poisson sprinkling of intensity $\nu\rho$, $\nu\to\infty$, by conditioning on the number of points.
\end{theorem}
\begin{proof}
\emph{Front.} For $y\in X_N$, $\tau_L(y)=\mathrm{rank}_L(y)/N$ because ranks increase along the order, so $D_h=X_N\cap\{\tau_L\le h'\}$ with $h'=\lfloor hN\rfloor/N$. Since $\tau_L$ takes its values in the grid $\frac1N\mathbb Z$, $\{\tau_L\le h\}=\{\tau_L\le h'\}$, so $G_{L,h}=G_{L,h'}$, and Corollary~\ref{cor:fronts}, which is uniform in $h$, applies directly. By Corollary~\ref{cor:fronts}, for fixed $\eta_1>0$, the conditional probability $p_N(X_N)$ that $\sup_h\|G_{L,h}-G_h\|_\infty>\eta_1$ tends to $0$ almost surely; since $0\le p_N\le1$, dominated convergence gives $\E\,p_N\to0$, which is the joint statement. For the Poisson sprinkling, restrict to the event $m/2\le N\le2m$, of probability tending to one for the mean $m=\nu\,\mu(\cR)$ of $|P_\nu|$; the width $\varepsilon$ is a function of the mean $\nu$, $N\varepsilon^D/\ln N\to\infty$ uniformly for $N\in[m/2,2m]$, and $\sup_{N\in[m/2,2m]}\E\,p_N\to0$ since $\E\,p_N\to0$; all the bounds below are uniform in this window.

\emph{Band.} Let $E_\varepsilon$ be the event that every set $B_\mathrm{dist}(z,\varepsilon/2)\cap\cR$ contains a point of $X_N$; covering $\cR$ by $C\varepsilon^{-D}$ balls of radius $\varepsilon/4$, each of volume $\ge c\varepsilon^D$ in $\cR$, gives $\P(E_\varepsilon^c)\le C\varepsilon^{-D}e^{-cw_{\min}N\varepsilon^D}\to0$. On $E_\varepsilon$ the denominators of $\chi_{h,\varepsilon}$ are positive and $\chi_{h,\varepsilon}$ is continuous. Since $G_{L,h}$ is $C_\Lambda$-Lipschitz, all the points in the support of $K_\varepsilon(z,\cdot)$ lie below the graph of $G_{L,h}$ if $t<G_{L,h}(x)-C_gR_K\varepsilon$, where $C_g$ depends on $g$ and on $C_\Lambda$ (the horizontal displacement within the support counts), so $\chi_{h,\varepsilon}=1$ there; symmetrically $\chi_{h,\varepsilon}=0$ if $t>G_{L,h}(x)+C_gR_K\varepsilon$. So every point of $\hat L_{h,\varepsilon}$ is within $C_gR_K\varepsilon+\eta_1$ of $\Lambda_h$. Conversely, for $x\in\mathrm{Good}(r)$ with $r=\eta_1+2C_gR_K\varepsilon$, the vertical segment above $x$ crosses the band inside $\cR$, where $\chi_{h,\varepsilon}$ passes from $1$ to $0$, so $(x,G_h(x))$ is within $\eta_1+C_gR_K\varepsilon$ of $\hat L_{h,\varepsilon}$.

\emph{Near the boundary.} For $x\notin\mathrm{Good}(r)$ there is $x'\in\mathrm{Good}(r)$ with $|x-x'|\le\ell(r)$ (Lemma~\ref{lem:Mod}), and $G_h$ is $C_\Lambda$-Lipschitz. Hence $\sup_hd_H(\hat L_{h,\varepsilon},\Lambda_h)\le\omega(\eta_1+\varepsilon)$ with $\omega(r)=Cr+(1+C_\Lambda)\ell(Cr)\to0$. Choose $\eta_1$ small, then $N$ large.
\end{proof}

\begin{corollary}[Quenched exponential form]\label{cor:KDexp}
Under the hypotheses of Theorem~\ref{thm:KD}, for every $\varepsilon'\in(0,\frac12)$ and $\eta>0$ there is $\theta'>0$ such that, almost surely, for all $N$ large enough,
\[
\P\Bigl[\sup_{h\in[\varepsilon',1-\varepsilon']}d_H(\hat L_{h,\varepsilon},\Lambda_h)>\eta\ \Big|\ X_N\Bigr]\le e^{-\theta'N}.
\]
In particular $\sup_{h\in[\varepsilon',1-\varepsilon']}d_H(\hat L_{h,\varepsilon},\Lambda_h)\to0$ almost surely, for the sequence of sprinklings of Theorem~\ref{thm:KD} and every coupling over $N$ in which, given the whole sequence of sprinklings, each $L$ is a uniform linear extension of $X_N$.
\end{corollary}
\begin{proof}
With $\omega$ as at the end of the proof of Theorem~\ref{thm:KD}, choose $\eta_1>0$ with $\sup_{0\le r\le2\eta_1}\omega(r)<\eta$, and $N$ so large that $\varepsilon_N\le\eta_1$. Corollary~\ref{cor:fronts} with $\eta_1$ gives $\kappa,\theta>0$ such that, almost surely for $N$ large, $\P[\sup_h\|G_{L,h}-G_h\|_\infty>\eta_1\mid X_N]\le e^{-\theta N}+2e^{-2N\kappa^2}$. The event $E_\varepsilon$ of the proof of Theorem~\ref{thm:KD} depends on $X_N$ only, and $\P(E_\varepsilon^c)\le C\varepsilon^{-D}e^{-cw_{\min}N\varepsilon^D}\le CN^{-2}$ for $N$ large, since $\varepsilon^{-D}\le N$ and $cw_{\min}N\varepsilon^D\ge3\ln N$ eventually; by the Borel--Cantelli lemma $E_\varepsilon$ holds for all $N$ large, almost surely. On $E_\varepsilon\cap\{\sup_h\|G_{L,h}-G_h\|_\infty\le\eta_1\}$ the steps \emph{Band} and \emph{Near the boundary} of that proof, which are deterministic, give $\sup_hd_H(\hat L_{h,\varepsilon},\Lambda_h)\le\omega(\eta_1+\varepsilon)<\eta$, since $\eta_1+\varepsilon\le2\eta_1$. Take $\theta'<\min(\theta,2\kappa^2)$. For the last assertion, the conditional probabilities given the whole sequence are then the displayed ones, whose sum is finite almost surely; the first Borel--Cantelli lemma, applied conditionally, and a countable family of $\eta$ conclude.
\end{proof}

This is~\cite{AJ26}, Conjecture~7.1(a), in dimension $D$ without the hypothesis that equation~(3.5) of~\cite{AJ26} has a classical solution, for regions with toric sections, uniformly in $h\in[\varepsilon',1-\varepsilon']$. Two differences with the conjecture as formulated in~\cite{AJ26} remain, and we state them explicitly. First, the limit leaves are those of the unique maximizer $\tau^*$, which are achronal Lipschitz graphs; the statement does not say that they are smooth or strictly spacelike. Second, it does not say that $\tau^*$ satisfies the local volume slicing $\alpha_\mathrm{lap}\sqrt{\det(\mathfrak h_{ij})}=C(x)$ of~\cite{AJ26}, Theorem~3.1 ($\alpha_\mathrm{lap}$ is the lapse and $\det(\mathfrak h_{ij})$ the determinant of the induced metric $\mathfrak h_{ij}\,dx^idx^j$ of the leaves, in coordinates adapted to the leaves with zero shift); Lemma~\ref{lem:VF} gives only the global step constraint. The theorem holds for every continuous metric satisfying $(H_g)$, by Lemma~\ref{lem:Ap} and Proposition~\ref{prop:Rep}. If equation~(3.5) of~\cite{AJ26} has a classical solution $\tau_A\in C^2(\cR^\circ)\cap C^1(\bar\cR)$ with timelike gradient, with multiplier $\beta_\mathrm{AJ}\equiv0$ and boundary values $0$ and $1$ (or, for a general multiplier $\beta_\mathrm{AJ}$, satisfying the volume constraint $(\tau_A)_\#\mu_\rho=$ Lebesgue), the proof is simpler: then $\tau_A=\tau^*$ by Proposition~\ref{prop:Cal} (resp.\ Proposition~\ref{prop:mult}(ii)), the leaves $\{\tau_A=h\}$ stay at distance $\ge\min(h,1-h)/\sup|\nabla\tau_A|$ from the boundary ($|\cdot|$ the coordinate Euclidean norm), and Lemma~\ref{lem:Mod} is not needed; it still uses the concentration around $\tau_A$.

\begin{corollary}[Local volume slicing]\label{cor:P1}
In the setting of Theorem~\ref{thm:P}, the leaves $\{\tau^*=h\}$ are smooth spacelike hypersurfaces, and the flow of $\mathbf a(d\tau^*)$, which satisfies $d\tau^*(\mathbf a(d\tau^*))=1$ and $\operatorname{div}\mathbf a(d\tau^*)=0$, maps the leaf $h$ onto the leaf $h+\delta$ and preserves the flux measure $\iota_{\mathbf a(d\tau^*)}d\mathrm{vol}$ on the leaves (not the induced area). In adapted coordinates with zero shift this is Al-Jiddah's relation $\alpha_\mathrm{lap}\sqrt{\det(\mathfrak h_{ij})}=C(x)$ (\cite{AJ26}, Theorem~3.1), here proved and without multiplier.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:Cal}, the smooth solution of Theorem~\ref{thm:P} is $\tau^*$; its leaves are smooth and spacelike since $d\tau^*$ is timelike. Put $\mathbf a=\mathbf a(d\tau^*)$. Then $d\tau^*(\mathbf a)=1$, so the flow of $\mathbf a$ maps the leaf $h$ onto the leaf $h+\delta$, and $\operatorname{div}\mathbf a=0$ is~\eqref{eq:ELD} with $\rho$ constant; by Cartan's formula, $\mathcal L_{\mathbf a}(\iota_{\mathbf a}d\mathrm{vol})=\iota_{\mathbf a}\bigl((\operatorname{div}\mathbf a)\,d\mathrm{vol}\bigr)=0$. In coordinates adapted to the leaves with zero shift, $g=\alpha_\mathrm{lap}^2d\tau^2-\mathfrak h_{ij}\,dx^idx^j$ and $\mathbf a=\partial_\tau$, so $\iota_{\mathbf a}d\mathrm{vol}=\alpha_\mathrm{lap}\sqrt{\det(\mathfrak h_{ij})}\,dx$ and its invariance under the flow reads $\alpha_\mathrm{lap}\sqrt{\det(\mathfrak h_{ij})}=C(x)$.
\end{proof}

\begin{corollary}[Local volume slicing, flat case]\label{cor:AJclassical}
In Minkowski space with toric sections and constant density, between arbitrary smooth spacelike graphs (Theorem~\ref{thm:P}), and for small $C^{1,\alpha}$ perturbations of the metric and density (Theorem~\ref{thm:Pert}), $\tau^*$ is a classical temporal solution of equation~(3.5) of~\cite{AJ26} with $\beta_\mathrm{AJ}\equiv0$, written for the metric $\tilde g=\rho^{2/D}g$ of \S\ref{sec:conformal} (equivalently of $\operatorname{div}_g(\rho\,\mathbf a(d\tau))=0$, equation~\eqref{eq:ELD}; for constant $\rho$ this is equation~(3.5) of~\cite{AJ26} for $g$ itself) (smooth in the first case, of class $C^{2,\alpha}$ in the second), its leaves are spacelike hypersurfaces of the same regularity, the local volume slicing $\rho\,\alpha_\mathrm{lap}\sqrt{\det(\mathfrak h_{ij})}=C(x)$ holds, and the smoothed leaves of a sprinkling with density $\rho$ converge to the leaves of this classical solution in the sense of Theorem~\ref{thm:KD}. For constant $\rho$ this is the conclusion of Al-Jiddah's Conjecture~7.1(a) in these settings, with the boundary relative to $\cR$ of \S\ref{sec:ajstatement}; for non-constant $\rho$ it is a weighted extension of it.
\end{corollary}
\begin{proof}
The classical solution is $\tau^*$ by Proposition~\ref{prop:Cal}. As in the proof of Corollary~\ref{cor:P1} (which is the first case with $\rho$ constant), the flow of $\mathbf a(d\tau^*)$ maps the leaf $h$ onto the leaf $h+\delta$ and, since $\operatorname{div}(\rho\,\mathbf a(d\tau^*))=0$ by~\eqref{eq:ELD}, preserves the flux measure $\iota_{\rho\mathbf a(d\tau^*)}d\mathrm{vol}$; in adapted coordinates with zero shift, $\mathbf a(d\tau^*)=\partial_\tau$ and this invariance reads $\rho\,\alpha_\mathrm{lap}\sqrt{\det(\mathfrak h_{ij})}=C(x)$. Theorem~\ref{thm:KD}, or its simpler form for a classical solution, gives the convergence of the smoothed leaves.
\end{proof}

These proofs use only that $\tau^*$ is a classical temporal solution, and the concentration of \S\ref{sec:conc}. The companion paper~\cite[Corollary~17.9]{ArtC}, published after version~1 of this one, proves the same conclusions for every smooth metric and every smooth positive density, between two disjoint smooth spacelike Cauchy hypersurfaces with compact sections; nothing here depends on it.

\subsection{Fluctuations}\label{sec:fluct}
Parts~(b) and~(c) of Conjecture~7.1 of~\cite{AJ26} concern the fluctuations, renormalized by $\sqrt\nu$, of the kernel-smoothed rank profile: around its conditional mean given the sprinkling for (b), and of that conditional mean around the smoothed profile $\tau^*_\varepsilon$, over sprinklings, for (c) (Problem~\ref{prob:fluct}). They are not treated here, and no result of the present paper depends on them: the leaves of part~(a) are controlled by the concentration of \S\ref{sec:conc} alone, and the large deviation principles of Section~\ref{sec:dev} are statements about profiles at the macroscopic scale. We record the remaining questions in Problem~\ref{prob:fluct}.

\clearpage\phantomsection\addcontentsline{toc}{part}{Part II. Exact shapes}\part*{Part II. Exact shapes}
\section{The exact maximizer of the square}\label{sec:shape}

This section identifies the maximizer of $\mathcal J$ for the uniform density on the square, $\tau^*(u,v)=\Phi((\Phi^{-1}(u)+\Phi^{-1}(v))/\sqrt2)$, lists its properties, gives a quantitative form of the concentration in this case, and computes the cost of rank profiles in probit coordinates.

\subsection{A slicing lemma}

The dual bound of Theorem~\ref{thm:Kstar} rests on one identity on lines, used as an inequality since $D^sf\ge0$. The proof of Theorem~\ref{thm:shape} below needs only two elementary facts on monotone functions with values in $[0,1]$: a translation bound for their difference quotients (Step~4) and Lebesgue's inequality $\int_a^bf'\le f(b)-f(a)$ (Step~5).

\begin{lemma}\label{lem:slice}
Let $f:\R\to[0,1]$ be non-decreasing, with Lebesgue--Stieltjes measure $df=f'\,dt+D^sf$ (the measure of the right-continuous version of $f$), where $D^sf\ge0$ is singular. For every $h\in C^1_c(\R)$,
\[
\int f'h\,dt+\int h\,d(D^sf)=-\int fh'\,dt .
\]
\end{lemma}
\begin{proof}
Integration by parts for Lebesgue--Stieltjes integrals with $h$ of class $C^1$ and compact support, and Lebesgue's decomposition of $df$, whose absolutely continuous density is $f'$ almost everywhere.
\end{proof}

In particular $\int f'h\le-\int fh'$ when $h\ge0$.

\begin{theorem}[Gaussian maximizer in the uniform square]\label{thm:shape}
For every $\tau\in\cA$, $\mathcal J[\tau]$ is well defined in $[-\infty,-\ln2]$. Moreover $\mathcal J[\tau]=-\ln2$ if and only if $\tau=\tau^*$ everywhere on $(0,1)^2$, where
\[
\tau^*(u,v)=\Phi\Bigl(\frac{\Phi^{-1}(u)+\Phi^{-1}(v)}{\sqrt2}\Bigr).
\]
\end{theorem}

No boundary condition is imposed; we use the convention $\ln0=-\infty$. Abrams and Kenyon~\cite{AK17} maximize on a planar domain, with values prescribed on part of its boundary, the same functional $\int\ln(F_xF_y)$ (their~(12)), write its Euler--Lagrange equation (their~(11)) and, at fixed energy, the first-order system~(5), and in their~\S5.3 construct a conjugate function $g$ such that $(g,f)$ multiplies area by $2$, a smooth antecedent of the pair $\tau^*_u\psi^*_v=\frac12$ of Section~\ref{sec:sid}; they do not give $\tau^*$ in closed form. The continuum version of their problem on the square that we consider prescribes only the limits $\tau\to0$ at the vertex $(0,0)$ and $\tau\to1$ at the vertex $(1,1)$, with no condition on the sides and no continuity at the two other vertices (a class requiring continuity on the closed square would exclude $\tau^*$). It is contained in our class, and $\tau^*$ belongs to it, so $\tau^*$ is also its unique maximizer. Al-Jiddah~\cite[\S4.6]{AJ26} solved this problem numerically by finite elements. Whether the lattice solutions of~\cite{AK17} converge to $\tau^*$ is a separate question in this degenerate case: $\tau^*$ has no limit at the corners $(0,1)$ and $(1,0)$, and $\nabla\tau^*\in L^p$ if and only if $p<\sqrt2$: with $z=(\alpha,\beta)$, $(\tau^*_u)^p=2^{-p/2}\exp(\frac p2z^\top Bz)$ for $B=\frac12\bigl(\begin{smallmatrix}1&-1\\-1&-1\end{smallmatrix}\bigr)$, whose eigenvalues are $\pm1/\sqrt2$, so $\int_Q(\tau^*_u)^p=2^{-p/2}(1-p^2/2)^{-1/2}$ for $p<\sqrt2$ and $+\infty$ for $p\ge\sqrt2$, and likewise for $\tau^*_v$.

Since $\tau^*$ pushes the uniform measure forward to the uniform measure on $[0,1]$ (Proposition~\ref{prop:props}), it is also the unique maximizer under the constraint that normalized ranks be uniform.

\subsection{Probit coordinates}

Write $\varphi$ for the standard normal density and put
\[
\alpha=\Phi^{-1}(u),\quad \beta=\Phi^{-1}(v),\quad t=\frac{\alpha+\beta}{\sqrt2},\quad s=\frac{\beta-\alpha}{\sqrt2}.
\]
The rotation $(\alpha,\beta)\mapsto(t,s)$ has Jacobian $1$, and $\alpha^2+\beta^2=t^2+s^2$ gives the key identity
\begin{equation}\label{eq:key}
\varphi(\alpha)\varphi(\beta)=\varphi(t)\varphi(s).
\end{equation}
For $\tau^*$ one finds
\[
p^*:=\tau^*_u=\frac{\varphi(t)}{\sqrt2\,\varphi(\alpha)},\qquad q^*:=\tau^*_v=\frac{\varphi(t)}{\sqrt2\,\varphi(\beta)}.
\]

\subsection{Proof of Theorem~\ref{thm:shape}}

\emph{Idea of the proof.} The field $F=(1/p^*,1/q^*)$ is divergence free (this is the Euler--Lagrange equation~\eqref{eq:EL}), tangent to the open sides, and its flux across every vertical line is $2$. The proof bounds $\Theta(\tau)=\iint\nabla\tau\cdot F$ (Step 2) by this flux; in probit coordinates the Gaussian weight is constant on each diagonal $\beta-\alpha=\mathrm{const}$, and on each diagonal the bound reduces to the increment of a monotone function with values in $[0,1]$ (Step 4).

\emph{Step 1: the value.} The function $\ln p^*=-\frac12\ln2+\frac12(\alpha^2-t^2)$ is a quadratic polynomial in $(\alpha,\beta)$. If $(u,v)$ is uniform, $(\alpha,\beta)$ and $(t,s)$ are standard Gaussian, so $\E\ln p^*=-\frac12\ln2$, and likewise for $q^*$. Hence $\mathcal J[\tau^*]=-\ln2$.

\emph{Step 2: concavity.} For $x\in[0,\infty)$ and $y>0$, $\ln x\le\ln y+x/y-1$, with equality if and only if $x=y$. Hence, almost everywhere,
\begin{equation}\label{eq:conc}
\ln\tau_u+\ln\tau_v\le\ln p^*+\ln q^*+\frac{\tau_u}{p^*}+\frac{\tau_v}{q^*}-2 .
\end{equation}
Let $\Theta(\tau)=\iint(\tau_u/p^*+\tau_v/q^*)$. Step 4 shows $\Theta(\tau)\le2$; then the right side of~\eqref{eq:conc} is integrable, $\mathcal J[\tau]$ is well defined in $[-\infty,\infty)$, and $\mathcal J[\tau]\le-\ln2+\Theta(\tau)-2\le-\ln2$.

\emph{Step 3: change of variables.} Put $T(\alpha,\beta)=\tau(\Phi(\alpha),\Phi(\beta))$, a non-decreasing function on $\R^2$ with values in $[0,1]$. Since $\Phi$ is a $C^1$ diffeomorphism with $\varphi>0$, $\tau_u=T_\alpha/\varphi(\alpha)$ wherever either side exists, and null sets correspond. With $du\,dv=\varphi(\alpha)\varphi(\beta)\,d\alpha\,d\beta$ and~\eqref{eq:key},
\[
\Theta(\tau)=\sqrt2\iint_{\R^2}(T_\alpha+T_\beta)\,\varphi(s)\,d\alpha\,d\beta .
\]

\emph{Step 4: the flux on the diagonals.} Fix $d\in\R$ and $h>0$, and put $D_h(x)=\bigl(T(x+h,x+d)-T(x,x+d-h)\bigr)/h$, which is non-negative since $T$ is non-decreasing in each variable. With $g(x)=T(x,x+d-h)$, non-decreasing with values in $[0,1]$, $D_h(x)=(g(x+h)-g(x))/h$, so for $a<b$
\[
\int_a^bD_h(x)\,dx=\frac1h\Bigl(\int_b^{b+h}g-\int_a^{a+h}g\Bigr)\le1,
\]
and $\int_\R D_h\le1$. Writing $D_h(x)$ as a forward difference quotient in $\alpha$ plus a backward one in $\beta$ at $(x,x+d)$, $D_h(x)\to(T_\alpha+T_\beta)(x,x+d)$ as $h\to0$ wherever both partial derivatives exist at $(x,x+d)$; they exist outside a null set, and are measurable (Lemma~\ref{lem:meas}). The shear $(x,d)\mapsto(x,x+d)$ preserves Lebesgue measure, so for almost every $d$ this holds for almost every $x$, and Fatou's lemma along $h=1/n$ gives
\[
\int_\R(T_\alpha+T_\beta)(x,x+d)\,dx\le1\qquad\text{for almost every }d .
\]
On the diagonal $\beta-\alpha=d$ the variable $s=d/\sqrt2$ is constant; integrating against $\sqrt2\,\varphi(d/\sqrt2)\,dd$, whose total mass is $2$, gives $\Theta(\tau)\le2$. The diagonal bound uses only that $T:\R^2\to[0,1]$ is non-decreasing in each variable.

\emph{Step 5: equality.} If $\mathcal J[\tau]=-\ln2$, then $\Theta(\tau)=2$ and~\eqref{eq:conc} is an equality almost everywhere, so $\tau_u=p^*$ a.e., that is $T_\alpha=T^*_\alpha$ a.e. For almost every $\beta$ this holds for almost every $\alpha$, and since $T(\cdot,\beta)$ is non-decreasing, Lebesgue's theorem on the derivative of a monotone function gives, for all $a<b$,
\[
T(b,\beta)-T(a,\beta)\ge\int_a^bT_\alpha(x,\beta)\,dx=T^*(b,\beta)-T^*(a,\beta).
\]
Thus $T-T^*$ is non-decreasing on that line. As $\alpha\to-\infty$, $T^*\to0$ and $T\ge0$; as $\alpha\to+\infty$, $T^*\to1$ and $T\le1$; hence $0\le T-T^*\le0$ on the whole line. The good lines are dense; for any $(\alpha,\beta)$ and good $\beta'<\beta<\beta''$, monotonicity gives $T^*(\alpha,\beta')\le T(\alpha,\beta)\le T^*(\alpha,\beta'')$, and continuity of $T^*$ gives $T=T^*$ everywhere. \qed

\subsection{Properties of the maximizer}\label{sec:props}

\begin{proposition}\label{prop:props}
\begin{enumerate}
\item[(a)] The profile $\tau^*$ satisfies the Euler--Lagrange equation~\eqref{eq:EL}, and $1/\tau^*_u\to0$ as $u\to0$ or $u\to1$ (similarly in $v$).
\item[(b)] Under the uniform measure, $\tau^*$ is uniform on $[0,1]$; more precisely $\tau^*(x)$ is the Gaussian measure of the half-plane $\{t<t(x)\}$.
\item[(c)] $\tau^*(1-u,1-v)=1-\tau^*(u,v)$, $\tau^*(u,1-u)=\frac12$, and $\nabla\tau^*(\frac12,\frac12)=(1/\sqrt2,1/\sqrt2)$.
\item[(d)] In the hodograph variables $\sigma=-\ln(\tau_u\tau_v)$ and $\zeta=\frac12\ln(\tau_u/\tau_v)$ of Section~\ref{sec:tip}, $\sigma=\ln2+\alpha\beta$ and $\zeta=(\alpha^2-\beta^2)/4$. With $z=\alpha+i\beta$, $(\zeta,\sigma-\ln2)=(\operatorname{Re}z^2/4,\operatorname{Im}z^2/2)$: the gradient map is $z\mapsto z^2$ up to scaling, a double cover branched at the center.
\item[(e)] On the diagonal $u=v$, with $s_d=-\ln(uv)$,
\[
\sigma=s_d-\ln s_d-\ln\pi+\frac{\ln s_d+\ln2\pi-2}{s_d}+O\Bigl(\frac{\ln^2s_d}{s_d^2}\Bigr)\qquad(s_d\to\infty).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(a) We have $1/p^*=\sqrt2\varphi(\alpha)/\varphi(t)$, so $\partial_u(1/p^*)=\frac{\sqrt2}{\varphi(t)}\cdot\frac{\beta-\alpha}2$ and $\partial_v(1/q^*)=\frac{\sqrt2}{\varphi(t)}\cdot\frac{\alpha-\beta}2$. As $u\to0$ at fixed $v$, $\alpha^2-t^2=\frac12(\alpha^2-2\alpha\beta-\beta^2)\to\infty$, so $1/p^*\to0$. (b) The variable $t$ is standard normal. (c) The map $(u,v)\mapsto(1-u,1-v)$ sends $(\alpha,\beta,t)$ to $(-\alpha,-\beta,-t)$, and $\Phi(-t)=1-\Phi(t)$; on the antidiagonal $\beta=-\alpha$, so $t=0$; at the center $\alpha=\beta=t=0$, so $p^*=q^*=1/\sqrt2$. (d) A direct computation gives $\sigma=\ln2-2\ln\varphi(t)+\ln\varphi(\alpha)+\ln\varphi(\beta)=\ln2+t^2-\frac12(\alpha^2+\beta^2)=\ln2+\alpha\beta$, and $\zeta=\frac12\ln(\varphi(\beta)/\varphi(\alpha))$. (e) On the diagonal $\alpha=\beta$, $\sigma=\alpha^2+\ln2$ and $s_d=-2\ln\Phi(\alpha)$; insert the asymptotic expansion of $\ln\Phi(\alpha)$ as $\alpha\to-\infty$.
\end{proof}

Part (e) is the diagonal law of the tip (\S\ref{sec:tip}), here obtained by direct computation, with no regularity hypothesis. Part (d) explains the two-sheeted structure of the gradient map: on the quadrant $\alpha,\beta<0$, $z\mapsto z^2$ is a diffeomorphism onto a half-plane. A second proof of Theorem~\ref{thm:shape}, by duality, is given in Remark~\ref{rem:dualexact}; uniqueness of the maximizer for every density $\rho>0$ almost everywhere is part of Theorem~\ref{thm:conc2}.

\subsection{Quantitative concentration}

We now make the count and the concentration of Theorems~\ref{thm:Bprime} and~\ref{thm:conc2} quantitative in the square.

\begin{theorem}[Quantitative concentration in the square]\label{thm:QC}
Let $X_N$ be $N$ i.i.d.\ uniform points of $Q=(0,1)^2$ with the product order, $\lambda$ uniform on $\mathcal O(X_N)$, $Z=\mathrm{vol}\,\mathcal O(X_N)=e(X_N)/N!$ and $a:=N^{-1/50}$. There is an absolute constant $C$ such that, for $N$ large, outside an event of probability at most $\exp(-N^{0.9})$ for the joint law of $(X_N,\lambda)$,
\[\Bigl|\tfrac1N\ln Z+\tfrac12\ln N-c_2\Bigr|\le C\,a\ln N\qquad\text{and}\qquad\|\tau_\lambda-\tau^*\|_{L^1}\le C\sqrt{a\ln N}.\]
Moreover $\P(X_N\text{ bad})\le\exp(-N^{0.9})$, where $X_N$ is good if the first bound holds and $\P[\|\tau_\lambda-\tau^*\|_1>C\sqrt{a\ln N}\mid X_N]\le\exp(-Na\ln N)$. The same holds for a Poisson sprinkling $\Pi_n$ of intensity $n$, with $Z=e(\Pi_n)/|\Pi_n|!$, $a=n^{-1/50}$ and $n$ in place of $N$ in the bounds.
\end{theorem}

The proof is in Appendix~\ref{app:QC}. The lower bound $\ln e(X_N)\ge\ln N!-\frac12N\ln N-O(N)$, with probability tending to one, is due to Brightwell~\cite[Corollary~4]{Bri92}. What is new is the centering at the slab constant $c_2$, defined as a limit in Proposition~\ref{prop:cD}, with error $O(N^{1-1/50}\ln N)$ for $\ln Z+\frac12N\ln N-c_2N$ instead of the $o(N)$ of Theorem~\ref{thm:Bprime}, together with the simultaneous control of the label profile. The proof rests on the rate estimate for the planar slab constant of Theorem~\ref{thm:c2rate}, which follows from the balance inequality of Lemma~\ref{lem:ratebal}.

\begin{corollary}[Rates for the birth ranks]\label{cor:QCranks}
In the setting of Theorem~\ref{thm:QC}, let $L$ be a uniform linear extension of $X_N$ and $\tau_L$ its rank profile. For $N$ large, outside the event of probability at most $\exp(-N^{0.9})$ of Theorem~\ref{thm:QC}, with $C$ the constant there:
\begin{enumerate}
\item[(a)] $\P\bigl[\|\tau_L-\tau^*\|_{L^1(Q)}>(C+1)N^{-1/100}\sqrt{\ln N}\bigm|X_N\bigr]\le\exp(-N^{49/50}\ln N)+2\exp(-2N^{24/25})$;
\item[(b)] for every $\delta\in(0,\frac12)$ there is $C_\delta$, depending only on $\delta$, such that
\begin{align*}
&\P\Bigl[\max_{x\in X_N\cap[\delta,1-\delta]^2}\Bigl|\frac{\mathrm{rank}_L(x)}N-\tau^*(x)\Bigr|>C_\delta N^{-1/300}(\ln N)^{1/6}\Bigm|X_N\Bigr]\\
&\qquad\le\exp(-N^{49/50}\ln N)+2\exp(-2N^{24/25}).
\end{align*}
\end{enumerate}
The same holds for the Poisson sprinkling $\Pi_n$, with the same exceptional event of probability at most $\exp(-n^{0.9})$, the ranks and the rank profile normalized by $|\Pi_n|$, $n$ in place of $N$ in the thresholds, and $2\exp(-n^{24/25})$ in place of $2\exp(-2N^{24/25})$.
\end{corollary}
\begin{proof}
Write $\varepsilon_N=CN^{-1/100}\sqrt{\ln N}$, so that, for good $X_N$, $\P[\|\tau_\lambda-\tau^*\|_1>\varepsilon_N\mid X_N]\le\exp(-N^{49/50}\ln N)$ (Theorem~\ref{thm:QC}, with $Na\ln N=N^{49/50}\ln N$). By Lemma~\ref{lem:labels-ranks}, given $X_N$ the sorted labels $U_{(k)}$ are uniform order statistics independent of $L$, $\lambda_x=U_{(\mathrm{rank}_L(x))}$ and $\tau_\lambda=\beta_N\circ\tau_L$, with $\beta_N(k/N)=U_{(k)}$ and $\beta_N(0)=0$. With $F_{\pi_N}$ the empirical distribution function of the labels, as in \S\ref{sec:dev}, $F_{\pi_N}(U_{(k)})=k/N$, so $|\beta_N(k/N)-k/N|\le\Delta:=\sup_{s\in[0,1]}|F_{\pi_N}(s)-s|$ for every $k$, and $\|\tau_\lambda-\tau_L\|_\infty\le\Delta$, $|\lambda_x-\mathrm{rank}_L(x)/N|\le\Delta$. The Dvoretzky--Kiefer--Wolfowitz inequality with Massart's constant~\cite{Mas90} gives $\P(\Delta>N^{-1/50})\le2\exp(-2N^{24/25})$, independently of $X_N$.

(a) On $\{\|\tau_\lambda-\tau^*\|_1\le\varepsilon_N\}\cap\{\Delta\le N^{-1/50}\}$, $\|\tau_L-\tau^*\|_1\le\varepsilon_N+N^{-1/50}\le(C+1)N^{-1/100}\sqrt{\ln N}$.

(b) With $\alpha=\Phi^{-1}(u)$, $\beta=\Phi^{-1}(v)$, $\tau^*_u=\varphi((\alpha+\beta)/\sqrt2)/(\sqrt2\,\varphi(\alpha))$ and symmetrically for $\tau^*_v$, by the explicit form of Theorem~\ref{thm:shape}; these are continuous on the compact square $[\delta/2,1-\delta/2]^2$, and we let $K_\delta$ bound $\tau^*_u+\tau^*_v$ there. For $x\in X_N\cap[\delta,1-\delta]^2$ and $0<b\le\delta/2$, apply Lemma~\ref{lem:Q} in the square (the order is the product order, so $J^\pm(x)\supset x\pm[0,b]^2$) with $B^\pm=x\pm[0,b]^2$, of area $b^2$, and $\sigma=\tau^*$: since $\tau^*$ is non-decreasing, $\operatorname{ess\,sup}_{B^+}\tau^*\le\tau^*(x+(b,b))\le\tau^*(x)+K_\delta b$ and $\operatorname{ess\,inf}_{B^-}\tau^*\ge\tau^*(x)-K_\delta b$, so $|\lambda_x-\tau^*(x)|\le K_\delta b+\|\tau_\lambda-\tau^*\|_1/b^2$. On the event $\{\|\tau_\lambda-\tau^*\|_1\le\varepsilon_N\}\cap\{\Delta\le N^{-1/50}\}$ of the proof of (a), the choice $b=\varepsilon_N^{1/3}$, when $b\le\delta/2$, gives $|\lambda_x-\tau^*(x)|\le(K_\delta+1)\varepsilon_N^{1/3}$, uniformly in $x$, and $|\mathrm{rank}_L(x)/N-\tau^*(x)|\le(K_\delta+1)\varepsilon_N^{1/3}+N^{-1/50}$. Since $\varepsilon_N^{1/3}=C^{1/3}N^{-1/300}(\ln N)^{1/6}$, this gives (b) with $C_\delta=\max\{(K_\delta+1)C^{1/3}+1,\ 2C^{1/3}/\delta\}$: when $b>\delta/2$, the threshold $C_\delta N^{-1/300}(\ln N)^{1/6}\ge2b/\delta$ exceeds $1$, while $|\mathrm{rank}_L(x)/N-\tau^*(x)|<1$, so the event of (b) is empty. Thus $C_\delta$ depends only on $\delta$, and ``$N$ large'' only on $C$.

For $\Pi_n$, let $M=|\Pi_n|$, $d_n=n^{-1/100}\sqrt{\ln n}$ and $\varepsilon_n=Cd_n$. Given $\Pi_n$, the argument above applies with $M$ points, the ranks divided by $M$, and the threshold $d_n$ for $\Delta$. On a good configuration $M$ is large: the labels all lie in $[0,\frac14]$ with conditional probability exactly $4^{-M}$ (the order polytope is star-shaped from the origin, and $\mathcal O\cap[0,\frac14]^M=\frac14\mathcal O$), and then $\tau_\lambda\le\frac14$, so $\|\tau_\lambda-\tau^*\|_1\ge\int_Q(\tau^*-\frac14)_+=\frac9{32}$, since $\tau^*$ is uniform under the uniform measure (Proposition~\ref{prop:props}(b)). For $n$ large $\varepsilon_n<\frac9{32}$, so goodness forces $4^{-M}\le\exp(-n^{49/50}\ln n)$, that is $M\ge n^{49/50}\ln n/\ln4$. The Dvoretzky--Kiefer--Wolfowitz bound then gives $\P(\Delta>d_n\mid\Pi_n)\le2\exp(-2Md_n^2)\le2\exp(-\frac2{\ln4}n^{24/25}(\ln n)^2)\le2\exp(-n^{24/25})$, without enlarging the exceptional event of Theorem~\ref{thm:QC}. Then (a) holds with $\varepsilon_n+d_n=(C+1)d_n$ and (b) as above, since $d_n\le n^{-1/300}(\ln n)^{1/6}$ for $n$ large.
\end{proof}

The exponents are not optimized. No bound of the form (b) holds on a neighborhood of the corner $(1,0)$, nor, by symmetry, of $(0,1)$. With probability exactly $1/N$, the point $x$ of $X_N$ with the largest $u$ also has the smallest $v$, since the orders of the two coordinates are independent uniform permutations; then $x$ is incomparable to every other point, so every linear extension of $X_N\setminus\{x\}$ admits the $N$ insertions of $x$, and $\mathrm{rank}_L(x)$ is uniform on $\{1,\dots,N\}$ given $X_N$. For every $a\in[0,1]$ this gives $\P[|\mathrm{rank}_L(x)/N-a|>\frac14\mid X_N]\ge\frac12-\frac1N$. The sorted values of the coordinates are independent of the two permutations, so, given this event, $x$ lies in any fixed neighborhood of $(1,0)$ with probability tending to one. Hence configurations of probability $(1-o(1))/N$, much larger than $\exp(-N^{0.9})$, violate (b) near the corner with conditional probability bounded below. The absence of a limit of $\tau^*$ at the corners (Lemma~\ref{lem:tau-cont}) is not by itself the obstruction (compare the remark after Proposition~\ref{prop:diamondranks}).

\subsection{Ranks in probit coordinates}

Let $\mathcal U$ be the set of rank profiles of Section~\ref{sec:dev}, the $U$ with $U_\#\mu=\mathrm{Leb}_{[0,1]}$ (here the $U\in\cA$ with $U_\#\mathrm{Leb}=\mathrm{Leb}_{[0,1]}$); the rate of Theorem~\ref{thm:LDP-ranks} is $I$ on $\mathcal U$ and $+\infty$ elsewhere. In every setting, for $\kappa\ge0$, put
\begin{equation}\label{eq:Rkappa}
R(\kappa)=\inf\{I(U):U\in\mathcal U,\ \|U-\tau^*\|_{L^1(\mu)}\ge\kappa\}
\end{equation}
(in the square $\mu$ is Lebesgue measure). By Theorem~\ref{thm:LDP-ranks}, $R(\kappa)$ is the exponential cost of an $L^1(\mu)$ deviation of size $\kappa$ of the rank profile at every continuity point of $R$; Section~\ref{sec:stab} studies it in every setting (Lemma~\ref{lem:rankcost}). Here $\rho=1$, $\gamma_k$ is the standard Gaussian measure on $\R^k$, and $(\alpha,\beta,t,s)$ are the probit coordinates above, so that $\tau^*=\Phi(t)$.

\begin{proposition}[Ranks in probit coordinates]\label{prop:probit}
In the flat square, let $U\in\mathcal U$ with $I(U)<\infty$ and $W(\alpha,\beta)=\Phi^{-1}(U(\Phi(\alpha),\Phi(\beta)))$, so that $W_\#\gamma_2=\gamma_1$. Then
(a) $I(U)=-\frac12\E_{\gamma_2}[\ln(\sqrt2W_\alpha)+\ln(\sqrt2W_\beta)]$;
(b) with $m_\alpha=\E[\alpha W]$, $m_\beta=\E[\beta W]$: $m_\alpha,m_\beta>0$, $m_\alpha^2+m_\beta^2\le1$ and $I(U)\ge-\frac12\ln(2m_\alpha m_\beta)$;
(c) $I(U)\ge-\ln\E[Wt]=-\ln\bigl(1-\frac12\|W-t\|^2_{L^2(\gamma_2)}\bigr)$, $t=(\alpha+\beta)/\sqrt2$;
(d) for $|\theta|<\pi/4$, $W_\theta=\cos\theta\,t+\sin\theta\,s$ ($s=(\beta-\alpha)/\sqrt2$) is non-decreasing with law $\gamma_1$ and $I(\Phi(W_\theta))=-\frac12\ln\cos2\theta$: the bound (b) is attained on the whole family of Gaussian rotations.
\end{proposition}
\begin{proof}
(a) The function $T=U\circ(\Phi,\Phi)$ has partial derivatives almost everywhere and $U_u=T_\alpha/\varphi(\alpha)$, as in Step~3 of the proof of Theorem~\ref{thm:shape}; since $T=\Phi(W)$ and $\Phi^{-1}$ is $C^1$ on $(0,1)$, $T_\alpha=\varphi(W)W_\alpha$ almost everywhere. Hence
\[
\ln(U_uU_v)=\ln W_\alpha+\ln W_\beta+2\ln\varphi(W)-\ln\varphi(\alpha)-\ln\varphi(\beta),
\]
and $\E\ln\varphi(W)=\E\ln\varphi(\alpha)=-\frac12\ln2\pi-\frac12$ because $W$ and $\alpha$ are standard Gaussian. In the square $I=\frac12(J(1)-\mathcal J)=-\frac12(\ln2+\mathcal J)$ (\S\ref{sec:squaresetting} and Theorem~\ref{thm:shape}), which is (a).

(b) The function $W$ is finite almost everywhere, since $W_\#\gamma_2=\gamma_1$. On almost every line $\beta=\mathrm{const}$, $\alpha\mapsto W(\alpha,\beta)$ is non-decreasing and $\int W^2\varphi(\alpha)\,d\alpha<\infty$, by Fubini's theorem and $\E W^2=1$. Then $|W(M)|\varphi(M)\to0$ as $M\to\pm\infty$: if $W(M)>0$ for large $M$, then $W(M)^2\int_M^\infty\varphi\le\int_M^\infty W^2\varphi\to0$ and $\int_M^\infty\varphi\ge\varphi(M)M/(M^2+1)$; otherwise $W\le0$ and $|W(M)|\le|W(0)|$ for $M\ge0$; similarly at $-\infty$. Lemma~\ref{lem:slice} does not apply as stated, since $W$ is unbounded and $\varphi$ is not compactly supported, but the Lebesgue--Stieltjes integration by parts for the non-decreasing function $W$, whose derivative has a non-negative singular part, gives on $[-M,M]$, with $\pm M$ continuity points of $W(\cdot,\beta)$,
\[
\int_{-M}^MW_\alpha\varphi\,d\alpha\le\bigl[W\varphi\bigr]_{-M}^M+\int_{-M}^MW\alpha\varphi\,d\alpha .
\]
Letting $M\to\infty$ (monotone convergence on the left, dominated convergence on the right, $|W\alpha|\varphi$ being integrable) gives $\int W_\alpha\varphi\le\int W\alpha\varphi$, and integrating in $\beta$, $\E[W_\alpha]\le\E[\alpha W]=m_\alpha$. These bounds make the positive parts of the two logarithms in (a) integrable, and $I(U)<\infty$ their negative parts; in particular $W_\alpha>0$ almost everywhere, so $0<\E W_\alpha\le m_\alpha$. Jensen's inequality gives $-\E\ln(\sqrt2W_\alpha)\ge-\ln(\sqrt2\,\E W_\alpha)\ge-\ln(\sqrt2m_\alpha)$, and likewise in $\beta$, whence $I(U)\ge-\frac12\ln(2m_\alpha m_\beta)$. Since $\alpha$ and $\beta$ are orthonormal in $L^2(\gamma_2)$ and $\|W\|_{L^2(\gamma_2)}=1$, Bessel's inequality gives $m_\alpha^2+m_\beta^2\le1$.

(c) We have $2m_\alpha m_\beta\le(m_\alpha+m_\beta)^2/2$, and $(m_\alpha+m_\beta)/\sqrt2=\E[Wt]=1-\frac12\E(W-t)^2$ because $\E W^2=\E t^2=1$.

(d) The function $W_\theta=((\cos\theta-\sin\theta)\alpha+(\cos\theta+\sin\theta)\beta)/\sqrt2$ has positive coefficients whose squares sum to $1$, so it is non-decreasing with law $\gamma_1$; $\partial_\alpha W_\theta\,\partial_\beta W_\theta=(\cos^2\theta-\sin^2\theta)/2$ is constant, so (a) gives $I(\Phi(W_\theta))=-\frac12\ln\cos2\theta$, and $m_\alpha,m_\beta$ are these two coefficients, so that $2m_\alpha m_\beta=\cos2\theta$.
\end{proof}

\begin{corollary}[Bounds on the rank cost near zero]\label{cor:rank-small}
In the flat square, $6\le\liminf_{\kappa\to0}R(\kappa)/\kappa^2\le\limsup_{\kappa\to0}R(\kappa)/\kappa^2\le2\pi^2$.
\end{corollary}
\begin{proof}
The lower bound follows from $R\ge J_0$ and $J_0(d)\ge6d^2$ (Lemma~\ref{lem:L1d}(f)): Theorem~\ref{thm:stab} gives $I(U)\ge J_0(\|U-\tau^*\|_{L^1})$ for every $U\in\mathcal U\subset\cA$, and $J_0$ is non-decreasing on $[0,\infty)$. Neither result depends on the present section. For the upper bound, let $\kappa_\theta=\|\Phi(W_\theta)-\Phi(t)\|_{L^1(\gamma_2)}$, the $L^1$ distance between the profile $\Phi(W_\theta)$ of Proposition~\ref{prop:probit}(d), which lies in $\mathcal U$, and $\tau^*=\Phi(t)$. With $G$ standard Gaussian and independent, $|\Phi(x)-\Phi(y)|=\P(G\text{ lies between }x\text{ and }y)$, so $\kappa_\theta=\P((W_\theta-G)(t-G)<0)$; the centered Gaussian variables $W_\theta-G$ and $t-G$ have variance $2$ and correlation $(1+\cos\theta)/2$, and Sheppard's formula~\cite[p.~120]{ODo14} gives
\[
\kappa_\theta=\frac1\pi\arccos\frac{1+\cos\theta}2=\frac2\pi\arcsin\frac{|\sin(\theta/2)|}{\sqrt2}=\frac{|\theta|}{\sqrt2\,\pi}+O(|\theta|^3),
\]
continuous and strictly increasing on $[0,\pi/4)$. Since $R$ is non-decreasing, for $\kappa\le\kappa_\theta$ we get $R(\kappa)\le R(\kappa_\theta)\le I(\Phi(W_\theta))=-\frac12\ln\cos2\theta=\theta^2+O(\theta^4)$. Taking for each small $\kappa$ the $\theta$ with $\kappa_\theta=\kappa$ gives $R(\kappa)/\kappa^2\le2\pi^2(1+O(\kappa^2))$.
\end{proof}

Here $J_0$ is the function of Theorem~\ref{thm:stab} and Lemma~\ref{lem:L1d}, the Legendre transform of $a\mapsto\ln(\sinh(a/2)/(a/2))$. On the Gaussian rotations, $I(\Phi(W_\theta))/\kappa_\theta^2\to2\pi^2$ and $J_0(\kappa_\theta)/\kappa_\theta^2\to6$ as $\theta\to0$: on this family, the upper bound of Corollary~\ref{cor:rank-small} exceeds the lower bound by the factor $2\pi^2/6\approx3.29$. A formal second-order expansion of $I$ around $\tau^*$, in the Hermite basis of $L^2(\gamma_2)$ and under the constraint that the law of $W$ remain $\gamma_1$, suggests $R(\kappa)\sim C_{\mathrm{form}}\kappa^2$ with $C_{\mathrm{form}}=\pi^2\big/\int_0^1\arcsin r\,(1-r^2/4)^{-1/2}\,dr\approx16.07$; Theorem~\ref{thm:Rkappa} below proves that this is the exact limit, so the upper bound $2\pi^2$ of the Gaussian rotations is not sharp. The closed form of $\kappa_\theta$ is Sheppard's formula~\cite[p.~120]{ODo14}, and $\|U-\tau^*\|_{L^1}$ is a continuous analogue of Spearman's footrule between rankings~\cite{DG77}; what is new is their combination with the cost of linear extensions.

\subsection{The exact rank cost near zero}\label{sec:Rkappa}

In this subsection $\rho=1$ in the square, $\E$ is the expectation under $\gamma_2$, and $(\alpha,\beta,t,s)$ are the probit coordinates; points of $\R^2$ are written in the coordinates $(t,s)$ when this is said. Let $H^1(\gamma_2)$ be the space of $f\in L^2(\gamma_2)$ whose distributional gradient lies in $L^2(\gamma_2)$,
\begin{gather*}
\mathcal Q(f)=\E[f^2+|\nabla f|^2],\qquad \mathcal V=\{f\in H^1(\gamma_2):\E[f\mid t]=0\},\\
K_\star=\int_0^1\frac{\arcsin r}{\sqrt{1-r^2/4}}\,dr ,
\end{gather*}
and $\Psi(x)=x-1-\ln x\ge0$ for $x>0$.

\begin{theorem}[Rank cost near zero]\label{thm:Rkappa}
In the flat square,
\[
\lim_{\kappa\downarrow0}\frac{R(\kappa)}{\kappa^2}=C_{\mathrm{form}}:=\frac{\pi^2}{K_\star},\qquad K_\star=\frac{\pi^2}{12}+\frac{\ln^22}2+\mathrm{Li}_2\bigl(-\tfrac12\bigr)=\frac{\pi^2}6-2\chi_2\bigl(\tfrac12\bigr),
\]
with $\chi_2(x)=\sum_{n\ge0}x^{2n+1}/(2n+1)^2$ Legendre's chi function; numerically $K_\star=0.61427933\ldots$ and $C_{\mathrm{form}}=16.066964\ldots$
\end{theorem}

\begin{corollary}[Small rank deviations]\label{cor:Rkappa-LDP}
In the flat square, almost surely, for every $\kappa>0$ at which $R$ is continuous (all but countably many), $\frac1N\ln\P[\|\tau_L-\tau^*\|_{L^1}\ge\kappa\mid X_N]\to-R(\kappa)$, and
\[
\lim_{\kappa\downarrow0}\ \lim_{N\to\infty}\frac{-\ln\P[\|\tau_L-\tau^*\|_{L^1}\ge\kappa\mid X_N]}{N\kappa^2}=C_{\mathrm{form}},
\]
the limit in $\kappa$ being taken along continuity points of $R$. Small deviations of the ranks thus cost $C_{\mathrm{form}}/6\approx2.678$ times as much as those of the labels, whose constant is $6$ (Theorem~\ref{thm:stab}, Lemma~\ref{lem:L1d}).
\end{corollary}

The limits are taken in this order, first $N\to\infty$ at fixed $\kappa$; nothing is claimed for $\kappa=\kappa_N\to0$, and no rate is claimed for $R(\kappa)/\kappa^2-C_{\mathrm{form}}$.

\begin{proof}[Proof of Corollary~\ref{cor:Rkappa-LDP}]
By Theorem~\ref{thm:LDP-ranks}, almost surely the conditional laws of $\tau_L$ satisfy a large deviation principle in $(\cM,L^1)$ with speed $N$ and rate $I$ on $\mathcal U$, $+\infty$ elsewhere. The map $U\mapsto\|U-\tau^*\|_{L^1}$ is continuous, so the closed set $\{\ge\kappa\}$ and the open set $\{>\kappa\}$ give the bounds $-R(\kappa)$ and $-\lim_{\kappa'\downarrow\kappa}R(\kappa')$; $R$ is non-decreasing, hence continuous outside a countable set, and Theorem~\ref{thm:Rkappa} gives the double limit.
\end{proof}

\begin{proposition}[The Gaussian variational constant]\label{prop:Bstar}
\[
B_\star^2:=\sup_{0\ne f\in\mathcal V}\frac{\E[\varphi(t)|f|]^2}{\mathcal Q(f)}=\frac{K_\star}{2\pi^2},
\]
and the supremum is attained at $f^*=\int_0^1T_rg\,dr$, where $g(t,s)=\varphi(t)\operatorname{sgn}s$ and $T_r$ is the Ornstein--Uhlenbeck (Mehler) operator of Lemma~\ref{lem:mehler}; explicitly
\[
f^*(t,s)=\int_0^1\frac{e^{-r^2t^2/(2(2-r^2))}}{\sqrt{2\pi(2-r^2)}}\Bigl(2\Phi\Bigl(\frac{rs}{\sqrt{1-r^2}}\Bigr)-1\Bigr)dr,\qquad \mathcal Q(f^*)=\E[\varphi(t)|f^*|]=\frac{K_\star}{2\pi^2}.
\]
\end{proposition}

A first-order optimal deviation of the ranks is thus the shear $W\approx t+\kappa f^*/B_\star^2$: points with $s>0$, that is $v>u$, are born later and those with $s<0$ earlier, by an amount that decays in $|t|$. The Gaussian rotations of Proposition~\ref{prop:probit}(d) correspond to $f\propto s$ and cost $2\pi^2\approx19.74$ (Corollary~\ref{cor:rank-small}). Theorem~\ref{thm:Rkappa} follows from $\lim R(\kappa)/\kappa^2=1/(2B_\star^2)$, proved below by an exact energy identity, an upper bound by flows that preserve the law and a lower bound by compactness, and from Proposition~\ref{prop:Bstar}. The proof uses from this paper only part~(a) of Proposition~\ref{prop:probit}, and for the corollary Theorems~\ref{thm:LDP-ranks} and~\ref{thm:stab}; it needs no minimizer and no regularity of the competitors.

\paragraph{Notation.} For $U\in\mathcal U$ put $W(\alpha,\beta)=\Phi^{-1}(U(\Phi(\alpha),\Phi(\beta)))$, so that $W_\#\gamma_2=\gamma_1$, $\tau^*$ corresponds to $W=t$, and $\|U-\tau^*\|_{L^1}=\E|\Phi(W)-\Phi(t)|$. Since $W_\#\gamma_2=\gamma_1$, $W$ is finite almost everywhere; for a box $[a,b]^2$ the open quadrants $\{x<a\}^2$ and $\{x>b\}^2$ contain points $z^\pm$ with $W(z^\pm)$ finite, and $W(z^-)\le W\le W(z^+)$ on the box. So $W$ is finite everywhere, bounded on bounded sets and non-decreasing in $\alpha$ and in $\beta$. It is Lebesgue measurable, and Fubini--Tonelli is used below for the completed product measure. Write $\varphi_2(\alpha,\beta)=\varphi(\alpha)\varphi(\beta)=\varphi(t)\varphi(s)$. On each line $\beta=\mathrm{const}$, let $D_\alpha W(\cdot,\beta)$ be the Lebesgue--Stieltjes measure of $W(\cdot,\beta)$, $\partial^a_\alpha W$ the density of its absolutely continuous part (almost everywhere the partial derivative $W_\alpha$ of Proposition~\ref{prop:probit}) and $D^s_\alpha W(\cdot,\beta)\ge0$ its singular part; likewise in $\beta$. Put $X_\alpha=\sqrt2\,\partial^a_\alpha W$, $X_\beta=\sqrt2\,\partial^a_\beta W$,
\[
\sigma_\alpha=\int_\R\Bigl(\int\varphi_2\,dD^s_\alpha W(\cdot,\beta)\Bigr)d\beta,\qquad\sigma_\beta\text{ likewise},\qquad S=\frac{\sigma_\alpha+\sigma_\beta}{\sqrt2}\in[0,\infty].
\]
These are measurable: $\beta\mapsto\int\varphi_2\,dD_\alpha W(\cdot,\beta)$ is a monotone limit of $\beta\mapsto-\int W\partial_\alpha(\psi_k\varphi_2)\,d\alpha$ with cut-offs $\psi_k\uparrow1$ (Lemma~\ref{lem:lineibp}(a)); $\partial^a_\alpha W=\limsup_nn(W(\alpha+\frac1n,\beta)-W(\alpha,\beta))$ wherever the derivative exists, so $\beta\mapsto\int\varphi_2\,\partial^a_\alpha W\,d\alpha$ is measurable (Tonelli); and on the full-measure set of $\beta$ where $\int\varphi_2\,dD_\alpha W(\cdot,\beta)<\infty$ (Lemma~\ref{lem:lineibp}(b)) the inner integral equals $\int\varphi_2\,dD_\alpha W(\cdot,\beta)-\int\varphi_2\,\partial^a_\alpha W\,d\alpha$, the null complement not affecting $\sigma_\alpha$.

\begin{lemma}[Integration by parts on lines]\label{lem:lineibp}
Let $U\in\mathcal U$. (a) For $p\in C^1_c(\R^2)$ and every $\beta$, $\int p\varphi_2\,dD_\alpha W(\cdot,\beta)=-\int W\,\partial_\alpha(p\varphi_2)\,d\alpha$. (b) For almost every $\beta$, $\int W(\alpha,\beta)^2\varphi(\alpha)\,d\alpha<\infty$ and $\int\varphi\,dD_\alpha W(\cdot,\beta)=\int W\alpha\varphi(\alpha)\,d\alpha$, both sides finite. The same holds with $\alpha$ and $\beta$ exchanged.
\end{lemma}

\begin{proof}
Fix $\beta$, $F=W(\cdot,\beta)$ and $\mu=D_\alpha F$. For continuity points $x<y$ of $F$ and $\psi\in C^1[x,y]$, writing $\psi(\alpha')=\psi(y)-\int_{\alpha'}^y\psi'$ and using Fubini and $\mu((x,a])=F(a)-F(x)$ for all but countably many $a$, $\int_{(x,y]}\psi\,d\mu=[F\psi]_x^y-\int_x^yF\psi'\,d\alpha$. (a) follows with $\psi=p\varphi_2(\cdot,\beta)$ and $x,y$ outside its support. (b) Since $\E W^2=1$, $\int F^2\varphi<\infty$ for almost every $\beta$, and then $|F(M)|\varphi(M)\to0$ as $M\to\pm\infty$, (if $F(M)>0$, $F(M)^2(1-\Phi(M))\le\int_M^\infty F^2\varphi$ and $1-\Phi(M)\ge\varphi(M)/(2M)$ for $M\ge1$, so $|F(M)|\varphi(M)\le(2M\varphi(M))^{1/2}(\int F^2\varphi)^{1/2}$; otherwise $|F(M)|\le|F(0)|$ for $M\ge0$), and symmetrically at $-\infty$. With $\psi=\varphi$, $\varphi'=-\alpha\varphi$ and continuity points $\pm M$, $\int_{(-M,M]}\varphi\,d\mu=[F\varphi]_{-M}^M+\int_{-M}^MF\alpha\varphi$; letting $M\to\infty$ (monotone convergence on the left, dominated convergence on the right, $|F\alpha|\varphi\le\frac12(F^2+\alpha^2)\varphi$) gives the identity, the right side being finite.
\end{proof}

\begin{lemma}[Energy identity]\label{lem:energyE3}
Let $U\in\mathcal U$ with $I(U)<\infty$. Then $X_\alpha,X_\beta>0$ almost everywhere, $\E X_\alpha,\E X_\beta\le\sqrt2$, $\Psi(X_\alpha),\Psi(X_\beta)\in L^1(\gamma_2)$, $S<\infty$ and
\[
I(U)=\tfrac12\,\E(W-t)^2+S+\tfrac12\bigl(\E\Psi(X_\alpha)+\E\Psi(X_\beta)\bigr),
\]
a sum of three non-negative terms.
\end{lemma}

\begin{proof}
Multiplying Lemma~\ref{lem:lineibp}(b) by $\varphi(\beta)$ and integrating gives $\E[\partial^a_\alpha W]+\sigma_\alpha=\E[\alpha W]$, so $\sigma_\alpha<\infty$ and $\E X_\alpha=\sqrt2(\E[\alpha W]-\sigma_\alpha)\le\sqrt2$ by Cauchy--Schwarz ($\E\alpha^2=\E W^2=1$); likewise in $\beta$. By Proposition~\ref{prop:probit}(a), $I(U)=-\frac12\E[\ln X_\alpha+\ln X_\beta]$; since $(\ln X_i)^+\le X_i\in L^1$ and $I(U)<\infty$, $X_i>0$ almost everywhere, $\ln X_i\in L^1$ and $\Psi(X_i)\in L^1$. With $\alpha+\beta=\sqrt2\,t$, $\E X_\alpha+\E X_\beta=2\E[tW]-2S$, and $\E[tW]=1-\frac12\E(W-t)^2$; hence $-\sum_i\E\ln X_i=\sum_i\E\Psi(X_i)-\sum_i\E(X_i-1)=\sum_i\E\Psi(X_i)+\E(W-t)^2+2S$.
\end{proof}

\paragraph{Upper bound.} For $f\in H^1(\gamma_2)$, $\bar f(t)=\E[f\mid t]$ lies in $H^1(\gamma_1)$ and $\bar f'=\E[\partial_tf\mid t]$: test the derivative of $f$ against $\psi(t)\varphi(s)\chi(s/R)$, $\psi\in C^\infty_c(\R)$, $\chi\in C^\infty_c$ equal to $1$ on $[-1,1]$, and let $R\to\infty$ by dominated convergence. Consequently $\mathcal V\cap C^\infty_c(\R^2)$ is dense in $\mathcal V$ for $\mathcal Q^{1/2}$: $C^\infty_c$ is dense in $H^1(\gamma_2)$ (cut off by $\chi(|x|/R)$, then mollify, the Gaussian density being bounded above and below on balls), and if $f_k\to f\in\mathcal V$ with $f_k\in C^\infty_c$, then for a fixed $\psi\in C^\infty_c(\R)$ with $\int\psi\varphi=1$, $\tilde f_k=f_k-\bar f_k(t)\psi(s)\in\mathcal V\cap C^\infty_c$ and $\mathcal Q(\bar f_k\psi)\to0$, since $\bar f_k=\E[f_k-f\mid t]$ and $\bar f_k'=\E[\partial_t(f_k-f)\mid t]$. As $|\E[\varphi(t)|f|]-\E[\varphi(t)|g|]|\le\|\varphi\|_\infty\mathcal Q(f-g)^{1/2}$, $B_\star$ is also the supremum over $\mathcal V\cap C^\infty_c$, and $B_\star\le\|\varphi\|_\infty<\infty$.

\begin{lemma}[Competitors that preserve the law]\label{lem:flowE3}
Let $0\ne f\in\mathcal V\cap C^\infty_c$ and, in the coordinates $(t,s)$, $\omega(t,s)=-\varphi_2(t,s)^{-1}\int_{-\infty}^s\partial_t(\varphi_2f)(t,u)\,du$. Then $\omega\in C^\infty_c$ and the flow $\mathcal F_a$ of the field $Y=(f,\omega)$ preserves $\gamma_2$. Let $W_a=t\circ\mathcal F_a$, as a function of $(\alpha,\beta)$, and $U_a=\Phi\circ W_a\circ(\Phi^{-1},\Phi^{-1})$. There are $a_0>0$ and $C$ such that for $|a|\le a_0$, $U_a\in\mathcal U$,
\[
I(U_a)\le\tfrac{a^2}2\mathcal Q(f)+C|a|^3,\qquad\|U_a-\tau^*\|_{L^1}\ge|a|\,\E[\varphi(t)|f|]-Ca^2 .
\]
\end{lemma}

\begin{proof}
The function $\omega$ is smooth and vanishes outside the $t$-projection of $\operatorname{supp}f$ and below it in $s$; above it, $\int_\R\partial_t(\varphi_2f)(t,u)\,du=\partial_t(\varphi(t)\E[f\mid t])=0$. So $\omega\in C^\infty_c$, $\operatorname{div}(\varphi_2Y)=0$, and the flow of $Y$, the identity off $\operatorname{supp}Y$, preserves $\gamma_2$ (Liouville); hence $(W_a)_\#\gamma_2=\gamma_1$ and $(U_a)_\#\mathrm{Leb}=\mathrm{Leb}_{[0,1]}$. From $\partial_aW_a=f\circ\mathcal F_a$ and $\partial_a^2W_a=(Y\cdot\nabla f)\circ\mathcal F_a$, $W_a=t+af+a^2r_a$ with $\sup_{|a|\le1}\|r_a\|_{C^1}<\infty$ and $W_a-t$ supported in $\operatorname{supp}Y$. So $\sqrt2\,\partial_\alpha W_a=1+\sqrt2\,a\,\partial_\alpha f+O(a^2)$ uniformly, likewise in $\beta$, and for $|a|\le a_0$ both lie in $[\frac12,\frac32]$: $U_a$ is non-decreasing in each variable, with values in $(0,1)$, so $U_a\in\mathcal U$. The function $U_a$ is $C^1$ and $\ln(\partial_uU_a\partial_vU_a)=\ln\partial_\alpha W_a+\ln\partial_\beta W_a+\frac12(\alpha^2+\beta^2)-W_a^2$; the first two terms are bounded and $\frac12(\alpha^2+\beta^2)-W_a^2$ is integrable with $\gamma_2$-mean $1-1=0$, so $I(U_a)<\infty$ directly from the definition. Since $W_a$ is $C^1$, $S=0$, and Lemma~\ref{lem:energyE3} with $\Psi(1+x)=\frac{x^2}2+O(|x|^3)$ gives $I(U_a)=\frac{a^2}2(\E f^2+\E|\nabla f|^2)+O(|a|^3)$. Finally $|\Phi(t+x)-\Phi(t)-\varphi(t)x|\le\frac{\varphi(1)}2x^2$, so $\E|\Phi(W_a)-\Phi(t)|\ge|a|\,\E[\varphi(t)|f|]-Ca^2$.
\end{proof}

Given $\varepsilon\in(0,1)$, take $f\in\mathcal V\cap C^\infty_c$ with $\E[\varphi|f|]^2\ge(1-\varepsilon)B_\star^2\mathcal Q(f)$, $\mu_f=\E[\varphi(t)|f|]$ and $a=(1+\varepsilon)\kappa/\mu_f$. For $\kappa$ small (so that $|a|\le a_0$), Lemma~\ref{lem:flowE3} gives $\|U_a-\tau^*\|_{L^1}\ge\kappa$, hence $R(\kappa)\le I(U_a)\le\frac{(1+\varepsilon)^2}{1-\varepsilon}\frac{\kappa^2}{2B_\star^2}+C\kappa^3$, and, letting $\kappa\to0$ and then $\varepsilon\to0$, $\limsup_{\kappa\to0}R(\kappa)/\kappa^2\le1/(2B_\star^2)$. In particular $R(\kappa)<\infty$ for small $\kappa$.

\paragraph{Lower bound.} Let $\kappa_n\downarrow0$ realize $\liminf R(\kappa)/\kappa^2$, and $U_n\in\mathcal U$ with $\|U_n-\tau^*\|_{L^1}\ge\kappa_n$ and $I_n:=I(U_n)\le R(\kappa_n)+\kappa_n^3\le C_0\kappa_n^2$; no minimizer is needed. Let $W_n$ be the probit form of $U_n$ and $f_n=(W_n-t)/\kappa_n$.

\emph{Step 1: bounds.} By Lemma~\ref{lem:energyE3}, $\E f_n^2\le2C_0$, $S_n\le I_n$ and $\E\Psi(X_i^{(n)})\le2I_n$. Since $(\sqrt x-1)^2\le\Psi(x)$, Cauchy--Schwarz and $\E X^{(n)}_i\le\sqrt2$ give $\E|X^{(n)}_i-1|\le\sqrt{2I_n}\,\sqrt{2\sqrt2+2}\le C\kappa_n$.

\emph{Step 2: compactness.} On each line, $|D_\alpha f_n|\le\kappa_n^{-1}(|\partial^a_\alpha W_n-2^{-1/2}|\,d\alpha+D^s_\alpha W_n)$, so $\iint\varphi_2\,d|D_\alpha f_n|\,d\beta\le\kappa_n^{-1}(2^{-1/2}\E|X^{(n)}_\alpha-1|+\sigma^{(n)}_\alpha)\le C'$, and likewise in $\beta$. On the ball $\mathbb B_{R+3}$, $\varphi_2\ge c_R>0$; integrating $|f_n(x+he_\alpha)-f_n(x)|\le|D_\alpha f_n|([x,x+he_\alpha])$ over the starting points ($f_n$ is everywhere defined, $W_n$ being so) and combining the two directions gives $\int_{\mathbb B_{R+2}}|f_n(x+h)-f_n(x)|\,dx\le2|h|C'/c_R$ for $|h|\le1$. With a cut-off $\eta_R\in C^\infty_c(\mathbb B_{R+1})$ equal to $1$ on $\mathbb B_R$, $\zeta_n=\eta_Rf_n$ satisfies $\int|\zeta_n(x+h)-\zeta_n(x)|\,dx\le C_R|h|$ and $\sup_n\|\zeta_n\|_{L^1}<\infty$ (by the $L^2(\gamma_2)$ bound), so by the Kolmogorov--Riesz theorem~\cite{HOH10} $(f_n)$ is precompact in $L^1(\mathbb B_R)$ for every $R$. A diagonal argument and weak compactness in $L^2(\gamma_2)$ give a subsequence (the two limits agree, testing against bounded compactly supported functions) with $f_n\rightharpoonup f$ weakly in $L^2(\gamma_2)$ and $f_n\to f$ in $L^1(\mathbb B_R)$ for every $R$.

\emph{Step 3: the constraints pass to the limit.} (i) We have $\kappa_n\le\E|\Phi(W_n)-\Phi(t)|\le\kappa_n\E[\varphi(t)|f_n|]+\frac{\varphi(1)}2\kappa_n^2\E f_n^2$, so $\E[\varphi(t)|f_n|]\ge1-C\kappa_n$; splitting on $\mathbb B_R$ and its complement, $\E[\varphi(t)|f_n|]\to\E[\varphi(t)|f|]$, hence $\E[\varphi(t)|f|]\ge1$. (ii) For $h\in C^\infty_c(\R)$ and $\mathcal H(x)=\int_{-\infty}^xh$, $W_n$ and $t$ have the same law, so $0=\E[\mathcal H(t+\kappa_nf_n)-\mathcal H(t)]=\kappa_n\E[h(t)f_n]+O(\kappa_n^2\E f_n^2)$; ($\mathcal H''=h'$ being bounded), hence $\E[h(t)f]=0$ for all $h$ and, $C^\infty_c(\R)$ being dense in $L^2(\gamma_1)$, $\E[f\mid t]=0$.

\emph{Step 4: the energy passes to the limit.} Let $p=(p_\alpha,p_\beta)\in C^\infty_c(\R^2)^2$ and $n$ so large that $\kappa_n\|p\|_\infty\le\frac12$. The identity $\Psi(x)-[\lambda(x-1)+\lambda+\ln(1-\lambda)]=\Psi((1-\lambda)x)\ge0$ with $\lambda=\kappa_np_i$ gives $\E\Psi(X^{(n)}_i)\ge\kappa_n\E[p_i(X^{(n)}_i-1)]+\E[\kappa_np_i+\ln(1-\kappa_np_i)]$. By Lemma~\ref{lem:lineibp}(a), with $\partial^*_\alpha p=\partial_\alpha p-\alpha p$ and $\E[p_\alpha]=-\sqrt2\,\E[t\,\partial^*_\alpha p_\alpha]$,
\[
\begin{aligned}\E[p_\alpha(X^{(n)}_\alpha-1)]&=-\sqrt2\,\kappa_n\E[f_n\partial^*_\alpha p_\alpha]-\sqrt2\iint p_\alpha\varphi_2\,dD^s_\alpha W_n\,d\beta\\&\ge-\sqrt2\,\kappa_n\E[f_n\partial^*_\alpha p_\alpha]-\sqrt2\,\|p\|_\infty\sigma^{(n)}_\alpha ,\end{aligned}
\]
and likewise in $\beta$. With $\ln(1-x)\ge-x-\frac{x^2}2-\frac23|x|^3$ for $|x|\le\frac12$ and Lemma~\ref{lem:energyE3},
\[
\frac{I_n}{\kappa_n^2}\ge\tfrac12\E f_n^2+\frac{(1-\kappa_n\|p\|_\infty)S_n}{\kappa_n^2}-\frac1{\sqrt2}\sum_i\E[f_n\partial^*_ip_i]-\frac14\sum_i\E p_i^2-\frac{\kappa_n}3\sum_i\E|p_i|^3 .
\]
The singular term is non-negative. With $\Lambda=\liminf I_n/\kappa_n^2$ and weak lower semicontinuity, $\Lambda\ge\frac12\E f^2+\sup_p\{-\frac1{\sqrt2}\ell(p)-\frac14\E|p|^2\}$, $\ell(p)=\sum_i\E[f\partial^*_ip_i]=\sum_i\int f\,\partial_i(p_i\varphi_2)$. Scaling $p$ gives $\ell(p)^2\le2\Lambda\,\E|p|^2$, so by the Riesz representation $\ell(p)=-\E[\Gamma\cdot p]$ with $\Gamma\in L^2(\gamma_2)^2$, $\Gamma=\nabla f$ in the sense of distributions, $f\in H^1(\gamma_2)$, and the supremum equals $\frac12\E|\nabla f|^2$ (take $p\to\sqrt2\nabla f$). Hence $\Lambda\ge\frac12\mathcal Q(f)$.

By Step~3, $f\in\mathcal V$ and $\E[\varphi(t)|f|]\ge1$, so $\mathcal Q(f)\ge1/B_\star^2$ and $\liminf_{\kappa\to0}R(\kappa)/\kappa^2\ge\liminf_nI_n/\kappa_n^2\ge1/(2B_\star^2)$. With the upper bound, $\lim_{\kappa\to0}R(\kappa)/\kappa^2=1/(2B_\star^2)$.

\paragraph{The constant.} Let $(H_k)$ be the orthonormal Hermite polynomials of $L^2(\gamma_1)$, so that the $H_i(t)H_j(s)$ form an orthonormal basis of $L^2(\gamma_2)$, and $\hat f_{ij}=\E[fH_i(t)H_j(s)]$. Integrating by parts against $H_iH_j\varphi_2$ (with the cut-off above) gives $\E(\partial_tf)^2=\sum i\hat f_{ij}^2$ and $\E(\partial_sf)^2=\sum j\hat f_{ij}^2$ for $f\in H^1(\gamma_2)$, so $\mathcal Q(f)=\sum(1+i+j)\hat f_{ij}^2$, and $f\in\mathcal V$ if and only if $\hat f_{i0}=0$ for all $i$.

\begin{lemma}[Mehler]\label{lem:mehler}
For $r\in[0,1)$ let $(t,t')$ and $(s,s')$ be independent pairs of standard Gaussians, each of correlation $r$, and $T_rq(x)=\E\,q(rx+\sqrt{1-r^2}Z)$, $Z$ standard Gaussian in $\R^2$. Then $T_r(H_iH_j)=r^{i+j}H_iH_j$ and $\E[q(t,s)q(t',s')]=\sum_{i,j}r^{i+j}\hat q_{ij}^2$ for $q\in L^2(\gamma_2)$~\cite[Ch.~11]{ODo14},~\cite[\S1.4]{Bog98}.
\end{lemma}

For $q\in L^2(\gamma_2)$ let $N(q)=\sup\{\E[qf]:f\in\mathcal V,\ \mathcal Q(f)\le1\}$. By Parseval and Cauchy--Schwarz, $N(q)^2\le A(q):=\sum_{i\ge0,j\ge1}\hat q_{ij}^2/(1+i+j)$, and the polynomials $P_n=\sum_{i+j\le n,\,j\ge1}\hat q_{ij}H_iH_j/(1+i+j)\in\mathcal V$, satisfy $\mathcal Q(P_n)=\E[qP_n]=A_n\uparrow A(q)$ with $A_n=\sum_{i+j\le n,\,j\ge1}\hat q_{ij}^2/(1+i+j)$, and, normalized, show $N(q)^2=A(q)$ (trivially if $A(q)=0$). Since $\E[\varphi(t)|f|]=\sup_{|h|\le1}\E[\varphi(t)hf]$, $B_\star=\sup_{|h|\le1}N(\varphi(t)h)$. Writing $(1+i+j)^{-1}=\int_0^1r^{i+j}dr$ and using Lemma~\ref{lem:mehler}, with $\bar q=\E[q\mid t]$,
\[
N(q)^2=\int_0^1\bigl(\E[q(t,s)q(t',s')]-\E[\bar q(t)\bar q(t')]\bigr)dr,
\]
and, conditioning on $(t,t')$,
\[
N(\varphi h)^2=\int_0^1\E_{t,t'}\bigl[\varphi(t)\varphi(t')\,C_r(h(t,\cdot),h(t',\cdot))\bigr]dr,
\]
where $C_r(a,b)=\E[a(s)b(s')]-\E a\,\E b$.

\begin{lemma}[Covariance bound]\label{lem:covE3}
For $r\in[0,1)$ and measurable $a,b:\R\to[-1,1]$, $C_r(a,b)\le\frac2\pi\arcsin r$, with equality for $a=b=\operatorname{sgn}$.
\end{lemma}

\begin{proof}
For measurable $A,B$ with $\gamma_1(A)=\Phi(x)$, $\gamma_1(B)=\Phi(y)$, Borell's noise stability theorem~\cite{Bor85},~\cite[Theorem~1.1]{MN15} gives $\P(s\in A,s'\in B)\le\Phi_r(x,y):=\P(s\le x,s'\le y)$ for $r\ge0$. By Plackett's identity~\cite{Pla54} $\partial_v\Phi_v(x,y)=p_v(x,y)$, the bivariate normal density of correlation $v$, so $\Phi_r(x,y)-\Phi(x)\Phi(y)=\int_0^rp_v(x,y)\,dv\le\int_0^r\frac{dv}{2\pi\sqrt{1-v^2}}=\frac{\arcsin r}{2\pi}$, since $x^2-2vxy+y^2\ge0$. Writing $a=-1+\int_{-1}^1\one_{\{a>\lambda\}}d\lambda$ and $b$ likewise, bilinearity, $C_r(\text{const},\cdot)=0$ and Fubini give $C_r(a,b)=\iint_{[-1,1]^2}C_r(\one_{\{a>\lambda\}},\one_{\{b>\mu\}})\,d\lambda\,d\mu\le4\cdot\frac{\arcsin r}{2\pi}$. For $a=b=\operatorname{sgn}$, $\E[\operatorname{sgn}s\operatorname{sgn}s']=1-\frac2\pi\arccos r=\frac2\pi\arcsin r$ (Sheppard~\cite[p.~120]{ODo14}).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:Bstar} and Theorem~\ref{thm:Rkappa}]
By Lemma~\ref{lem:covE3},
\[
N(\varphi h)^2\le\int_0^1\frac2\pi\arcsin r\ \E[\varphi(t)\varphi(t')]\,dr,
\]
with equality for $h=\operatorname{sgn}s$, which does not depend on $t$; and $\E[\varphi(t)\varphi(t')]=\frac1{2\pi}\det(I+\Sigma_r)^{-1/2}=\frac1{4\pi\sqrt{1-r^2/4}}$. Hence $B_\star^2=K_\star/(2\pi^2)$ and $1/(2B_\star^2)=\pi^2/K_\star$. For $g=\varphi(t)\operatorname{sgn}s$, $\bar g=0$, and $f^*=\sum\hat g_{ij}H_iH_j/(1+i+j)$, a limit in $\mathcal Q^{1/2}$ of polynomials of $\mathcal V$ (Cauchy by the Hermite form of $\mathcal Q$, $H^1(\gamma_2)$ being complete and $\mathcal V$ closed), has $\mathcal Q(f^*)=\E[gf^*]=B_\star^2$; by Lemma~\ref{lem:mehler}, $f^*=\int_0^1T_rg\,dr$, which is the displayed formula ($T_r\varphi(t)=e^{-r^2t^2/(2(2-r^2))}/\sqrt{2\pi(2-r^2)}$, $T_r\operatorname{sgn}(s)=2\Phi(rs/\sqrt{1-r^2})-1$). It has the sign of $s$, so $\E[\varphi(t)|f^*|]=\E[gf^*]=B_\star^2$. For the closed form of $K_\star$, put $r=\sin\theta$ and integrate by parts with $\frac d{d\theta}2\arcsin(\frac12\sin\theta)=\cos\theta/\sqrt{1-\sin^2\theta/4}$: $K_\star=\frac{\pi^2}6-2\int_0^{\pi/2}\arcsin(\frac12\sin\theta)\,d\theta=\frac{\pi^2}6-2\chi_2(\frac12)$, by the series of $\arcsin$ and $\int_0^{\pi/2}\sin^{2n+1}=\frac{4^n(n!)^2}{(2n)!(2n+1)}$; then $\chi_2(x)=\frac12(\mathrm{Li}_2(x)-\mathrm{Li}_2(-x))$ and $\mathrm{Li}_2(\frac12)=\frac{\pi^2}{12}-\frac{\ln^22}2$ give the dilogarithm form.
\end{proof}

\begin{remark}[Numerical checks]\label{rem:Rkappa-num}
The three forms of $K_\star$ agree to $30$ digits (adaptive quadrature, dilogarithm, series of $\chi_2$), and quadrature of the explicit $f^*$ gives $\mathcal Q(f^*)/(2\E[\varphi|f^*|]^2)=C_{\mathrm{form}}$ to relative error $7\cdot10^{-14}$. An independent construction of competitors, $t+af^*$ made exactly $\gamma_1$-distributed by re-quantiling, gives, for the tested values of $a$, ratios $I/\mathrm{dist}^2$ that decrease towards $C_{\mathrm{form}}$ as $a$ decreases (status N; scripts and outputs in the deposit, Section~\ref{sec:method}). The proof shows that near-minimizing sequences have, after normalization, subsequential limits that are extremals of $B_\star$; whether $f^*$ is the only one up to sign is not claimed.
\end{remark}

\section{Duality in the square}\label{sec:sid}

For every density $\rho\in\mathcal D$ on the square, the maximal value $J(\rho)$ and the maximal value $J(\bar\rho)$ of the reflected density add up to $-2\ln2$ (Theorem~\ref{thm:strongdual}); maximizers exist for every such $\rho$, and they are unique $\rho$-almost everywhere, quantitatively (Corollary~\ref{cor:U2}, through Theorem~\ref{thm:stab} of Section~\ref{sec:stab}). The weak inequality is an area argument for the pair $(\tau,\psi)$; equality is reached by a continuous max-flow/min-cut theorem.

\subsection{The conjugate problem}

Let $\cA$ be as in \S\ref{sec:setting}, and $\bar\cA$ the set of $\psi:(0,1)^2\to[0,1]$ non-increasing in $u$ and non-decreasing in $v$. The reflection $\sigma\mapsto1-\sigma(u,1-v)$ is a bijection $\cA\to\bar\cA$. Let $\mathcal D$ be the set of probability densities on $(0,1)^2$ with $\int\rho|\ln\rho|<\infty$, put $\bar\rho(u,v)=\rho(u,1-v)$, and recall $\mathcal J_\rho[\tau]=\int\rho\ln(\tau_u\tau_v/\rho)$ and $J(\rho)=\sup_\cA\mathcal J_\rho$, with the conventions $\ln0=-\infty$ and $\rho\ln(\cdot/\rho)=0$ on $\{\rho=0\}$. These functionals depend only on the class of $\tau$ modulo null sets: two monotone functions that agree almost everywhere have the same partial derivatives almost everywhere (Fubini and the one-dimensional case). The change of variables $v\mapsto1-v$ gives
\[
J(\bar\rho)=\sup_{\psi\in\bar\cA}\bar{\mathcal J}_\rho[\psi],\qquad\bar{\mathcal J}_\rho[\psi]=\int\rho\ln\frac{|\psi_u|\psi_v}{\rho}.
\]
If $P_n$ is the order of $n$ independent points with density $\rho$, then $\bar P_n$ is the order of the points $(U_i,1-V_i)$, which have density $\bar\rho$. A density in $\mathcal D$ need not have uniform marginals; let $F_1,F_2$ be its marginal distribution functions, with densities $p_1,p_2$, and $c$ the density of its copula (the permuton of $\rho$), so that $\rho=c(F_1,F_2)\,p_1p_2$ almost everywhere and $\int c\ln c=\int\rho\ln\rho-\sum_i\int p_i\ln p_i<\infty$. Extend $\sigma$ to the closed square by $\sigma(z)=\sup\{\sigma(z'):z'\in Q,\ z'\le z\}$ ($0$ if this set is empty), so that $\sigma\circ(F_1,F_2)$ lies in $\cA$, the identities between derivatives below being required $\rho\,dz$-almost everywhere. Then $\mathcal J_\rho[\sigma\circ(F_1,F_2)]=\mathcal J_c[\sigma]$, since the pull-back multiplies the partial derivatives by $p_1$ and $p_2$, which cancel in the logarithm. Conversely, the generalized quantile functions have reciprocal derivatives at corresponding points almost everywhere, and the plateaus of $F_i$ carry no marginal mass, so $J(\rho)$ and $J(c)$ correspond and one may replace $\rho$ by $c$. By Chabrillac and Crouzeix~\cite{CC87}, functions in $\cA$ and $\bar\cA$ are differentiable almost everywhere; their partial derivatives are those of Lemma~\ref{lem:meas}.

\subsection{Weak duality}

\begin{theorem}[Weak duality]\label{thm:weakdual}
Let $\rho\in\mathcal D$.
\begin{enumerate}
\item For $\tau\in\cA$ and $\psi\in\bar\cA$, $\mathcal J_\rho[\tau]$ and $\bar{\mathcal J}_\rho[\psi]$ are well defined in $[-\infty,\infty)$, and $J(\rho)$, $J(\bar\rho)$ are finite.
\item For all $\tau\in\cA$, $\psi\in\bar\cA$, where $\det D(\tau,\psi)=\tau_u\psi_v+\tau_v|\psi_u|\ge0$,
\[
\mathcal J_\rho[\tau]+\bar{\mathcal J}_\rho[\psi]\le-2\ln2-2\Bigl(1-\int\det D(\tau,\psi)\Bigr)\le-2\ln2 .
\]
In particular $J(\rho)+J(\bar\rho)\le-2\ln2$.
\item If both terms are finite, equality $\mathcal J_\rho[\tau]+\bar{\mathcal J}_\rho[\psi]=-2\ln2$ holds if and only if $\tau_u\psi_v=\tau_v|\psi_u|=\rho/2$ almost everywhere. Then $(\tau,\psi)$ pushes $\rho\,dz$ forward to Lebesgue measure on $(0,1)^2$.
\end{enumerate}
\end{theorem}

The proof uses two lemmas on the map $f=(\tau,\psi)$. For his functional on locally uniform permutations, Sj\"ostrand proves an injectivity lemma and invokes an area theorem of the same kind~\cite[Lemma~5.3 and Theorem~5.4, the latter quoted from Fremlin's \emph{Measure Theory}, 263D]{Sjo22}, and certifies a maximizer by a conjugate function~\cite[Theorem~5.5]{Sjo22}; his rigidity lemma concerns an everywhere differentiable function with non-vanishing partial derivatives and rectangular image~\cite[Lemma~12.5]{Sjo22}, and he applies it, together with the comparison of the partial derivatives of two maximizers of~\cite[Proposition~12.4]{Sjo22} (which assumes his $\Phi$ strictly concave), in the rhombus case~\cite[Proposition~12.7]{Sjo22}. Here $\rho\in\mathcal D$ is arbitrary, $\tau$ and $\psi$ are only monotone, and the equality case is reached for every density by Theorem~\ref{thm:strongdual}.

\begin{lemma}[Injectivity]\label{lem:inj}
Let $\tau\in\cA$, $\psi\in\bar\cA$, $f=(\tau,\psi)$, and let $A$ be the set of points $z$ such that $\tau$ and $\psi$ are differentiable at $z$ and $\det Df(z)>0$. Then $f$ is injective on $A$.
\end{lemma}
\begin{proof}
Let $z=(u,v)$ and $z'=(u',v')$ be distinct points with $f(z)=f(z')$. Up to exchanging them, either (i) $u\le u'$, $v\le v'$, or (ii) $u\le u'$, $v\ge v'$. In case (i), monotonicity makes $\tau$ constant on the rectangle $R=[u,u']\times[v,v']$. If $R$ has non-empty interior, $D\tau(z)$ vanishes on the open cone $\{e_1>0,e_2>0\}$, hence $D\tau(z)=0$; if $R$ is a horizontal segment, $\psi$, being monotone in $u$ with $\psi(z)=\psi(z')$, is constant on it too, so $Df(z)e_1=0$; vertical segments are similar. In case (ii), $\psi(z)\ge\psi(a,v)\ge\psi(a,b)\ge\psi(u',b)\ge\psi(z')=\psi(z)$ for $(a,b)\in[u,u']\times[v',v]$, so $\psi$ is constant on that rectangle and the same argument applies with the cone $\{e_1>0,e_2<0\}$. In every case $\det Df$ vanishes at each of $z,z'$ where $f$ is differentiable, so $z$ and $z'$ are not both in $A$.
\end{proof}

\begin{lemma}[Area]\label{lem:area}
With $\tau,\psi,f,A$ as in Lemma~\ref{lem:inj}, $\int_{(0,1)^2}\det D(\tau,\psi)\le1$. Moreover, for a suitable null set $Z$ and every Borel $g\ge0$, $\int_Ag(f(z))\det Df(z)\,dz=\int_{f(A\setminus Z)}g$.
\end{lemma}
\begin{proof}
The map $f$ is measurable (Lemma~\ref{lem:meas}) and differentiable almost everywhere on the open set $\Omega=(0,1)^2$~\cite{CC87}, hence approximately differentiable almost everywhere on $\Omega$. By Haj\l{}asz~\cite{Haj93}, Theorem~2 (which extends the Lipschitz area formula of Federer~\cite{Fed69}, Theorem~3.2.3), $f$ can be redefined on a null set $Z$ so that the area formula $\int_Eg(f)|\det Df|=\int g(y)N(f,E\setminus Z,y)\,dy$ holds for every measurable $E$. The set $A$ is measurable: it is $\{\det Df>0\}$ intersected with the complement of a null set, and Lebesgue measure is complete. With $E=A$ and $N(f,A\setminus Z,y)\le1$ (Lemma~\ref{lem:inj}) we get the second statement. At points of differentiability outside $A$, $\det Df=0$, so $\int_\Omega\det Df=\int_A\det Df$; taking $g=1$ gives the first statement, since $f$ takes values in $[0,1]^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weakdual}]
(1) On each horizontal line $u\mapsto\tau(u,v)$ is non-decreasing with values in $[0,1]$, so $\int\tau_u\le1$ by Lebesgue's theorem and Tonelli; similarly for $\tau_v$, $|\psi_u|$, $\psi_v$. Young's inequality $x\ln y\le x\ln x-x+y$, applied to $\rho\ln\tau_u$ and to $\rho\ln\tau_v$, followed by subtraction of $\rho\ln\rho$, gives $\rho\ln(\tau_u\tau_v/\rho)\le\rho\ln\rho-2\rho+\tau_u+\tau_v$, which is integrable; so the positive part of the integrand is integrable, and $J(\rho)\le\int\rho\ln\rho$. The profile $(u+v)/2$ gives $J(\rho)\ge-\ln4-\int\rho\ln\rho>-\infty$.

(2) Almost everywhere on $\{\rho>0\}$, with $a=\tau_u\psi_v$, $b=\tau_v|\psi_u|$, $\det=a+b$,
\[
\rho\ln\frac{\tau_u\tau_v}{\rho}+\rho\ln\frac{|\psi_u|\psi_v}{\rho}=\rho\ln\frac{ab}{\rho^2}\le2\rho\ln\frac{a+b}{2\rho}\le-2\ln2\cdot\rho+2(\det-\rho),
\]
by $ab\le((a+b)/2)^2$ and $\ln y\le y-1$. On $\{\rho=0\}$ the left side is $0\le2\det$. Integrating, using (1) and Lemma~\ref{lem:area}, gives (2); taking suprema gives $J(\rho)+J(\bar\rho)\le-2\ln2$.

(3) If $\tau_u\psi_v=\tau_v|\psi_u|=\rho/2$ almost everywhere, the integrand equals $-2\ln2\cdot\rho$ and $\det=\rho$. Conversely, equality with finite terms forces equality almost everywhere in both pointwise inequalities: $a=b$ and $\det=\rho$ on $\{\rho>0\}$, and $\det=0$ on $\{\rho=0\}$. In the equality case $\int\det=1$, and Lemma~\ref{lem:area} with $g$ arbitrary gives $f_\#(\rho\,dz)=\one_{f(A\setminus Z)}\,dy$ with $|f(A\setminus Z)|=1$.
\end{proof}

\begin{remark}[Two exact instances]\label{rem:dualexact}
For $\rho=1$, the function $\tau^*$ of Theorem~\ref{thm:shape} and $\psi^*(u,v)=1-\tau^*(u,1-v)$ satisfy $\tau^*_u\psi^*_v=\tau^*_v|\psi^*_u|=\frac12$ exactly, since $\varphi(t)\varphi(s)=\varphi(\alpha)\varphi(\beta)$ for the probit coordinates $\alpha=\Phi^{-1}(u)$, $\beta=\Phi^{-1}(v)$ and $t=(\alpha+\beta)/\sqrt2$, $s=(\beta-\alpha)/\sqrt2$. Theorem~\ref{thm:weakdual} thus gives a second proof of Theorem~\ref{thm:shape}, uniqueness included: if $\mathcal J[\tau]=-\ln2$, then $(\tau,\psi^*)$ is an equality pair, so $\tau_u=\tau^*_u$ almost everywhere, and on almost every horizontal line the absolutely continuous part of $d\tau$ already has mass $\int_0^1\tau^*_u\,du=1$, so its singular part vanishes, $\tau(0+,v)=0$ and $\tau=\tau^*$ on that line; monotonicity and the continuity of $\tau^*$ extend the equality to every point. The calibration field of \S\ref{sec:shape} is $(1/\tau^*_u,1/\tau^*_v)=2(\psi^*_v,-\psi^*_u)$. For the Gaussian copula $\rho_r$, the pair $\Phi((\alpha+\beta)/\sqrt{2+2r})$, $\Phi((\beta-\alpha)/\sqrt{2-2r})$ is an equality pair, and since $\bar\rho_r=\rho_{-r}$ this gives $J(\rho_r)+J(\rho_{-r})=-2\ln2$.
\end{remark}

\subsection{Strong duality}

\begin{theorem}[Strong duality]\label{thm:strongdual}
For every $\rho\in\mathcal D$, $\mathcal J_\rho$ attains its maximum on $\cA$, and
\[
J(\rho)+J(\bar\rho)=-2\ln2 .
\]
Moreover, for every maximizer $\tau$ of $\mathcal J_\rho$ there is a maximizer $\psi$ of the conjugate problem with $\tau_u\psi_v=\tau_v|\psi_u|=\rho/2$ almost everywhere, and $(\tau,\psi)$ pushes $\rho\,dz$ forward to Lebesgue measure.
\end{theorem}

No regularity of $\rho$ or of the maximizer is assumed; $\rho$ may vanish and need not be bounded. The idea is that optimality of $\tau$ says that the field $q=(\rho/\tau_u,\rho/\tau_v)$ has ``flux at most $2$ across every decreasing curve'' (literally so for the regularized fields of Lemma~\ref{lem:F4}; for $q\in L^1$ this is the variational statement $h(q)\le2$); a continuous max-flow/min-cut argument then produces a stream function $\psi$ that dominates $q$, with oscillation at most $2$.

\begin{lemma}[First-order condition]\label{lem:F3}
The functional $\mathcal J_\rho$ has a maximizer $\tau$. For any maximizer, $q=(\rho/\tau_u,\rho/\tau_v)$ (with $q=0$ on $\{\rho=0\}$) satisfies $q\ge0$, $\int(q_1+q_2)\le4$, $\int q\cdot\nabla\tau=2$, and
\[
h(q):=\sup_{\sigma\in\cA}\int q\cdot\nabla\sigma=2 .
\]
\end{lemma}
\begin{proof}
The class $\cA$ is compact in $L^1$: $|D\tau|((0,1)^2)\le2$, the embedding $BV\hookrightarrow L^1$ is compact, and an $L^1$ limit of functions of $\cA$ has a subsequence converging almost everywhere, hence a representative in $\cA$: the pointwise $\limsup$ of the subsequence is separately non-decreasing and equals the limit almost everywhere; with Lemma~\ref{lem:usc} and Theorem~\ref{thm:weakdual}(1), a maximizer exists. Since $\mathcal J_\rho[\tau]$ is finite, $\tau_u\tau_v>0$ a.e.\ on $\{\rho>0\}$ and $q\cdot\nabla\tau=2\rho$. If $\mathcal J_\rho[\sigma]>-\infty$, the concave function $t\mapsto\mathcal J_\rho[(1-t)\tau+t\sigma]$ is maximal at $0$ (the partial derivatives of $(1-t)\tau+t\sigma$ are $(1-t)\tau_u+t\sigma_u$ and $(1-t)\tau_v+t\sigma_v$ almost everywhere), and monotone convergence of the difference quotients, whose weighted sum $\rho[\ln((1-t)\tau_u+t\sigma_u)-\ln\tau_u]/t+\dots$ is non-decreasing as $t\downarrow0$ and bounded below by $-4\ln2\,\rho$ for $t\le\frac12$ (since $\ln((1-t)a+tb)\ge\ln((1-t)a)$; concavity of $\ln$ gives the monotonicity of the quotients), gives $\int q\cdot\nabla\sigma-2\le0$. In general apply this to $\sigma_s=(1-s)\sigma+s\frac{u+v}2$, for which $\mathcal J_\rho[\sigma_s]\ge\int\rho\ln(s^2/(4\rho))>-\infty$, and let $s\to0$; $s=1$ gives $\int(q_1+q_2)\le4$.
\end{proof}

\begin{lemma}[Min-flow equals max-cut]\label{lem:F4}
Let $q\in L^1((0,1)^2;[0,\infty)^2)$ with $h(q)\le H<\infty$. There is $\tilde\psi:(0,1)^2\to[0,H]$, non-increasing in $u$ and non-decreasing in $v$, with $\partial_v\tilde\psi\ge q_1$ and $-\partial_u\tilde\psi\ge q_2$ almost everywhere.
\end{lemma}
\begin{proof}
\emph{Regularization.} Extend $q$ by $0$ and let $r=(q*k_\varepsilon)|_Q$, which is continuous and non-negative on $\bar Q$, with $k_\varepsilon$ a standard mollifier at scale $\varepsilon$. For $\sigma\in\cA$, extend $\sigma$ to $\R^2$ by $\hat\sigma(z)=\sup\{\sigma(w):w\in Q,\ w\le z\}$ ($0$ if this set is empty, $\le$ coordinatewise); then $\hat\sigma$ is non-decreasing in each variable on $\R^2$ with values in $[0,1]$ and equals $\sigma$ at every point of $Q$, since $w=z$ is admissible and monotonicity bounds the other values by $\sigma(z)$ (outside $Q$, at the corners $(0,1)$ and $(1,0)$, the set may be empty and $\hat\sigma=0$ there by convention); and the one-dimensional integration by parts on each line with Fubini (as in the proof of Lemma~\ref{lem:bvslice}) gives $D_u\hat\sigma=\int d_u\hat\sigma(\cdot,v)\,dv$ and similarly for $D_v\hat\sigma$; hence $\nabla\sigma\,dz\le D\hat\sigma$ as measures on $Q$ and, by Fubini, $\int_Qr\cdot\nabla\sigma\le\int_Qq\cdot\nabla(\hat\sigma*\check k_\varepsilon)\le h(q)$, since $\hat\sigma*\check k_\varepsilon$ restricted to $Q$ lies in $\cA$. So $h(r)\le H$.

\emph{Longest paths.} Call a continuous curve $\gamma=(\gamma_1,\gamma_2)$ in $\bar Q$ admissible if $\gamma_1$ is non-increasing and $\gamma_2$ non-decreasing, with weight $W(\gamma)=\int r_2(\gamma)\,d(-\gamma_1)+\int r_1(\gamma)\,d\gamma_2$, and put $\psi_r(z)=\sup\{W(\gamma):\gamma\text{ admissible from }(1,0)\text{ to }z\}$. Extending paths by vertical and horizontal segments gives $\psi_r(u,v+s)\ge\psi_r(u,v)+\int_v^{v+s}r_1(u,t)\,dt$ and $\psi_r(u-s,v)\ge\psi_r(u,v)+\int_{u-s}^ur_2(t,v)\,dt$, so $\psi_r$ is non-increasing in $u$, non-decreasing in $v$, and $0\le\psi_r\le\psi_r(0,1)$. To bound $\psi_r(0,1)$, let $\gamma$ be admissible from $(1,0)$ to $(0,1)$. In the rotated coordinates $s=v-u\in[-1,1]$, $t=u+v$, the coordinate $s$ is non-decreasing along $\gamma$, and for any two parameters the increments satisfy $|\Delta t|\le\Delta s$ (since $\Delta u\le0\le\Delta v$), so after reparametrization $\gamma$ is the graph of a $1$-Lipschitz function $t=T(s)$ with $T(\pm1)=1$, and
\[
W(\gamma)=\int_{-1}^1\Bigl[r_2(\gamma(s))\frac{1-T'(s)}2+r_1(\gamma(s))\frac{1+T'(s)}2\Bigr]ds .
\]
For $\lambda\in(0,1)$ let $T_\lambda=(1-\lambda)T+\lambda$. It has the same endpoints, Lipschitz constant $1-\lambda<1$, and its graph $\gamma_\lambda$ lies in the interior of $Q$ except at the two corners, because $Q$ is convex and $(s,1)$ is interior for $|s|<1$. Since $T_\lambda\to T$ uniformly and $T_\lambda'\to T'$ in $L^1$ as $\lambda\to0$, uniform continuity of $r$ and dominated convergence give $W(\gamma_\lambda)\to W(\gamma)$. Along $\gamma_\lambda$, $du=(dt-ds)/2\le-\frac\lambda2ds$ and $dv=(dt+ds)/2\ge\frac\lambda2ds$, so $\gamma_\lambda$ is the graph $v=g(u)$ of a strictly decreasing bi-Lipschitz function $g$ on $[0,1]$, with $g(0)=1$ and $g(1)=0$. The function $\sigma_\delta=\min(1,\max(0,(v-g(u))/\delta))$ lies in $\cA$, and
\[
\int_Qr\cdot\nabla\sigma_\delta=\frac1\delta\iint_{\{g(u)<v<g(u)+\delta\}\cap Q}\bigl(r_1|g'(u)|+r_2\bigr)\,dv\,du\longrightarrow W(\gamma_\lambda)\qquad(\delta\to0),
\]
where the part of the band outside $Q$, near the corner $(0,1)$, lies over $u\in[0,g^{-1}(1-\delta)]$; there $\int|g'|=\delta$, and $|g'|\ge\lambda/2$ (since $dv\ge\frac\lambda2ds\ge\frac\lambda2|du|$) gives $g^{-1}(1-\delta)\le2\delta/\lambda$, so this part costs at most $\|r\|_\infty(\delta+2\delta/\lambda)\le3\|r\|_\infty\delta/\lambda$, which tends to $0$. Hence $\delta\to0$ gives $W(\gamma_\lambda)\le h(r)\le H$, and then $\lambda\to0$ gives $W(\gamma)\le H$ (conversely $\int r\cdot\nabla\sigma\le\sup_\gamma W(\gamma)$ for $\sigma\in\cA$: if $\sup W>0$ by Lemma~\ref{lem:area} applied to $(\sigma,\psi_r/\sup W)$; if $\sup W=0$, every path to an intermediate point extends to the terminal corner with non-negative weight, so $\psi_r\equiv0$, the segment inequalities force $r=0$ and $h(r)=0$; so $h(r)$ equals the longest weight), and $\psi_r$ takes values in $[0,H]$.

\emph{Limit.} By $BV$ compactness, $\psi_{r_\varepsilon}\to\tilde\psi$ along a subsequence, almost everywhere and in $L^1$, with $\tilde\psi$ of the same monotonicity type and values in $[0,H]$ (as a monotone representative take the pointwise $\limsup$ of the subsequence, as in the proof of Lemma~\ref{lem:F3}). The functions $\psi_{r_\varepsilon}(u,v)-\int_0^vr_{\varepsilon,1}(u,t)\,dt$ are non-decreasing in $v$ and converge in $L^1$ to $\tilde\psi-\int_0^vq_1$; along a further subsequence the convergence holds in $L^1(dv)$ on almost every vertical line, where the limit therefore agrees almost everywhere with a non-decreasing function $N(u,\cdot)$. So on such a line $\tilde\psi(u,\cdot)$ and $N(u,\cdot)+\int_0^\cdot q_1(u,t)\,dt$ agree on a set of full measure, hence on a dense set of common continuity points, and they have the same derivative almost everywhere: $\partial_v\tilde\psi\ge q_1$ almost everywhere. The bound $-\partial_u\tilde\psi\ge q_2$ is identical.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:strongdual}]
Let $\tau$ be a maximizer and $q$ as in Lemma~\ref{lem:F3}, so $h(q)=2$. Lemma~\ref{lem:F4} with $H=2$ gives $\psi=\tilde\psi/2\in\bar\cA$ with $\psi_v\ge q_1/2$ and $|\psi_u|\ge q_2/2$. Then
\[
\bar{\mathcal J}_\rho[\psi]\ge\int_{\rho>0}\rho\ln\frac{q_1q_2}{4\rho}=\int_{\rho>0}\rho\ln\frac{\rho}{4\tau_u\tau_v}=-2\ln2-J(\rho),
\]
so $J(\bar\rho)\ge-2\ln2-J(\rho)$, and Theorem~\ref{thm:weakdual} gives equality. Hence $\psi$ is a conjugate maximizer, $(\tau,\psi)$ is an equality pair, and Theorem~\ref{thm:weakdual}(3) gives the rest.
\end{proof}

\begin{remark}[The discrete shadow]
Theorem~\ref{thm:strongdual} is a continuum analogue, for permutons with a density, of the entropy splitting $H(G,p)+H(\bar G,p)=H(p)$ of perfect graphs, among which permutation graphs, due to Csisz\'ar, K\"orner, Lov\'asz, Marton and Simonyi~\cite{CKLMS90}. The link between $\ln e(P)$ and graph entropy goes back to Kahn and Kim~\cite{KK95}. We do not use this analogy.
\end{remark}

\subsection{Uniqueness for every density}

For $\sigma\in\cA$ put $I(\sigma)=\frac12(J(\rho)-\mathcal J_\rho[\sigma])$, let $\tau_\rho$ be a maximizer (Lemma~\ref{lem:F3}), and let $J_0$ be the Legendre transform of $c(a)=\ln(\sinh(a/2)/(a/2))$ (Section~\ref{sec:stab}). The quantitative form below rests on Theorem~\ref{thm:stab}, proved in Section~\ref{sec:stab} without using it.

\begin{corollary}[Uniqueness for every density]\label{cor:U2}
In the square, for every $\rho\in\mathcal D$ (possibly vanishing on an open set), two maximizers of $\mathcal J_\rho$ coincide $\rho$-almost everywhere; quantitatively, $I(\sigma)\le\eta$ implies $\|\sigma-\tau_\rho\|_{L^1(\rho)}\le J_0^{-1}(\eta)\le\sqrt{\eta/6}$.
\end{corollary}
\begin{proof}
In the square $I(\sigma)=\sup\cS_\rho-\cS_\rho[\sigma]=\frac12\bigl(J(\rho)-\mathcal J_\rho[\sigma]\bigr)$ for $\sigma\in\cA$. Let $\tau_\rho$ be a maximizer (Lemma~\ref{lem:F3}). By Theorem~\ref{thm:strongdual}, $(\tau_\rho,\psi)$ pushes $\rho\,dz$ forward to Lebesgue measure on $(0,1)^2$, so $\tau_\rho$ pushes it forward to Lebesgue measure on $(0,1)$; with this, Theorem~\ref{thm:stab} applies in (Square) for every $\rho\in\mathcal D$ (its inequality uses only the first-order condition~\eqref{eq:FO}, that is Lemma~\ref{lem:F3}, and its equality case the push-forward); its proof does not use the present corollary. It gives $I(\sigma)\ge J_0(d)$ with $d=\|\sigma-\tau_\rho\|_{L^1(\rho)}$. If $I(\sigma)\le\eta$, then $J_0(d)\le\eta$, and since $J_0$ is continuous and strictly increasing from $[0,\frac12)$ onto $[0,\infty)$ with $J_0(d)\ge6d^2$ (Lemma~\ref{lem:L1d}(f)), $d\le J_0^{-1}(\eta)\le\sqrt{\eta/6}$. A second maximizer has $I=0$, hence $d=0$.
\end{proof}

Theorem~\ref{thm:Usquare} assumes $\rho>0$ almost everywhere and shows by an example that nothing better than uniqueness $\rho$-almost everywhere can hold when $\rho$ vanishes on an open set. Uniqueness $\rho$-almost everywhere also follows from the argument of Theorem~\ref{thm:UD}, since Lemma~\ref{lem:VF} does not require $\rho>0$; the corollary is its quantitative form: a near maximizer is close to the maximizer in $L^1(\rho)$, with the optimal constant of Theorem~\ref{thm:stab}.

\section{The causal diamond}\label{sec:diamond}

In the causal diamond of $\R^{1,D-1}$ the maximizer exists, is unique and radial, and takes the Dirichlet values $0$ and $1$ on the null boundaries by itself (Theorem~\ref{thm:diamondD}); birth orders of a uniform sprinkling concentrate on it (Corollary~\ref{cor:diamondconc}), with pointwise control of the ranks away from the corner sphere (Proposition~\ref{prop:diamondranks}). In high dimension the maximizer converges, at the scale $1/D$ near the corner sphere, to the Gaussian form of dimension $2$ (Theorem~\ref{thm:G}); at every finite $D\ge3$ it is not of the form $G(a(u)+b(v))$ with smooth increasing $G,a,b$ (Corollary~\ref{cor:NW}); and for $D=3,4,5,6$ its maximal value is bracketed by certified numerical bounds (Proposition~\ref{prop:Fbounds}, status N).

\subsection{Existence, uniqueness and boundary values}\label{sec:diamondD}
Let $\diamond=\{(t,x)\in\R\times\R^{D-1}:|x|<1-|t|\}$ with the Minkowski metric, $B$ the unit ball of $\R^{D-1}$, and $\cM_\diamond$ the set of functions $\diamond\to[0,1]$ non-decreasing for the causal order, modulo equality almost everywhere. Since $\diamond$ is causally convex, its intrinsic order is the restriction of the order of Minkowski space. Write $h(p)=\sqrt{q(p)}=\sqrt{p_t^2-|p_x|^2}$, with $q$ as in \S\ref{sec:setting}, on the closed future cone $\mathcal C$ and $\cS_\diamond[\tau]=\int_\diamond\ln h(\nabla\tau)\,dz$, with $\nabla\tau$ the density of the absolutely continuous part of $D\tau$ (uniform density; other normalizations change $\cS_\diamond$ by a constant and a factor). Put $u=t-|x|$, $v=t+|x|$; $\diamond$ corresponds to $T=\{-1<u\le v<1\}$.

\begin{theorem}[The diamond]\label{thm:diamondD}
Let $D\ge2$ and $k=D-2$.
\begin{enumerate}
\item[(i)] The functional $\cS_\diamond$ has a unique maximizer $\tau^*_\diamond$ on $\cM_\diamond$. It is invariant under $O(D-1)$ and under $(t,x)\mapsto(-t,x)$, $\tau\mapsto1-\tau$, it pushes the uniform probability on $\diamond$ forward to the uniform law on $[0,1]$, and $\tau^*_\diamond(t,x)=\theta(t-|x|,t+|x|)$, where $\theta$ is the unique maximizer of
\[
\mathcal E_k[\theta]=\int_T(v-u)^k\,\tfrac12\bigl(\ln\theta_u+\ln\theta_v\bigr)\,du\,dv
\]
among the functions $T\to[0,1]$ that are non-decreasing in $u$ and in $v$, modulo equality almost everywhere, with no boundary condition (uniqueness is almost everywhere; statements for ``every'' point refer to the non-decreasing upper semicontinuous representative).
\item[(ii)] (Tips) $\mu(J^-(z))\le\tau^*_\diamond(z)\le1-\mu(J^+(z))$ for every $z\in\diamond$, with $\mu$ the uniform probability on $\diamond$, and every non-decreasing representative. In radial form, $\mu(S^-(u,v))\le\theta(u,v)\le1-\mu(S^+(u,v))$, where $S^\pm(u,v)=\{z:u(z)\gtrless u,\ v(z)\gtrless v\}$ (non-strict inequalities).
\item[(iii)] (Null boundary) For every $v_2<1$, $\sup_{v\le v_2}\theta(u,v)\to0$ as $u\downarrow-1$, and for every $u_2>-1$, $\inf_{u\ge u_2}\theta(u,v)\to1$ as $v\uparrow1$. More precisely, if $-1<u_0<v_1<v_2<1$ and $k(u_0+1)\le(v_1-u_0)/8$, there is $C$ with $\theta(u,v)\le s(u_0,v_1)+C(u+1)^{1/4}/(1-v_2)$ for $u\in(-1,u_0)$, $v\in[v_1,v_2]$, where $s(u_0,v_1)=1-\mu\{u(z)\ge u_0,\ v(z)\ge v_1\}\to0$ as $u_0,v_1\downarrow-1$.
\end{enumerate}
\end{theorem}

So the Dirichlet values $0$ on the past null boundary and $1$ on the future null boundary come by themselves, continuously away from the corner sphere $\{t=0,|x|=1\}$, where $\tau^*_\diamond$ has no limit, exactly as $\tau^*$ at the corners $(0,1)$ and $(1,0)$ of the square. For $D=2$, $\tau^*_\diamond(u,v)=\tau^*\bigl(\frac{1+u}2,\frac{1+v}2\bigr)$ with $\tau^*$ of Theorem~\ref{thm:shape} and the light-cone coordinates $u=t-r$, $v=t+r$.

\begin{proof}
We obtain a maximizer by compactness and upper semicontinuity, its uniqueness by the lattice argument of Theorem~\ref{thm:UD}, and from uniqueness the symmetries and the radial reduction; (ii) follows from monotonicity and the push-forward property, and (iii) from a comparison with an explicit supersolution near the null boundary.

\emph{Bounds.} For $\tau\in\cM_\diamond$, slicing along $\partial_t$~\cite[\S3.11]{AFP00} gives $\partial_t\tau(\diamond)\le |B|$, and $|D\tau|\le\sqrt2\,\partial_t\tau$ since the polar of $D\tau$ lies in $\mathcal C$. As $h(p)\le p_t$ on $\mathcal C$, Jensen's inequality gives $\int_L\ln h(\nabla\tau)\le|L|\ln(|B|/|L|)$ for every measurable $L\subset\diamond$ of positive measure, so $\sup\cS_\diamond<\infty$ and the positive parts are uniformly integrable; and $\cS_\diamond[(t+1)/2]>-\infty$.

\emph{Compactness.} By the mass bound and BV compactness in $L^1_\mathrm{loc}$, with domination by $1$, $\cM_\diamond$ is precompact in $L^1(\diamond)$. It is closed: if $\tau_n\to\tau$ almost everywhere and $z\ll z'$, there are balls $U\ni z$, $U'\ni z'$ with $U\ll U'$, so $\operatorname{ess\,sup}_U\tau\le\operatorname{ess\,inf}_{U'}\tau$; the upper semicontinuous representative $\bar\tau(z)=\lim_{r\downarrow0}\operatorname{ess\,sup}_{B(z,r)}\tau$ is then non-decreasing on $\{z\ll z'\}$, and on $\{z\preceq z'\}$ by approximation $z'+\delta e_0$ and upper semicontinuity. It is a representative: at a Lebesgue point $z$, $\operatorname{ess\,sup}_{B(z,r)}\tau$ is at most the mean of $\tau$ over a ball strictly in the future of $B(z,r)$, at distance and radius comparable to $r$, and these means tend to $\tau(z)$; so $\bar\tau=\tau$ almost everywhere. The bound $|D\tau|\le\sqrt2\,\partial_t\tau$ comes from the positivity of the distributional derivatives of $\tau$ in the causal directions.

\emph{Upper semicontinuity.} Let $\tau_n\to\tau$ in $\cM_\diamond$. For $\vartheta\in(0,1]$, $g_\vartheta=\ln(h+\vartheta)$ is concave and finite on $\mathcal C$, since $h$ is concave and $1$-homogeneous there, and $G_\vartheta=-g_\vartheta+p_t+1\ge0$ is convex, lower semicontinuous, with recession function $p_t$ on $\mathcal C$ ($+\infty$ outside). Its perspective is convex, lower semicontinuous, $1$-homogeneous and non-negative on $\R\times\R^D$. Reshetnyak's theorem~\cite[Theorem~2.38]{AFP00}, applied to $(\mathcal L^D,D\tau_n)$ on $\Omega_\varepsilon=\{z\in\diamond:\operatorname{dist}(z,\partial\diamond)>\varepsilon\}$, gives $\liminf[-\int_{\Omega_\varepsilon}g_\vartheta(\nabla\tau_n)+\partial_t\tau_n(\Omega_\varepsilon)]\ge-\int_{\Omega_\varepsilon}g_\vartheta(\nabla\tau)+\partial_t\tau(\Omega_\varepsilon)$, and for all but countably many $\varepsilon$, $\limsup\partial_t\tau_n(\Omega_\varepsilon)\le\partial_t\tau(\Omega_\varepsilon)$. The layer $\diamond\setminus\Omega_\varepsilon$ contributes at most $|L_\varepsilon|\ln(|B|/|L_\varepsilon|)$ by the bounds. Letting $\vartheta\downarrow0$ (monotone convergence, dominated above by $\partial_t\tau$) and then $\varepsilon\downarrow0$ gives $\limsup\cS_\diamond[\tau_n]\le\cS_\diamond[\tau]$. This is the classical route for sublinear functionals of measures~\cite{GS64}; unlike the cell argument of Lemma~\ref{lem:prof}(d), it needs no grid adapted to the boundary.

\emph{Existence and uniqueness.} A maximizing sequence has a limit point by compactness, which is a maximizer by upper semicontinuity. The proof of Theorem~\ref{thm:UD} uses only that $\cM_\diamond$ is a lattice, that $\cS_\diamond$ depends pointwise on $\nabla\tau$, that $\sup\cS_\diamond<\infty$ with integrable positive parts, and Lemma~\ref{lem:VF}, which uses only the reparametrization $\tau\mapsto g\circ\tau$ and $\cS_\diamond[(t+1)/2]>-\infty$; it applies verbatim and gives uniqueness and the push-forward property.

\emph{Symmetry and reduction.} Rotations and the time reversal preserve $\diamond$, $\cM_\diamond$ and $\cS_\diamond$, so uniqueness gives the invariance, and the upper semicontinuous representative is $O(D-1)$-invariant everywhere. If $z\preceq z'$ then $u\le u'$ and $v\le v'$ (since $|x'|-|x|\le|x'-x|\le t'-t$); conversely, if $u\le u'$ and $v\le v'$, the point $z_1$ with the same $(u,v)$ as $z$ on the ray of $z'$ satisfies $z_1\preceq z'$ (minimize $|x'-x|$ over the angle). So $\tau=\theta(u,v)$, which takes the same value at $z$ and $z_1$, is in $\cM_\diamond$ if and only if $\theta$ is non-decreasing in $u$ and $v$. Off the axis, $\nabla\tau=(\theta_u+\theta_v,(\theta_v-\theta_u)x/|x|)$ almost everywhere, so $h(\nabla\tau)^2=4\theta_u\theta_v$, and $dz=((v-u)/2)^k\frac12du\,dv\,d\Omega$; the axis is null. Hence $\cS_\diamond[\theta(u,v)]$ is a positive multiple of $\mathcal E_k[\theta]$ plus a constant, and the maximizer is radial with profile the unique maximizer of $\mathcal E_k$.

(ii) For the non-decreasing representative, $J^+(z)\subset\{\tau^*_\diamond\ge\tau^*_\diamond(z)\}$, which has $\mu$-measure $1-\tau^*_\diamond(z)$ by (i); similarly for $J^-(z)$. For the radial form, monotonicity of $\theta$ for the product order gives $S^+(u,v)\subset\{\tau^*_\diamond\ge\theta(u,v)\}$, and the same argument applies.

(iii) Fix $u_0,v_1,v_2$ as stated and let $U=\{u<u_0,\ v>v_1\}$, a causally convex open set at positive distance from the axis and the tips. Its boundary consists of an inner part $\{u=u_0\}\cup\{v=v_1\}$ in $\diamond$, a piece of the past null boundary $\{u=-1\}$, a piece of the future null boundary $\{v=1\}$ and part of the corner sphere. For $w=W(u,v)$ radial, smooth and timelike, a direct computation (with $q(dw)=4W_uW_v$, the flux $\mathbf a(p)=p^\sharp/q(p)$ of~\eqref{eq:ELD}, and, for $P=1/W_u$, $Q=1/W_v$, $\operatorname{div}\mathbf a(dw)=\frac12[P_u+Q_v-k(P-Q)/(v-u)]$) gives $\operatorname{div}\mathbf a(dw)=2^{1-D}r^{-k}L[W]$ with $L[W]=\partial_u((v-u)^k/W_u)+\partial_v((v-u)^k/W_v)$, and for $W=s+C(u+1+\delta)^{1/4}(1-v+\varepsilon)^{-1}$, $s\ge0$,
\[
L[W]=\frac{(v-u)^k}{C\,a\,b}\Bigl[3-\frac{4k(u+1+\delta)}{v-u}+\frac{k(1-v+\varepsilon)}{v-u}-2\Bigr]\ge0\quad\text{on }U,
\]
where $a=(u+1+\delta)^{1/4}$, $b=(1-v+\varepsilon)^{-1}$, as soon as $k(u_0+1+\delta)\le(v_1-u_0)/4$, which follows from the hypothesis $k(u_0+1)\le(v_1-u_0)/8$ once $k\delta\le(v_1-u_0)/8$, that is, for $\varepsilon$ small. So $w$ is a supersolution. Choose $C=3((u_0+1)/2)^{-1/4}$, so that $w\ge1$ near $\{u=u_0\}$; $s=1-\mu\{u\ge u_0,v\ge v_1+\eta'\}$, so that $\tau^*_\diamond\le s\le w$ near $\{v=v_1\}$ by the radial form of (ii) and monotonicity; and $\delta=(\varepsilon/C)^4$, so that $w\ge1\ge\tau^*_\diamond$ on $\{v=1\}$. Then $\zeta=\min(\tau^*_\diamond,w)$ on $U$, $\zeta=\tau^*_\diamond$ elsewhere, lies in $\cM_\diamond$: $U$ is causally convex, $w$ is non-decreasing in $U$, and a causal curve enters $U$ only through $\{v=v_1\}$, where $\tau^*_\diamond\le s\le w$; and Lemma~\ref{lem:E}, whose proof does not involve the boundary, gives $\int_F\langle \mathbf a(\nabla\tau^*_\diamond),\nabla w-\nabla\tau^*_\diamond\rangle\le0$ on $F=\{\tau^*_\diamond>w\}\cap U$. Test the supersolution with $\varphi=(\tau^*_\diamond-w)^+$ by the Gauss--Green formula in $BV(U)$~\cite[Theorem~3.87]{AFP00}: the trace of $\varphi$ vanishes on the inner boundary and on $\{v=1\}$, and on the past null boundary the outer normal $\nu=(-1,x/|x|)/\sqrt2$ is past causal while $\mathbf a(dw)$ is future timelike, so $\mathbf a(dw)\cdot\nu<0$ and the boundary term is non-positive \emph{whatever the trace of $\tau^*_\diamond$ there}. As in the proof of Theorem~\ref{thm:comp}, the singular part of $D\varphi$ contributes $S_s=\int\vartheta\,\mathbf a(dw)\cdot dD^s\tau^*_\diamond\ge0$, because the polar of $D^s\tau^*_\diamond$ is future causal and $\mathbf a(dw)$ is future timelike, hence strictly positive against every non-zero future causal covector. With $a=\nabla\tau^*_\diamond$ and $b=\nabla w$, the Gauss--Green formula gives $\int_F\mathbf a(b)\cdot(a-b)+S_s\le0$, and the first variation gives $\int_F\mathbf a(a)\cdot(a-b)\ge0$; so $S_s\le\int_F(\mathbf a(a)-\mathbf a(b))\cdot(a-b)\le0$ by concavity. The strict concavity of $\ln h$ on the open cone then gives $a=b$ on $F$ and $S_s=0$, so $D\varphi=0$ on $U$, and $\varphi=0$ on each connected component of $U$, since each meets the inner boundary. Hence $\theta\le s+C(u+1+\delta)^{1/4}/(1-v+\varepsilon)$ almost everywhere on $U$, and everywhere for the upper semicontinuous representative by monotonicity and continuity of the barrier; let $\varepsilon\downarrow0$ and $\eta'\downarrow0$. Finally $s(u_0,v_1)\to0$ as $u_0,v_1\downarrow-1$ with $u_0+1=(v_1+1)/(8D)$, which respects the constraint. The future boundary follows by time reversal.
\end{proof}

The formula for $\operatorname{div}\mathbf a(dw)$ was checked exactly in rational arithmetic for $D=2,\dots,5$, and the bracket symbolically for every $k$. The sign $\mathbf a(dw)\cdot\nu<0$ on a past null boundary is the comparison form of the natural boundary condition of the free problem: it makes the trace condition of Theorem~\ref{thm:comp} unnecessary for supersolutions there. The functions $((u+1)(v+1))^{D/2}$, proportional to $\ell(p,z)^D$ for the past tip $p$, solve the Euler--Lagrange equation of $\mathcal E_k$ exactly (with exponent $a$, the equation is proportional to $2a-k-2$); they leave $[0,1]$ and serve only as a local model at the tip. The maximizer is not known in closed form for $D\ge3$ (Problem~\ref{prob:diamondD}).

\subsection{Birth orders in the diamond}\label{sec:diamondconc}
The diamond $\diamond=\{|x|<1-|t|\}$ is the intersection of the chronological future and past of its tips, hence causally convex, and Theorem~\ref{thm:N} applies with $\rho=1/|\diamond|$, for which $\cS_\rho=\cS_\diamond/|\diamond|+\frac1D\ln|\diamond|$.

\begin{corollary}[The diamond]\label{cor:diamondconc}
Let $D\ge2$ and let $X_N$ be uniform in $\diamond$. Almost surely,
\[
\ln e(X_N)=\ln N!-\tfrac1DN\ln N+N\Bigl(c_D+\frac{\max\cS_\diamond}{|\diamond|}+\tfrac1D\ln|\diamond|\Bigr)+o(N),
\]
the profiles $\tau_\lambda$ and $\tau_L(z)=\max\{\mathrm{rank}_L(x)/N:x\preccurlyeq z\}$ converge to $\tau^*_\diamond$ of Theorem~\ref{thm:diamondD} in $L^1$ at exponential rate, and $\tau_\lambda$ satisfies a large deviation principle with rate $(\max\cS_\diamond-\cS_\diamond[\sigma])/|\diamond|$. The birth fronts, graphs over the unit ball of the front functions $G^{\tau_L}_h$ of the pasts $\{\tau_L\le h\}$ (Lemma~\ref{lem:fronts}, truncated at the boundary of $\diamond$), converge uniformly in $h$ to the graphs of $G^{\tau^*_\diamond}_h$, at exponential rate, and the region of $\diamond$ below the limiting front of level $h$ has exactly the fraction $h$ of the volume.
\end{corollary}
\begin{proof}
The diamond is a causally convex region of Minkowski space and the uniform density is constant, so we are in (Convex). Theorem~\ref{thm:N} gives the count, the exponential concentration of $\tau_\lambda$ and its large deviation principle, with the unique maximizer $\tau^*_\diamond$ of Theorem~\ref{thm:diamondD}. Theorems~\ref{thm:LDP-ranks} and~\ref{thm:LDP-fronts} are stated in each setting, hence in (Convex), which allows null boundaries (\S\ref{sec:convex}); their good rate functions vanish only at $\tau^*_\diamond$, which pushes $\mu$ forward to the uniform law by Theorem~\ref{thm:diamondD}(i), and are therefore bounded below by a positive constant off every neighborhood of $\tau^*_\diamond$ (resp.\ of $\mathfrak G(\tau^*_\diamond)$). The upper bounds of the two principles give the exponential convergence of $\tau_L$ in $L^1$ and of the fronts, uniformly in $h$ since the norm of Theorem~\ref{thm:LDP-fronts} is $\sup_h\sup_x$; by Lemma~\ref{lem:fronts}(a), which concerns every past set, the fronts of $\{\tau_L\le h\}$ are graphs over the projection of $\diamond$, the unit ball, for every $N$. The limiting front of level $h$ is the graph of $G^{\tau^*_\diamond}_h$; by Lemma~\ref{lem:fronts}(a) the region of $\diamond$ below it is $\{\tau^*_\diamond\le h\}$ up to a null set, of mass $h$ by Theorem~\ref{thm:diamondD}(i). It is a graph over the whole ball, and it may meet the future boundary of $\diamond$ where a vertical section of $\diamond$ lies entirely in $\{\tau^*_\diamond\le h\}$.
\end{proof}

So Corollary~\ref{cor:diamondconc} gives a law of large numbers for the sprinkled diamond of Minkowski space, in particular for $D=4$. The ranks converge pointwise away from the corner sphere $\Sigma_c=\{t=0,|x|=1\}$, up to the jump $j$ of the upper semicontinuous representative of $\tau^*_\diamond$ (defined before Theorem~\ref{thm:BDunif}). Near $\Sigma_c$, uniform concentration at exponential rate fails, and for $D\ge4$ even uniform convergence in probability fails; for $D=2$ and $D=3$ the latter question is open.

\begin{proposition}[Ranks]\label{prop:diamondranks}
\textup{(a)} For every compact $K\subset\bar\diamond\setminus\Sigma_c$ and $\varepsilon>0$ there is $\theta_K=\theta_K(D,\varepsilon)>0$ such that, almost surely, for all sufficiently large $N$,
\[
\P\Bigl[\max_{x\in X_N\cap K}\Bigl|\frac{\mathrm{rank}_L(x)}N-\tau^*_\diamond(x)\Bigr|>\max_K\bar j+\varepsilon\ \Big|\ X_N\Bigr]\le e^{-\theta_KN},
\]
where $\bar j$ is $j$ on $\diamond$ and $0$ on $\partial\diamond$, and the same holds for the labels. The tips and the axis are included.

\textup{(b)} For every neighborhood $U$ of a point of $\Sigma_c$, almost surely, for $N$ large,
\[\P\Bigl[\max_{x\in X_N\cap U}\Bigl|\frac{\mathrm{rank}_L(x)}N-\tau^*_\diamond(x)\Bigr|>\frac14\ \Big|\ X_N\Bigr]\ge e^{-o(N)}:\] no uniform concentration at exponential rate is possible near $\Sigma_c$.

\textup{(c)} If $D\ge4$, there are $c>0$ and $N_0$ such that, for every $N\ge N_0$, with probability at least $c$ over the sprinkling of $N$ points (an event that depends on $N$), this conditional probability is at least $\frac12-\frac1N$: there is not even uniform convergence in probability near $\Sigma_c$.
\end{proposition}
\begin{proof}
In the coordinates $u=t-|x|$, $v=t+|x|$, $\diamond=\{u>-1,v<1\}$ and $\Sigma_c=\{u=-1,v=1\}$. (a) On $K$, $c=\min_K2(1-|x|)>0$. By Theorem~\ref{thm:diamondD}(iii) there is $\eta$ with $\theta\le\varepsilon$ on $\{-1<u<-1+2\eta,\ v\le1-c/4\}$ and $\theta\ge1-\varepsilon$ symmetrically. For $x$ with $u(x)<-1+\eta$, the cube $B^+$ of side $s$ centered at $x+c_Qse_0$, $c_Q=(1+\sqrt{D-1})/2$, lies in $J^+(x)$, and $0\le u(y)-u(x)\le(1+\sqrt{D-1})s$, $0\le v(y)-v(x)\le(1+\sqrt{D-1})s$ for $y\in B^+$, by the triangle inequality, even if the cube crosses the axis; so $B^+$ lies in the region where $\theta\le\varepsilon$, and the sandwich of Lemma~\ref{lem:Q} gives $|\lambda_x-\tau^*_\diamond(x)|\le\varepsilon+\kappa/s^D$ on $\{\|\tau_\lambda-\tau^*_\diamond\|_1\le\kappa\}$. The future side is symmetric. On the rest of $K$, a compact subset of $\diamond$, the cubes $B^\pm$ of side $s$ give the error $\omega(2c_Qs)+\kappa/s^D$ with $\omega(r)=\sup_x[\tau^*_\diamond(x+re_0)-\tau^*_\diamond(x-re_0)]$, which decreases to $\max j$ as $r\downarrow0$. Fix $s$, then $\kappa=\varepsilon s^D$, and apply Corollary~\ref{cor:diamondconc}; given $X_N$, the sorted labels are the order statistics of $N$ uniform variables independent of $L$, so the Dvoretzky--Kiefer--Wolfowitz inequality~\cite{Mas90} passes from labels to ranks.

(b) Let $\alpha_N=N^{-1/4}$ and $W_N=\{0<u+1<\alpha_N,\ 0<1-v<\alpha_N\}\cap U$, of volume at least $c\alpha_N^2$; almost surely it contains a point $x_N$ for $N$ large. Since $u$ and $v$ are non-decreasing, the predecessors of $x_N$ lie in $\{u+1<\alpha_N\}$ and its successors in $\{1-v<\alpha_N\}$, so both sets have $o(N)$ points. For a finite poset $P$ of cardinality $N$ and $A={\downarrow}x$ of cardinality $m$, concatenating a linear extension of $A$ with one of $P\setminus A$ gives an extension in which $x$ has rank $m$, and every extension decomposes injectively into an extension of $A$, one of $P\setminus A$ and the positions of $A$; hence $\P(\mathrm{rank}(x)=m)\ge\binom Nm^{-1}$, and symmetrically for the maximal rank. One of the two ranks, $o(N)$ or $N-o(N)$, is at distance at least $\frac N2-o(N)$ from $N\tau^*_\diamond(x_N)$, with probability at least $e^{-o(N)}$.

(c) Let $\alpha=N^{-2/D}$ and $W_N$ as above with this $\alpha$, so that a point falls in $W_N$ with probability $p_N\asymp\alpha^2$. The comparable points of $z\in W_N$ lie in the two causal intervals from the past tip to $z$ and from $z$ to the future tip, whose squared proper heights are $(u+1)(v+1)\le2\alpha$ and $(1-u)(1-v)\le2\alpha$; their mass is at most $C\alpha^{D/2}=C/N$, so $z$ is incomparable to all other points with probability at least $e^{-2C}$. If $I_N$ counts these isolated points in $W_N$, the second moment method gives $\P(I_N>0)\ge e^{-4C}Np_N/(1+Np_N)$, bounded below when $Np_N\asymp N^{1-4/D}$ is, that is for $D\ge4$. The rank of an isolated point is uniform on $\{1,\dots,N\}$ and its label uniform on $[0,1]$.
\end{proof}

The lack of a limit of $\tau^*_\diamond$ at $\Sigma_c$ does not by itself imply (b), since a function coincides with itself on every sample; the obstruction is combinatorial. For $D=2$ and $D=3$, whether uniform convergence in probability holds near $\Sigma_c$ is open. If $\tau^*_\diamond$ is continuous in $\diamond$, then $j\equiv0$ and (a) holds with $\varepsilon$ alone; for $D\ge3$ this continuity, not proved here, is part of~\cite[Theorem~13.1]{ArtC}.
\subsection{The diamond in high dimension, and no Stouffer form at finite dimension}\label{sec:diamondHD}
\paragraph{Normalization.} We normalize: $\bar\cS_D[\tau]=|\diamond|^{-1}\cS_\diamond[\tau]$, and for $k>-1$, $\bar{\mathcal E}_k=Z_k^{-1}\mathcal E_k$ with $Z_k=\int_T(v-u)^k=2^{k+2}/((k+1)(k+2))$, and $M_k=\sup\bar{\mathcal E}_k$ over the class $\mathcal A_T$ of Theorem~\ref{thm:diamondD}(i). Since $h(\nabla\tau)^2=4\theta_u\theta_v$ for radial $\tau$, and, for non-radial $\tau$, by slicing along the half-planes $\{(t,r\omega):r>0\}$, $\omega\in S^{D-2}$, on each of which the restriction is non-decreasing in $(u,v)$ and $h(\nabla\tau)^2\le p_t^2-p_r^2$, we get $\sup\bar\cS_D=M_{D-2}+\ln2$, without using the existence of a maximizer. The change $u=2U-1$, $v=2V-1$ and the folding $\theta\mapsto\theta(\min,\max)$ (with symmetrization in the other direction) identify $M_k$ with $M_{\rho}-\ln2$ for $\rho=\frac{(k+1)(k+2)}2|V-U|^k$ on the square.

\paragraph{Notation.} In the square $\square=(0,1)^2$ we write $\alpha=\Phi^{-1}(U)$, $\beta=\Phi^{-1}(V)$, $t=(\alpha+\beta)/\sqrt2$, $s=(\beta-\alpha)/\sqrt2$, $\tau^*=\Phi(t)$, $p^*=\tau^*_U$, $q^*=\tau^*_V$, and for a probability density $\rho$ on a product of intervals, $\mathcal E_\rho[\theta]=\int\rho\,\frac12(\ln\theta_u+\ln\theta_v)$ over functions with values in $[0,1]$, non-decreasing in each variable; this integral is taken wherever it exists (it may have infinite positive and negative parts for some $\rho$); under the hypotheses of Theorem~\ref{thm:K} it is well defined, including densities with $\int\rho\ln\rho=+\infty$, and Theorem~\ref{thm:K} is stated for it (only when $\int\rho\ln\rho<\infty$ do we use that $\mathcal E_\rho=\frac12(\mathcal J_\rho+\int\rho\ln\rho)$ with $\mathcal J_\rho$ of \S\ref{sec:squaresetting}, and $\mathcal E_k$ is the unnormalized analogue with weight $(v-u)^k$), $M_\rho=\sup\mathcal E_\rho$, $\Psi(z)=z-1-\ln z$.

\paragraph{Entropic calibration.} The calibration of Theorem~\ref{thm:shape} survives a change of density, with an exact defect.

\begin{theorem}[Entropic calibration]\label{thm:K}
Let $f:\R\to[0,\infty)$ be measurable with $\int f\varphi=1$, $\rho_0(U,V)=f(s)$, and $\rho$ a probability density on $\square$ with $\mathrm{KL}(\rho\|\rho_0)<\infty$ and $\E_\rho[\alpha^2+\beta^2]<\infty$. For every $\theta:\square\to[0,1]$ non-decreasing in each variable, $\mathcal E_\rho[\theta]\in[-\infty,\infty)$ is well defined and
\[
\mathcal E_\rho[\theta]=\mathcal E_\rho[\tau^*]+\mathrm{KL}(\rho\|\rho_0)-\tfrac12\Delta(\theta)-\tfrac12B(\theta),\qquad\mathcal E_\rho[\tau^*]=-\tfrac12\ln2-\tfrac12\E_\rho[\alpha\beta],
\]
where, with $r_U=\theta_U/p^*$, $r_V=\theta_V/q^*$ and $m=\rho/\rho_0$ ($m=0$ on $\{\rho=\rho_0=0\}$, with $0\ln0=0$), $\Delta(\theta)=2-\int f(s)(r_U+r_V)\ge0$ and $B(\theta)=\int_{\rho>0}\rho[\Psi(r_U/m)+\Psi(r_V/m)]+\int_{\rho=0}\rho_0(r_U+r_V)\ge0$. In particular $\mathcal E_\rho[\tau^*]\le M_\rho\le\mathcal E_\rho[\tau^*]+\mathrm{KL}(\rho\|\rho_0)$, and every $\theta$ with $\mathcal E_\rho[\theta]\ge M_\rho-\varepsilon$ has $\Delta+B\le2(\mathrm{KL}(\rho\|\rho_0)+\varepsilon)$. If $\rho=f(s)$ with $\int fs^2\varphi<\infty$, then $\tau^*$ maximizes $\mathcal E_\rho$, $M_\rho=-\frac12\ln2+\frac14(\E_f[s^2]-1)$, and it is the unique maximizer if $f>0$ a.e.
\end{theorem}
\begin{proof}
\emph{Weighted flux.} In probit coordinates
\[
T(\alpha,\beta)=\theta(\Phi(\alpha),\Phi(\beta)),\qquad \theta_U/p^*\,dU\,dV=\sqrt2\,T_\alpha\varphi(s)\,d\alpha\,d\beta,
\]
so $I_F(\theta)=\int F(s)(r_U+r_V)=\sqrt2\iint(T_\alpha+T_\beta)F(s)\varphi(s)$. Step~4 of the proof of Theorem~\ref{thm:shape} gives $\int_\R(T_\alpha+T_\beta)(x,x+d)\,dx\le1$ for almost every $d$, and $s=d/\sqrt2$ is constant on each such diagonal; integrating against $\sqrt2\,F(d/\sqrt2)\varphi(d/\sqrt2)\,dd$ gives $I_F(\theta)\le2\int F\varphi$ for every measurable $F\ge0$, with equality for $\theta=\tau^*$.
\emph{Pointwise identity.} On $\{\rho>0\}$, $m\in(0,\infty)$ a.e., and $m\ln r=(r-1)+(m\ln m-m+1)-m\Psi(r/m)$. Hence $\rho\ln\theta_U=\rho\ln p^*+\rho_0(r_U-1)+\rho_0(m\ln m-m+1)-[\rho\Psi(r_U/m)\one_{\rho>0}+\rho_0r_U\one_{\rho=0}]$, and the same in $V$. The first three terms are integrable ($|\ln p^*|\le1+\alpha^2+\beta^2$, the flux bound, and $\int\rho_0(m\ln m-m+1)=\mathrm{KL}$), the bracket is non-negative, and summing gives the identity, using $\ln p^*+\ln q^*=-\ln2-\alpha\beta$. For $\rho=f(s)$, $\mathrm{KL}=0$ and $\alpha\beta=(t^2-s^2)/2$ with $t$ standard Gaussian independent of $s$; if $M_\rho$ is attained then $B=0$, so $\theta_U=p^*$, $\theta_V=q^*$ a.e.\ when $f>0$, and the equality case of Theorem~\ref{thm:shape} gives $\theta=\tau^*$.
\end{proof}

By the change of marginals $\theta\mapsto\theta\circ(P^{-1},Q^{-1})$, this gives an exact Stouffer form $\Phi\bigl((\Phi^{-1}P(u)+\Phi^{-1}Q(v))/\sqrt2\bigr)$ for the whole family of densities $p(u)q(v)f\bigl((\Phi^{-1}Q(v)-\Phi^{-1}P(u))/\sqrt2\bigr)$, which contains densities that are not products, provided $p,q>0$ a.e., $\E_\rho\bigl(|\ln p(u)|+|\ln q(v)|\bigr)<\infty$ and $\int fs^2\varphi<\infty$. Without the integrability condition the statement fails: $p(u)=\frac2\pi/(u(1+\ln^2(1/u)))$ makes $\mathcal E_\rho\equiv+\infty$ on part of the class.

\paragraph{Dual bound.} The flux of the calibration field can be deformed by a divergence-free perturbation; this gives a dual form of Theorem~\ref{thm:K}, which yields the upper bounds of Proposition~\ref{prop:Fbounds} below.

\begin{theorem}[Dual bound]\label{thm:Kstar}
Let $F\in C^1(\R)$, $F>0$, with $\int F\varphi=1$, and let $\mu,\nu\in C^1(\R^2)$ be bounded, with $\inf(1+\mu)>0$, $\inf(1+\nu)>0$,
\[
\partial_\alpha\bigl(\varphi(s)F(s)\mu\bigr)+\partial_\beta\bigl(\varphi(s)F(s)\nu\bigr)=0\ \text{on }\R^2,\qquad\iint\varphi(s)F(s)\bigl(|\mu|+|\nu|\bigr)\,dt\,ds<\infty .
\]
Let $\rho$ be a probability density on $\square$ with $\E_\rho[\alpha^2+\beta^2]<\infty$, $\mathrm{KL}(\rho\|1)<\infty$ and $\E_\rho|\ln F(s)|<\infty$. Then
\[
M_\rho\le\mathcal E_\rho[\tau^*]+\mathrm{KL}(\rho\|1)-\E_\rho\ln F(s)-\tfrac12\E_\rho\bigl[\ln(1+\mu)+\ln(1+\nu)\bigr].
\]
\end{theorem}

For $\mu=\nu=0$ this is the upper bound of Theorem~\ref{thm:K} for the reference $f=F$, since $\mathrm{KL}(\rho\|1)-\E_\rho\ln F=\mathrm{KL}(\rho\|F(s))$; Theorem~\ref{thm:K} also allows references that vanish, and densities with $\mathrm{KL}(\rho\|1)=\infty$.

\begin{proof}
\emph{Flux bound.} Put $a=\sqrt2\varphi(s)F(s)(1+\mu)$ and $b=\sqrt2\varphi(s)F(s)(1+\nu)$, positive and $C^1$. We show $\iint(aT_\alpha+bT_\beta)\,d\alpha\,d\beta\le2$ for every $\theta\in\cA$. Let $\chi_R(t)$ and $\eta_R(s)$ be $C^1$ cut-offs, equal to $1$ on $[-R,R]$, vanishing off $[-R-1,R+1]$, monotone on each side with $\int|\chi_R'|=1$ there, and non-decreasing in $R$; on each side their transitions are translates of fixed $C^1$ functions, so that $\sup|\chi_R'|=\sup|\chi_1'|$ and $\sup|\eta_R'|=\sup|\eta_1'|$. Lemma~\ref{lem:slice} (with $D^sf\ge0$), on the lines $\beta=\text{const}$ and $\alpha=\text{const}$, and Fubini give
\[
\iint(aT_\alpha+bT_\beta)\chi_R\eta_R\le-\iint T\bigl[\partial_\alpha(a\chi_R\eta_R)+\partial_\beta(b\chi_R\eta_R)\bigr].
\]
Since $(\partial_\alpha+\partial_\beta)s=0$ and by the divergence condition, $\partial_\alpha a+\partial_\beta b=0$. With $\partial_\alpha=(\partial_t-\partial_s)/\sqrt2$ and $\partial_\beta=(\partial_t+\partial_s)/\sqrt2$, the right side is $-\iint T[(2\varphi F+\varphi F(\mu+\nu))\chi_R'(t)\eta_R(s)+\varphi F(\nu-\mu)\chi_R(t)\eta_R'(s)]$. For each $s$, $0\le T\le1$ and the signs of $\chi_R'$ give $-\int T\chi_R'\,dt\le1$, so the main term is at most $2\int\varphi F=2$; the two remainders are bounded by $\sup|\chi_1'|$ and $\sup|\eta_1'|$ times $\iint_{\{R\le|t|\le R+1\}\cup\{R\le|s|\le R+1\}}\varphi F(|\mu|+|\nu|)$, which tends to $0$. Monotone convergence as $R\to\infty$ gives the flux bound.

\emph{Pointwise inequality.} For $\rho\ge0$, $c>0$ and $x\ge0$, $\rho\ln x\le cx-\rho+\rho\ln(\rho/c)$, by concavity of the logarithm. Take $c_U=a/\varphi(\beta)$ and $c_V=b/\varphi(\alpha)$, so that $\iint c_U\theta_U\,dU\,dV=\iint aT_\alpha\,d\alpha\,d\beta$ and likewise in $V$. Since $\varphi(\alpha)\varphi(\beta)=\varphi(t)\varphi(s)$, $\sqrt2\varphi(s)/\varphi(\beta)=1/p^*$, so $c_U=F(s)(1+\mu)/p^*$ and $c_V=F(s)(1+\nu)/q^*$. Summing the inequalities for $x=\theta_U$ and $x=\theta_V$, halving, integrating and using the flux bound,
\begin{multline*}
\mathcal E_\rho[\theta]\le1-1+\tfrac12\E_\rho\bigl[\ln(\rho/c_U)+\ln(\rho/c_V)\bigr]\\=\E_\rho\ln\rho+\tfrac12\E_\rho[\ln p^*+\ln q^*]-\E_\rho\ln F-\tfrac12\E_\rho[\ln(1+\mu)+\ln(1+\nu)],
\end{multline*}
which is the claim, since $\frac12\E_\rho[\ln p^*q^*]=\mathcal E_\rho[\tau^*]$ and $\E_\rho\ln\rho=\mathrm{KL}(\rho\|1)$. Each term is integrable: $(\rho\ln\rho)^-\le1/e$ on $\square$; $\ln(1+\mu)$ and $\ln(1+\nu)$ are bounded; $\ln p^*=\frac12(\alpha^2-t^2)-\frac12\ln2$ and $\ln q^*$ are quadratic, hence $\rho$-integrable by the moment assumption; and the positive part of $\rho\ln\theta_U$ is dominated by $c_U\theta_U+\rho|\ln(\rho/c_U)|$.
\end{proof}

\paragraph{High dimension.} Put $u=-1+x/k$, $v=1-y/k$. Then $\bar{\mathcal E}_k[\theta]=\ln k+\mathcal K_k[\Theta]$, where $\Theta(x,y)=\theta(-1+x/k,1-y/k)$, which is non-increasing in $y$, and $\mathcal K_k[\Theta]=\int\rho_k\frac12(\ln\Theta_x+\ln(-\Theta_y))$ is the functional with the probability density $\rho_k=w_k/W_k$ on $T_k=\{x,y\ge0,x+y\le2k\}$, $w_k=(1-(x+y)/2k)^k\le e^{-(x+y)/2}$, $W_k=4k^2/((k+1)(k+2))$. As $k\to\infty$, $\rho_k\to\rho_\infty=\frac14e^{-(x+y)/2}$ on $Q=(0,\infty)^2$: two independent exponential laws of mean $2$. Under $\rho_\infty$, $X=1-e^{-x/2}$ and $Y=e^{-y/2}$ (the exponential survival function) are independent uniforms, which is why the Gaussian form of dimension $2$ reappears. Let
\[
\Theta_\infty(x,y)=\Phi\Bigl(\frac{\Phi^{-1}(1-e^{-x/2})+\Phi^{-1}(e^{-y/2})}{\sqrt2}\Bigr),
\]
$\alpha(x)=\Phi^{-1}(1-e^{-x/2})$, $\beta(y)=\Phi^{-1}(e^{-y/2})$, $m=2\int_\R\varphi(a)^2/\Phi(-a)\,da=\E[\xi\alpha(\xi)]$ for $\xi$ exponential of mean $2$, and $g_1=3-z^2/8$, $g_2=2-3z^2/8-z^3/24+z^4/128$ with $z=x+y$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig_diamond.pdf}
\caption{The causal diamond in the radial coordinates $r=|x|$ and $t$. (a)~Level lines $0.1,0.25,0.5,0.75,0.9$ of the exact profile for $D=2$, $\tau^*\bigl(\frac{1+u}2,\frac{1+v}2\bigr)$ with $\tau^*$ of Theorem~\ref{thm:shape} and the light-cone coordinates $u=t-r$, $v=t+r$ (Theorem~\ref{thm:diamondD}); the color is the value of the profile, on the birth-fraction scale from $0$ to $1$ of Figure~\ref{fig:square}, and level lines below $\frac12$ are drawn in white. (b)~The radial domain for any $D$: the past null boundary carries the value $0$, the future null boundary the value $1$ (each drawn in the color of its value), and the open circle is the corner sphere $\Sigma_c$, where the maximizer has no limit; with $k=D-2$, the hatched region $k(1-r)\le8$, drawn for $D=18$, is the part of the diamond that panel~(c) shows, at the scale $1/k$ (dashed connectors). (c)~The same level lines for the limiting profile $\Theta_\infty$ of Theorem~\ref{thm:G}, in the rescaled coordinates $k(1-r)=(x+y)/2$ and $k\,t=(x-y)/2$, where $x=k(1+u)$ and $y=k(1-v)$ are the rescaled null distances to the two boundaries (here $x$ is not the spatial point). Panels (a) and (c) are computed from the closed formulas; no maximizer at finite $D\ge3$, no sample and no joint limit in $N$ and $D$ are shown.}\label{fig:diamond}
\end{figure}

\begin{theorem}[The diamond as $D\to\infty$]\label{thm:G}
Let $k=D-2>0$ (real $k$ allowed), $\kappa_k=\frac{2k}{k+3}-\frac k{k+1}-\frac k{k+2}+\ln\frac{(k+1)(k+2)}{k^2}=\frac{21}2k^{-2}+O(k^{-3})$ and $M_k^\flat=\ln k-\frac32\ln2-\frac k{k+3}-\frac12\E_{\rho_k}[\alpha\beta]$.
\begin{enumerate}
\item[(i)] (Value) $M_k^\flat\le M_k\le M_k^\flat+\kappa_k$ for every $k>0$, and
\[
\sup\bar\cS_D=\ln(D-2)-1-\tfrac12\ln2+\frac{\mathfrak c_1}{D-2}+\frac{\mathfrak c_2}{(D-2)^2}+o(D^{-2}),
\]
an expansion in powers of $1/(D-2)$, with $\mathfrak c_1=3-m^2/8$ and $\mathfrak c_2=b_2+\gamma^-$, where $b_2=-9-\frac12\E_{\rho_\infty}[\alpha\beta g_2]$ and $\gamma^-=\frac12\E_\gamma\bigl[(\partial_t(-\mathcal L)^{-1/2}g_1)^2\bigr]$, $\mathcal L$ the Ornstein--Uhlenbeck generator of the plane in the coordinates $(t,s)$.
\item[(ii)] (Shape, with a rate) If $\bar{\mathcal E}_k[\theta]\ge M_k-\varepsilon$ and $\eta=\kappa_k+\varepsilon\le1$, then in probit coordinates $T(\alpha,\beta)=\Theta(x(\alpha),y(\beta))$, $T^*=\Phi(t)$,
\[
\iint\varphi(s)\bigl(|T_\alpha-T^*_\alpha|+|T_\beta-T^*_\beta|\bigr)\le(3\sqrt2+2)\sqrt\eta,\qquad\sup_K|T-T^*|\le C_K\eta^{1/4}
\]
for every compact $K$. In particular the rescaled maximizer $\tau^*_D$ converges to $\Theta_\infty(x,y)$ uniformly on compact sets of the rescaled null distances $(x,y)$ to the past and future boundaries, measured in units of $1/(D-2)$, with integrated rate $O(1/D)$, and $\int_\diamond|\tau^*_D-\Theta_\infty|\,d\mu\to0$.
\end{enumerate}
Numerically (statistics-free quadrature): $m=1.80639457\ldots$, $\mathfrak c_1=2.59211733\ldots$, $b_2=-4.22647469\ldots$, $\gamma^-=1.05269451\ldots$, $\mathfrak c_2=-3.17378019\ldots$ (status N).
\end{theorem}

So in high dimension the distance of a uniform point of the diamond to the corner sphere is $O_{\P}(1/D)$ (for every $\varepsilon>0$ there is $C$ such that a proportion at least $1-\varepsilon$ of the volume lies within $C/D$ of it), the limiting rank profile depends only on the two rescaled null distances, and it is the Stouffer combination of $1-e^{-a/2}$ and $e^{-b/2}$: an exact closed form in the limit $D\to\infty$. Whether the Gaussian form of dimension $2$ is a good approximation at finite $D$ is a separate question, which the expansion does not settle; Proposition~\ref{prop:Fbounds} compares the best profile $\Phi(a\,t)$ with certified bounds for $D=3,\dots,6$. The constant $\mathfrak c_1$ is the $1/(D-2)$ correction of the value, and $\mathfrak c_2$ the next one; $\gamma^-$ is the second-order gain of the true maximizer over the Stouffer profile.

\begin{proof}
After the change of marginals the rescaled problem is that of the square for a density $\tilde\rho_k$ close to $1$: Theorem~\ref{thm:K} gives the value bracket and, through its defect identity, the shape~(ii); at second order, test profiles give the lower bound and the dual bound of Theorem~\ref{thm:Kstar} the upper bound.

(i) \emph{Value bracket.} Extending $\Theta$ by monotonicity to $Q$ does not change $\mathcal K_k$, since $\rho_k=0$ off $T_k$. The change of marginals with $p(x)=\frac12e^{-x/2}$, $q(y)=\frac12e^{-y/2}$ sends $\Theta_\infty$ to $\tau^*$, adds $-\ln2-\E_{\rho_k}[x+y]/4=-\ln2-k/(k+3)$, and turns $\rho_k$ into a density $\tilde\rho_k=\rho_k/\rho_\infty\le4/W_k$ on $\square$ with $\mathrm{KL}(\tilde\rho_k\|1)=\mathrm{KL}(\rho_k\|\rho_\infty)$. Under $\rho_k$, $(x,y)=2k(P_1,P_2)$ with $(P_1,P_2,P_3)$ of Dirichlet law $(1,1,k+1)$, so $(x+y)/2k$ is $\mathrm{Beta}(2,k+1)$ and the digamma identity $\E\ln(1-B)=-1/(k+1)-1/(k+2)$ gives $\mathrm{KL}=\kappa_k$. Theorem~\ref{thm:K} with $f\equiv1$ gives the bracket. For the expansion, $R_k=\tilde\rho_k=(4/W_k)e^{e_k(z)}\one_{z<2k}$ with $e_k(z)=k\ln(1-z/2k)+z/2$ satisfies $|R_k-1-g_1/k-g_2/k^2|\le C(1+z)^6k^{-3}$ on $z\le k$, and the tail $z>k$ has probability $(1+k/2)e^{-k/2}$; under $\rho_\infty$, $\alpha$ and $\beta$ are standard Gaussian and $x,y$ independent, $\E[\alpha\beta]=0$, and Gaussian integration by parts gives $\E[x\alpha]=m=-\E[y\beta]$, hence $\E_{\rho_k}[\alpha\beta]=m^2/(4k)+\E_{\rho_\infty}[\alpha\beta g_2]/k^2+O(k^{-3})$. This proves the bracket expansion of $M_k^\flat$ to order $k^{-2}$, and the first-order term of $M_k$ since $\kappa_k=O(k^{-2})$.

It remains to show $k^2\gamma_k\to\gamma^-$ for $\gamma_k=M_k-M_k^\flat\in[0,\kappa_k]$. Below, $\E$ is the standard Gaussian expectation in $(t,s)$, $(\cdot)_{ij}$ are Hermite coefficients and $\partial_t^*=t-\partial_t$ is the Gaussian adjoint.

\emph{Second order, lower bound.} For $\vartheta\in C^\infty_c$, the reference slopes and the distances of $\Phi(t)$ to $0$ and $1$ are bounded below on the support, so the test profiles $\Phi(t)+\frac ck\vartheta$ are admissible for $k$ large, the expansions of the logarithm and of $R_k-1-g_1/k-g_2/k^2$ are uniform on the support, and the term of order $1/k$ vanishes after integration in $t$; this gives $k^2\gamma_k\ge\frac c2\E[g_1(\mathcal A+\mathcal B)]-\frac{c^2}4\E[\mathcal A^2+\mathcal B^2]+o(1)$ with $\mathcal A=\sqrt2\vartheta_\alpha/\varphi(t)$, $\mathcal B=\sqrt2\vartheta_\beta/\varphi(t)$. For $\vartheta=\varphi(t)H$, $\mathcal A=(\partial_t-t)H-\partial_sH$ and $\mathcal B=(\partial_t-t)H+\partial_sH$ (the rotation absorbs the factor $\sqrt2$), and the quadratic problem becomes $-\langle g_1,\partial_t^*H\rangle-\frac12(\|\partial_t^*H\|^2+\|\partial_sH\|^2)$ after absorbing $c$; for $H$ a polynomial, $H\chi_R$ with a smooth two-variable cut-off is compactly supported and approximates $H$ in both derivative norms as $R\to\infty$, and optimizing coefficient by coefficient gives $\frac12\sum_{i\ge1,j\ge0}\frac i{i+j}(g_1)_{ij}^2=\gamma^-$.

\emph{Second order, upper bound.} Let $(\mu_0,\nu_0)$ be smooth, compactly supported, with $\partial_\alpha(\varphi(s)\mu_0)+\partial_\beta(\varphi(s)\nu_0)=0$, and $(\mu,\nu)=(\mu_0,\nu_0)/k$, so that $1+\mu,1+\nu>0$ for $k$ large. These fields are bounded, of class $C^1$, compactly supported and divergence free, and $\tilde\rho_k\le4/W_k$ has finite moments and $\mathrm{KL}(\tilde\rho_k\|1)=\kappa_k$; so Theorem~\ref{thm:Kstar} with $F\equiv1$ applies and gives, for $\rho=\tilde\rho_k$,
\[
M_\rho\le\mathcal E_\rho[\tau^*]+\mathrm{KL}(\rho\|1)-\tfrac12\E_\rho[\ln(1+\mu)+\ln(1+\nu)]
\]
and testing the divergence condition against $\Phi(t)$ gives $\E[\mu_0+\nu_0]=0$. (For constant $\mu=\nu=c>0$ the bound fails, since the flux at infinity is then multiplied by $1+c$; such fields violate the integrability condition of Theorem~\ref{thm:Kstar}.) With $\sigma=\mu_0+\nu_0$ and $\delta=\nu_0-\mu_0$, the divergence condition reads $\partial_t\sigma=\partial_s^*\delta$, that is $\sqrt i\,\sigma_{ij}=\sqrt j\,\delta_{i-1,j-1}$ ($i,j\ge1$) and $\sigma_{i0}=0$ ($i\ge1$), and, using $\E\sigma=0$, $\limsup k^2\gamma_k\le\frac12\E[g_1^2]-\frac12\E[g_1\sigma]+\frac18\E[\sigma^2+\delta^2]$. (The term $\frac12\E[g_1^2]$ comes from $k^2\kappa_k\to\frac{21}2$ and $\E[g_1^2]=21$.) The minimum of the right side under the constraint is attained at $\sigma_{ij}=\frac{2j}{i+j}(g_1)_{ij}$, $\delta_{i-1,j-1}=\frac{2\sqrt{ij}}{i+j}(g_1)_{ij}$, and equals $\gamma^-$. The fields $\sigma=\partial_s^*H$, $\delta=\partial_tH$ satisfy the constraint exactly; every finite truncation of the minimizer is of this form with $H$ a Hermite polynomial, and $H\chi_R$ gives compactly supported admissible fields approximating it, which proves $\limsup k^2\gamma_k\le\gamma^-$.

(ii) \emph{Shape.} By the defect bound of Theorem~\ref{thm:K}, $\Delta+B\le2\eta$. Since $(\sqrt z-1)^2\le\Psi(z)$, Cauchy--Schwarz, the flux bound and Pinsker's inequality give $\int(|r_U-1|+|r_V-1|)\le(6+2\sqrt2)\sqrt\eta$, which is the first bound. Along each line $s=\text{const}$, $t\mapsto T$ is non-decreasing, and its limits as $t\to\pm\infty$ are $\sup T$ and $\inf T$, since each such line is cofinal in both directions of the product order. By the restriction of $BV$ functions to lines in the direction $(1,1)/\sqrt2$ (\cite{AFP00}, Theorems~3.107--3.108), for almost every $s$ the density of the absolutely continuous part of the slice derivative is $(T_\alpha+T_\beta)/\sqrt2$; let $\mu_s^\mathrm{sing}$ be the singular part. The identity
\[
2-I_1(T)=2\int\varphi(s)\bigl[(1-\sup_tT)+\inf_tT+\mu_s^\mathrm{sing}(\R)\bigr]ds
\]
controls the singular parts and the boundary values, which gives $\int\varphi(s)\sup_t|T-T^*|\,ds\le\eta+C\sqrt\eta$. Finally, a pointwise error $a$ at a point of $K$ forces, by monotonicity and the regularity of $T^*$, an error at least $a/2$ on a sector of radius proportional to $a$, whose projection on the $s$ axis has length proportional to $a$; hence $a^2\le C_K\sqrt\eta$, the uniform bound on compacts. The statements on $\tau^*_D$ follow from Theorem~\ref{thm:diamondD}(i), which provides the maximizer.
\end{proof}

\paragraph{Certified bounds at finite dimension.} The same calibration near $D=2$ gives $dM_k/dk|_{k=0}=-\frac12\E[\alpha\beta\ln|\Phi(\alpha)-\Phi(\beta)|]\approx0.33789188$ (numerical quadrature, status N) for independent standard Gaussians $\alpha,\beta$, so the value of the diamond is differentiable in the dimension at $D=2$. Indeed, for the folded density $\rho_k=\frac{(k+1)(k+2)}2|V-U|^k$, Theorem~\ref{thm:K} with $f\equiv1$ gives $\mathcal E_{\rho_k}[\tau^*]\le M_k+\ln2\le\mathcal E_{\rho_k}[\tau^*]+\mathrm{KL}(\rho_k\|1)$, where $\mathrm{KL}(\rho_k\|1)\le\chi^2(\rho_k\|1)=O(k^2)$ as $k\to0$, because for $|k|\le a<\frac12$ and $d=|V-U|$, $|\rho_k-1|\le C|k|(1+|\ln d|)\max(d^{-a},2^a)$, a function in $L^2$ (this also justifies the differentiation under the integral), and $\mathcal E_{\rho_k}[\tau^*]=-\frac12\ln2-\frac12\E_{\rho_k}[\alpha\beta]$; since $\E_0[\alpha\beta]=0$, differentiating at $k=0$ gives the formula. At finite $D$, the profiles $\Phi(a\,t)$ in the folded square give closed-form lower bounds, Theorem~\ref{thm:K} gives an upper bound whose only non-closed ingredient is a one-dimensional relative entropy, and the certified upper ends below come from the dual bound of Theorem~\ref{thm:Kstar}, evaluated with ball arithmetic on two-dimensional tiles:

\begin{proposition}[Certified bounds]\label{prop:Fbounds}
For $k>-1$, with $A_k=\E_k[\alpha^2]$ and $C_k=\E_k[\alpha\beta]$ under the density $\frac{(k+1)(k+2)}2|V-U|^k$ on $\square$, $M_k\ge L_k=-\frac12\ln(A_k+C_k)-\frac32\ln2+\frac{A_k-1}2$, attained among the profiles $\Phi(a\,t)$ at $a^*=(A_k+C_k)^{-1/2}$. For $D=3$, $A_1=1+\frac{\sqrt3}{2\pi}$, $C_1=-\frac{\sqrt3}\pi$; for $D=4$, $A_2=1+\frac{\sqrt3}\pi$, $C_2=-\frac3\pi$; $D=5,6$ have closed forms with $\arcsin$ of $\sqrt{3/8}$, $\frac14$, $\frac1{\sqrt6}$, $\frac13$. Sharper two-sided bounds hold as certified numerical results (status N), computed with ball arithmetic and outward rounding:
\begin{gather*}
\max\bar\cS_3\in[-0.0468695425,\,-0.0468415068],\\
\max\bar\cS_4\in[0.1894994121,\,0.1894996359],\\
\max\bar\cS_5\in[0.3822691683,\,0.3823680875],\\
\max\bar\cS_6\in[0.5444889406,\,0.5444988747].
\end{gather*}
\end{proposition}
\begin{table}[tbp]
\centering\setlength{\abovecaptionskip}{0pt}\setlength{\belowcaptionskip}{6pt}
\caption{Certified enclosures (status N) of the normalized maximal entropy $\max\bar\cS_D=M_{D-2}+\ln2$ of the diamond, from Proposition~\ref{prop:Fbounds}, computed in ball arithmetic with outward rounding; the width is the difference of the printed endpoints. The last column is the proved lower bound $L_{D-2}+\ln2$ of the same proposition, evaluated numerically to four decimals, which the certified computation improves. No proof uses these numbers.}\label{tab:Fbounds}
\begin{tabular}{rrrrr}
\toprule
& & & & analytic lower bound\\
$D$ & lower endpoint & upper endpoint & width & $L_{D-2}+\ln2$, rounded\\
\midrule
$3$ & $-0.0468695425$ & $-0.0468415068$ & $0.0000280357$ & $-0.0475$\\
$4$ & $0.1894994121$ & $0.1894996359$ & $0.0000002238$ & $0.1875$\\
$5$ & $0.3822691683$ & $0.3823680875$ & $0.0000989192$ & $0.3787$\\
$6$ & $0.5444889406$ & $0.5444988747$ & $0.0000099341$ & $0.5394$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of the bound $L_k$]
For $a>0$ the profile $\theta=\Phi(a\,t)$ takes values in $[0,1]$ and is non-decreasing in $U$ and in $V$. Since $dU=\varphi(\alpha)\,d\alpha$ and $t=(\alpha+\beta)/\sqrt2$, $\ln\theta_U=\ln a-\frac12\ln2-\frac12a^2t^2+\frac12\alpha^2$, and likewise in $V$ with $\beta$. The density is symmetric under $U\leftrightarrow V$, so $\E_k[\beta^2]=A_k$ and $\E_k[t^2]=A_k+C_k$, which is positive, and finite for $k>-1$ because the marginals of the density are bounded. Hence $\mathcal E_\rho[\Phi(a\,t)]=\ln a-\frac12\ln2-\frac12a^2(A_k+C_k)+\frac12A_k$; it is maximal at $a^*=(A_k+C_k)^{-1/2}$, with value $-\frac12\ln(A_k+C_k)-\frac12\ln2+\frac12(A_k-1)$, and $M_k=M_\rho-\ln2$ (\S\ref{sec:diamondHD}) gives $M_k\ge L_k$. For $k=0$, $A_0=1$, $C_0=0$ and $L_0=-\frac32\ln2$ is the value of the square. The values of $A_k$ and $C_k$ for $k=1,2$ are elementary integrals; they agree with adaptive quadrature (status N for this check). The two-sided intervals are discussed below.
\end{proof}

The widths are $2.8\cdot10^{-5}$, $2.2\cdot10^{-7}$, $9.9\cdot10^{-5}$ and $9.9\cdot10^{-6}$, so the two ends share $3$, $6$, $3$ and $4$ significant digits. The lower ends are values of explicit admissible profiles $\Phi(H)$, with $H$ a finite Hermite--Gaussian expansion in the folded square (even degree in $s$, total degree at most $10$, rational coefficients), evaluated in ball arithmetic. The upper ends come from Theorem~\ref{thm:Kstar}.

The right side of Theorem~\ref{thm:Kstar}, for explicit $F$, $\mu$ and $\nu$ and the density $\rho_k$ of the folded diamond, was evaluated with python-flint (Arb) on $288$ tiles, with analytic tail bounds; a second implementation in floating point agrees, and the test $k=0$ recovers the value of the square. The values given by an independent spectral solver lie in every interval; for $D=3,4$, the values of a finite-difference solver, extrapolated by Richardson's rule from three grids, agree with them to within $4\cdot10^{-4}$ (status N). The intervals are certified numerical results (status N); the code, the certificates, the closed forms for $D=5,6$ and the solver outputs are in the code and data deposit described in Section~\ref{sec:method}. The profile $\Phi(a\,t)$ is not itself a solution for any $a$ when $k>0$, by the next result.

\paragraph{No Stouffer form at finite dimension.}

\begin{proposition}[Separable solutions]\label{prop:NW}
Let $k\notin\{0,-\frac32,-2\}$ and let $\theta=G(a(u)+b(v))$ solve $\partial_u((v-u)^k/\theta_u)+\partial_v((v-u)^k/\theta_v)=0$ on $T^\circ$, with $a,b\in C^6$, $G\in C^3$ on the range of $a+b$, and $G',a',b'>0$. Then, up to $\theta\mapsto\lambda_1\theta+\lambda_0$, either $\theta=u+v$, or $\theta=\pm(\pm(u-x_0)(v-x_0))^{D/2}$ with $x_0\notin(-1,1)$, the volume of the cone with vertex $(x_0,x_0)$ on the axis. Conversely these functions are solutions.
\end{proposition}
\begin{proof}
Put $A=1/a'$, $B=1/b'$, $F=a(u)+b(v)$, $K=1/G'$, $L=K'/K$ and $f=(B(v)-A(u))/(v-u)$. Dividing the equation by $(v-u)^kK(F)$ gives $kf+A'(u)+B'(v)+2L(F)=0$. The operator $A\partial_u-B\partial_v$ kills functions of $F$; applying it and multiplying by $(v-u)^2$ gives
\[
k\bigl[B^2-A^2-(v-u)(AA'+BB')\bigr]+(v-u)^2(AA''-BB'')=0 .
\]
Letting $v\downarrow u$ gives $A=B$. With $P=A^2$ and $R=AA''$, it becomes $R(v)-R(u)=k[P(v)-P(u)-(v-u)(P'(u)+P'(v))/2]/(v-u)^2$; the Taylor coefficients of order $1$ and $3$ in $v-u$ give $R'=-kP'''/12$ and $R'''=-\frac3{40}kP^{(5)}$, while differentiating the first gives $R'''=-kP^{(5)}/12$, so $P^{(5)}\equiv0$. Then $2PP''-P'^2=4P(-kP''/12+r_0)$; the coefficient of $x^{2n-2}$ for $\deg P=n\ge3$ is $np_n^2[(2+k/3)(n-1)-n]\ne0$, so $\deg P\le2$. If $\deg P=1$, $P=p_1x+p_0$, then $P''=0$ and the identity gives $-p_1^2=4r_0P$, which forces $p_1=0$. For $\deg P=2$, $2PP''-P'^2=4p_0p_2-p_1^2$ is constant, which forces $r_0=kp_2/6$ and a zero discriminant. So $P$ is a positive constant or $c(x-x_0)^2$, $x_0\notin(-1,1)$. In the first case $L\equiv0$ and $\theta$ is affine in $u+v$. In the second, $A=\sqrt c\,|u-x_0|$, $a=\operatorname{sgn}(u-x_0)\ln|u-x_0|/\sqrt c+\text{const}$, $2L\equiv\pm(k+2)\sqrt c$ with the sign of $x_0$, and integrating $G$ shows that $\theta$ is an affine function of $|(u-x_0)(v-x_0)|^{D/2}$, the cone volume. The converse is a direct computation.
\end{proof}

We expect the proposition to extend to continuous $G,a,b$ when $\theta\in C^\infty(T^\circ)$ with $\theta_u,\theta_v>0$: on a compact interior rectangle the conjugated translations $\theta(\cdot,v_0)^{-1}\circ\theta(\cdot,v)$ are smooth and commute, and differentiating their commutation at $v=v_0$ should give a smooth generating field and the separation of the slope ratio (equivalently, we expect that a topologically parallelisable smooth $3$-web is hexagonal, hence smoothly parallelisable by the Blaschke--Bol theory). We do not write this out, and the passage from local to global on $T^\circ$ is the point left open; and state the corollary for smooth $G,a,b$.

\begin{corollary}[No Stouffer form]\label{cor:NW}
Let $D\ge3$ and let $\theta_D$ be the profile of $\tau^*_\diamond$ (Theorem~\ref{thm:diamondD}). Then $\theta_D$ does not agree almost everywhere on $T^\circ$ with any function $G(a(u)+b(v))$ with $G\in C^3$, $a,b\in C^6$ and $G',a',b'>0$. In particular it is not of the probit-additive form $\Phi(a(u)+b(v))$ that holds for $D=2$, and, with this regularity and these derivative conditions, its level sets do not form a separable web.
\end{corollary}
\begin{proof}
Suppose that $\theta_D=H:=G(a(u)+b(v))$ almost everywhere, with $G,a,b$ as stated, and let $k=D-2\ge1$. Then $H\in C^3(T^\circ)$ with $H_u=G'a'>0$ and $H_v=G'b'>0$. Since $H$ is strictly increasing in each variable and $0\le H\le1$ almost everywhere, $0<H<1$ on $T^\circ$. The non-decreasing upper semicontinuous representative of $\theta_D$, $\lim_{r\downarrow0}\operatorname{ess\,sup}_{B(z,r)}\theta_D$, equals $H$ at every point of $T^\circ$, by continuity of $H$; so the statements of Theorem~\ref{thm:diamondD} for every point hold for $H$. Let $\varphi\in C^\infty_c(T^\circ)$. On $\operatorname{supp}\varphi$ the slopes $H_u,H_v$ and the margins $H$, $1-H$ have positive minima, so for $|\varepsilon|$ small $H+\varepsilon\varphi$ is non-decreasing in $u$ and in $v$, with values in $[0,1]$, for both signs of $\varepsilon$; and, $\mathcal E_k[H]=\max\mathcal E_k$ being finite, $\mathcal E_k[H+\varepsilon\varphi]-\mathcal E_k[H]$ is an integral over $\operatorname{supp}\varphi$ of a function smooth in $\varepsilon$ and uniformly bounded. Since $H$ maximizes $\mathcal E_k$ (Theorem~\ref{thm:diamondD}(i)), the derivative at $\varepsilon=0$ vanishes: $\int_T(v-u)^k(\varphi_u/H_u+\varphi_v/H_v)\,du\,dv=0$. As $(v-u)^k/H_u$ and $(v-u)^k/H_v$ are of class $C^2$, integration by parts gives $\partial_u((v-u)^k/H_u)+\partial_v((v-u)^k/H_v)=0$ classically on $T^\circ$, and by Proposition~\ref{prop:NW} ($k\notin\{0,-\frac32,-2\}$) $H$ is affine in $u+v$ or a cone volume, up to an affine map. By Theorem~\ref{thm:diamondD}(iii), $\theta_D\to0$ on the past null boundary $u=-1$ and $\theta_D\to1$ on the future null boundary $v=1$, away from the corner sphere. An affine function of $u+v$ is not constant on $\{u=-1\}$, and $\lambda_1((u-x_0)(v-x_0))^{D/2}+\lambda_0$ with $x_0\le-1$ vanishes on $\{u=-1\}$ only if $x_0=-1$, and then is not constant on $\{v=1\}$; the case $x_0\ge1$ is symmetric. No regularity of $\tau^*_\diamond$ is assumed: the representation $G(a(u)+b(v))$ supplies it.
\end{proof}

Corollary~\ref{cor:NW} needs no regularity theory. The classical regularity of $\tau^*_\diamond$ in $\diamond$ for $D\ge3$, left open in version~1 of this paper, has since been proved in the companion paper~\cite[Theorem~13.1]{ArtC}; no proof of the present paper uses it. So, among the smooth separable representations covered by Corollary~\ref{cor:NW}, the Gaussian form is special to dimension $2$, and reappears only in the limit $D\to\infty$ (Theorem~\ref{thm:G}), where the weight becomes a product at the scale $1/D$.

\section{Exact stability and the cost of ranks}\label{sec:stab}

This section shows that the deficit $I$ controls the $L^1(\mu)$ distance to the maximizer with an exact, universal profile $J_0$, the same in every setting (Theorem~\ref{thm:stab}); hence, for the norm of $L^1(\mu)$, the exponent of the label large deviation principles of Section~\ref{sec:dev} is $J_0(\kappa)$ exactly (Corollary~\ref{cor:stab-exponent}); for $\rho=1$ in the square, where this is the Lebesgue norm, it is the optimal exponent in Theorem~\ref{thm:conc2}. For ranks the cost is strictly larger (Theorem~\ref{thm:ranks-more}).

\paragraph{Notation.} In each setting, $\cM$ is the class of admissible profiles ($\cA$ in (Square), $\cM_D$ in (Slab), $\cM_R$ in (Convex), $\cM_\diamond$ for the diamond), $\mu=\rho\,d\mathrm{vol}$ is the probability of the sprinkling and $\tau^*$ a maximizer. In (Square), $\rho\in\mathcal D$ is arbitrary, $J(\rho)=\max_\cA\mathcal J_\rho$ is attained (Theorem~\ref{thm:strongdual}) and $I(\sigma)=\frac12(J(\rho)-\mathcal J_\rho[\sigma])$. In the Lorentzian settings $I(\sigma)=\cS_\rho[\tau^*]-\cS_\rho[\sigma]$; for the diamond we take $\rho=1/|\diamond|$, which divides $\cS_\diamond$ by $|\diamond|$. Let $c(a)=\ln(\sinh(a/2)/(a/2))$ for $a>0$, $c(0)=0$; $c'(a)=\frac12\coth(a/2)-\frac1a$ increases from $0$ to $\frac12$. The Legendre transform $J_0(d)=\sup_{a\ge0}(ad-c(a))$ is convex, strictly increasing and continuous on $[0,\frac12)$, equal to $+\infty$ on $[\frac12,\infty)$, and $J_0(d)\ge6d^2$, $J_0(d)=6d^2+O(d^4)$ (Lemma~\ref{lem:L1d}). Finally $g_a(x)=a^{-1}\ln(1+(e^a-1)x)$, the quantile function of the density $ae^{ay}/(e^a-1)$ on $[0,1]$, and $\check g_a(x)=1-g_a(1-x)$.

\paragraph{The first-order condition.} The proofs use only the following consequence of maximality. In (Square), Lemma~\ref{lem:F3} gives, for every $\sigma\in\cA$, $\int q\cdot\nabla\sigma\le2$ with $q=(\rho/\tau^*_u,\rho/\tau^*_v)$; with $b=\frac12(\sigma_u/\tau^*_u+\sigma_v/\tau^*_v)$ on $\{\rho>0\}$ this reads
\begin{equation}\label{eq:FO}
\int\rho\,b\le1,
\end{equation}
with equality for $\sigma=\tau^*$. In the Lorentzian settings, Lemma~\ref{lem:E} gives, for every $\zeta\in\cM$,
\[
\int\rho\,\frac{\langle\nabla\tau^*,\nabla\zeta\rangle}{q(\nabla\tau^*)}\,d\mathrm{vol}\le1;
\]
with the flux $\mathbf a=\mathbf a(\nabla\tau^*)=(\nabla\tau^*)^\sharp/q(\nabla\tau^*)$ of~\eqref{eq:ELD}, defined almost everywhere since $q(\nabla\tau^*)>0$ almost everywhere, and $b=\nabla\zeta(\mathbf a)$, this is again~\eqref{eq:FO}. The proof of Lemma~\ref{lem:E} uses only that $(\tau^*+s\zeta)/(1+s)\in\cM$, the concavity of $\frac12\ln q$, $\rho>0$ almost everywhere, $\int\rho=1$ and the finiteness of $\cS_\rho[\tau^*]$; it therefore applies verbatim in (Convex) and in the diamond.

\begin{theorem}[Exact stability profile]\label{thm:stab}
In each of the settings (Square) with any $\rho\in\mathcal D$, (Slab), (Convex) and the diamond, for every maximizer $\tau^*$ and every $\sigma\in\cM$,
\[I(\sigma)\ge J_0(d),\qquad d:=\|\sigma-\tau^*\|_{L^1(\mu)},\]
where $J_0$ is the Legendre transform of $c(a)=\ln\bigl(\sinh(a/2)/(a/2)\bigr)$; $J_0(d)\ge6d^2$. Equality holds for $\sigma=g_a\circ\tau^*$ and for $\sigma=\check g_a\circ\tau^*$, $g_a(x)=a^{-1}\ln(1+(e^a-1)x)$, $\check g_a(x)=1-g_a(1-x)$, with $d=c'(a)$; hence $\inf\{I(\sigma):\|\sigma-\tau^*\|_{L^1(\mu)}\ge\kappa\}=J_0(\kappa)$ for $\kappa\in[0,\frac12)$, and the constant $6$ is optimal.
\end{theorem}
\begin{proof}
We insert into the first-order condition~\eqref{eq:FO} the composition of the maximizer and the competitor with an explicit two-variable function $\tilde H$ satisfying~\eqref{eq:Hid}; equality is attained by the monotone relabelings $g_a\circ\tau^*$ and $\check g_a\circ\tau^*$.

\emph{The test function.} For $a>0$ and $s,t>0$ put $H(s,t)=s\bigl[1+\ln(t/s)+\frac a2|t-s|+c(at)\bigr]$. On each branch, with $\delta=\operatorname{sgn}(t-s)$,
\[
H_s=\ln\frac ts+\frac{\delta a}2(t-2s)+c(at),\qquad H_t=\frac{sa}2\Bigl(\coth\frac{at}2+\delta\Bigr)=\begin{cases}sa/(1-e^{-at})&(t>s),\\ sa/(e^{at}-1)&(t<s),\end{cases}
\]
since $ac'(at)=\frac a2\coth(at/2)-1/t$. With $c(at)=at/2+\ln(1-e^{-at})-\ln(at)$ one gets $\ln H_t=\ln(s/t)+\delta at/2-c(at)$, hence
\begin{equation}\label{eq:Hid}
H_s+\ln H_t=a|t-s|\qquad(s\ne t).
\end{equation}
The function $H$ is continuous, of class $C^1$ on each closed half-plane $\{t\ge s\}$, $\{t\le s\}$ (with the formulas extended), $H_t>0$, and the derivative along the diagonal, $\frac d{dr}H(s+r,s+r)=(H_s+H_t)(s,s)$, is the same for both branches: the difference of the two values at $t=s$ is $-as+sa[(1-e^{-as})^{-1}-(e^{as}-1)^{-1}]=0$. For $\varepsilon\in(0,1)$ let $H_\varepsilon(s,t)=H(s+\varepsilon,t+\varepsilon)$ on $[0,1]^2$. There its partial derivatives are bounded on each branch, $\partial_tH_\varepsilon\ge m_\varepsilon>0$, and $H_\varepsilon$ is Lipschitz; let $C_\varepsilon\ge0$ with $\partial_sH_\varepsilon+C_\varepsilon\ge0$ on both branches and $\tilde H=H_\varepsilon+C_\varepsilon s$. Then $\tilde H$ is non-decreasing in each variable on $[0,1]^2$, $\tilde H_s+\ln\tilde H_t=C_\varepsilon+a|t-s|$ off the diagonal, and $\tilde H(1,1)-\tilde H(0,0)=H_\varepsilon(1,1)-H_\varepsilon(0,0)+C_\varepsilon$, with $H_\varepsilon(1,1)=(1+\varepsilon)[1+c(a(1+\varepsilon))]\to1+c(a)$ and $H_\varepsilon(0,0)=\varepsilon[1+c(a\varepsilon)]\to0$ as $\varepsilon\to0$.

Let $\sigma\in\cM$ with $I(\sigma)<\infty$, and write $T=\tau^*$, $U=\sigma$.

\emph{Step 1: a pointwise bound.} In (Square), on $\{\rho>0\}$, $T_u,T_v,U_u,U_v\in(0,\infty)$ almost everywhere, since $\mathcal J_\rho[T]$ and $\mathcal J_\rho[U]$ are finite. With $r_u=U_u/T_u$, $r_v=U_v/T_v$ and $b=\frac12(r_u+r_v)$ (the $b$ of~\eqref{eq:FO} for $\sigma=U$), $r_ur_v\le b^2$, so $I(U)=\frac12\int\rho\ln(T_uT_v/(U_uU_v))\ge-\int\rho\ln b$. In the Lorentzian settings, almost everywhere $q(\nabla T)>0$ and $q(\nabla U)>0$, and the reversed Cauchy--Schwarz inequality (proof of Lemma~\ref{lem:revCS}) gives $b=\nabla U(\mathbf a)=\langle\nabla T,\nabla U\rangle/q(\nabla T)\ge\sqrt{q(\nabla U)/q(\nabla T)}$, so, with $f=\frac12\ln q$, $f(\nabla U)-f(\nabla T)\le\ln b$ and again $I(U)\ge-\int\rho\ln b$. Moreover $\ln b\in L^1(\mu)$: $(\ln b)^+\le b$ is integrable by~\eqref{eq:FO}, and if $A$ is the difference of the integrands ($U$ minus $T$), then $A\le\ln b$ gives $(\ln b)^-\le A^-$, integrable since $I(U)<\infty$.

\emph{Step 2: the composed profile.} Put $\zeta=(\tilde H(T,U)-\tilde H(0,0))/(\tilde H(1,1)-\tilde H(0,0))$. Since $\tilde H$ is non-decreasing in each variable and $T,U\in\cM$, $\zeta\in\cM$. Almost everywhere,
\begin{equation}\label{eq:chainH}
\nabla\zeta\,\bigl(\tilde H(1,1)-\tilde H(0,0)\bigr)=\tilde H_s(T,U)\nabla T+\tilde H_t(T,U)\nabla U,
\end{equation}
where on $\{U=T\}$ the common diagonal value $\tilde H_s+\tilde H_t$ replaces the two coefficients. Indeed $T$ and $U$ are of bounded variation (Lemma~\ref{lem:F3} in (Square), Lemma~\ref{lem:prof} in (Slab), the proofs of Theorems~\ref{thm:N} and~\ref{thm:diamondD} in (Convex) and for the diamond), hence approximately differentiable almost everywhere with approximate gradient equal to the density of the absolutely continuous part~\cite[Thm.~3.83]{AFP00}. At a point $z$ where both are and $U(z)\ne T(z)$, $\tilde H$ is $C^1$ near $(T(z),U(z))$ and the chain rule for approximate gradients gives~\eqref{eq:chainH}. On $\{U=T\}$, Lemma~\ref{lem:posgrad} applied to $U-T$ gives $\nabla U=\nabla T$ almost everywhere; at such a point, with $r=T(z)=U(z)$ and $D_r=(\tilde H_s+\tilde H_t)(r,r)$,
\begin{align*}
\tilde H(T(z'),U(z'))-\tilde H(r,r)&=\bigl[\tilde H(T(z'),U(z'))-\tilde H(T(z'),T(z'))\bigr]\\
&\quad+\bigl[\tilde H(T(z'),T(z'))-\tilde H(r,r)\bigr].
\end{align*}
The first bracket is $O(|(U-T)(z')|)$, hence $o(|z'-z|)$ in the approximate sense, since $U-T$ vanishes at $z$ with zero approximate gradient; the second is $D_r(T(z')-r)+o(|T(z')-r|)$, because $r\mapsto\tilde H(r,r)$ is $C^1$ with derivative $D_r$, and $T(z')-r=O(|z'-z|)$ in the approximate sense. So $\zeta$ has approximate gradient $D_r\nabla T(z)/(\tilde H(1,1)-\tilde H(0,0))$, which is~\eqref{eq:chainH} on $\{U=T\}$.

\emph{Step 3: the first-order condition for $\zeta$.} In (Square), $\frac12(\zeta_u/T_u+\zeta_v/T_v)=[\tilde H_s+\tilde H_tb]/(\tilde H(1,1)-\tilde H(0,0))$ by~\eqref{eq:chainH}; in the Lorentzian settings, $\nabla\zeta(\mathbf a)$ is the same expression, since $\nabla T(\mathbf a)=1$. So~\eqref{eq:FO} for $\zeta$ gives
\begin{equation}\label{eq:FOzeta}
\int\rho\bigl[\tilde H_s(T,U)+b\,\tilde H_t(T,U)\bigr]\le\tilde H(1,1)-\tilde H(0,0),
\end{equation}
where on $\{U=T\}$, $b=1$ almost everywhere and the integrand is the diagonal value $\tilde H_s+\tilde H_t$.

\emph{Step 4: conclusion.} For $b,y>0$, $by-\ln b\ge1+\ln y$. Off $\{U=T\}$, with $y=\tilde H_t(T,U)$ and the identity for $\tilde H$,
\[
-\ln b\ge1+\ln\tilde H_t-b\tilde H_t=1+C_\varepsilon+a|U-T|-(\tilde H_s+b\tilde H_t).
\]
On $\{U=T\}$, $b=1$ and, for either extended branch, $\tilde H_s=C_\varepsilon-\ln\tilde H_t$ at $t=s$, so $\tilde H_s+\tilde H_t=C_\varepsilon+\tilde H_t-\ln\tilde H_t\ge1+C_\varepsilon$, which is the same inequality. Integrating against $\rho$ and using~\eqref{eq:FOzeta} and $\int\rho=1$,
\[
-\int\rho\ln b\ge1+C_\varepsilon+ad-(\tilde H(1,1)-\tilde H(0,0))=1+ad-(H_\varepsilon(1,1)-H_\varepsilon(0,0)).
\]
With Step~1 and $\varepsilon\to0$, $I(U)\ge ad-c(a)$, and the supremum over $a>0$ gives $I(U)\ge J_0(d)$.

\emph{Equality.} Let $g\in C^1([0,1])$ be increasing with $g'>0$, $g(0)=0$, $g(1)=1$. Then $g\circ\tau^*\in\cM$ and, by Vol'pert's chain rule~\cite[Thm.~3.96]{AFP00}, the absolutely continuous part of $D(g\circ\tau^*)$ is $g'(\tau^*)\nabla\tau^*$. In (Square) $\mathcal J_\rho[g\circ\tau^*]=\mathcal J_\rho[\tau^*]+2\int\rho\ln g'(\tau^*)$, and in the Lorentzian settings $\cS_\rho[g\circ\tau^*]=\cS_\rho[\tau^*]+\int\rho\ln g'(\tau^*)$, by homogeneity of $f$. In both cases $I(g\circ\tau^*)=-\int\ln g'(\tau^*)\,d\mu=-\int_0^1\ln g'$, because $\tau^*_\#\mu$ is Lebesgue measure: by Lemma~\ref{lem:VF} in (Slab) and, through its proof, which applies in every class $\cM_\cR$, in (Convex); by Theorem~\ref{thm:diamondD}(i) for the diamond; and in (Square) by the first marginal of the push-forward in Theorem~\ref{thm:strongdual}. Likewise $\|g\circ\tau^*-\tau^*\|_{L^1(\mu)}=\int_0^1|g(x)-x|\,dx$. For $g=g_a$, Lemma~\ref{lem:L1d}(e) gives $-\int_0^1\ln g_a'=ac'(a)-c(a)=J_0(c'(a))$, and $\int_0^1|g_a-x|\,dx=c'(a)$; the same holds for $\check g_a$ by the symmetry $x\mapsto1-x$. Since $c'$ maps $(0,\infty)$ onto $(0,\frac12)$, the infimum is $J_0(\kappa)$ for every $\kappa\in[0,\frac12)$, and $J_0(d)=6d^2+O(d^4)$ shows that the constant $6$ is optimal.
\end{proof}

The proof uses neither the form of $\tau^*$, nor its regularity, nor its uniqueness: only~\eqref{eq:FO}, the chain rule in $BV$ and the logarithmic structure of the integrand. In the one-dimensional case the inequality $-\int_0^1\ln g'\ge J_0(\int_0^1|g-x|)$ is known in equivalent forms: it follows from Bobkov, Houdr\'e and Tetali~\cite[Prop.~4.1, p.~267]{BHT06} combined with Gozlan and L\'eonard~\cite[Thm.~7.8(a,b)]{GL07}, which together give $H(\nu\,|\,\mathrm{Leb})\ge J_0(W_1(\nu,\mathrm{Leb}))$ for probability measures $\nu$ on $[0,1]$, with $g$ the quantile function of $\nu$ (see Lemma~\ref{lem:L1d}); what is new here, to our knowledge, is that the same profile holds in every setting, with no regularity and with densities that may vanish.

\begin{corollary}[Exact exponent]\label{cor:stab-exponent}
In every setting where the label large deviation principle holds in $(\cM,L^1)$ with rate $I$, almost surely, for every $\kappa\in(0,\frac12)$,
$\lim_N\frac1N\ln\P[\|\tau_\lambda-\tau^*\|_{L^1(\mu)}\ge\kappa\mid X_N]=-J_0(\kappa)$, and the upper limit is $-\infty$ for $\kappa\ge\frac12$.
\end{corollary}
\begin{proof}
The map $\sigma\mapsto\|\sigma-\tau^*\|_{L^1(\mu)}$ is continuous on $(\cM,L^1)$: profiles take values in $[0,1]$, so $\int|\sigma_n-\sigma|\,d\mu\le M\|\sigma_n-\sigma\|_1+\mu\{w>M\}$ for every $M$, with $w$ the coordinate density of $\mu$ (Section~\ref{sec:dev}), even when $w$ is unbounded. Upper bound: the closed set $F_\kappa=\{\|\sigma-\tau^*\|_{L^1(\mu)}\ge\kappa\}$ has $\inf_{F_\kappa}I\ge J_0(\kappa)$ by Theorem~\ref{thm:stab} and the monotonicity of $J_0$, and the infimum is $+\infty$ if $\kappa\ge\frac12$. Lower bound: the open set $\{\|\sigma-\tau^*\|_{L^1(\mu)}>\kappa\}$ contains $g_b\circ\tau^*$ for $c'(b)\in(\kappa,\frac12)$, of rate $J_0(c'(b))$, which tends to $J_0(\kappa)$ as $c'(b)\downarrow\kappa$ by continuity of $J_0$ on $[0,\frac12)$. The almost sure statement for every $\kappa$ follows from an event common to the rational $\kappa$, by monotonicity and continuity of $J_0$.
\end{proof}

The corollary concerns the norm of $L^1(\mu)$. For the Lebesgue norm, used in Theorems~\ref{thm:conc2}, \ref{thm:AD} and~\ref{thm:N}(b), the principle gives the bounds $-\inf\{I:\|\sigma-\tau^*\|_{L^1}>\kappa\}$ and $-\inf\{I:\|\sigma-\tau^*\|_{L^1}\ge\kappa\}$, and this constrained cost differs from $J_0(\kappa)$ in general: on a region $R$ on which $\mu$ is the normalized Lebesgue measure of the coordinates, $d\mu=dz/|R|$ with $|R|=\int_Rdz$ (for instance a region in (Convex) with constant density), it is $J_0(\kappa/|R|)$, and even at volume $1$, on the flat slab of height $1$ with $\tau^*(t)=2(t-\frac12)^3+\frac12(t-\frac12)+\frac12$ and $\rho=\partial_t\tau^*$ (a maximizer by the calibration of Proposition~\ref{prop:Cal}, since $\rho\,\mathbf a(\nabla\tau^*)=\partial_t$ is divergence free), $g_a\circ\tau^*$ costs $a^2/24+O(a^4)$ for a Lebesgue distance $41a/420+O(a^3)$ (the coefficient of $a^2$ in $g_a(x)-x$ is $x(x-1)(2x-1)/6$, antisymmetric about $x=\frac12$, so its integral against the law of $\tau^*(t)$, symmetric about $\frac12$ since $\tau^*(1-t)=1-\tau^*(t)$, vanishes; the coefficient of $a^3$ is $-1787/720720$), so $J_0$ of this distance exceeds the cost by $\frac{19}{1225}a^2+O(a^4)$. If the coordinate density $w$ of $\mu$ satisfies $w\ge w_{\min}>0$, then $\|\cdot\|_{L^1(\mu)}\ge w_{\min}\|\cdot\|_{L^1}$, and the exponent $\theta$ of Theorems~\ref{thm:conc2} and~\ref{thm:AD} may be taken to be any number in $(0,J_0(w_{\min}\kappa))$ (any finite number if this is $+\infty$); no optimality is claimed.

Recall that $\mathcal U=\{U\in\cM:U_\#\mu=\mathrm{Leb}_{[0,1]}\}$ is the set of profiles with uniform ranks (Section~\ref{sec:dev}), and the rank cost $R$ of~\eqref{eq:Rkappa}; for $\rho=1$ in the square, $\mu$ is Lebesgue measure.

\begin{lemma}[Rank cost]\label{lem:rankcost}
Recall $R(\kappa)=\inf\{I(U):U\in\mathcal U,\ \|U-\tau^*\|_{L^1(\mu)}\ge\kappa\}$. In each setting $R\ge J_0$, $R$ is non-decreasing and the infimum is attained when finite. In the settings and under the hypotheses of Theorem~\ref{thm:LDP-ranks}, $R$ is moreover the exact exponent of rank deviations at every continuity point of $R$.
\end{lemma}
\begin{proof}
The lower bound is Theorem~\ref{thm:stab}. The class $\cM$ is compact in $L^1$ (Lemma~\ref{lem:F3} in (Square), Lemma~\ref{lem:prof}(a) in (Slab), the proofs of Theorems~\ref{thm:N} and~\ref{thm:diamondD} in (Convex) and for the diamond). The class $\mathcal U$ is closed: if $U_n\to U$ in $L^1$, then also in $L^1(\mu)$ (truncation of $w$ as in the proof of Corollary~\ref{cor:stab-exponent}), and $\int\phi(U_n)\,d\mu\to\int\phi(U)\,d\mu$ for bounded continuous $\phi$. The set $\{\|U-\tau^*\|_{L^1(\mu)}\ge\kappa\}$ is closed and $I$ is lower semicontinuous (Lemma~\ref{lem:usc} in (Square), also for unbounded $\rho$; Lemma~\ref{lem:prof}(d); the proofs of Theorems~\ref{thm:N} and~\ref{thm:diamondD}), so the infimum is attained when $R(\kappa)<\infty$, and $R$ is non-decreasing by definition. With Theorem~\ref{thm:LDP-ranks}, $-R(\kappa+)\le\liminf\frac1N\ln\P[\|\tau_L-\tau^*\|_{L^1(\mu)}>\kappa\mid X_N]\le\limsup\frac1N\ln\P[\|\tau_L-\tau^*\|_{L^1(\mu)}\ge\kappa\mid X_N]\le-R(\kappa)$, where $R(\kappa+)=\lim_{\delta\downarrow0}R(\kappa+\delta)$; so $R$ is the exact exponent at its continuity points, which are all but countably many.
\end{proof}

\begin{theorem}[Ranks cost strictly more]\label{thm:ranks-more}
In each of the settings (Square) (every $\rho\in\mathcal D$), (Slab), (Convex), the diamond: if $U\in\mathcal U$ and $d=\|U-\tau^*\|_{L^1(\mu)}\in(0,\frac12)$, then $I(U)>J_0(d)$. Hence $R(\kappa)>J_0(\kappa)$ for every $\kappa\in(0,\frac12)$.
\end{theorem}
\begin{proof}
Suppose $I(U)=J_0(d)=ad-c(a)$ with $c'(a)=d$, and let $T=\tau^*$ and $b$ be as in the proof of Theorem~\ref{thm:stab}. For $F:[0,1]^2\to\R$ Lipschitz, non-decreasing in each variable, of class $C^1$ off the diagonal with the same tangential matching as $\tilde H$, put $\mathfrak D(F)=F(1,1)-F(0,0)-\int(F_s(T,U)+bF_t(T,U))\,d\mu$. Since the normalization of $F(T,U)$ lies in $\cM$, \eqref{eq:FO} and~\eqref{eq:chainH} give $\mathfrak D(F)\ge0$; $\mathfrak D$ is linear and $\mathfrak D(F+Cs)=\mathfrak D(F)$. With $\Psi(v)=v-1-\ln v\ge0$, keeping the terms dropped in Steps~1--4 of that proof gives
\begin{align*}
0&\le\mathfrak D(\tilde H_\varepsilon)+\int\Psi\bigl(b\,\partial_t\tilde H_\varepsilon(T,U)\bigr)\,d\mu\\
&\le I(U)+H_\varepsilon(1,1)-H_\varepsilon(0,0)-1-ad\longrightarrow I(U)-J_0(d)=0
\end{align*}
as $\varepsilon\to0$, where $\tilde H_\varepsilon$ is the function $\tilde H$ built from $H_\varepsilon$. The same holds for the reflected function $K_\varepsilon(s,t)=-H(1-s+\varepsilon,1-t+\varepsilon)$, which satisfies the same identity~\eqref{eq:Hid} and has the same difference at the corners. Since $T$ and $U$ are uniform, their values lie in $(0,1)$ almost surely; by Fatou's lemma and the strict positivity of $\Psi$ off $1$, $bH_t(T,U)=1$ and $bK_t(T,U)=1$ $\mu$-almost everywhere. On the diagonal $b=1$ almost everywhere, while the two values of $H_t(s,s)$, $sa/(1-e^{-as})$ and $sa/(e^{as}-1)$, lie strictly on either side of $1$ for $s>0$; so $\{U=T\}$ is $\mu$-null. On $\{U>T\}$, $H_t=K_t$ reads $T/(1-e^{-aU})=(1-T)/(e^{a(1-U)}-1)$, that is $e^{aU}=1+(e^a-1)T$: $U=g_a(T)$ and $b=g_a'(T)$. By reflection $U=\check g_a(T)$ and $b=\check g_a'(T)$ on $\{U<T\}$.

It remains to see that the proportion of the two branches does not depend on $T$. For $\chi\in C^1_c((0,1)^2)$, $\tilde H_\varepsilon\pm\lambda\chi$, plus a term linear in $s$, is admissible for small $\lambda>0$ independent of $\varepsilon$, since $\partial_tH_\varepsilon$ is bounded below on the support of $\chi$; linearity of $\mathfrak D$ and $\mathfrak D(\tilde H_\varepsilon)\to0$ give $\int(\chi_s(T,U)+b\chi_t(T,U))\,d\mu=0$. Let $p(s)$ be the conditional probability of the branch $g_a$ given $T=s$. For $\xi\in C^1_c(0,1)$, take $\chi=\xi(s)$ near the relevant part of the graph of $g_a$ and $\chi=0$ near that of $\check g_a$ (the two graphs are disjoint in the open square); on the branch, $\chi_s+b\chi_t=\frac d{ds}\chi(s,g_a(s))=\xi'(s)$, so $\int_0^1p(s)\xi'(s)\,ds=0$ and $p$ is constant almost everywhere. The law of $U$ is then $p\nu_a+(1-p)\check\nu_a$, with density $\frac a{e^a-1}[pe^{ay}+(1-p)e^{a(1-y)}]$, which is strictly convex, hence not uniform: a contradiction with $U\in\mathcal U$. Finally let $\kappa\in(0,\frac12)$. If $R(\kappa)=\infty$ there is nothing to prove. Otherwise $R(\kappa)=I(U)$ for some $U\in\mathcal U$ with $d=\|U-\tau^*\|_{L^1(\mu)}\ge\kappa$ (Lemma~\ref{lem:rankcost}); $d<\frac12$, since $d\ge\frac12$ would give $I(U)\ge J_0(d)=\infty$ by Theorem~\ref{thm:stab}; so the first part and the monotonicity of $J_0$ give $R(\kappa)=I(U)>J_0(d)\ge J_0(\kappa)$.
\end{proof}

The same argument gives a necessary condition for equality in Theorem~\ref{thm:stab} without the rank constraint: $I(U)=J_0(d)$ with $d\in(0,\frac12)$ forces $U=g_a(T)$ or $U=\check g_a(T)$ $\mu$-almost everywhere on each branch, with a constant proportion of branches ($0<U<1$ $\mu$-almost everywhere follows from $I(U)<\infty$ by Lemma~\ref{lem:posgrad}). That a marginal constraint can strictly change an entropic minimization is known: Borga, Das, Mukherjee and Winkler show it for large deviations of permutons~\cite[Remark~1.8 and Proposition~1.9; arXiv version, pp.~4--5]{BDMW22}; they give no separation at every distance, which is what Theorem~\ref{thm:ranks-more} adds.

\begin{proposition}[Height-sensitive bound]\label{prop:height}
In each of the settings (Square) with any $\rho\in\mathcal D$, (Slab), (Convex), the diamond, for every $U\in\cM$ with $I(U)<\infty$ and $h\in(0,1)$, with $x=\mu(\tau^*\le h<U)$, $y=\mu(U\le h<\tau^*)$ and $D_b(p\|h)=p\ln\frac ph+(1-p)\ln\frac{1-p}{1-h}$ the binary relative entropy,
$I(U)\ge D_b(h-x\|h)+D_b(h+y\|h)\ge(x+y)^2$. If $U\in\mathcal U$ then $x=y$ and $\mu(\{U\le h\}\triangle\{\tau^*\le h\})^2\le4h(1-h)I(U)$. For labels (that is, for $U\in\cM$ without the rank constraint) and fixed $h$, the first bound is attained by one-sided displacements ($y=0$, or $x=0$), and it is not attained when $x>0$ and $y>0$.
\end{proposition}
\begin{proof}
(i) \emph{Lattice.} The functions $U\vee\tau^*$ and $U\wedge\tau^*$ lie in $\cM$, and by Lemma~\ref{lem:posgrad} the integrands of $U\vee\tau^*$ and $U\wedge\tau^*$ add up almost everywhere to those of $U$ and $\tau^*$; the positive parts are integrable, so $I(U\vee\tau^*)+I(U\wedge\tau^*)=I(U)+I(\tau^*)=I(U)$, as in the proof of Theorem~\ref{thm:UD}. (ii) \emph{Relabeling.} For $V\in\cM$ and $g\in C^1([0,1])$ increasing with $g'>0$, $g(0)=0$, $g(1)=1$, the computation in the proof of Theorem~\ref{thm:stab} gives $0\le I(g\circ V)=I(V)-\int\ln g'(V)\,d\mu$. With $g'=e^F/\int_0^1e^F$, $F$ continuous, $I(V)\ge\int F\,d\nu-\ln\int_0^1e^F$, $\nu=V_\#\mu$, and the supremum over $F$ is $\mathrm{KL}(\nu\|\mathrm{Leb}_{[0,1]})$ (Donsker--Varadhan); by the data processing inequality for $y\mapsto\one_{y\le h}$, $I(V)\ge D_b(\nu[0,h]\|h)$. (iii) Since $\tau^*_\#\mu$ is Lebesgue measure, $\mu(U\vee\tau^*\le h)=\mu(U\le h,\tau^*\le h)=h-x$ and $\mu(U\wedge\tau^*\le h)=h+y$, which with (i) and (ii) gives the first inequality. (iv) The identity $\partial_p^2D_b(p\|h)=1/(p(1-p))\ge4$ gives $D_b(h\pm z\|h)\ge2z^2$, hence $\ge(x+y)^2$. For $U\in\mathcal U$, $\mu(U\le h)=(h-x)+y=h$ gives $x=y$, and $\mathcal F(x)=D_b(h-x\|h)+D_b(h+x\|h)$ has $\mathcal F(0)=\mathcal F'(0)=0$ and $\mathcal F''(x)=w(h-x)+w(h+x)\ge2w(h)=2/(h(1-h))$ by convexity of $w(p)=1/(p(1-p))$, so $\mathcal F(x)\ge x^2/(h(1-h))$; finally $\mu(\{U\le h\}\triangle\{\tau^*\le h\})=x+y=2x$.

\emph{One-sided optimality.} For $0<x<h$ let $g$ map $[0,h-x]$ affinely onto $[0,h]$ and $[h-x,1]$ onto $[h,1]$; the formula $I(g\circ\tau^*)=-\int_0^1\ln g'$ of the proof of Theorem~\ref{thm:stab} holds for this Lipschitz $g$ by the chain rule for Lipschitz functions of scalar $BV$ functions~\cite[Thm.~3.99]{AFP00}, since the break point carries no mass of $\tau^*_\#\mu$. Then $U=g\circ\tau^*\ge\tau^*$ has $y=0$, $\mu(\tau^*\le h<U)=x$, and $I(U)=-\int_0^1\ln g'=D_b(h-x\|h)$. Symmetrically, for $0<y<1-h$, the map $g$ sending $[0,h+y]$ affinely onto $[0,h]$ and $[h+y,1]$ onto $[h,1]$ gives $U=g\circ\tau^*\le\tau^*$ with $x=0$, $\mu(U\le h<\tau^*)=y$ and $I(U)=D_b(h+y\|h)$. At the ends $x=h$ and $y=1-h$, the relabelings $g(s)=h+(1-h)s$ and $g(s)=hs$ attain $D_b(0\|h)$ and $D_b(1\|h)$ (with $0\ln0=0$; the same computation applies, although $g(0)\ne0$ or $g(1)\ne1$). \emph{No equality for two-sided displacements.} Let $V_+=U\vee\tau^*$, $V_-=U\wedge\tau^*$ and $G_\pm$ their distribution functions under $\mu$. Equality in both entropic bounds forces the laws of $V_\pm$ to have constant densities on $[0,h]$ and on $(h,1]$ (by the chain rule for relative entropy, the entropy lost in passing to the two bins is the sum, over the bins of positive mass, of the mass of the bin times the relative entropy of the conditional law with respect to the uniform law on the bin); the chain rule then gives $I(G_\pm\circ V_\pm)=0$ (a zero slope of $G_\pm$ corresponds to an interval without mass, and the break point has no mass), so $G_\pm\circ V_\pm=\tau^*$ $\mu$-almost everywhere by Theorem~\ref{thm:stab}. Through the quantiles, the mass $h-x<h$ gives $V_+>\tau^*$ and the mass $h+y>h$ gives $V_-<\tau^*$, $\mu$-almost everywhere; but at every point one of $V_\pm$ equals $\tau^*$, a contradiction.
\end{proof}

For small $h$ and a fixed relative displacement $x/h$, the cost is of order $h$ (about $x^2/h$): the bound is sensitive to the height of the level. It does not by itself allow levels $h=h_N\to0$ in a large deviation principle.

\section{The tip of the square}\label{sec:tip}

Near the corner $(0,0)$ the first elements of a random linear extension are born. Brightwell and \L{}uczak~\cite[\S11, Problem~4]{BL12} ask whether the conditional probability that the point minimizing $u+v$ is born first tends to zero almost surely; their survey~\cite[\S4]{BL16} considers the point closest to the origin in Euclidean distance. Corollary~\ref{cor:qs} treats both choices (\S\ref{sec:firstborn}); these questions concern the random order at the scale of single points. This section describes the deterministic limit at the macroscopic scale: the exact maximizer $\tau^*$ near this corner. A linearization of Kenyon and Prause turns the Euler--Lagrange equation into a constant coefficient equation in hodograph variables, under which a weight evolves by a normal-inverse-Gaussian semigroup (Theorem~\ref{thm:NIG}). For $\tau^*$ the gradient map is the squaring map (Proposition~\ref{prop:props}(d)), and the whole tip becomes explicit (Theorem~\ref{thm:tip}).

\subsection{Hodograph variables}

Let $\tau$ be a $C^2$ solution of~\eqref{eq:EL} with $p=\tau_u>0$, $q=\tau_v>0$ (in this section $p,q$ denote these slopes, not a covector and the quadratic form of \S\ref{sec:functional}), so that $\tau_{uu}/p^2+\tau_{vv}/q^2=0$. Its Hessian is $\tau_{uu}\tau_{vv}-\tau_{uv}^2=-(p/q)^2\tau_{vv}^2-\tau_{uv}^2\le0$, with equality only where $D^2\tau=0$, so the gradient map is a local diffeomorphism wherever $D^2\tau\ne0$. Put
\[
\sigma=-\ln(pq),\qquad\zeta=\tfrac12\ln(p/q),\qquad\psi=up+vq-\tau,\qquad W=\frac\psi{pq}.
\]
For the metric $\eta=2\,du\,dv$ of \S\ref{sec:settings}, $|d\tau|_\eta^2=2pq$: the levels of $\sigma$ are the curves where the Lorentzian norm of the gradient is constant, and $\zeta$ is the rapidity of the covector $d\tau$ (its $\eta$-dual vector, the gradient vector, has position rapidity $-\zeta$ in the convention $\zeta=\frac12\ln(u/v)$ of \S\ref{sec:firstborn}; the laws below are even, so the sign convention has no effect). For $\tau^*$, $pq\to0$, hence $\sigma\to+\infty$, at the past tip; the two slopes need not tend to $0$ separately ($p\to\infty$ near the edge $u=0$), and for a general solution even $\sigma\to\infty$ is a hypothesis on the tip sheet.

\begin{lemma}\label{lem:hodo}
Where the gradient map is a local diffeomorphism:
\begin{enumerate}
\item[(a)] \eqref{eq:EL} is equivalent to $p^2\psi_{pp}+q^2\psi_{qq}=0$, that is, to
\begin{equation}\label{eq:L}
W_{\sigma\sigma}-W_\sigma+\tfrac14W_{\zeta\zeta}=0 ;
\end{equation}
\item[(b)] with $p=e^{-\sigma/2+\zeta}$ and $q=e^{-\sigma/2-\zeta}$,
\[
u=q\bigl(W-W_\sigma+\tfrac12W_\zeta\bigr),\qquad v=p\bigl(W-W_\sigma-\tfrac12W_\zeta\bigr),\qquad\tau=pq\,(W-2W_\sigma);
\]
\item[(c)] the flux of $F=(1/\tau_u,1/\tau_v)$ across a level arc $\{\sigma=c\}$, traversed in increasing $\zeta$ and with the normal pointing away from the tip (the map $(u,v)\mapsto(\sigma,\zeta)$ reverses orientation, so the right normal points to decreasing $\sigma$), is $\int(2W-2W_\sigma-W_{\zeta\zeta})\,d\zeta$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Legendre duality, $\tau_{uu}=\psi_{qq}/J$ and $\tau_{vv}=\psi_{pp}/J$ with $J=\det D^2\psi$. With $x=\ln p$, $y=\ln q$, $p^2\partial_p^2=\partial_x^2-\partial_x$; writing $\psi=e^{x+y}W$ gives $W_{xx}+W_x+W_{yy}+W_y=0$, which is~\eqref{eq:L} in the variables $(\sigma,\zeta)=(-x-y,\frac12(x-y))$. (b) Differentiate $\psi=pqW$: $u=\psi_p$, $v=\psi_q$, $\tau=up+vq-\psi$. (c) Compute $(1/p)\,dv-(1/q)\,du$ along the arc, using (b) and $dp/d\zeta=p$, $dq/d\zeta=-q$.
\end{proof}

Part (a) is a rewriting of the linearization of Kenyon and Prause~\cite[\S5]{KP22}, who treat the surface tension $-\ln(st)$ (``enharmonic functions'', see also Abrams and Kenyon~\cite{AK17}). The identities were checked symbolically, in the coordinates chosen here.

\subsection{The semigroup}

For $\delta>0$ let
\[
N_\delta(x)=\frac\delta\pi\,e^\delta\,\frac{K_1\bigl(\sqrt{\delta^2+x^2}\bigr)}{\sqrt{\delta^2+x^2}},
\]
with $K_1$ the modified Bessel function: the density of the normal-inverse-Gaussian law with parameters $(1,0,0,\delta)$ in the notation of~\cite{BN97}, with characteristic function $\exp(\delta(1-\sqrt{1+k^2}))$, variance $\delta$ and fourth cumulant $3\delta$.

\begin{theorem}[Normal-inverse-Gaussian semigroup]\label{thm:NIG}
Let $\tau$ be a $C^2$ solution of~\eqref{eq:EL} with $\tau_u,\tau_v>0$ on an open set $\Omega$, and assume that $(u,v)\mapsto(\sigma,\zeta)$ is a diffeomorphism of $\Omega$ onto $\mathcal H=\{\sigma>\sigma_1,\ \zeta\in\R\}$ and that $\int|W(\sigma,\zeta)|\,d\zeta\le Ce^{\gamma\sigma}$ for all $\sigma>\sigma_1$, for some $\gamma<1$. Then for all $\sigma>\sigma'>\sigma_1$,
\[
W(\sigma,\cdot)=N_{(\sigma-\sigma')/2}*W(\sigma',\cdot).
\]
\end{theorem}

\begin{proof}
\emph{Interior estimates.} With $W=e^{\sigma/2}\varphi$ and $\zeta=\xi/2$, \eqref{eq:L} becomes $\Delta\varphi=\frac14\varphi$, an elliptic equation with constant coefficients, so $|D^\alpha W(z)|\le C_\varepsilon\int_{B(z,\varepsilon/2)}|W|$ for $|\alpha|\le3$, with $C_\varepsilon$ independent of $z$. By Tonelli, $\int|D^\alpha W(\sigma,\zeta)|\,d\zeta\le C'_\varepsilon e^{\gamma\sigma}$ for $\sigma\ge\sigma_1+\varepsilon$.
\emph{Fourier transform in $\zeta$.} By differentiation under the integral sign, with the domination locally uniform in $\sigma$ given by the interior estimates, $\widehat W(\sigma,k)$ is $C^2$ in $\sigma$, with derivatives the transforms of $W_\sigma$, $W_{\sigma\sigma}$. Since $W,W_\zeta,W_{\zeta\zeta}\in L^1(d\zeta)$, $W$ and $W_\zeta$ tend to $0$ at $\pm\infty$, the boundary terms vanish, and $\widehat W''-\widehat W'-\frac{k^2}4\widehat W=0$.
\emph{Choice of the root.} The roots $\lambda_\pm=\frac12(1\pm\sqrt{1+k^2})$ are distinct, and $\lambda_+\ge1>\gamma$. Since $|\widehat W(\sigma,k)|\le Ce^{\gamma\sigma}$, the mode $e^{\lambda_+\sigma}$ is absent for each $k$, so $\widehat W(\sigma,k)=\widehat W(\sigma',k)\exp(\delta(1-\sqrt{1+k^2}))$ with $\delta=(\sigma-\sigma')/2$. The injectivity of the Fourier transform on $L^1$ concludes (at $k=0$ the factor is $1$).
\end{proof}

\begin{corollary}\label{cor:A}
Under the hypotheses of Theorem~\ref{thm:NIG}, the mass $M=\int W\,d\zeta$ does not depend on $\sigma$. If $W(\sigma',\cdot)\ge0$ is not identically zero, then $W(\sigma,\cdot)>0$ for $\sigma>\sigma'$, and if moreover $M>0$ and $W(\sigma',\cdot)$ has a finite moment of order $n$, the cumulants of the probability density $W(\sigma,\cdot)/M$ satisfy $\kappa_j(\sigma)=\kappa_j(\sigma')+\kappa_j(\NIG_\delta)$ for every $j\le n$. Since $\NIG_\delta$ is even and centered, the mean and the odd cumulants of order at most $n$ are constant; if $n\ge2$, $\Var(\sigma)=\Var(\sigma')+\frac{\sigma-\sigma'}2$ exactly, and if $n\ge4$, $\kappa_4$ grows by $3\delta$. If $M\ne0$, $\sup_\zeta|\sqrt\sigma\,W(\sigma,\zeta)/M-\pi^{-1/2}e^{-(\zeta-\mu)^2/\sigma}|\to0$ for every fixed $\mu$ (for instance $\mu=0$). If $W\ge0$, $M>0$ and $\zeta(\sigma')$ has density $W(\sigma',\cdot)/M$, then $\zeta(\sigma')+B_{T_\delta}$ has density $W(\sigma,\cdot)/M$, with $B$ a standard Brownian motion and $T_\delta$ the hitting time of $\delta$ by a Brownian motion with drift $1$, the three independent.
\end{corollary}
\begin{proof}
The first statements follow from $\widehat W(\sigma,0)=\widehat W(\sigma',0)$, from the positivity of $N_\delta$, and from the additivity of cumulants under convolution. The local limit theorem follows from the Fourier representation and Laplace's method, since $\delta(1-\sqrt{1+k^2})=-\delta k^2/2+O(\delta k^4)$ for $|k|\le1$, $1-\sqrt{1+k^2}\le-c|k|$ for $|k|>1$, and $|\widehat W(\sigma',k)|\le\|W(\sigma',\cdot)\|_{L^1}$; a fixed shift $\mu$ changes the Gaussian by $o(1)$ uniformly. The last statement is the subordination representation of $\NIG$ laws~\cite{BN97}.
\end{proof}

\subsection{The tip of the exact maximizer}

Recall $\alpha=\Phi^{-1}(u)$, $\beta=\Phi^{-1}(v)$, $t=(\alpha+\beta)/\sqrt2$ and $\tau^*=\Phi(t)$ (Theorem~\ref{thm:shape}). The \emph{tip sheet} is the quarter $\mathcal T=(0,\frac12)^2=\{\alpha<0,\ \beta<0\}$.

\begin{theorem}[The tip]\label{thm:tip}
\begin{enumerate}
\item[(i)] On $\mathcal T$, $\sigma=\ln2+\alpha\beta$ and $\zeta=(\alpha^2-\beta^2)/4$, and $(u,v)\mapsto(\sigma,\zeta)$ is a diffeomorphism of $\mathcal T$ onto $\{\sigma>\ln2\}$. With $c=\sigma-\ln2$,
\[
W=\sqrt2\,\Phi(\alpha)\,e^{\zeta+c/2}+\sqrt2\,\Phi(\beta)\,e^{-\zeta+c/2}-2\,\Phi(t)\,e^{c},\qquad |W|\le(1+\sqrt2)\,e^{c/2}e^{-|\zeta|}.
\]
\item[(ii)] For every $\sigma>\ln2$,
\begin{gather*}
W(\sigma,\cdot)=N_{(\sigma-\ln2)/2}*W_\mathrm{tip},\\
W_\mathrm{tip}(\zeta)=\sqrt2\,e^{|\zeta|}\,\Phi\bigl(-2\sqrt{|\zeta|}\bigr)+\tfrac{\sqrt2}2\,e^{-|\zeta|}-2\,\Phi\bigl(-\sqrt{2|\zeta|}\bigr),
\end{gather*}
and $W_\mathrm{tip}$ is the density of $L+\frac12UZ^2$, where $L$, $U$, $Z$ are independent, $L$ has the Laplace density $\frac12e^{-|x|}$, $U$ is uniform on $[-1,1]$ and $Z$ is standard normal. Equivalently, $\widehat W_\mathrm{tip}(k)=\dfrac{\sqrt{1+ik}-\sqrt{1-ik}}{ik\,(1+k^2)}$.
\item[(iii)] Consequently $W>0$ on $\mathcal T$, $\int W(\sigma,\zeta)\,d\zeta=1$, the mean of $\zeta$ under $W(\sigma,\cdot)$ is $0$, and
\[
\Var(\sigma)=\frac{\sigma-\ln2}2+\frac94,\qquad\kappa_4(\sigma)=\frac32(\sigma-\ln2)+\frac{105}8 .
\]
Under the weight $W$, the rapidity of the gradient at level $\sigma$ is distributed as $L+\frac12UZ^2+B_{T_{(\sigma-\ln2)/2}}$, with the four variables independent.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) The formulas for $\sigma,\zeta$ are Proposition~\ref{prop:props}(d). With $z=\alpha+i\beta$ in the open third quadrant, $z^2=(\alpha^2-\beta^2)+2i\alpha\beta$ is a diffeomorphism onto the upper half-plane, and $(\alpha,\beta)\mapsto(u,v)$ is a diffeomorphism of $(-\infty,0)^2$ onto $\mathcal T$. Next $p=\varphi(t)/(\sqrt2\varphi(\alpha))$ and $q=\varphi(t)/(\sqrt2\varphi(\beta))$, so $pq=\frac12e^{-\alpha\beta}=e^{-\sigma}$, and $t^2-\beta^2=2\zeta+c$, $t^2-\alpha^2=-2\zeta+c$. Hence $u/q=\sqrt2\Phi(\alpha)e^{(t^2-\beta^2)/2}=\sqrt2\Phi(\alpha)e^{\zeta+c/2}$, $v/p=\sqrt2\Phi(\beta)e^{-\zeta+c/2}$, $\tau/(pq)=2\Phi(t)e^c$, and $W=u/q+v/p-\tau/(pq)$. For the bound, use $\Phi(x)\le\frac12e^{-x^2/2}$ for $x\le0$ and assume $\zeta\ge0$ by symmetry. Then $\alpha^2=4\zeta+\beta^2\ge4\zeta$, so $\Phi(\alpha)e^\zeta\le\frac12e^{-\zeta}$; $\Phi(\beta)e^{-\zeta}\le\frac12e^{-\zeta}$; and $t^2=\frac12(\alpha^2+\beta^2)+c$, so $\Phi(t)e^c\le\frac12e^{c/2-(\alpha^2+\beta^2)/4}\le\frac12e^{c/2-\zeta}$.

(ii) By (i), Theorem~\ref{thm:NIG} applies on $\mathcal T$ with $\sigma_1=\ln2$ and $\gamma=\frac12$; $\tau^*$ solves~\eqref{eq:EL} (Proposition~\ref{prop:props}(a)) and its gradient map is a local diffeomorphism on $\mathcal T$. So $\widehat W(\sigma,k)=\widehat W(\sigma',k)e^{\frac{\sigma-\sigma'}2(1-\sqrt{1+k^2})}$ for $\sigma>\sigma'>\ln2$. Let $\sigma'\downarrow\ln2$. For fixed $\zeta$, the point of the level $\{\sigma=\sigma'\}$ with abscissa $\zeta$ is $z=-\sqrt{4\zeta+2ic'}$ (principal root, $c'=\sigma'-\ln2$), which tends to the point of the boundary of the quadrant with $z^2=4\zeta$. The formula of (i) is continuous on the closed quadrant, so $W(\sigma',\zeta)\to W_\mathrm{tip}(\zeta)$, the value of the formula at $\beta=0$, $\alpha=-2\sqrt\zeta$ for $\zeta\ge0$ (symmetrically for $\zeta<0$), which is the displayed $W_\mathrm{tip}$. By the bound of (i), dominated convergence gives $\widehat W(\sigma',k)\to\widehat W_\mathrm{tip}(k)$. Hence $W(\sigma,\cdot)=N_{(\sigma-\ln2)/2}*W_\mathrm{tip}$.

To identify $W_\mathrm{tip}$, compute its two-sided Laplace transform for $|s|<1$, $G(s)=\int e^{s\zeta}W_\mathrm{tip}(\zeta)\,d\zeta=\Lambda(s)+\Lambda(-s)$ with $\Lambda(s)=\int_0^\infty e^{s\zeta}W_\mathrm{tip}(\zeta)\,d\zeta$. Integrating by parts, with $\frac d{d\zeta}\Phi(-\sqrt{2\zeta})=-\frac{e^{-\zeta}}{2\sqrt{\pi\zeta}}$ and $\frac d{d\zeta}\Phi(-2\sqrt\zeta)=-\frac{e^{-2\zeta}}{\sqrt{2\pi\zeta}}$, and using $\int_0^\infty e^{-a\zeta}\zeta^{-1/2}d\zeta=\sqrt{\pi/a}$,
\[
\Lambda(s)=\frac1{1+s}\Bigl(\frac1{\sqrt{1-s}}-\frac{\sqrt2}2\Bigr)+\frac{\sqrt2}{2(1-s)}+\frac1s-\frac1{s\sqrt{1-s}},\qquad G(s)=\frac{\sqrt{1+s}-\sqrt{1-s}}{s\,(1-s^2)} .
\]
Now $1/(1-s^2)$ is the Laplace transform of $\frac12e^{-|x|}$, and $\frac{\sqrt{1+s}-\sqrt{1-s}}s=\frac12\int_{-1}^1(1+us)^{-1/2}du=\E\,e^{sUZ^2/2}$, since $\E e^{\theta Z^2/2}=(1-\theta)^{-1/2}$ for $\theta<1$ and $U$ is symmetric. So $W_\mathrm{tip}$ and the density of $L+\frac12UZ^2$ have the same two-sided Laplace transform on $(-1,1)$; both are integrable with exponential tails, so they coincide. The characteristic function follows by analytic continuation to $s=ik$.

(iii) Corollary~\ref{cor:A} is stated for $\sigma'>\sigma_1$; here we use (ii) directly: $W(\sigma,\cdot)=N_\delta*W_\mathrm{tip}$ with $N_\delta>0$, $W_\mathrm{tip}\ge0$ and $\int W_\mathrm{tip}=1$, so $W(\sigma,\cdot)$ is a positive probability density, even since $W_\mathrm{tip}$ is, and cumulants add because $W_\mathrm{tip}$ has exponential tails, hence moments of all orders. From $\ln G(s)=\frac98s^2+\frac{105}{8}\cdot\frac{s^4}{24}+O(s^6)$, $\kappa_2(W_\mathrm{tip})=\frac94$ (that is, $\Var L+\Var\frac12UZ^2=2+\frac14$) and $\kappa_4(W_\mathrm{tip})=\frac{105}8$; add the cumulants $\delta$ and $3\delta$ of $N_\delta$, $\delta=(\sigma-\ln2)/2$. The last statement combines (ii) with the subordination representation of $N_\delta$.
\end{proof}

Numerical checks (status N) at the following parameter values gave these discrepancies: with $25$ working digits (mpmath), the characteristic function of $W(\sigma,\cdot)$, computed by quadrature along the levels, agrees with $\widehat W_\mathrm{tip}(k)e^{\delta(1-\sqrt{1+k^2})}$ to within $2\cdot10^{-26}$, that is, at the rounding level, for $\sigma\in\{1.5,3,6\}$ and $k\in\{0,0.3,1,2.5\}$; and the closed form of $G$ agrees with a double-precision quadrature of the Laplace transform of $W_\mathrm{tip}$ to within $10^{-15}$, a few units of double-precision rounding, at $s\in\{0,0.1,0.3,0.5,0.7,0.9\}$ ($G$ is even) (scripts and outputs in the deposit, Section~\ref{sec:method}). In $\Lambda$ and $G$ the singularity at $s=0$ is removable, and $G(0)=\widehat W_\mathrm{tip}(0)=1$.

\begin{remark}[What the theorem replaces]
Without the explicit form of $\tau^*$, Corollary~\ref{cor:A} can only be applied under regularity hypotheses on the solution (a diffeomorphic tip sheet, $W\ge0$ with integrable derivatives, level arcs ending on the open edges, no flux through the lateral corners $(0,1)$ and $(1,0)$, in the region between two level arcs and the edges), under which, with the uniform law of the levels on $[0,1]$ and complete level arcs, a flux argument gives $M=1$ (for almost every level, by the coarea formula). The flux of $F$ across a level arc $\{\tau=s\}$ is $\int F\cdot\nabla\tau/|\nabla\tau|\,d\ell=2\,\frac{d}{ds}|\{\tau<s\}|$, with $d\ell$ the arc length, which equals $2$ exactly under the volume constraint $|\{\tau<s\}|=s$ (for $\tau^*$ it holds by the first marginal in Theorem~\ref{thm:strongdual}, or directly because $t$ is standard Gaussian); since $\operatorname{div}F=0$, with no flux through the open edges and the lateral corners $(0,1),(1,0)$, Lemma~\ref{lem:hodo}(c) carries this flux $2$ to the levels of $\sigma$. The flux $2$ is transversal: for $\tau^*$, and under the conditional hypotheses above, for a smooth $g$ on the closed square $\iint F\cdot\nabla g=2[g(1,1)-g(0,0)]$, so the extreme corners are a source and a sink and the total oriented flux of $F$ vanishes, while $\operatorname{div}(\tau F)=F\cdot\nabla\tau=2$, an analogue of the Jacobian identity of Abrams and Kenyon~\cite[\S5.3]{AK17}, with the four boundary points reduced to two corners. Theorem~\ref{thm:tip} makes all of this unconditional for $\tau^*$, and identifies the initial law $W_\mathrm{tip}$ at the level $\sigma=\ln2$, which is the boundary $\{\alpha\beta=0\}$ of $\mathcal T$, that is, the segments $u=\frac12$ and $v=\frac12$; on this level $pq=\frac12$, and the gradient is $(1/\sqrt2,1/\sqrt2)$ only at the center $\zeta=0$. The family $W(\sigma,\cdot)=N_{(\sigma-\ln2)/2}*W_\mathrm{tip}$ describes the gradient of the deterministic profile $\tau^*$ in the tip region; it is not the law $p_A$ of the first element of a random linear extension of an ideal, studied in \S\ref{sec:firstborn}. The function $N_{(\sigma-\sigma_0)/2}(\zeta)$ is also an exact solution of~\eqref{eq:L}, a ``pure tip'', not used here; by (iii) it has the same variance as the weight of $\tau^*$ for $\sigma_0=\ln2-\frac92$.
\end{remark}

\clearpage\phantomsection\addcontentsline{toc}{part}{Part III. Who is born first}\part*{Part III. Who is born first}
\section{The first born in the quadrant}\label{sec:firstborn}

This section works at the scale of single points, near the corner of the square where the first elements are born. Let $\mathbf X$ be a Poisson process of unit intensity on the open quadrant $\R^2_+$ with the product order; almost surely it is a causal set (all pasts are finite). We use the null coordinates $(u,v)$, the coordinate $w=uv$ and the rapidity $\zeta=\frac12\ln(u/v)$; then $du\,dv=dw\,d\zeta$. The boost $G_\xi(u,v)=(e^\xi u,e^{-\xi}v)$ preserves the order, Lebesgue measure and the law of $\mathbf X$, and translates $\zeta$ by $\xi$.

An \emph{ideal} is a finite non-empty down-set $A\subset\mathbf X$ (or of any poset). For $S$ a set of points, $p_A(S)$ is the probability that the first element of a uniformly random linear extension of $A$ lies in $S$, and $r_A(S)=|A|\,p_A(S)$ is its \emph{mass}; $F_k(K)=\sup\{p_A(K):A\text{ ideal},\ |A|=k\}$. Let $Q_s=[0,s]^2$, let $x_0$ be the point of $\mathbf X$ with the smallest $u+v$, and $q_s=p_{\mathbf X\cap Q_s}(\{x_0\})$; this is the quantity $q_n$ of~\cite[\S11, Problem~4]{BL12} with $Q_n=[0,n]^2$, that is, $n=s$; elsewhere in this section $n$ denotes $s^2$. Brightwell and \L{}uczak ask whether $q_s\to0$ almost surely, and (Problem~3) whether $\mathbf X$ carries an order-invariant measure; their motivation is the same question for sprinklings of four-dimensional Minkowski space with an origin (Section~\ref{sec:cone}). An \emph{invariant history in the broad sense} is the law of an infinite sequence $(W_1,W_2,\dots)$ of distinct elements of $\mathbf X$ whose prefixes $\{W_1,\dots,W_k\}$ are ideals and whose order is uniform given the set of each prefix; elements of $\mathbf X$ may never appear. The definition makes sense for any random countable causal set. Total variation is $\|\mu-\nu\|_{\mathrm{TV}}=\sup_S|\mu(S)-\nu(S)|=\sum(\mu-\nu)_+$. For an empty set, or a prefix size that is not available, the law of the first element is the unit mass at a cemetery point $\dagger$; projections to the rapidity are the sub-probabilities obtained by discarding $\dagger$. In the comparisons of rapidities below (Remark~\ref{rem:qs-prob} and Theorem~\ref{thm:qs-mean}) the two sub-probabilities are translates of each other, hence have the same mass.

Corollary~\ref{cor:qs} answers Problem~4 positively ($q_s\to0$ almost surely), and Corollary~\ref{cor:nohistory2} answers Problem~3 negatively. With rates, $\E q_s\le C\ln\ln s/\sqrt{\ln s}$ (Theorem~\ref{thm:qs-mean}) and, almost surely, $q_s=O((\ln\ln s)^{1+\varepsilon}/\sqrt{\ln s})$ as $s\to\infty$, for every $\varepsilon>0$ (Theorem~\ref{thm:qs-as}). The mechanism is a symmetry: near the corner the macroscopic profile $\tau^*$ of Theorem~\ref{thm:shape} is almost invariant under boosts (Lemma~\ref{lem:boost-defect}), so the law of the first element is almost invariant under boosts (Theorem~\ref{thm:boost-stability}), and a law on the line that is almost invariant under a translation gives little mass to every window. The almost sure statements come from a mass transport argument on ideals (\S\ref{sec:noconc}), and quantitative rates from Theorem~\ref{thm:QC} (\S\ref{sec:rates}). In the light cone of dimension $D\ge3$, the expanding diamonds $s\diamond_0$ are not almost invariant under a fixed non-trivial boost, and Section~\ref{sec:cone} uses another mechanism, the decorrelation of boosted observations; we do not claim that no truncation gives an analogue of Theorem~\ref{thm:boost-stability}. Section~\ref{sec:ideals} collects elementary facts on ideals, \S\ref{sec:boost} proves boost stability, \S\ref{sec:noconc} excludes concentration on ideals, \S\ref{sec:BLproblems} draws the answers, and \S\ref{sec:rates} gives the rates.

\emph{Notation.} Besides the symbols above: $E_t=\{\tau^*\le t\}$ and the boost defect $\gamma_\xi(t)$ (Lemma~\ref{lem:boost-defect}); $w_t$, the upper boundary of $E_t$ in the coordinates $(\zeta,w)$; $\alpha=\Phi^{-1}(u)$, $\beta=\Phi^{-1}(v)$, the probit coordinates; $C_j$, $R_j(b)$, $A_j$, $V_j$ and the thin region $B$ (\S\ref{sec:noconc}); $I_L(i)$, the window of half-width $L$ around rapidity $i$; and, in \S\ref{sec:rates}, $n=s^2$ and the fixed exponent $b_0=10^{-3}$.

The inputs from the earlier sections are: Theorem~\ref{thm:conc2} with $\rho=1$, whose maximizer $\tau_1$ is $\tau^*$ by Theorem~\ref{thm:shape}; Lemma~\ref{lem:Q}; the decomposition into ranks and labels (Lemma~\ref{lem:labels-ranks}) with the Dvoretzky--Kiefer--Wolfowitz inequality~\cite{Mas90}; and, for the rates, Theorem~\ref{thm:QC}. Two elementary lemmas come first.

\begin{lemma}[Continuity away from the two corners]\label{lem:tau-cont}
The profile $\tau^*$ has no limit at $(1,0)$ and $(0,1)$ ($\tau^*(1-\varepsilon,\varepsilon)=\frac12$), but for every $\delta\in(0,1)$ it extends continuously to $[0,1-\delta/2]^2$, by $0$ on the axes.
\end{lemma}
\begin{proof}
Write $\tau^*=\Phi((\alpha+\beta)/\sqrt2)$ with $\alpha=\Phi^{-1}(u)$, $\beta=\Phi^{-1}(v)$. On $\{(1-\varepsilon,\varepsilon)\}$, $\alpha=-\beta$, so $\tau^*=\frac12$; on $\{(1-\varepsilon,\varepsilon^2)\}$, $\alpha+\beta\to-\infty$ as $\varepsilon\to0$, so $\tau^*\to0$: there is no limit at $(1,0)$, nor, by symmetry, at $(0,1)$. If $v\le1-\delta/2$, then $\beta\le\Phi^{-1}(1-\delta/2)<\infty$, and as $u\to0$, $\alpha+\beta\to-\infty$ uniformly in $v$; symmetrically in $u$. So $\tau^*$, continuous on $(0,1-\delta/2]^2$, tends to $0$ uniformly at the axes, and its extension by $0$ is continuous on $[0,1-\delta/2]^2$.
\end{proof}

\begin{lemma}[Telescoping windows]\label{lem:telescope}
Let $\varrho$ be a probability on $\R$ and $\xi>0$. For every half-open interval $I$ of length $\xi$, $\varrho(I)\le\|\varrho-\varrho(\cdot-\xi)\|_{\mathrm{TV}}$.
\end{lemma}
\begin{proof}
Write $\varrho_\xi(A)=\varrho(A-\xi)$. With $I=[x,x+\xi)$ the sets $I-k\xi$, $k\ge0$, are disjoint, so $\varrho(I-k\xi)\to0$ and
\begin{align*}
\varrho(I)&=\sum_{k\ge0}\bigl[\varrho(I-k\xi)-\varrho(I-(k+1)\xi)\bigr]=\sum_{k\ge0}(\varrho-\varrho_\xi)(I-k\xi)\\
&\le(\varrho-\varrho_\xi)_+(\R)=\|\varrho-\varrho_\xi\|_{\mathrm{TV}} .
\end{align*}
Only the finiteness of $\varrho$ is used, so the lemma holds for sub-probabilities of equal mass as well.
\end{proof}

\subsection{Ideals and the law of the first element}\label{sec:ideals}

\begin{lemma}[Monotone mass; Chan--Pak]\label{lem:monotone-mass}
Let $A\subset B$ be finite ideals of a poset, $A$ an ideal of $B$, and $m$ minimal in $A$. Then $r_A(m)\le r_B(m)$; hence $r_A(S)\le r_B(S)$ for every $S$.
\end{lemma}
\begin{proof}
Let $\cO(D)=\{\lambda\in[0,1]^D:\lambda_a\le\lambda_b\text{ if }a\prec b\}$ be the order polytope; $\vol\cO(D)=e(D)/|D|!$~\cite{Sta86}, with $e(D)$ the number of linear extensions. The first element is $m$ with probability $e(D-m)/e(D)$, so $r_D(m)=|D|\,e(D-m)/e(D)=\vol\cO(D-m)/\vol\cO(D)$, with $\vol\cO(\varnothing)=1$. Adding the elements of $B\setminus A$ one at a time, in the order of a linear extension of $B\setminus A$, each intermediate set is an ideal of $B$, the added element is maximal in it and $m$ stays minimal. It therefore suffices to treat $B=A\cup\{y\}$ with $y$ maximal in $B$ and $y\ne m$ (the case $A=\{m\}$, where $r_A(m)=1$, is covered by the same argument).

Integrating out $\lambda_y$, $\vol\cO(A\cup y)/\vol\cO(A)=\E_A[g]$, where $\E_A$ is the expectation for the uniform law on $\cO(A)$ and $g(\lambda)=1-\max_{a\prec y}\lambda_a$ ($g=1$ if $y$ has no predecessor); likewise $\vol\cO(A\cup y-m)/\vol\cO(A-m)=\E_{A-m}[g']$ with $g'=1-\max_{a\prec y,\,a\ne m}\lambda_a$. We need $\E_A[g]\le\E_{A-m}[g']$. First $g\le g'$. Next, $m$ being minimal in $A$, the fiber of $\lambda_m$ over $\lambda_{A-m}$ is $[0,c_m]$ with $c_m=\min_{z\succ m}\lambda_z$ ($c_m=1$ if $m$ has no successor), so $\E_A[g']=\E_{A-m}[g'c_m]/\E_{A-m}[c_m]$. The function $g'$ is non-increasing and $c_m$ non-decreasing in each coordinate. Since $\cO(A-m)$ is stable under coordinatewise minimum and maximum, for every integer $M$ the points of $(M^{-1}\mathbb Z)^{A-m}\cap\cO(A-m)$ form a distributive lattice on which the uniform measure satisfies the condition of Fortuin, Kasteleyn and Ginibre~\cite{FKG71}, so the two functions are negatively correlated there; letting $M\to\infty$ ($\cO(A-m)$ has non-empty interior and the functions are continuous) gives $\E_{A-m}[g'c_m]\le\E_{A-m}[g']\,\E_{A-m}[c_m]$. Hence $\E_A[g]\le\E_A[g']\le\E_{A-m}[g']$.

For the second assertion, $r_A(x)=0$ unless $x$ is minimal in $A$, and a minimal element of $A$ is minimal in $B$; sum over $x\in S$.
\end{proof}

The lemma is a special case of the generalized Fishburn inequality of Chan and Pak~\cite[Theorem~3.4, (3-5)]{ChP23}: for lower ideals $A',B'$ and upper ideals $C',D'$ of a finite poset $(Y,\prec)$ with $A'\cap C'=B'\cap D'=\varnothing$, $f(Y-V)f(Y-W)\ge f(Y-A'-C')f(Y-B'-D')$, where $V=(A'\cap B')\cup(C'\cup D')$, $W=(A'\cup B')\cup(C'\cap D')$ and $f(S)=e(S)/|S|!$. In the poset induced on $Y=B$, take $A'=\{m\}$, $C'=B\setminus A$ and $B'=D'=\varnothing$, so that $V=B\setminus A$ and $W=\{m\}$; the inequality then reads $f(A)f(B-m)\ge f(A-m)f(B)$, that is, $|B|\,e(B-m)/e(B)\ge|A|\,e(A-m)/e(A)$. We keep the short proof above for completeness. In particular $r_P(m)\ge1$ for every minimal element $m$ of a finite poset $P$, so $q_s\ge1/|\mathbf X\cap Q_s|$ as soon as $x_0\in Q_s$.

\begin{corollary}[Contraction]\label{cor:contraction}
For ideals $A\subset B$, $p_B\ge(|A|/|B|)\,p_A$ (laws extended by $0$), so $\|p_A-p_B\|_{\mathrm{TV}}\le1-|A|/|B|$. The constant is optimal (antichains).
\end{corollary}
\begin{proof}
For $x\in A$, $p_B(x)=r_B(x)/|B|\ge r_A(x)/|B|=(|A|/|B|)\,p_A(x)$ by Lemma~\ref{lem:monotone-mass}. Hence $(p_A-p_B)_+\le(1-|A|/|B|)\,p_A$ and $\|p_A-p_B\|_{\mathrm{TV}}\le1-|A|/|B|$. If $B$ is an antichain and $A\subset B$, $p_A$ and $p_B$ are uniform on $A$ and $B$, and the distance is exactly $1-|A|/|B|$.
\end{proof}

\begin{lemma}[Prefixes]\label{lem:prefixes}
Let $A$ be an ideal with $|A|\ge k$ and $A_k$ the set of the first $k$ elements of a uniformly random linear extension of $A$. Then $p_A=\E[p_{A_k}]$. Consequently $k\mapsto F_k(S)$ is non-increasing, and every invariant history $\mu$ satisfies $\mu(W_1\in S)\le F_k(S)$ for all $k$.
\end{lemma}
\begin{proof}
Let $L$ be a uniform linear extension of $A$. For an ideal $S$ of $A$ with $|S|=k$, the linear extensions of $A$ whose first $k$ elements form $S$ are the concatenations of a linear extension of $S$ and one of $A\setminus S$, since the constraints between the down-set $S$ and the up-set $A\setminus S$ are automatic. So, given $A_k=S$, the restriction of $L$ to $S$ is a uniform linear extension of $S$; the first element of $L$ is that of this restriction, and $p_A=\E[p_{A_k}]$. If $|A|=k'\ge k$, then $p_A(S)=\E[p_{A_k}(S)]\le F_k(S)$, so $F_{k'}(S)\le F_k(S)$. For an invariant history, the order of $\{W_1,\dots,W_k\}$ is uniform given this set, so $\mu(W_1\in S)=\E_\mu[p_{\{W_1,\dots,W_k\}}(S)]\le F_k(S)$.
\end{proof}

\subsection{Early regions are almost boost invariant}\label{sec:boost}

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{figures/fig_boost.pdf}
\caption{(a)~The early regions $E_t=\{\tau^*\le t\}$ (solid boundaries) and their images under a unit boost $G_1$ (dashed), in the coordinates $(\zeta,uv)$, $\zeta$ the rapidity, heights divided by $t$, for $t=0.1$ (blue) and $t=10^{-8}$ (vermilion) on the same axes, each labeled on the plot. A unit boost translates $\zeta$ by $1$ and preserves $uv$. The hatched set is $E_t\setminus G_1E_t$; since $du\,dv=d\zeta\,d(uv)$, its area in the plotted coordinates is $|E_t\setminus G_1E_t|/t$, the boost defect $\gamma_1(t)$ of Lemma~\ref{lem:boost-defect}, $\gamma_1(0.1)\approx0.32$ and $\gamma_1(10^{-8})\approx0.13$, against $1/\sqrt{\pi\ln(1/t)}\approx0.37$ and $0.13$ (rounded values, computed from~\eqref{eq:boostdefect} divided by $t$): it tends to $0$, but only logarithmically. (b)~Schematic of the counting step for rectangular sources in the proof of Proposition~\ref{prop:sources2}, on the same rapidity axis: the windows $I_H(i)$ of the sources served by one good block intersect pairwise, so their distinct integer centers lie in an interval of length $2H$ and there are at most $2H+1$ of them (here $H=2$; dotted, a point common to the five windows). The thin sources, excluded by a Mecke count, are not drawn. The curves of~(a) are computed from the formula of Theorem~\ref{thm:shape}; nothing is simulated, and the probability $q_s$ is not shown.}\label{fig:boost}
\end{figure}

\begin{lemma}[Boost defect of early regions]\label{lem:boost-defect}
Let $E_t=\{\tau^*\le t\}\subset Q$, with $\tau^*$ the maximizer of Theorem~\ref{thm:shape}. For every fixed $\xi\ne0$, $\gamma_\xi(t):=|E_t\setminus G_\xi E_t|/t\to0$ as $t\to0$; more precisely $\gamma_\xi(t)\sim|\xi|/\sqrt{\pi\ln(1/t)}$.
\end{lemma}
\begin{proof}
With $\alpha=\Phi^{-1}(u)$, $\beta=\Phi^{-1}(v)$ and $c_t=\Phi^{-1}(t)/\sqrt2$, $E_t=\{\alpha+\beta\le2c_t\}$ is a down-set and $|E_t|=t$ (Proposition~\ref{prop:props}(b)). The symmetry $(u,v)\mapsto(v,u)$ preserves $E_t$ and changes $\xi$ into $-\xi$, so we may assume $\xi>0$. Parametrize the boundary of $E_t$ by $\alpha=c_t+x$, $\beta=c_t-x$: there $w=w_t(x):=\Phi(c_t+x)\Phi(c_t-x)$ and $\zeta=\zeta(x):=\frac12\ln(\Phi(c_t+x)/\Phi(c_t-x))$. The function $\zeta$ is odd and strictly increasing, and by strict concavity of $\ln\Phi$, $w_t$, as a function of $\zeta$, is even and decreasing in $|\zeta|$. In the coordinates $(w,\zeta)$, $E_t=\{w\le w_t(\zeta)\}$ and $G_\xi E_t=\{w\le w_t(\zeta-\xi)\}$; the positive part of $w_t(\zeta)-w_t(\zeta-\xi)$ lives on $\{\zeta<\xi/2\}$, and integrating there,
\begin{equation}\label{eq:boostdefect}
|E_t\setminus G_\xi E_t|=\int\bigl(w_t(\zeta)-w_t(\zeta-\xi)\bigr)_+\,d\zeta=\int_{-\xi/2}^{\xi/2}w_t(\zeta)\,d\zeta .
\end{equation}
With the Mills ratio $\varpi(y)=\varphi(y)/\Phi(y)>-y$, $\zeta'(x)=\frac12(\varpi(c_t+x)+\varpi(c_t-x))\ge|c_t|$ for $t<\frac12$, so $|\zeta|\le\xi/2$ forces $|x|\le\xi/(2|c_t|)$. By Taylor's formula, $\ln\Phi(c_t\pm x)=\ln\Phi(c_t)\pm x\varpi(c_t)+O(x^2\sup|\varpi'|)$, and $\varpi'=-\varpi(\varpi+y)$ is bounded uniformly on the segments $[c_t-x,c_t+x]$ involved (for $y<0$, $0<\varpi(y)+y\le1/|y|$ and $\varpi(y)\le|y|+1/|y|$); the first-order terms cancel in the product, so $w_t(\zeta)=\Phi(c_t)^2(1+O_\xi(c_t^{-2}))$ uniformly on $|\zeta|\le\xi/2$, and $|E_t\setminus G_\xi E_t|=\xi\Phi(c_t)^2(1+o(1))$ as $t\to0$. With $t=\Phi(\sqrt2c_t)$ and $\Phi(y)\sim\varphi(y)/|y|$ as $y\to-\infty$,
\[
\frac{\Phi(c_t)^2}{\Phi(\sqrt2c_t)}\sim\frac{\varphi(c_t)^2/c_t^2}{\varphi(\sqrt2c_t)/(\sqrt2|c_t|)}=\frac1{\sqrt\pi\,|c_t|},
\]
and $|c_t|=|\Phi^{-1}(t)|/\sqrt2\sim\sqrt{\ln(1/t)}$. Hence $\gamma_\xi(t)\sim\xi/\sqrt{\pi\ln(1/t)}$.
\end{proof}

By~\eqref{eq:boostdefect}, $\gamma_\xi(t)$ is continuous in $t\in(0,1)$, and $\gamma_0=0$.

The boost stability rests on the fact that a prefix of a uniform linear extension contains, with high probability, all the points of a slightly smaller early region.

\begin{lemma}[Inclusion of prefixes]\label{lem:prefix-inclusion}
Let $0<r<t<1$, $\delta\in(0,1)$ and $K=E_r\cap(0,1-\delta]^2$. Let $A$ be the prefix of size $\lfloor ts^2\rfloor$ of a uniformly random linear extension of $\mathbf X\cap Q_s$. Then $\P(\mathbf X\cap sK\subset A)\to1$ as $s\to\infty$.
\end{lemma}
\begin{proof}
Rescale $Q_s$ to $Q=[0,1]^2$ by $z\mapsto z/s$: $\mathbf X\cap Q_s$ becomes a Poisson process $\Pi$ of intensity $n=s^2$ on $Q$, with $N'=|\Pi|$ points, and $A$ the set of the first $\lfloor tn\rfloor$ elements of a uniform linear extension $L$ of $\Pi$, realized by labels $\lambda$ uniform on $\cO(\Pi)$ (Lemma~\ref{lem:labels-ranks}). Let $\omega_\delta$ be the modulus of continuity of $\tau^*$ on $[0,1-\delta/2]^2$ (Lemma~\ref{lem:tau-cont}), choose $b\le\delta/2$ with $\omega_\delta(2b)\le(t-r)/4$ and put $\kappa=b^2(t-r)/4$. For $x\in K$ the square $B^+=x+[0,b]^2$ lies in $[0,1-\delta/2]^2\cap J^+(x)$ and $\sup_{B^+}\tau^*\le r+(t-r)/4$. On $\{\|\tau_\lambda-\tau^*\|_1<\kappa\}$, Lemma~\ref{lem:Q} (whose proof applies verbatim to $\sigma=\tau^*$ on $Q$) gives $\lambda_x\le r+(t-r)/2$ for every $x\in\Pi\cap K$. The sorted labels are uniform order statistics independent of $L$ (Lemma~\ref{lem:labels-ranks}), and $\mathrm{rank}_L(x)/N'$ is the value at $\lambda_x$ of their empirical distribution function; on the event of the Dvoretzky--Kiefer--Wolfowitz inequality~\cite{Mas90} with deviation $(t-r)/4$, of probability at least $1-2e^{-N'(t-r)^2/8}$, $\mathrm{rank}_L(x)/N'\le r+3(t-r)/4$. Fix $\varepsilon>0$ with $(r+3(t-r)/4)(1+\varepsilon)<t$. On $\{N'\le(1+\varepsilon)n\}$, $\mathrm{rank}_L(x)<\lfloor tn\rfloor$ for $n$ large, so $x\in A$. Given $N'=m$, $\Pi$ consists of $m$ i.i.d.\ uniform points; by Theorem~\ref{thm:conc2} with $\rho=1$ (and $\tau_1=\tau^*$) and dominated convergence, $b_m:=\P(\|\tau_\lambda-\tau^*\|_1\ge\kappa)\to0$ for the joint law with $m$ points. Hence
\begin{align*}
\P(\mathbf X\cap sK\not\subset A)&\le\P\bigl(N'\notin[(1+t)n/2,(1+\varepsilon)n]\bigr)+\sup_{m\ge(1+t)n/2}b_m\\
&\quad+2e^{-(1+t)n(t-r)^2/16}\to0,
\end{align*}
by the law of large numbers for $N'$ and $t<1$. Since $(1+t)/2>t$, the event where the prefix of size $\lfloor tn\rfloor$ does not exist ($N'<\lfloor tn\rfloor$) is contained in the first term.
\end{proof}

\begin{theorem}[Boost stability]\label{thm:boost-stability}
For every $\xi\in\R$, $\E\|p_{\mathbf X\cap Q_s}-p_{\mathbf X\cap G_\xi Q_s}\|_{\mathrm{TV}}\to0$ as $s\to\infty$. More precisely, $\limsup_s\E\|\cdot\|\le2\gamma_\xi(t)$ for every $t\in(0,1)$.
\end{theorem}
\begin{proof}
Fix $\xi$ and $t\in(0,1)$, then $r<t$ and $\delta\in(0,1)$, and let $K=E_r\cap(0,1-\delta]^2$, a down-set. Let $\Omega_\mathrm{sz}$ be the event that $\mathbf X\cap Q_s$ and $\mathbf X\cap G_\xi Q_s$ both have at least $\lfloor ts^2\rfloor$ points; $\P(\Omega_\mathrm{sz}^c)\le2\P(\mathrm{Poisson}(s^2)<\lfloor ts^2\rfloor)\to0$, and off $\Omega_\mathrm{sz}$ we bound the total variation by $1$. On $\Omega_\mathrm{sz}$, by Lemma~\ref{lem:prefixes}, $p_{\mathbf X\cap Q_s}=\E[p_A\mid\mathbf X]$ and $p_{\mathbf X\cap G_\xi Q_s}=\E[p_{A'}\mid\mathbf X]$, where $A$ and $A'$ are the prefixes of size $\lfloor ts^2\rfloor$ of uniform linear extensions of $\mathbf X\cap Q_s$ and $\mathbf X\cap G_\xi Q_s$. Since $G_{-\xi}\mathbf X$ has the law of $\mathbf X$ and $G_\xi$ preserves the order, Lemma~\ref{lem:prefix-inclusion} applies to $A'$ with $G_\xi(sK)$ in place of $sK$. Let $J=sK\cap G_\xi(sK)$, a down-set, and $Y=\mathbf X\cap J$. On the events of Lemma~\ref{lem:prefix-inclusion} for $A$ and $A'$ and on $\{Y\ne\varnothing\}$, $Y\subset A$ and $Y\subset A'$ are nested ideals, and Corollary~\ref{cor:contraction} gives
\[
\|p_A-p_Y\|_{\mathrm{TV}}\le1-|Y|/\lfloor ts^2\rfloor,\qquad\|p_{A'}-p_Y\|_{\mathrm{TV}}\le1-|Y|/\lfloor ts^2\rfloor;
\]
elsewhere we bound by $1$. Since $|Y|$ is Poisson with mean $s^2|K\cap G_\xi K|$, $|Y|/s^2\to|K\cap G_\xi K|$ in probability, and, all quantities being bounded,
\[
\limsup_s\E\|p_{\mathbf X\cap Q_s}-p_{\mathbf X\cap G_\xi Q_s}\|_{\mathrm{TV}}\le2\bigl(1-|K\cap G_\xi K|/t\bigr).
\]
Now $|K\cap G_\xi K|\ge|E_r\cap G_\xi E_r|-2b_\delta$ with $b_\delta=|E_r\setminus(0,1-\delta]^2|$, and $|E_r\cap G_\xi E_r|=r(1-\gamma_\xi(r))$ since $G_\xi$ preserves area. Let $\delta\to0$ ($b_\delta\to0$), then $r\uparrow t$ (continuity of $\gamma_\xi$): the $\limsup$ is at most $2\gamma_\xi(t)$, for every $t$. Let $t\to0$ (Lemma~\ref{lem:boost-defect}).
\end{proof}

\begin{remark}[The first element in probability]\label{rem:qs-prob}
Let $\nu_s$ be the law, averaged over $\mathbf X$, of the rapidity of the first element of a uniform linear extension of $\mathbf X\cap Q_s$; it has no atom. The boost $G_\xi$ maps the first element for $G_{-\xi}\mathbf X\cap Q_s$ to that for $\mathbf X\cap G_\xi Q_s$, so $\|\nu_s-\nu_s(\cdot-\xi)\|_{\mathrm{TV}}\le\E\|p_{\mathbf X\cap Q_s}-p_{\mathbf X\cap G_\xi Q_s}\|_{\mathrm{TV}}\to0$, and Lemma~\ref{lem:telescope} gives $\nu_s([x,x+\xi))\to0$ for every $x$ and $\xi>0$. Hence $\E q_s\le\P(|\zeta(x_0)|>H)+\nu_s([-H,H])\to0$ ($s\to\infty$, then $H\to\infty$): $q_s\to0$ in probability. Theorem~\ref{thm:qs-mean} makes this quantitative.
\end{remark}

\subsection{No concentration on ideals}\label{sec:noconc}

\begin{lemma}[Successors of bounded rank]\label{lem:bounded-successors}
Almost surely, for every $y\in\mathbf X$ and $K\ge1$, the set $\{z\in\mathbf X:z\succeq y,\ |\{x\in\mathbf X:x\preceq z\}|\le K\}$ is finite.
\end{lemma}
\begin{proof}
Let $N(z)=|\{x\in\mathbf X:x\preceq z\}|$. Almost surely, for all rationals $u',v'>0$, $|\mathbf X\cap[0,u]\times[0,v']|\to\infty$ as $u\to\infty$ and $|\mathbf X\cap[0,u']\times[0,v]|\to\infty$ as $v\to\infty$ (strips of infinite area; countably many). For $y=(u_0,v_0)\in\mathbf X$ choose rationals $u_1<u_0$, $v_1<v_0$; if $z=(u,v)\succeq y$, the past of $z$ contains $\mathbf X\cap[0,u]\times[0,v_1]$ and $\mathbf X\cap[0,u_1]\times[0,v]$, so $N(z)\le K$ confines $z$ to a bounded box.
\end{proof}

Since the past of $y$ is finite, the set $C_y(K)$ of the elements comparable to $y$ with $N\le K$ is finite.

\begin{lemma}[Compactification]\label{lem:compactification}
Let $P$ be a countable causal set satisfying the conclusion of Lemma~\ref{lem:bounded-successors}, $S\subset P$ finite, and $(A_j)$ ideals with $|A_j|\to\infty$ and $\limsup_jp_{A_j}(S)>0$. Then $P$ carries an invariant history in the broad sense $\mu$ with $\mu(W_1\in S)>0$.
\end{lemma}
\begin{proof}
Let $\hat P=P\cup\{\infty\}$ be the one-point compactification of $P$ with the discrete topology. Extend the uniform linear extension of $A_j$ by $\infty$ to a random word in $\hat P^{\mathbb N}$; pass first to a subsequence along which $p_{A_j}(S)$ tends to its upper limit, then, by Prokhorov's theorem, to a further subsequence along which the word converges in law to a random word $W$, with $\P(W_1\in S)>0$, since $\{W_1\in S\}$ is open and closed. For $F$ finite, $\{W_i\notin F\}$ and $\{W_i=y\}$ ($y\in P$) are open and closed, and $\{W_i=\infty\}=\bigcap_F\{W_i\notin F\}$ is closed.

(i) The finite letters of $W$ are distinct, and every predecessor of a finite letter comes before it: these are cylinder events, open and closed, of probability zero for every $j$, since $A_j$ is an ideal.

(ii) \emph{Exchanging $\infty$ and a finite letter.} Let $y\in P$, $i<K$ and $F\supset C_y(K)$ finite. In a linear extension of a finite ideal, the element $z$ in position $p$ has $N(z)\le p$, $N(z)$ being the number of elements below or equal to $z$, since its whole past comes before it; so if it is in position $i$ or $i+1\le K$ and outside $F$, it is incomparable to $y$. For $|A_j|>i+1$, transposing positions $i$ and $i+1$ is a bijection between the extensions in $\{W_i\notin F,\ W_{i+1}=y\}\cap\mathcal C$ and those in $\{W_i=y,\ W_{i+1}\notin F\}\cap\mathcal C$, where $\mathcal C$ is an open and closed cylinder on the other positions (letters fixed, or ``$\notin F'$''). The equality of probabilities, exact for $j$ large, passes to the limit; then $F\uparrow P$ (monotone limit) and a $\pi$--$\lambda$ argument extend it to cylinders involving $\{W_k=\infty\}$. So the law of $W$ is invariant under the exchange of two neighboring letters of which one is $\infty$ and the other finite, and likewise of two neighboring incomparable finite letters.

(iii) By (ii), the sequence $\xi_i=\mathbf 1[W_i\text{ finite}]$ is invariant under neighboring transpositions, hence exchangeable; by de Finetti's theorem the number of ones is almost surely $0$ or $\infty$. On $\{W_1\in S\}$ there are therefore almost surely infinitely many finite letters.

(iv) Condition on the invariant event that there are infinitely many finite letters and delete the letters $\infty$: this gives a word $W'$, whose prefixes are ideals by (i). Fix a prefix length $k$, a pattern $\pi=(i_1<\dots<i_k)$ giving the positions of the first $k$ finite letters (a countable family), and two orderings $w,w'$ of the same prefix set that differ by a transposition of consecutive incomparable elements. Carry the letter concerned next to its neighbor by exchanges with $\infty$, transpose, and carry it back: $\P(E(w,\pi))=\P(E(w',\pi))$. Summing over $\pi$, and since the graph of linear extensions under neighboring transpositions is connected, the order of a prefix of $W'$ is uniform given its set. Finally $\P(W'_1\in S)\ge\P(W_1\in S)>0$.
\end{proof}

The compactification is close to the ``point mass at infinity'' that Brightwell and \L{}uczak discuss in~\cite[\S7]{BL12}; for the weak closedness of the class of order-invariant measures see~\cite[Theorem~6.5]{BL11}.

\emph{Cells, rectangles and thin ideals.} For $j\in\mathbb Z$ let $C_j=\{j-\frac12\le\zeta<j+\frac12\}$; $G_1$ maps $C_j$ to $C_{j+1}$ and preserves the law of $\mathbf X$. Fix $a\in(0,1)$, $k$ large and $\ell=\lfloor ak\rfloor$. Let $R_j(b)=[0,e^j\sqrt b]\times[0,e^{-j}\sqrt b]$, a rectangle of area $b$ with $R_j(b)=G_jQ_{\sqrt b}$; let $V_j$ be the smallest $b$ with $|\mathbf X\cap R_j(b)|=\ell$, and $A_j=\mathbf X\cap R_j(V_j)$, an ideal with $|A_j|=\ell$ and $V_j\sim\mathrm{Gamma}(\ell,1)$. For $z\in C_j$, $\min(ue^{-j},ve^j)=\sqrt w\,e^{-|\zeta-j|}\ge e^{-1/2}\sqrt w$, so $w(z)\ge eV_j$ implies $R_j(V_j)\subset\{z'\preceq z\}$, hence $A_j\subset\{x\in\mathbf X:x\preceq z\}$. Let $B=\bigcup_j\{z\in C_j:w(z)<eV_j\}$, the \emph{thin region}. An ideal $D$ with $|D|=k$ is either \emph{thin} ($D\subset B$), or contains a point $z\in C_j\setminus B$ for some $j$, and then $A_j\subset D$. For $L>0$ and $i\in\mathbb Z$ let $I_L(i)=\{z:|\zeta(z)-i|\le L\}$, and $I_H=I_H(0)$.

\begin{lemma}[A Mecke count]\label{lem:mecke}
With the cells $C_j$, the ideals $A_j$ and the thin region $B$ defined above, $\E|\mathbf X\cap B\cap C_0|\le e\ell$.
\end{lemma}
\begin{proof}
By the Mecke formula (Lemma~\ref{lem:mecke-cone}; \cite[Theorem~4.1]{LP17}), $\E|\mathbf X\cap B\cap C_0|=\int_{C_0}\P\bigl(w(z)<eV_0(\mathbf X\cup\{z\})\bigr)\,dz$. Adding a point can only lower $V_0$, so this is at most $\int_{C_0}\P(w(z)<eV_0)\,dz=\E|\{z\in C_0:w(z)<eV_0\}|=e\,\E V_0=e\ell$, since $du\,dv=dw\,d\zeta$ and $C_0$ has width $1$ in $\zeta$.
\end{proof}

\begin{proposition}[Sources are rare]\label{prop:sources2}
For integers $L,H\ge1$ and $a=1/r$ with $r\in\{2,3,\dots\}$, $\varepsilon=a/16$, the event $E_{L,H,a}$ that, for every $k\ge1$, there is an ideal $D$ with $|D|=k$, $p_D(I_L(0))\ge\frac12$ and $p_D(I_H(0))\ge1-\varepsilon$, is measurable and $\P(\bigcup_HE_{L,H,a})\le2(2L+2)e\,a$; hence $\P(\bigcup_L\bigcap_r\bigcup_HE_{L,H,1/r})=0$.
\end{proposition}
Thin sources are excluded by a Mecke count, rectangular ones by monotone mass and boost stability; the two cases cover all sources.
\begin{proof}
\emph{Measurability.} The points of $\mathbf X$ can be enumerated measurably (by increasing $u+v$), so the finite ideals form a countable family of finite sets of indices, the ideal condition is a countable intersection of comparisons, and $p_D$ is a measurable function of the finite poset $D$. Hence $E_{L,H,a}$ is measurable.

\emph{Thin sources.} Call $i\in\mathbb Z$ a thin source if there is a thin ideal $D_i$ with $|D_i|=k$ and $p_{D_i}(I_L(i))\ge\frac12$. Fix $M,\Lambda\ge1$. For the thin sources $i\in[-M,M]$ that have a witness $D_i$ contained in the cells $C_j$ with $|j-i|\le\Lambda$, the union $U$ of the witnesses is a finite thin ideal. By Lemma~\ref{lem:monotone-mass}, $k/2\le r_{D_i}(I_L(i))\le r_U(I_L(i))$, and $\sum_ir_U(I_L(i))\le(2L+2)|U|$, since a point lies in at most $\lfloor2L\rfloor+1\le2L+2$ windows and $\sum_{m\in U}r_U(m)=|U|$. Hence $(k/2)\cdot\#\{\text{such sources}\}\le(2L+2)\sum_{|j|\le M+\Lambda}|\mathbf X\cap B\cap C_j|$. Take expectations, divide by $2M+1$, let $M\to\infty$, then $\Lambda\to\infty$ (monotone limit; every witness is finite), and use stationarity under $G_1$ and Lemma~\ref{lem:mecke}:
\[
\P(0\text{ is a thin source})\le\tfrac2k(2L+2)\,e\ell\le2(2L+2)e\,a,\qquad\text{uniformly in }k .
\]

\emph{Rectangular sources.} Let $\varepsilon=a/16$. If an ideal $D_i$ with $|D_i|=k$ contains $A_j$ and $p_{D_i}(I_H(i))\ge1-\varepsilon$, Lemma~\ref{lem:monotone-mass} applied to the complement of $I_H(i)$ gives $\ell\,p_{A_j}(I_H(i)^c)\le k\varepsilon$, hence $p_{A_j}(I_H(i))\ge7/8$ for $k$ large. Call $i$ a rectangular source if $p_{A_j}(I_H(i))\ge7/8$ for some $j$. By Theorem~\ref{thm:boost-stability} for the boosted squares (rectangles) $R_j(\ell)=G_jQ_{\sqrt\ell}$, stationarity, and Corollary~\ref{cor:contraction} ($A_j\subset\mathbf X\cap R_j(\ell)$ or the reverse, two nested ideals whose sizes differ by $O(\sqrt\ell)$ in mean), $\E\|p_{A_0}-p_{A_d}\|_{\mathrm{TV}}\to0$ as $\ell\to\infty$, for every fixed integer $d$. Group the indices into blocks of $M_b$ consecutive integers; the block starting at $b$ is good if $\max_{0\le d<M_b}\|p_{A_b}-p_{A_{b+d}}\|_{\mathrm{TV}}<\frac14$. By Markov's inequality and stationarity, a block is bad with a probability $\delta_{M_b,\ell}$ that does not depend on $b$ and tends to $0$ as $\ell\to\infty$. A rectangular source served by an index $j$ of a good block satisfies $p_{A_b}(I_H(i))>\frac78-\frac14>\frac12$; two such sources have intersecting windows, so a good block serves at most $2H+1$ sources, and any block at most $M_b(2H+1)$. Counting the sources $i\in[-M,M]$ served by indices $j$ with $|j-i|\le\Lambda$, then letting $M,\Lambda\to\infty$,
\[
\P(0\text{ is a rectangular source})\le(2H+1)\bigl(1/M_b+\delta_{M_b,\ell}\bigr).
\]

\emph{Conclusion.} On $E_{L,H,a}$ there is, for each $k$, an ideal $D$ with $|D|=k$, $p_D(I_L(0))\ge\frac12$ and $p_D(I_H(0))\ge1-\varepsilon$; by the dichotomy, for $k$ large, $0$ is a thin or a rectangular source. So $\P(E_{L,H,a})\le2(2L+2)e\,a+(2H+1)(1/M_b+\delta_{M_b,\ell})$; let $k\to\infty$ (so $\ell\to\infty$), then $M_b\to\infty$: $\P(E_{L,H,a})\le2(2L+2)e\,a$. Since $E_{L,H,a}$ increases with $H$, $\P(\bigcup_HE_{L,H,a})\le2(2L+2)e\,a$, and $\P(\bigcup_L\bigcap_r\bigcup_HE_{L,H,1/r})\le\sum_L\inf_r2(2L+2)e/r=0$.
\end{proof}

\begin{corollary}[No invariant history]\label{cor:nohistory2}
Almost surely, $\mathbf X$ carries no invariant history in the broad sense; in particular it carries no order-invariant measure in the sense of~\cite{BL12}.
\end{corollary}
\begin{proof}
Deterministically, if $\mathbf X$ carries an invariant history $\mu$, there is an integer $L$ with $\mu(W_1\in I_L(0))\ge\frac34$, since $W_1$ is a point of $\mathbf X$, of finite rapidity, and for each $a=1/r$ an integer $H$ with $\mu(W_1\in I_H(0))\ge1-\varepsilon/8$, $\varepsilon=a/16$. By Lemma~\ref{lem:prefixes}, $\mu(W_1\in S)=\E_\mu[p_{D_k}(S)]$ with $D_k=\{W_1,\dots,W_k\}$; by Markov's inequality, for every $k$, $\P_\mu(p_{D_k}(I_L(0))\ge\frac12)\ge\frac12$ and $\P_\mu(p_{D_k}(I_H(0)^c)>\varepsilon)\le\frac18$, so some prefix of size $k$ satisfies both conditions. The configuration therefore lies in $\bigcup_L\bigcap_r\bigcup_HE_{L,H,1/r}$, a null event by Proposition~\ref{prop:sources2}. On a fixed causal set, condition~(2) of~\cite[\S3]{BL12} is exactly the conditional uniformity of the prefixes of a history in the broad sense, whether or not the extension exhausts the causal set; so an order-invariant measure in the sense of~\cite{BL12} is an invariant history in the broad sense, and faithfulness adds only the exhaustion.
\end{proof}

\begin{theorem}[No concentration]\label{thm:noconc2}
Almost surely, for every bounded $K\subset\R^2_+$, $F_k(K)\to0$ as $k\to\infty$.
\end{theorem}
\begin{proof}
For $K=[0,m]^2$, $F_\infty(K)=\lim_kF_k(K)$ is the limit of a non-increasing sequence (Lemma~\ref{lem:prefixes}) of measurable variables, so $\{F_\infty(K)>0\}$ is measurable. On this event Lemma~\ref{lem:compactification}, whose hypothesis holds almost surely by Lemma~\ref{lem:bounded-successors}, gives an invariant history in the broad sense, so the event is contained in the null event of Corollary~\ref{cor:nohistory2}. Take the countable intersection over $m\in\mathbb N$.
\end{proof}

\subsection{The problems of Brightwell and \L uczak in dimension two}\label{sec:BLproblems}

Corollary~\ref{cor:nohistory2} answers Problem~3 of~\cite[\S11]{BL12}; Problem~4 is the following.

\begin{corollary}[Vanishing probability that the oldest point is born first]\label{cor:qs}
Almost surely $q_s\to0$ as $s\to\infty$. The same holds for the point of $\mathbf X$ closest to the origin~\cite[\S4]{BL16}, and almost surely the probability that the first element of a uniformly random linear extension of $\mathbf X\cap Q_s$ lies in $[0,1]^2$ tends to $0$.
\end{corollary}
\begin{proof}
The set $\mathbf X\cap Q_s$ is an ideal whose size tends to infinity, and $x_0\in[0,m]^2$ for some finite $m$, so $q_s\le F_{|\mathbf X\cap Q_s|}([0,m]^2)\to0$ almost surely by Theorem~\ref{thm:noconc2}. The same argument applies to the point closest to the origin and to $[0,1]^2$.
\end{proof}

\begin{proposition}[The first born of a sample is near the past tip]\label{prop:sample-tip}
Let $X_N$ be $N$ independent uniform points either of $Q$ with the product order, with $M=\max(u,v)$, or, for $D\ge3$, of the diamond $\diamond_0$ of Section~\ref{sec:cone} with the causal order, with $M=v=z^0+|\mathbf z|$. Almost surely, for every $\delta>0$, $p_{X_N}\{M\ge\delta\}\to0$ as $N\to\infty$.
\end{proposition}
\begin{proof}
The square is the setting (Square). The diamond $\diamond_0$ with the uniform density is a bounded causally convex region of Minkowski space with Lipschitz boundary, an instance of (Convex), and it is the image of $\diamond$ by a translation and a dilation, which preserve the order, the uniform law, the ranks and the labels (\S\ref{sec:cone}); so Lemma~\ref{lem:GC} and Theorem~\ref{thm:LDP-ranks} apply in both. Lemma~\ref{lem:prefixes} and Corollary~\ref{cor:contraction} are combinatorial and hold for every finite poset, here $X_N$. Let $T$ be the maximizer, $\tau^*$ in $Q$ and $\tau_{\diamond_0}=\theta(u,v)$ in $\diamond_0$ (\S\ref{sec:cone}, from Theorem~\ref{thm:diamondD}), $\mu$ the uniform probability and $\mu_N$ the empirical measure of $X_N$. The set $\{M<\delta\}$ is a past set. Fix $t\in(0,1)$, let $k=\lfloor tN\rfloor$, let $P$ be the set of the first $k$ elements of a uniform linear extension $L$ of $X_N$, and $L_t=\{T\le t\}$. By Lemma~\ref{lem:prefixes}, $p_{X_N}=\E[p_P\mid X_N]$. The set $A=P\cap\{M<\delta\}$ is an ideal of $P$ and $p_A$ is carried by $\{M<\delta\}$, so Corollary~\ref{cor:contraction} gives $p_P\{M<\delta\}\ge|A|/|P|$, that is $p_P\{M\ge\delta\}\le|P\cap\{M\ge\delta\}|/k$ (also when $A=\varnothing$).

Now $P=X_N\cap\{\tau_L\le k/N\}$, and $\{\tau_L\le k/N\}$, $L_t$ are past sets, so their union and intersection are past sets and, by Lemma~\ref{lem:GC}, $\mu_N(\{\tau_L\le k/N\}\triangle L_t)\le\mu(\{\tau_L\le k/N\}\triangle L_t)+2\Delta_N$. For $r>0$ the symmetric difference lies in $\{|T-t|<r+1/N\}\cup\{|\tau_L-T|\ge r\}$, of $\mu$-measure at most $2r+2/N+\|\tau_L-T\|_{L^1(\mu)}/r$, since $T_\#\mu$ is uniform (Proposition~\ref{prop:props}(b) in $Q$, Theorem~\ref{thm:diamondD}(i) and \S\ref{sec:cone} in $\diamond_0$). Likewise $L_t\cap\{M\ge\delta\}=L_t\setminus(L_t\cap\{M<\delta\})$ is a difference of nested past sets, so $\mu_N(L_t\cap\{M\ge\delta\})\le\mu(L_t\cap\{M\ge\delta\})+2\Delta_N$. Hence
\[
p_{X_N}\{M\ge\delta\}\le\frac Nk\Bigl[\mu(L_t\cap\{M\ge\delta\})+4\Delta_N+2r+\tfrac2N+\E\bigl[\min(1,\|\tau_L-T\|_1/r)\bigm|X_N\bigr]\Bigr].
\]
Almost surely $\Delta_N\to0$ (Lemma~\ref{lem:GC}) and, by Theorem~\ref{thm:LDP-ranks}, whose rate function vanishes only at $T$, $\P[\|\tau_L-T\|_1>r^2\mid X_N]\to0$; letting $N\to\infty$ and then $r\downarrow0$ gives $\limsup_Np_{X_N}\{M\ge\delta\}\le\mu(L_t\cap\{M\ge\delta\})/t$.

It remains to show that this ratio tends to $0$ as $t\downarrow0$; since the left side does not depend on $t$, rational $t$ and $\delta$ suffice. In $Q$, by symmetry consider $u\ge\delta$, with $\delta<1$: on $L_t$, $\Phi^{-1}(u)+\Phi^{-1}(v)\le\sqrt2\,\Phi^{-1}(t)$, so $v\le v_t:=\Phi(\sqrt2\,\Phi^{-1}(t)-\Phi^{-1}(\delta))$ and $\mu(L_t\cap\{u\ge\delta\})\le v_t$. With $y=-\Phi^{-1}(t)\to\infty$, the Gaussian tail bounds give $v_t/t=O\bigl(y\exp(-\frac12(\sqrt2y+\Phi^{-1}(\delta))^2+\frac12y^2)\bigr)\to0$. In $\diamond_0$, Lemma~\ref{lem:cone-barrier} with $a=\frac34$, $b=\frac32(D-1)$ (so that $1/a+(D-1)/b=2$ and $a\le b$) gives $\theta\ge u^{3/4}v^{b}$, so on $L_t\cap\{v\ge\delta\}$, $u\le(t\delta^{-b})^{4/3}$; the uniform probability of $\{u\le\epsilon\}$ on $\diamond_0=\{0<u\le v<1\}$, with density proportional to $(v-u)^{D-2}$ in $(u,v)$, is at most $C_D\epsilon$, so $\mu(L_t\cap\{v\ge\delta\})/t\le C_D\delta^{-4b/3}t^{1/3}\to0$.
\end{proof}

At the scale of single points, the first born of the quadrant escapes every bounded set (Theorem~\ref{thm:noconc2}); Proposition~\ref{prop:sample-tip} says that at the scale of the window it is nevertheless at the past tip.

\subsection{Rates}\label{sec:rates}

The rates rest on Theorem~\ref{thm:QC} through the following consequence, with $c=1/150$ and $Q=(0,1)^2$: \emph{for a Poisson process $\Pi$ of intensity $n$ on $Q$, there are events $\mathcal G'_n$ with $\P(\mathcal G'^c_n)\le\exp(-n^{1/2})$ for $n$ large, on which $\P[\|\tau_\lambda-\tau^*\|_1>n^{-c}\mid\Pi]\le n^{-c}$.} Indeed, with $a=n^{-1/50}$, $C\sqrt{a\ln n}\le n^{-1/150}$ and $\exp(-na\ln n)\le n^{-1/150}$ for $n$ large, and the exceptional sprinklings have probability at most $\exp(-n^{0.9})$. Throughout, $n=s^2$ and $b_0=10^{-3}$.

\begin{lemma}[Uniform counting]\label{lem:uniform-counting}
Let $\Pi$ be a Poisson process of intensity $n$ on $Q=(0,1)^2$. Outside an event of probability at most $\exp(-n^{1/2})$ ($n$ large), for every down-set $E\subset Q$, $\bigl||\Pi\cap E|-n|E|\bigr|\le Cn^{9/10}$.
\end{lemma}
\begin{proof}
Take the grid of $m_0^2$ half-open cells of side $1/m_0$, $m_0=\lceil n^{1/10}\rceil$, each of mean $\mu=n/m_0^2\ge n^{4/5}/4$. The Chernoff bound for the Poisson law gives $\P(|\mathrm{Poi}(\mu)-\mu|>\mu n^{-1/10})\le2\exp(-\mu n^{-1/5}/3)\le2\exp(-n^{3/5}/12)$, and the union over the $m_0^2\le4n^{1/5}$ cells has probability at most $\exp(-n^{1/2})$ for $n$ large. Outside this event, a down-set $E$ contains the cells contained in $E$ and meets at most $2m_0-1$ other (``mixed'') cells. Indeed, if the cells $(i,j)$ and $(i',j')$ are mixed with $i<i'$ and $j<j'$, the lower corner of $(i',j')$ dominates a point of $(i,j)$ outside $E$; since $E^c$ is an up-set, $(i',j')\subset E^c$, a contradiction; so each diagonal $i-j=\mathrm{const}$ carries at most one mixed cell. Hence $|\Pi\cap E|\le(1+n^{-1/10})(n|E|+2m_0\mu)\le n|E|+Cn^{9/10}$, and likewise $|\Pi\cap E|\ge(1-n^{-1/10})(n|E|-2m_0\mu)\ge n|E|-Cn^{9/10}$.
\end{proof}

\begin{proposition}[Prefixes are close to deterministic ideals]\label{prop:prefix-ideal}
Let $b_0=10^{-3}$ and $n=s^2$. For $s\ge s_0$ there is an event $\mathcal G_s$ of $\mathbf X$ with $\P(\mathcal G_s^c)\le2\exp(-n^{1/2})$ on which, for every $t\in[n^{-b_0},1)$, with $A(s,t):=\mathbf X\cap sE_t$,
\[\|p_{\mathbf X\cap Q_s}-p_{A(s,t)}\|_{\mathrm{TV}}\le Cn^{-1/500}\quad\text{and}\quad\bigl||A(s,t)|-nt\bigr|\le Cn^{9/10}.\]
For each fixed $\xi$, the same holds for the boosted square $G_\xi Q_s$ and $\mathbf X\cap G_\xi(sE_t)$, on an event $\mathcal G_{s,\xi}$ that depends on $\xi$, with the same $s_0$ and the same bound on the exceptional probability, since $G_\xi$ preserves the law of $\mathbf X$; no single event serves all boosts.
\end{proposition}
\begin{proof}
Rescale $Q_s$ to the unit square: $\mathbf X\cap Q_s$ becomes a Poisson process $\Pi$ of intensity $n$ on $Q$, and $E_t$ is fixed.

\emph{The random prefix.} Given $\mathbf X$, let $\lambda$ be uniform on $\cO(\Pi)$ and $D_t=\{x:\lambda_x\le t\}$, a down-set of $\Pi$. For every down-set $S$ of $\Pi$, $\{\lambda\in\cO(\Pi):D_t=S\}$ is the product of the labelings of $S$ in $\cO(S)$ with values in $[0,t]$ and of the non-decreasing labelings of $\Pi\setminus S$ with values in $(t,1]$, since the constraints between the down-set $S$ and the up-set $\Pi\setminus S$ hold automatically. So, given $D_t=S\ne\varnothing$, the order induced on $S$ is a uniform linear extension of $S$, whose first element is that of the extension of $\Pi$. Hence $\|p_{\mathbf X\cap Q_s}-\E[p_{D_t}\mid\mathbf X]\|_{\mathrm{TV}}\le\P(D_t=\varnothing\mid\mathbf X)=(1-t)^{|\Pi|}$, with the cemetery convention.

\emph{The good event.} Let $\mathcal G_s=\mathcal G'_n\cap\{$Lemma~\ref{lem:uniform-counting} holds for $\Pi\}$, so $\P(\mathcal G_s^c)\le2\exp(-n^{1/2})$; on $\mathcal G_s$, $\P[\|\tau_\lambda-\tau^*\|_1>\delta\mid\mathbf X]\le\delta$ with $\delta=n^{-1/150}$.

\emph{Comparison.} Suppose $\|\tau_\lambda-\tau^*\|_1\le\delta$ and put $E_1=\{\tau_\lambda\le t\}$, $E_2=E_t$, down-sets of $Q$. For $\varepsilon_n=n^{-1/300}$, $E_1\triangle E_2\subset\{|\tau^*-t|\le\varepsilon_n\}\cup\{|\tau_\lambda-\tau^*|>\varepsilon_n\}$ has area at most $2\varepsilon_n+\delta/\varepsilon_n=3\varepsilon_n$, since $|E_t|=t$ for every $t$ and by Markov's inequality. As $\tau_\lambda(x)=\lambda_x$ at the points of $\Pi$ (Lemma~\ref{lem:labels-ranks}), $D_t=\Pi\cap E_1$ and $A=\Pi\cap E_2$ is the rescaled $A(s,t)$; $E_1\cap E_2$ is a down-set, so Lemma~\ref{lem:uniform-counting} gives $|D_t\triangle A|=|\Pi\cap E_1|+|\Pi\cap E_2|-2|\Pi\cap E_1\cap E_2|\le3n\varepsilon_n+Cn^{9/10}$, and $|A|\ge nt-Cn^{9/10}\ge\frac12n^{1-b_0}$. The sets $D_t$, $A$ and $D_t\cap A$ are ideals, the last non-empty since $|D_t\triangle A|=o(|A|)$. Corollary~\ref{cor:contraction}, applied to $D_t\cap A\subset D_t$ and $D_t\cap A\subset A$, shows that both laws dominate $|D_t\cap A|\,p_{D_t\cap A}/\max(|D_t|,|A|)$, so
\[
\|p_{D_t}-p_A\|_{\mathrm{TV}}\le1-\frac{|D_t\cap A|}{\max(|D_t|,|A|)}\le\frac{|D_t\triangle A|}{|A|}\le Cn^{-1/300+b_0}\le Cn^{-1/500},
\]
since $\frac1{300}-\frac1{1000}=\frac7{3000}>\frac1{500}$. Integrating in $\lambda$, on $\mathcal G_s$, $\|p_{\mathbf X\cap Q_s}-p_A\|_{\mathrm{TV}}\le(1-t)^{|\Pi|}+n^{-1/150}+Cn^{-1/500}\le C'n^{-1/500}$, since $|\Pi|\ge n/2$ by Lemma~\ref{lem:uniform-counting} and $t\ge n^{-b_0}$. The count $|A|=nt+O(n^{9/10})$ is Lemma~\ref{lem:uniform-counting}. One event serves all $t$.

\emph{Boosted square.} The image $G_{-\xi}\mathbf X$ is a Poisson process with the law of $\mathbf X$, $G_{-\xi}(\mathbf X\cap G_\xi Q_s)=G_{-\xi}\mathbf X\cap Q_s$, and $G_\xi$ preserves the order; apply the above to $G_{-\xi}\mathbf X$.
\end{proof}

\begin{theorem}[Rate in mean]\label{thm:qs-mean}
Uniformly in $x\in\R$ and $\xi\in(0,1]$, $\E\,p_{\mathbf X\cap Q_s}(\zeta\in[x,x+\xi))\le C\xi/\sqrt{\ln s}+C s^{-1/250}$, where $\zeta$ is the rapidity. Consequently $\E q_s\le C\ln\ln s/\sqrt{\ln s}$.
\end{theorem}
\begin{proof}
\emph{Non-asymptotic boost defect.} By~\eqref{eq:boostdefect}, $|E_t\setminus G_\xi E_t|\le \xi\,w_t(0)=\xi \Phi(c_t)^2$, $w_t$ being even and decreasing in $|\zeta|$. By the Mills inequalities $\varphi(y)|y|/(1+y^2)\le\Phi(y)\le\varphi(y)/|y|$ for $y<0$, and $\varphi(c)^2/\varphi(\sqrt2c)=1/\sqrt{2\pi}$,
\[
\frac{\Phi(c_t)^2}{\Phi(\sqrt2c_t)}\le\frac{1+2c_t^2}{2\sqrt\pi\,|c_t|^3}\le\frac C{|c_t|}\qquad(c_t\le-1),
\]
and the lower Mills inequality at $y=\sqrt2c_t$ gives $t\ge e^{-c_t^2}|c_t|/(\sqrt\pi(1+2c_t^2))\ge e^{-c_t^2}/(3\sqrt\pi|c_t|)$, so $\ln(1/t)\le c_t^2+\ln(3\sqrt\pi|c_t|)\le4c_t^2$ and $|c_t|\ge\frac12\sqrt{\ln(1/t)}$. Hence, for $t\le\Phi(-\sqrt2)$, $\gamma_\xi(t)\le C\xi/\sqrt{\ln(1/t)}$, uniformly in $\xi >0$.

\emph{Comparison of the two squares.} Fix $t=n^{-b_0}$, which is at most $\Phi(-\sqrt2)$ for $n$ large. For each fixed $\xi$, on $\mathcal G_s\cap\mathcal G_{s,\xi}$, of probability at least $1-4\exp(-n^{1/2})$, independent of $\xi$ by invariance of the law of $\mathbf X$ under $G_\xi$ (the bad event is added to the bound), Proposition~\ref{prop:prefix-ideal} gives $\|p_{\mathbf X\cap Q_s}-p_{\mathbf X\cap G_\xi Q_s}\|_{\mathrm{TV}}\le2Cn^{-1/500}+\|p_A-p_{A^\xi}\|_{\mathrm{TV}}$ with $A=\mathbf X\cap sE_t$ and $A^\xi=\mathbf X\cap G_\xi(sE_t)$. By Corollary~\ref{cor:contraction} as in that proof (the trivial bound $1$ if $A\cap A^\xi=\varnothing$), and since $\max(x_1,x_2)/\max(y_1,y_2)\le\max(x_1/y_1,x_2/y_2)$, $\|p_A-p_{A^\xi}\|_{\mathrm{TV}}\le\max(|A\setminus A^\xi|/|A|,|A^\xi\setminus A|/|A^\xi|)$. The variables $|A\setminus A^\xi|$ and $|A^\xi\setminus A|$ are Poisson with mean $\mu=n t\gamma_\xi(t)$, so $\E\max(|A\setminus A^\xi|,|A^\xi\setminus A|)\le\mu+2\sqrt\mu$; with $|A|,|A^\xi|\ge nt-Cn^{9/10}$,
\[
\E\|p_{\mathbf X\cap Q_s}-p_{\mathbf X\cap G_\xi Q_s}\|_{\mathrm{TV}}\le\gamma_\xi(t)+C(nt)^{-1/2}+Cn^{-1/500}\le\frac{C\xi}{\sqrt{b_0\ln n}}+Cn^{-1/500}.
\]

\emph{Windows.} Let $\nu_s$ be as in Remark~\ref{rem:qs-prob}. As there, $\|\nu_s-\nu_s(\cdot-\xi)\|_{\mathrm{TV}}\le\E\|p_{\mathbf X\cap Q_s}-p_{\mathbf X\cap G_\xi Q_s}\|_{\mathrm{TV}}$, and Lemma~\ref{lem:telescope} gives $\E\,p_{\mathbf X\cap Q_s}(\zeta\in[x,x+\xi))=\nu_s([x,x+\xi))\le\|\nu_s-\nu_s(\cdot-\xi)\|_{\mathrm{TV}}$. This is the first assertion, since $\ln n=2\ln s$ and $n^{-1/500}=s^{-1/250}$.

\emph{The oldest point.} Given $u+v$, $x_0$ is uniform on the segment, so $u/(u+v)$ is uniform and $\P(|\zeta(x_0)|>H)=2/(1+e^{2H})$. With $q_s\le p_{\mathbf X\cap Q_s}(I_H)$ on $\{|\zeta(x_0)|\le H,\ x_0\in Q_s\}$, $I_H=\{|\zeta|\le H\}$, covered by $\lceil2H\rceil+1$ windows of length $1$,
\[
\E q_s\le2e^{-2H}+(2H+3)\bigl(C/\sqrt{\ln s}+Cs^{-1/250}\bigr)+\P(x_0\notin Q_s),
\]
and $H=\frac12\ln\ln s$ gives $\E q_s\le C\ln\ln s/\sqrt{\ln s}$.
\end{proof}

\begin{corollary}[Tightness]\label{cor:qs-tight}
The family $(q_s\sqrt{\ln s})_{s\ge3}$ is tight: for every $\eta>0$ there are $M$ and $s_\eta$ such that $\P(q_s\sqrt{\ln s}>M)\le\eta$ for $s\ge s_\eta$.
\end{corollary}
\begin{proof}
Fix $H$ with $2e^{-2H}\le\eta/3$. As in the last step of the proof of Theorem~\ref{thm:qs-mean}, $q_s\le p_{\mathbf X\cap Q_s}(I_H)$ on $\{|\zeta(x_0)|\le H,\ x_0\in Q_s\}$, and $\E\,p_{\mathbf X\cap Q_s}(I_H)\le(2H+3)(C/\sqrt{\ln s}+Cs^{-1/250})$. By Markov's inequality,
\[\P(q_s\sqrt{\ln s}>M)\le2e^{-2H}+\frac{(2H+3)\,C\,(1+\sqrt{\ln s}\,s^{-1/250})}M+\P(x_0\notin Q_s),\]
and the last two terms are at most $\eta/3$ each for $M$ large and then $s$ large.
\end{proof}

\begin{corollary}[Escape distance]\label{cor:qs-distance}
For $s$ large and uniformly in $r\ge1$, $\E\,p_{\mathbf X\cap Q_s}([0,r]^2)\le C(1+\ln r+\ln\ln s)/\sqrt{\ln s}$. Consequently, for every $\varepsilon>0$, the probability that the first element of a uniform linear extension of $\mathbf X\cap Q_s$ lies in $[0,\exp(\varepsilon\sqrt{\ln s})]^2$ is at most $C\varepsilon+o(1)$ on average over $\mathbf X$.
\end{corollary}
\begin{proof}
Let $H\ge0$. The part of $[0,r]^2$ where $|\zeta|\le H$ is covered by $\lceil2H\rceil+1$ windows of the rapidity of length $1$, so its mean mass is at most $(2H+3)(C/\sqrt{\ln s}+Cs^{-1/250})$ by Theorem~\ref{thm:qs-mean}. For the rest, $p_A(S)\le|A\cap S|$ for every ideal $A$ and set $S$, so its mean mass is at most its area; $\zeta=\frac12\ln(u/v)>H$ means $v<e^{-2H}u$, so this area is at most $2\cdot\frac12r^2e^{-2H}=r^2e^{-2H}$. With $H=\ln r+\frac14\ln\ln s$ the second term is $(\ln s)^{-1/2}$, which gives the bound. For $r=\exp(\varepsilon\sqrt{\ln s})$ it is $C\varepsilon+O(\ln\ln s/\sqrt{\ln s})$.
\end{proof}

\begin{lemma}[Nesting]\label{lem:nesting}
Let $b_0=10^{-3}$. For $R\ge R_0(b_0)$ and $\ell\in[R,(1+b_0/4)R]$ put $m(\ell)=\exp\bigl((2-b_0)R+(8/b_0)(\ell/R-1)\bigr)$ and $t(\ell)=m(\ell)e^{-2\ell}$. Then $t(\ell)\in[e^{-2b_0\ell},1)$, $m((1+b_0/4)R)/m(R)=e^2$, and $\ell\mapsto e^\ell E_{t(\ell)}$ is non-decreasing for inclusion.
\end{lemma}
\begin{proof}
\emph{Bounds on $t$.} By definition, $\ln t(\ell)=(2-b_0)R-2\ell+(8/b_0)(\ell/R-1)$. For $\ell\in[R,(1+b_0/4)R]$, $\ln t\le(2-b_0)R-2R+2=-b_0 R+2<0$, and $\ln t\ge(2-b_0)R-2(1+b_0/4)R=-\frac32b_0 R\ge-2b_0\ell$. So $t(\ell)\in[e^{-2b_0\ell},1)$, that is, $t\ge n^{-b_0}$ with $n=e^{2\ell}$, and $\ln(1/t)\in[b_0 R-2,\frac32b_0 R]$. Write $c=c_{t(\ell)}=\Phi^{-1}(t(\ell))/\sqrt2$; by the Mills inequalities (proof of Theorem~\ref{thm:qs-mean}), $c^2\ge\ln(1/t)-\ln(3\sqrt\pi|c|)$ and $c^2\le\ln(1/t)$, so $c^2\ge b_0 R/3$ for $R\ge R_0(b_0)$, with $R_0(b_0)=C/b_0$.

\emph{Derivative of $\ln w_t$ in $c$ at fixed $\zeta$.} With $\varpi=\varphi/\Phi$, $\varpi_\pm=\varpi(c\pm x)$ and $x=x(c,\zeta)$ defined by $\ln\Phi(c+x)-\ln\Phi(c-x)=2\zeta$, differentiation gives $\varpi_+(1+x_c)=\varpi_-(1-x_c)$, so $x_c=(\varpi_--\varpi_+)/(\varpi_++\varpi_-)$ and
\[
\partial_c\ln w_t=\varpi_+(1+x_c)+\varpi_-(1-x_c)=\frac{4\varpi_+\varpi_-}{\varpi_++\varpi_-}=\frac4{1/\varpi_++1/\varpi_-}\le2\varpi(c),
\]
since $1/\varpi(y)=\Phi(y)/\varphi(y)=\int_0^\infty e^{ys-s^2/2}\,ds$ is convex, so $\frac12(1/\varpi_++1/\varpi_-)\ge1/\varpi(c)$. Also $\partial_c\ln w_t>0$.

\emph{Derivative of $c$ in $\ell$.} From $t=\Phi(\sqrt2c)$, $c'(\ell)=(t'/t)\,\Phi(\sqrt2c)/(\sqrt2\varphi(\sqrt2c))=-(2-8/(b_0 R))/(\sqrt2\varpi(\sqrt2c))<0$.

\emph{Conclusion.} At fixed $\zeta$, $e^\ell E_{t(\ell)}=\{w\le e^{2\ell}w_{t(\ell)}(\zeta)\}$, and
\[
\frac d{d\ell}\bigl[2\ell+\ln w_{t(\ell)}(\zeta)\bigr]=2-\partial_c\ln w_t\,|c'|\ge2-\Bigl(2-\frac8{b_0 R}\Bigr)\frac{\sqrt2\,\varpi(c)}{\varpi(\sqrt2c)} .
\]
The Mills inequalities give $|y|\le\varpi(y)\le|y|+1/|y|$ for $y<0$, so $\sqrt2\varpi(c)/\varpi(\sqrt2c)\le1+1/c^2\le1+3/(b_0 R)$, and the derivative is at least $2-(2-8/(b_0 R))(1+3/(b_0 R))=2/(b_0 R)+24/(b_0 R)^2>0$. Every ray of fixed rapidity grows, so the family is non-decreasing for inclusion. Finally $m((1+b_0/4)R)/m(R)=\exp((8/b_0)(b_0/4))=e^2$.
\end{proof}

\begin{theorem}[Almost sure rate]\label{thm:qs-as}
Almost surely, for every $\varepsilon>0$ and every bounded $B\subset\R^2_+$, as $s\to\infty$, $q_s=O_{\mathbf X,\varepsilon}\bigl((\ln\ln s)^{1+\varepsilon}/\sqrt{\ln s}\bigr)$ and $p_{\mathbf X\cap Q_s}(B)=O_{\mathbf X,\varepsilon,B}\bigl((\ln\ln s)^{1+\varepsilon}/\sqrt{\ln s}\bigr)$. The same holds for the point closest to the origin. These are upper bounds only; the heuristic of Remark~\ref{rem:qs-heuristic} suggests $q_s\asymp(\ln s)^{-1/2}$.
\end{theorem}
\begin{proof}
Fix rationals $H,\varepsilon>0$. Let $R_i=R_1'(1+b_0/4)^{i-1}$, $i\ge1$, with $R_1'\ge R_0(b_0)$; range $i$ is the set of integers $s$ with $\ln s\in[R_i,R_{i+1})$, so that each $s$ lies in one range, and $s_i^+$ is its largest element. For $s$ in range $i$ put $\ell=\ln s$ and $A_s=\mathbf X\cap sE_{t(\ell)}$, with the parameters of Lemma~\ref{lem:nesting} for $R=R_i$.

\emph{Events.} Since $n^{1/2}=s$, the series $\sum_s\P(\mathcal G_s^c)\le\sum_s2e^{-s}$ converges, so by Borel--Cantelli, almost surely $\mathcal G_s$ holds for every $s\ge s_0(\mathbf X)$. On $\mathcal G_s$, Proposition~\ref{prop:prefix-ideal} applies with $t=t(\ln s)\ge n^{-b_0}$ (Lemma~\ref{lem:nesting}).

\emph{Comparison within a range.} For $s\ge s_0$ in range $i$, $A_s\subset A_{s_i^+}$ by Lemma~\ref{lem:nesting}; these are two ideals, so Corollary~\ref{cor:contraction} gives $p_{A_s}(I_H)\le(|A_{s_i^+}|/|A_s|)\,p_{A_{s_i^+}}(I_H)$. By Lemma~\ref{lem:uniform-counting}, $|A_s|=m(\ell)+O(n^{9/10})$ with $m(\ell)\ge n^{1-b_0}\gg n^{9/10}$, so the ratio is at most $e^2(1+o(1))\le2e^2$. With Proposition~\ref{prop:prefix-ideal} at both ends,
\[
\sup_{s\in\text{range }i}p_{\mathbf X\cap Q_s}(I_H)\le2e^2\,p_{\mathbf X\cap Q_{s_i^+}}(I_H)+Ce^{-R_i/250}.
\]
\emph{Markov and Borel--Cantelli.} By Theorem~\ref{thm:qs-mean} with $2H+2$ windows of length $1$, $\E\,p_{\mathbf X\cap Q_{s_i^+}}(I_H)\le C_H/\sqrt{R_i}$, so $\P\bigl(p_{\mathbf X\cap Q_{s_i^+}}(I_H)>i^{1+\varepsilon}/\sqrt{R_i}\bigr)\le C_Hi^{-1-\varepsilon}$, which is summable. Almost surely, for $i$ large, $\sup_{\text{range }i}p_{\mathbf X\cap Q_s}(I_H)\le Ci^{1+\varepsilon}/\sqrt{R_i}$. Since $i\le C_{b_0}\ln R_i\le C\ln\ln s$ and $R_i\ge\ln s/(1+b_0/4)$ on range $i$, $p_{\mathbf X\cap Q_s}(I_H)=O((\ln\ln s)^{1+\varepsilon}/\sqrt{\ln s})$.

\emph{Conclusion.} Intersect over rational $H,\varepsilon$; for a real $\varepsilon$ take a rational $\varepsilon'<\varepsilon$. For $q_s$, take $H>|\zeta(x_0)|$: $q_s\le p_{\mathbf X\cap Q_s}(I_H)$. For $B$ bounded, $\mathbf X\cap B$ is almost surely finite, hence contained in some $I_H$, and $p_{\mathbf X\cap Q_s}(B)\le p_{\mathbf X\cap Q_s}(I_H)$; use the countable family $B=[0,m]^2$. The point closest to the origin is treated like $x_0$.

\emph{Real $s$.} For real $s$ and $s'=\lceil s\rceil$, the squares $Q_s=[0,s]^2\subset Q_{s'}$ are nested past sets, the point $x_0$ does not depend on $s$, and $\mathbf X\cap Q_s\subset\mathbf X\cap Q_{s'}$ are ideals, so Corollary~\ref{cor:contraction} gives $p_{\mathbf X\cap Q_s}(B)\le(|\mathbf X\cap Q_{s'}|/|\mathbf X\cap Q_s|)\,p_{\mathbf X\cap Q_{s'}}(B)$ for every $B$, and likewise for $q_s$ once $x_0\in Q_s$. Since $|Q_{s'}|/|Q_s|\to1$, almost surely $|\mathbf X\cap Q_{s'}|/|\mathbf X\cap Q_s|\to1$, so the bounds hold as $s\to\infty$ through the reals.
\end{proof}

\begin{remark}[Heuristics and limits]\label{rem:qs-heuristic}
The exponent of $\sqrt{\ln s}$ comes from the exact boost defect $\gamma_\xi(t)\asymp\xi/\sqrt{\ln(1/t)}$ at $t=n^{-b_0}$ (Lemma~\ref{lem:boost-defect}); heuristically only, this is also the order of $q_s$, which suggests $q_s\asymp(\ln s)^{-1/2}$. In mean, the factor $\ln\ln s$ comes from the choice $H=\frac12\ln\ln s$; almost surely, at fixed $H$, the factor $(\ln\ln s)^{1+\varepsilon}$ comes from Borel--Cantelli. The nesting of Lemma~\ref{lem:nesting} avoids any loss of a power of $\ln s$. The only lower bound we have is $q_s\ge1/|\mathbf X\cap Q_s|$ when $x_0\in Q_s$ (after Lemma~\ref{lem:monotone-mass}); $q_s\sqrt{\ln s}$ is tight (Corollary~\ref{cor:qs-tight}); whether it is bounded away from $0$, and its limit law, are Problem~\ref{prob:qs}. Only Proposition~\ref{prop:prefix-ideal} uses Theorem~\ref{thm:QC}; it needs both a polynomial conditional bound on good sprinklings and an exceptional probability $\exp(-n^{1/2})$ for the sprinklings, since Theorem~\ref{thm:qs-mean} adds the latter to the expectation. The statements are asymptotic: with $b_0=10^{-3}$, the condition $t\le\Phi(-\sqrt2)$ at $t=n^{-b_0}$ already requires $\ln s$ of order $10^3$.
\end{remark}

\section{The first born in the light cone, \texorpdfstring{$D\ge3$}{D ≥ 3}}\label{sec:cone}

This section settles, in every dimension $D\ge3$ and negatively, the first alternative of the question that Brightwell and {\L}uczak give as the motivation of their Problem~3~\cite[\S11]{BL12}, for sprinklings of four-dimensional Minkowski space with an origin: a Poisson sprinkling of the future light cone carries no invariant history (Corollary~\ref{cor:cone-nohistory}); equivalently, the law of the first element of a uniform linear extension of a large ideal escapes every bounded set (Theorem~\ref{thm:cone-noconc}), and both follow from a count of sources (Proposition~\ref{prop:cone-sources}); and the first born of the sprinkled diamond escapes to the null boundary in a uniformly distributed direction (Theorem~\ref{thm:cone-angular}). The proofs combine three ingredients: the variational profile of the diamond (Section~\ref{sec:diamond}), localized near the null boundary by an explicit barrier (Lemma~\ref{lem:cone-barrier}); the invariance of the Poisson process under boosts, made quantitative by a decorrelation estimate in Fock space (Lemma~\ref{lem:cone-cov}); and the counting of Section~\ref{sec:firstborn}, carried out on a compact hyperbolic quotient (Lemma~\ref{lem:cone-thin}). After the statements (\S\ref{sec:cone-results}), \S\ref{sec:cone-geom} describes the order in hyperbolic coordinates, \S\ref{sec:cone-barrier} localizes the profile, \S\ref{sec:cone-polar} and \S\ref{sec:cone-cov} prepare the boosts, \S\ref{sec:cone-transfer} passes from sublevel sets to the diamond, \S\ref{sec:cone-angular} proves the angular law and \S\ref{sec:cone-ideals} treats all ideals.

\emph{Setting.} Throughout this section $m=D-1$ and $k=D-2\ge1$. Let $\mathcal C=\{z=(z^0,\mathbf z):z^0>|\mathbf z|\}$ be the open future cone of the origin of $\R^{1,m}$, with the causal order $z\preccurlyeq z'$ if and only if $z'-z\in\overline{\mathcal C}$, and let $\mathbf X$ be a Poisson process of unit intensity on $\mathcal C$. Almost surely no two points of $\mathbf X$ are null separated, and $(\mathbf X,\preccurlyeq)$ is a causal set: the past of $z$ in $\mathcal C$ is the diamond $J^-(z)\cap\mathcal C$, of finite volume. Ideals, $p_A$ and $r_A=|A|\,p_A$ are as in Section~\ref{sec:firstborn}, except that here $p_\varnothing=0$ (no cemetery point). For two sub-probabilities $\mu,\nu$, of possibly different masses (one of them possibly zero), $\|\mu-\nu\|=\sup_S|\mu(S)-\nu(S)|\le1$; this is the only total variation used in this section. For a bounded $B\subset\mathcal C$, the quantity $F_K(B)$ of Theorem~\ref{thm:cone-noconc} is the quantity $F_k(K)$ of Section~\ref{sec:firstborn}, written with $K$ for the size since $k=D-2$ here.

\emph{Hyperbolic coordinates.} Write $z=Ry$, with $R=((z^0)^2-|\mathbf z|^2)^{1/2}>0$ the proper time and $y$ in the future sheet $\mathbb H^m$ of the unit hyperboloid; $o=(1,0)$, $\zeta=d(o,y)$ is the rapidity and $y=(\cosh\zeta,\sinh\zeta\,U)$, with $U\in S^k$ the direction, defined off the axis $\{\mathbf z=0\}$, a null set that almost surely contains no point of $\mathbf X$; statements on directions concern points off the axis. Then $dz=R^m\,dR\,dy$ and $dy=\sinh^k\zeta\,d\zeta\,d\Omega(U)$. The null coordinates from the origin are $u=z^0-|\mathbf z|=Re^{-\zeta}$ and $v=z^0+|\mathbf z|=Re^{\zeta}$. The diamond $\diamond_0=\{z\in\mathcal C:v<1\}=\{R<e^{-\zeta}\}=\{0<u\le v<1\}$ is a down-set of $\mathcal C$, since $v$ is non-decreasing for $\preccurlyeq$; $\mu$ is the uniform probability on $\diamond_0$ and $|\diamond_0|$ its volume. The isometries of $\mathbb H^m$ (the orthochronous Lorentz group $O^+(1,m)$, reflections included) act on $\mathcal C$ and preserve $\preccurlyeq$, Lebesgue measure, $R$ and the law of $\mathbf X$. For $e\in S^k$ and $\xi>0$, $g_e$ is the boost of rapidity $\xi$ towards $e$, so that $d(o,g_eo)=\xi$; we take $g_e=\exp(\xi K_e)$, with $K_e$ the generator of the boosts towards $e$, so that $(e,\mathbf X)\mapsto g_e^{-1}\mathbf X$ is jointly measurable. For $i\in\mathbb H^m$, $B_H(i)$ denotes the open hyperbolic ball and also the cone $\{Ry:y\in B_H(i),\ R>0\}$, which is invariant under dilations.

\emph{The profile.} The translation that takes the past tip of the diamond $\diamond$ of Section~\ref{sec:diamondD} to $0$, followed by the dilation of ratio $\frac12$, maps $\diamond$ onto $\diamond_0$ and preserves the order, the ranks and the labels. By Theorem~\ref{thm:diamondD}, the free problem on $\diamond_0$ has a unique maximizer $\tau_{\diamond_0}(z)=\theta(u(z),v(z))$, where $\theta(u,v)$ now denotes the function $\theta$ of Theorem~\ref{thm:diamondD}(i) evaluated at $(2u-1,2v-1)$. It is non-decreasing in $u$ and in $v$ and pushes $\mu$ forward to the uniform law on $[0,1]$. We write $\theta$ also for the function $z\mapsto\theta(u(z),v(z))$ on $\diamond_0$ and for its upper semicontinuous representative, and $L_t=\{z\in\diamond_0:\theta(z)\le t\}$, so that $\mu(L_t)=t$.

\subsection{Main results}\label{sec:cone-results}

\begin{theorem}[No concentration in the cone]\label{thm:cone-noconc}
Almost surely, for every bounded $B\subset\mathcal C$,
\[\lim_{K\to\infty}F_K(B)=0,\qquad F_K(B):=\sup\{p_A(B):A\text{ ideal of }\mathbf X,\ |A|=K\}.\]
\end{theorem}

\begin{corollary}[Brightwell--{\L}uczak's question in the cone]\label{cor:cone-nohistory}
Almost surely, $\mathbf X$ carries no invariant history in the broad sense; in particular no order-invariant measure in the sense of~\cite{BL12}.
\end{corollary}

\begin{corollary}[Vanishing probability that the oldest point is born first]\label{cor:cone-oldest}
Let $x_0$ be the point of $\mathbf X$ with the smallest coordinate $z^0$. Almost surely, the probability that the first element of a uniform linear extension of $\mathbf X\cap s\diamond_0$ is $x_0$ tends to $0$, and so does the probability that it lies in $B$, for every bounded $B$.
\end{corollary}

\begin{theorem}[Angular law of the first born]\label{thm:cone-angular}
Let $\mathrm{vel}(z)=\mathbf z/z^0\in\overline{\mathbb B}$ be the velocity. For every continuous $f$ on $\overline{\mathbb B}$,
\[\int f(\mathrm{vel})\,dp_{\mathbf X\cap s\diamond_0}\longrightarrow\int_{S^k}f\,d\sigma\quad\text{in probability},\ s\to\infty,\]
with $\sigma$ the uniform probability on $S^k=\partial\mathbb B$.
\end{theorem}

\begin{corollary}[Escape to the null boundary]\label{cor:cone-escape}
Almost surely, for every $\delta>0$ and $T>0$, uniformly over ideals $A$ with $|A|\to\infty$: $p_A\{z^0-|\mathbf z|\ge\delta\}\to0$ and $p_A\{z^0\le T\}\to0$.
\end{corollary}

Theorem~\ref{thm:cone-noconc} and Corollaries~\ref{cor:cone-nohistory}, \ref{cor:cone-oldest} and~\ref{cor:cone-escape} are proved in \S\ref{sec:cone-ideals}, Theorem~\ref{thm:cone-angular} in \S\ref{sec:cone-angular}. In the language of Brightwell and {\L}uczak, Corollary~\ref{cor:cone-nohistory} says that, for almost every sprinkling of the light cone, there is no order-invariant measure; no assumption on a rule that would choose such a measure is needed. Bombelli, Henson and Sorkin~\cite[Theorem~1]{BHS09} had shown that there is no measurable equivariant map from sprinklings to the hyperboloid. Corollary~\ref{cor:cone-escape} says that, almost surely and uniformly over large ideals, the first born goes to infinity along the null boundary; Theorem~\ref{thm:cone-angular} adds that, in the expanding diamonds $s\diamond_0$ and in probability, its direction becomes uniform.

\subsection{Geometry of the cone}\label{sec:cone-geom}

\begin{lemma}[Causal order in hyperbolic coordinates]\label{lem:cone-G0}
(a) For $R,S>0$ and $x,y\in\mathbb H^m$, $Ry\preccurlyeq Sx$ if and only if $S\ge Re^{d(x,y)}$.
(b) For $e,f\in S^k$, $\cosh d(g_eo,g_fo)=1+\sinh^2\xi\,(1-e\cdot f)$.
(c) Let $\xi\ge2$ and $z$ have direction $U$ with $U\cdot e\ge-\frac12$; then $g_ez\in C_e:=\{\zeta\ge \xi-\ln4,\ \angle(U,e)\le8e^{-\xi}\}$.
(d) Let $\omega=\angle(U,e)$ and $\omega'=\angle(U(g_ez),e)$. If $\omega\le\varepsilon<1$, then $\zeta(g_ez)\ge \xi-\ln2$ and $\tan(\omega'/2)\le e^{-\xi}\tan(\omega/2)$.
(e) With $s_k(a)=\sigma\{U:\angle(U,e)\le a\}\le c_ka^k$ and $C_*:=c_k8^k$, $c_k=|S^{k-1}|/(k|S^k|)$: every $z$ lies in $C_e$ for $e$ in a set of $\sigma$-measure $\le C_*e^{-k\xi}$, and for every ball $B_H(i)$, $\sigma\{e:C_e\cap B_H(i)\ne\emptyset\}\le C_He^{-k\xi}$ uniformly in $i$.
\end{lemma}
\begin{proof}
(a) The vector $Sx-Ry$ lies in $\overline{\mathcal C}$ if and only if $q(Sx-Ry)\ge0$ and $Sx^0\ge Ry^0$. Since $q(Sx-Ry)=S^2+R^2-2RS\cosh d(x,y)$, the first condition means $S\ge Re^{d(x,y)}$ or $S\le Re^{-d(x,y)}$, and the second branch gives $Sx^0<Ry^0$ unless $d(x,y)=0$.

(b) The number $\cosh d(a,b)$ is the Minkowski product of $a,b\in\mathbb H^m$, and $g_eo=(\cosh\xi,\sinh\xi\,e)$, $g_fo=(\cosh\xi,\sinh\xi\,f)$, so $\cosh d(g_eo,g_fo)=\cosh^2\xi-\sinh^2\xi\,e\cdot f=1+\sinh^2\xi\,(1-e\cdot f)$.

(c) Write $z_\parallel=\mathbf z\cdot e$ and $\mathbf z_\perp=\mathbf z-z_\parallel e$, and primes for the components of $g_ez$. Since $z_\parallel\ge-\frac12|\mathbf z|\ge-\frac12z^0$, we get $z^{0\prime}=\cosh\xi\,z^0+\sinh\xi\,z_\parallel\ge z^0(\cosh\xi-\frac12\sinh\xi)\ge z^0e^\xi/4$ and $z'_\parallel=\sinh\xi\,z^0+\cosh\xi\,z_\parallel\ge z^0(e^\xi/4-e^{-\xi})\ge z^0e^\xi/8$ for $\xi\ge2$, while $\mathbf z'_\perp=\mathbf z_\perp$ and $|\mathbf z_\perp|<z^0$. Hence the angle between the direction of $g_ez$ and $e$ is at most $\tan^{-1}(8e^{-\xi})\le8e^{-\xi}$, and $e^{\zeta(g_ez)}\ge\cosh\zeta(g_ez)=z^{0\prime}/R\ge e^\xi/4$, since $z^0\ge R$.

(d) Now $z_\parallel\ge|\mathbf z|\cos\varepsilon>0$, so $z^{0\prime}\ge z^0\cosh\xi$, $\cosh\zeta(g_ez)\ge\cosh\xi$ and $\zeta(g_ez)\ge\xi$. Next, $\tan(\omega'/2)=|\mathbf z_\perp|/(|\mathbf z'|+z'_\parallel)$. At fixed $|\mathbf z|$ and $\omega$, $z'_\parallel>0$ and $|\mathbf z'|$ increase with $z^0\ge|\mathbf z|$, so the right side is largest for $z^0=|\mathbf z|$; for such a null vector, $z'_\parallel+|\mathbf z'|=|\mathbf z|e^\xi(1+\cos\omega)$ and $\tan(\omega'/2)=e^{-\xi}\tan(\omega/2)$ (the aberration formula).

(e) In polar coordinates on $S^k$ (with $|S^0|=2$ when $k=1$),
\[
s_k(a)=\frac{|S^{k-1}|}{|S^k|}\int_0^{\min(a,\pi)}\sin^{k-1}\phi\,d\phi\le c_ka^k,
\]
and $s_k(a)\sim c_ka^k$ as $a\downarrow0$. A point $z$ with direction $U$ lies in $C_e$ only if $\angle(U,e)\le8e^{-\xi}$, that is, for $e$ in the cap of radius $8e^{-\xi}$ around $U$, of measure at most $s_k(8e^{-\xi})\le C_*e^{-k\xi}$. For the second assertion (with $\xi\ge2$ as in (c)), let $y,y'\in B_H(i)$ have rapidities $\zeta,\zeta'\ge\xi-\ln4$ and directions at angle $\omega$. The hyperbolic law of cosines, $\cosh d(y,y')=\cosh(\zeta-\zeta')+\sinh\zeta\sinh\zeta'(1-\cos\omega)$, and $d(y,y')<2H$ give $1-\cos\omega\le(\cosh2H-1)/\sinh^2(\xi-\ln4)$, so $\omega\le C'_He^{-\xi}$. The directions of the points of $B_H(i)\cap\{\zeta\ge\xi-\ln4\}$ therefore lie in a cap of radius $C'_He^{-\xi}$, and $\{e:C_e\cap B_H(i)\ne\varnothing\}$ in the concentric cap of radius $(C'_H+8)e^{-\xi}$, of measure at most $C_He^{-k\xi}$ with $C_H=c_k(C'_H+8)^k$. If $B_H(i)\cap\{\zeta\ge\xi-\ln4\}=\varnothing$, the set is empty.
\end{proof}

With $\varepsilon\in(0,1)$ and $\xi\ge2$ as in (c), put $b_\xi=2e^{-\xi}\tan(\varepsilon/2)$, which bounds $\omega'$, and $E_e=\{\zeta\ge\xi-\ln2,\ \angle(U,e)\le b_\xi\}$. By (d), $g_ez\in E_e$ whenever $\angle(U(z),e)\le\varepsilon$, and, as in (e), each $z$ lies in $E_e$ for $e$ in a set of measure at most $s_k(b_\xi)$.

\subsection{Barrier and localization}\label{sec:cone-barrier}

The barrier rests on the first variation of $\mathcal S$ at the maximizer, which we state on the diamond.

\begin{lemma}[First variation on the diamond]\label{lem:cone-firstvar}
Let $p=\nabla\theta$ be the absolutely continuous part of the gradient of $\theta$ on $\diamond_0$. Then $q(p)>0$ almost everywhere and, for every $\phi\in\cM_{\diamond_0}$ (the non-decreasing functions $\diamond_0\to[0,1]$),
\[\int\frac{\langle p,\nabla\phi\rangle}{q(p)}\,d\mu\le1=\int\frac{\langle p,p\rangle}{q(p)}\,d\mu .\]
\end{lemma}
\begin{proof}
With $\rho=1/|\diamond_0|$, $\cS[\sigma]=\frac12\int\ln q(\nabla\sigma)\,d\mu$ up to an additive constant, and $\cS[\theta]$ is finite (Theorem~\ref{thm:diamondD}), so $q(p)>0$ almost everywhere. For $h\in(0,1]$, $u_h=(\theta+h\phi)/(1+h)\in\cM_{\diamond_0}$ and $\nabla u_h=(p+h\nabla\phi)/(1+h)$, so $\cS[u_h]\le\cS[\theta]$ reads
\[
\int\frac{\frac12\ln q(p+h\nabla\phi)-\frac12\ln q(p)}h\,d\mu\le\frac{\ln(1+h)}h .
\]
The function $h\mapsto\frac12\ln q(p+h\nabla\phi)$ is concave, since $\frac12\ln q$ is concave on the closed future cone, so the integrand is non-increasing in $h$; at $h=1$ it is non-negative, since $q(p+\nabla\phi)\ge q(p)$ for two covectors of the closed future cone; and as $h\downarrow0$ it increases to $\langle p,\nabla\phi\rangle/q(p)$. By monotone convergence, $\int\langle p,\nabla\phi\rangle/q(p)\,d\mu\le1$. The equality for $\phi=\theta$ holds since $\langle p,p\rangle=q(p)>0$ almost everywhere. No boundary condition is used; the same argument is used in the proof of Theorem~\ref{thm:diamondD}(iii).
\end{proof}

\begin{lemma}[Barrier]\label{lem:cone-barrier}
Let $0<a\le b$ with $1/a+m/b=2$ and $W=u^av^b$. Then $\theta\ge W$ a.e.\ on $\diamond_0$, and everywhere for the upper semicontinuous representative.
\end{lemma}

\emph{Computation.} For a radial, smooth, timelike $W$, the proof of Theorem~\ref{thm:diamondD}(iii) gives $\operatorname{div}\mathbf a(dW)=2^{1-D}r^{-k}L[W]$, with $r=|\mathbf z|=(v-u)/2$, $\mathbf a(p)=p^\sharp/q(p)$ and $L[W]=\partial_u((v-u)^k/W_u)+\partial_v((v-u)^k/W_v)$. For $W=u^av^b$,
\[
L[W]=\frac{(v-u)^k}W\Bigl[\frac1a+\frac1b-2+\frac{k(v/b-u/a)}{v-u}\Bigr]=\frac{(v-u)^{k-1}}W\cdot\frac{ku(D-2b)}b
\]
under $1/a+m/b=2$. Moreover $a\le b$ if and only if $1/a\ge1/b$, that is $2-m/b\ge1/b$, that is $b\ge D/2$. Hence $\operatorname{div}\mathbf a(dW)\le0$ off the axis $\{\mathbf z=0\}$. (The formula and the bracket were also checked symbolically, and the divergence formula in rational arithmetic for $D=3,4$, with the scripts of the deposit, Section~\ref{sec:method}; the proof does not use these checks.)

\begin{proof}
The idea is to test the first variation of Lemma~\ref{lem:cone-firstvar} against $\max(\theta,W-\varepsilon)$: since $W$ is a subsolution off the axis, the strict concavity of $\frac12\ln q$ forces $(W-\varepsilon-\theta)_+$ to vanish.

Fix $\varepsilon\in(0,1)$, put $\psi=(W-\varepsilon-\theta)_+$ and $E_+=\{\psi>0\}$.

\emph{Support.} Since $W\le u^a$ on $\diamond_0$, $\psi=0$ on $\{u<\varepsilon^{1/a}\}$. By Theorem~\ref{thm:diamondD}(iii), transported to $\diamond_0$, there is $\delta'>0$ with $\theta\ge1-\varepsilon$ on $\{u\ge\varepsilon^{1/a},\ v\ge1-\delta'\}$; as $W-\varepsilon\le1-\varepsilon$, $\psi=0$ there. So $\operatorname{supp}\psi\subset K_\varepsilon:=\{u\ge\varepsilon^{1/a},\ v\le1-\delta'\}$, a compact subset of $\diamond_0$ (it contains a closed segment of the axis, interior to $\diamond_0$, and avoids the tips and the corner sphere).

\emph{First variation.} The function $\max(\theta,W-\varepsilon)$ is non-decreasing for $\preccurlyeq$ ($W$ is, since $u$ and $v$ are) and takes values in $[0,1]$, so it lies in $\cM_{\diamond_0}$. Lemma~\ref{lem:cone-firstvar} gives, with $p=\nabla\theta$ and $q_0=\nabla W$,
\begin{equation}\label{eq:cone-fv}
\int_{E_+}\mathbf a(p)\cdot(q_0-p)\,d\mu\le0 .
\end{equation}
Here the absolutely continuous part of the gradient of $\max(\theta,W-\varepsilon)$ is $q_0$ almost everywhere on $E_+$ and $p$ almost everywhere elsewhere (\cite[Theorem~3.99]{AFP00}, as in the proof of Theorem~\ref{thm:comp}), and $d\mu=dz/|\diamond_0|$.

\emph{Testing the subsolution.} On $K_\varepsilon$, $u\ge\varepsilon^{1/a}>0$, so $W_u,W_v\ge c>0$, $q_0$ is future timelike and $\mathbf a(q_0)$ is bounded and continuous off the axis. Let $T_\varrho=\{|\mathbf z|<\varrho\}$, let $\chi\in C^1_c(\diamond_0)$, $0\le\chi\le1$, be equal to $1$ on a neighborhood of $K_\varepsilon$, and $\Omega=\operatorname{supp}\chi$. The field $\chi\mathbf a(q_0)$ is $C^1$ on $\diamond_0$ minus the axis and vanishes near $\partial\diamond_0$. The Gauss--Green formula in $BV$~\cite[Theorem~3.87]{AFP00}, applied to $\chi\mathbf a(q_0)$ (extended to a field in $C^1_c(\R^D)$ from a neighborhood of the closure of $\diamond_\varrho\cap\Omega$) on the Lipschitz domain $\diamond_\varrho=\{z:|\mathbf z|>\varrho\}\cap\mathcal Y$, with $\psi$ extended by $0$ off $\diamond_0$ (a $BV$ function, since $\operatorname{supp}\psi\subset K_\varepsilon$), where $\mathcal Y$ is an open cylinder with smooth boundary containing $\Omega$, whose only boundary part where the field does not vanish is $\partial T_\varrho$, gives
\[
\int\psi\operatorname{div}(\chi\mathbf a(q_0))\,dz=-\int\chi\mathbf a(q_0)\cdot dD\psi+\int_{\partial T_\varrho}\psi\chi\mathbf a(q_0)\cdot\nu\,d\mathcal H^{D-1}.
\]
On $\operatorname{supp}\psi\subset K_\varepsilon$, $\chi=1$ nearby, so the left side is $\int\psi\operatorname{div}\mathbf a(q_0)\le0$ and $\chi\mathbf a(q_0)=\mathbf a(q_0)$ under $D\psi$. The last term is $O(\varrho^k)$ (area of $\partial T_\varrho\cap\Omega$, $\psi\le1$, $\mathbf a(q_0)$ bounded on $K_\varepsilon$), which tends to $0$ since $k\ge1$. For the chain rule: $w=W-\varepsilon$ is locally Lipschitz on $\diamond_0$, axis included, $w-\theta\in BV_\mathrm{loc}(\diamond_0)$ and $D(w-\theta)=(q_0-p)\,dz-D^s\theta$. Vol'pert's chain rule~\cite[Theorem~3.99]{AFP00}, for $f(s)=s_+$, gives $D\psi=\one_{E_+}(q_0-p)\,dz+D^s\psi$ with $D^s\psi=-g\,\nu_\theta|D^s\theta|$, $0\le g\le1$, where $D^s\theta=\nu_\theta|D^s\theta|$ and $\nu_\theta$ is a covector in the future polar cone (the derivative of a non-decreasing function). Since $\mathbf a(q_0)$ is a future timelike vector, $\nu_\theta(\mathbf a(q_0))>0$, so $-\int\mathbf a(q_0)\cdot dD^s\psi=\int g\,\nu_\theta(\mathbf a(q_0))\,d|D^s\theta|\ge0$. (Here ``$\cdot$'' is the pairing of covectors and vectors, with no second use of the metric.) Letting $\varrho\downarrow0$,
\begin{equation}\label{eq:cone-sub}
\int_{E_+}\mathbf a(q_0)\cdot(q_0-p)\,dz\ge\int g\,\nu_\theta(\mathbf a(q_0))\,d|D^s\theta|\ge0 .
\end{equation}

\emph{Conclusion.} \eqref{eq:cone-fv} and~\eqref{eq:cone-sub} give $\int_{E_+}(\mathbf a(q_0)-\mathbf a(p))\cdot(q_0-p)\ge0$. On the open cone, $\mathbf a=\nabla(\frac12\ln q)$ and $\frac12\ln q$ is strictly concave: $h=\sqrt q$ is $1$-homogeneous and concave, the Hessian of $\ln h$ is $(hh''-h'\otimes h')/h^2$, and it is negative definite since $h''$ is non-positive with kernel $\R p$ and $h'\cdot p=h>0$. Moreover $q(p)>0$ almost everywhere (Lemma~\ref{lem:cone-firstvar}). So $(\mathbf a(q_0)-\mathbf a(p))\cdot(q_0-p)<0$ wherever $p\ne q_0$, hence $p=q_0$ almost everywhere on $E_+$, and then $g=0$ $|D^s\theta|$-almost everywhere. Thus $D\psi=0$ on $\diamond_0$ minus the axis. The axis has dimension $1<D-1$, so it is $\mathcal H^{D-1}$-null and $|D\psi|$ does not charge it~\cite[Lemma~3.76]{AFP00}: $D\psi=0$ on the connected set $\diamond_0$, and $\psi$ is constant, hence zero since its support is compact. So $\theta\ge W-\varepsilon$ almost everywhere; let $\varepsilon\downarrow0$. Since $W$ is continuous, the inequality holds everywhere for the upper semicontinuous representative.
\end{proof}

Numerical check (status N): on the numerical solutions of the diamond problem computed by the finite-difference solver of the deposit ($D=3,4$, grid step $1/n$ with $n\le160$, that is, up to $161$ nodes per direction), $\theta\ge u^av^b$ at every node for $40$ admissible pairs $(a,b)$, from $a=b=D/2$ to $b=20D$ (deposit, Section~\ref{sec:method}; this check is not used in the proof).

\begin{corollary}[Localization]\label{cor:cone-loc}
(a) With $\alpha=D/2+\sqrt m$, for every $H$, $\mu(B_H(o)\mid L_t)\le C_{H,D}\,t^{D/\alpha-1}\to0$ as $t\downarrow0$.
(b) On $L_t$, $\zeta/\ln(1/t)\to k/(4m)$ in $\mu(\cdot\mid L_t)$-probability as $t\downarrow0$. (Part~(b) locates the early region and is not used below.)
\end{corollary}
\begin{proof}
(a) Take $a=(1+\sqrt m)/2$ and $b=\sqrt m\,a$: then $1/a+m/b=2$, $a\le b$, and $W=u^av^b=R^{a+b}e^{(b-a)\zeta}=R^\alpha e^{k\zeta/2}$. By Lemma~\ref{lem:cone-barrier}, $L_t\cap B_H(o)\subset\{W\le t\}\cap B_H(o)\subset\{R\le t^{1/\alpha}\}\cap B_H(o)$ up to a null set, a set of volume $\mathrm{vol}(B_H(o))\,t^{D/\alpha}/D$. Since $\mu(L_t)=t$, $\mu(B_H(o)\mid L_t)\le C_{H,D}t^{D/\alpha-1}$, and $D/\alpha-1>0$ if and only if $D^2>4(D-1)$, that is $(D-2)^2>0$.

(b) Put $P=-\ln u$ and $Q=-m\ln v$. On $\diamond_0$, $P\ge Q/m>0$, and the density of $(P,Q)$ under $\mu$ is $De^{-P-Q}(1-e^{-P+Q/m})^k\le De^{-P-Q}$ (the density of $\mu$ with respect to $du\,dv\,d\sigma(U)$ is $mD(v-u)^k$). For fixed $(P,Q)$ with $P\ge Q/m$, the pair $a=(1+\sqrt{Q/P})/2$, $b=m(1+\sqrt{P/Q})/2$ satisfies $1/a+m/b=2$, and $a\le b$ if and only if $\sqrt{Q/P}\le m$, which follows from $Q\le mP$; it gives $-\ln W=aP+bQ/m=(\sqrt P+\sqrt Q)^2/2$. Applying Lemma~\ref{lem:cone-barrier} to a countable dense set of admissible pairs and using the continuity in $(a,b)$, $-\ln\theta\le(\sqrt P+\sqrt Q)^2/2$ almost everywhere on $\diamond_0$. Put $\varsigma=\ln(1/t)$. On $L_t$, $(\sqrt P+\sqrt Q)^2/2\ge\varsigma$, that is $P+Q\ge\varsigma+(\sqrt P-\sqrt Q)^2/2\ge\varsigma$. Then $\mu(L_t\cap\{P+Q>\varsigma+r\})\le\iint_{P+Q>\varsigma+r}De^{-P-Q}\,dP\,dQ=D(1+\varsigma+r)e^{-\varsigma-r}$ and $\mu(L_t)=e^{-\varsigma}$, so $\mu(P+Q>\varsigma+r\mid L_t)\le D(1+\varsigma+r)e^{-r}$. With $r=2\ln\varsigma$: with conditional probability tending to $1$, $P+Q\in[\varsigma,\varsigma+2\ln\varsigma]$ and $(\sqrt P-\sqrt Q)^2\le4\ln\varsigma$, so $P/\varsigma\to\frac12$, $Q/\varsigma\to\frac12$, and $\zeta/\varsigma=(P-Q/m)/(2\varsigma)\to(1-1/m)/4=k/(4m)$.
\end{proof}

\subsection{Polarization and the boosted domain}\label{sec:cone-polar}

\begin{lemma}[Polarization]\label{lem:cone-polar}
For $R>0$ and $d(o,y)<d(o,y')$, $\theta(Ry)\le\theta(Ry')$ (u.s.c.\ representative, $\theta:=1$ off $\diamond_0$). Hence, for $0<t<1$ and up to a null set, $L_t=\{R<R_t(\zeta)\}$ with $R_t:[0,\infty)\to(0,1]$ non-increasing and $\ln R_t$ $1$-Lipschitz.
\end{lemma}
\begin{proof}
Extend $\theta$ by $1$ on $\mathcal C\setminus\diamond_0$; since $\diamond_0$ is a down-set of $\mathcal C$, the resulting function $\tau$ is non-decreasing on $\mathcal C$. Let $P$ be a totally geodesic hyperplane of $\mathbb H^m$ not containing $o$ and $\mathcal T$ the corresponding reflection (a linear Lorentz reflection in a timelike hyperplane of $\R^{1,m}$; it preserves $\mathcal C$, $\preccurlyeq$, $R$ and Lebesgue measure); let $H_+$ be the open half-space (the cone over the hyperbolic half-space) containing $o$ and $H_-=\mathcal TH_+$. The polarization of $\tau$ is $\tau^P=\min(\tau,\tau\circ\mathcal T)$ on $H_+$, $\max(\tau,\tau\circ\mathcal T)$ on $H_-$ and $\tau$ on $P$.

\emph{The polarized profile $\tau^P$ is non-decreasing.} If $z\preccurlyeq z'$ lie on the same side, then $\mathcal Tz\preccurlyeq\mathcal Tz'$, and the minimum (or maximum) of two non-decreasing functions is non-decreasing. If $z\in H_+$ and $z'\in H_-$, then $\min(\tau z,\tau\mathcal Tz)\le\tau z\le\tau z'\le\max(\tau z',\tau\mathcal Tz')$. If $z=Ry\in H_-$ and $z'=Sx\in H_+$, it suffices that $z\preccurlyeq\mathcal Tz'$ and $\mathcal Tz\preccurlyeq z'$, the other two comparisons being $z\preccurlyeq z'$ and $\mathcal Tz\preccurlyeq\mathcal Tz'$. Since $x$ and $y$ lie on either side of $P$, $d(\mathcal Tx,y)\le d(x,y)$: the geodesic segment $[x,y]$ meets $P$ at a point $w$, and $d(\mathcal Tx,y)\le d(\mathcal Tx,w)+d(w,y)=d(x,y)$. By Lemma~\ref{lem:cone-G0}(a), $S\ge Re^{d(x,y)}\ge Re^{d(\mathcal Tx,y)}$, so $z\preccurlyeq\mathcal Tz'$; likewise $\mathcal Tz\preccurlyeq z'$. Points of $P$ are treated in the same way.

\emph{The polarized profile equals $1$ off $\diamond_0$.} At fixed $R$, the section of $\diamond_0$ is the ball $\{d(o,\cdot)<-\ln R\}$. If $z\notin\diamond_0$ and $\mathcal Tz\notin\diamond_0$, then $\tau^P(z)=1$. If $z\notin\diamond_0$ and $\mathcal Tz\in\diamond_0$, then $d(o,\mathcal Tz)<d(o,z)$, so $z\in H_-$ (of a pair of reflected points, the one closer to $o$ lies on the side of $o$) and $\tau^P(z)=\max(1,\cdot)=1$. Hence $\tau^P|_{\diamond_0}\in\cM_{\diamond_0}$, and if $z\in\diamond_0$, $\mathcal Tz\notin\diamond_0$, then $\tau^P(z)=\min(\tau(z),1)=\tau(z)$.

\emph{The functional $\cS$ is unchanged.} The functional $\cS$ depends only on the absolutely continuous part $\nabla$ of the gradient. On $\diamond_0\setminus\mathcal T\diamond_0$, $\tau^P=\tau$, and two $BV$ functions that agree on a measurable set have almost everywhere the same approximate gradient there. On the $\mathcal T$-invariant set $\diamond_0\cap\mathcal T\diamond_0$, split $H_+$ (the hyperplane $P$ is null) into $E_1=\{\tau<\tau\circ\mathcal T\}$, $E_2=\{\tau>\tau\circ\mathcal T\}$ and $E_3=\{\tau=\tau\circ\mathcal T\}$. On $E_1\cap H_+$, $\tau^P=\tau$ at $z$ and at $\mathcal Tz$. On $E_2\cap H_+$, $\tau^P=\tau\circ\mathcal T$ at $z$ and at $\mathcal Tz$; since $\nabla(\tau\circ\mathcal T)(z)=\mathcal T^*\nabla\tau(\mathcal Tz)$ and $h(\mathcal T^*p)=h(p)$ for $h=\sqrt q$, the change of variables $z\mapsto\mathcal Tz$, of Jacobian $1$, preserves $\int\ln h$. On $E_3$, $\nabla\tau=\nabla(\tau\circ\mathcal T)$ almost everywhere. Summing, $\int_{\diamond_0\cap\mathcal T\diamond_0}\ln h(\nabla\tau^P)=\int_{\diamond_0\cap\mathcal T\diamond_0}\ln h(\nabla\tau)$. (Possible jumps of $\tau^P$ across $P$ belong to the singular part, which does not count.)

\emph{Uniqueness.} By Theorem~\ref{thm:diamondD}(i), $\tau^P=\theta$ almost everywhere on $\diamond_0$. So $\tau(z)\le\tau(\mathcal Tz)$ for almost every $z\in H_+\cap\diamond_0\cap\mathcal T\diamond_0$, and trivially if $\mathcal Tz\notin\diamond_0$. For the upper semicontinuous representative $\bar\theta(z)=\lim_{r\downarrow0}\operatorname{ess\,sup}_{B(z,r)}\tau$: $\mathcal T$ being a linear diffeomorphism, $\mathcal TB(z,r)\subset B(\mathcal Tz,\|\mathcal T\|r)$, whence $\bar\theta(z)\le\bar\theta(\mathcal Tz)$ for every $z\in H_+$ in the interior of $\diamond_0$. Given $y,y'$ with $d(o,y)<d(o,y')$, the bisector $P$ of $y,y'$ does not contain $o$, $o$ lies on the side of $y$, and $\mathcal T(Ry)=Ry'$; hence $\theta(Ry)\le\theta(Ry')$.

\emph{The form of $L_t$.} At fixed $R$, $\theta(R\,\cdot)$ is a non-decreasing function of $\zeta=d(o,\cdot)$; at fixed $y$, $\theta(\cdot\,y)$ is non-decreasing in $R$, since $u$ and $v$ are. Put $R_t(\zeta)=\sup\{R:\theta(Ry_\zeta)\le t\}$, where $y_\zeta$ is at distance $\zeta$ from $o$ (the value does not depend on the choice). \emph{Positivity}: the equality $\mu(L_t)=t>0$ provides a point $Ry\in L_t$, and by radial monotonicity $\theta(Ro)\le\theta(Ry)\le t$, so $R_t(0)\ge R>0$, and $R_t(\zeta)\ge R_t(0)e^{-\zeta}>0$ by the Lipschitz argument below. Then $\{R<R_t(\zeta)\}\subset L_t\subset\{R\le R_t(\zeta)\}$, and the difference, contained in the graph $\{R=R_t(\zeta)\}$, is null by Fubini's theorem (at most one radius per direction). The function $R_t$ is non-increasing by the monotonicity in $\zeta$. If $R<R_t(\zeta)e^{-\xi}$, then $(R,y_{\zeta+\xi})\preccurlyeq(Re^\xi,y_\zeta)$ by Lemma~\ref{lem:cone-G0}(a) (on a geodesic from $o$, $d(y_\zeta,y_{\zeta+\xi})=\xi$), and the latter point lies in $L_t$; $L_t$ being a down-set, $R_t(\zeta+\xi)\ge R_t(\zeta)e^{-\xi}$, so $\ln R_t$ is $1$-Lipschitz.
\end{proof}

Numerical check (status N): on the same finite-difference solutions ($D=3,4$, $n=40,80,160$), with $\theta$ interpolated bilinearly at $200$ equally spaced rapidities on each of $37$ curves $R=\text{const}$, $0.05\le R\le0.95$, the radial monotonicity holds up to interpolation artifacts. The negative increments are at most $10^{-5}$ in absolute value ($9.4\cdot10^{-6}$ at worst, for $D=4$, $n=40$); their number decreases as the resolution increases ($49$, $26$, $14$ for $D=3$ and $116$, $62$, $31$ for $D=4$, out of $7363$ steps), while their largest size decreases for $D=4$ but not monotonically for $D=3$ (deposit, Section~\ref{sec:method}; not used in the proof).

\begin{lemma}[Boosted domain]\label{lem:cone-J}
For $\xi>0$, $J_{t,\xi}:=\{R<R_t(\zeta+\xi)\}$ is a rotation-invariant down-set, $J_{t,\xi}\subset L_t$, $g_eJ_{t,\xi}\subset L_t$ for every $e$, and $\varkappa:=|J_{t,\xi}|/|L_t|\le e^{-k\xi}$, with $\varkappa\to e^{-k\xi}$ as $t\downarrow0$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:cone-polar}, $R_t$ is non-increasing and $\ln R_t$ is $1$-Lipschitz. \emph{Down-set.} If $Ry\preccurlyeq Sx$ with $S<R_t(d(o,x)+\xi)$, then $R\le Se^{-d(x,y)}<R_t(d(o,x)+\xi)e^{-d(x,y)}\le R_t(d(o,y)+\xi)$, by the Lipschitz property of $\ln R_t$ and $|d(o,x)-d(o,y)|\le d(x,y)$. Rotation invariance is clear, and $J_{t,\xi}\subset L_t$ because $R_t$ is non-increasing. For $z=Ry\in J_{t,\xi}$, $g_ez=R\,g_ey$ and $d(o,g_ey)=d(g_e^{-1}o,y)\le\xi+\zeta$, so $R<R_t(\zeta+\xi)\le R_t(d(o,g_ey))$ and $g_ez\in\{R<R_t(\zeta)\}\subset L_t$.

\emph{Volume.} In the hyperbolic coordinates, $|J_{t,\xi}|=\int d\Omega\int\sinh^k\zeta\,R_t(\zeta+\xi)^D/D\,d\zeta=\int d\Omega\int_{\zeta'\ge\xi}\sinh^k(\zeta'-\xi)\,R_t(\zeta')^D/D\,d\zeta'$ and $|L_t|=\int d\Omega\int\sinh^k\zeta'\,R_t(\zeta')^D/D\,d\zeta'$, so $\varkappa=\E\bigl[(\sinh((\zeta-\xi)_+)/\sinh\zeta)^k\bigm|L_t\bigr]$, under the law of $\zeta$ for $\mu(\cdot\mid L_t)$. The integrand lies in $[0,e^{-k\xi}]$, since $\sinh(\zeta-\xi)\le e^{-\xi}\sinh\zeta$, and tends to $e^{-k\xi}$ as $\zeta\to\infty$; by Corollary~\ref{cor:cone-loc}(a), $\zeta\to\infty$ in $\mu(\cdot\mid L_t)$-probability as $t\downarrow0$, whence $\varkappa\to e^{-k\xi}$.
\end{proof}

\subsection{Decorrelation of boosted observations}\label{sec:cone-cov}

The proof uses one fact of hyperbolic geometry.

\emph{Bisector criterion.} Let $c,c'\in\mathbb H^m$, $r=d(c,c')>0$, and $H_{c'}$ the closed half-space bounded by their bisector on the side of $c'$. If $y$ is at distance $l$ from $c$, in a direction at angle $\omega$ with the geodesic from $c$ to $c'$, then $y\in H_{c'}$ if and only if $\tanh l\cos\omega\ge\tanh(r/2)$. Indeed, let $x$ be the signed abscissa of the orthogonal projection of $y$ on the oriented geodesic from $c$ to $c'$; the right triangle gives $\tanh x=\tanh l\cos\omega$, and $y\in H_{c'}$ if and only if $x\ge r/2$. In particular $y\in H_{c'}$ forces $\cos\omega\ge\tanh(r/2)$.

\begin{lemma}[Decorrelation]\label{lem:cone-cov}
(a) Let $J\subset\mathcal C$ be a Borel set of finite volume, invariant under the rotations fixing $o$, $F(\mathbf X):=\int U\,dp_{\mathbf X\cap J}$ ($F=0$ if $\mathbf X\cap J=\emptyset$), and $Z:=\int_{S^k}e\cdot F(g_e^{-1}\mathbf X)\,d\sigma(e)$. Then
\[\E Z^2\le\iint\min\bigl\{1,2\sigma(U_1\ge\tanh(r_{e,f}/2))^{1/2}\bigr\}\,d\sigma(e)\,d\sigma(f)=:\varpi_k(\xi),\]
where $\cosh r_{e,f}=1+\sinh^2\xi\,(1-e\cdot f)$,
and $\varpi_k(\xi)\to0$ as $\xi\to\infty$. The bound depends neither on $J$ nor on its scale.

(b) For $j\ge0$ let $F^{(j)}(\mathbf X):=\int U^{\otimes j}\,dp_{\mathbf X\cap J}-\E[\,\cdot\,]$ (tensors of $(\R^m)^{\otimes j}$, Hilbert--Schmidt norm $\le1$ before centering; $j=0$ gives the centered scalar $\one\{\mathbf X\cap J\ne\emptyset\}-\P(\mathbf X\cap J\ne\emptyset)$), and for bounded measurable $f$ on $S^k$ let $Z^{(j)}:=\int f(e)\langle F^{(j)}(g_e^{-1}\mathbf X),e^{\otimes j}\rangle\,d\sigma(e)$. Then $\E(Z^{(j)})^2\le\|f\|_\infty^2\varpi_k(\xi)$.
\end{lemma}
\begin{proof}
\emph{Equivariance.} For a rotation $\varrho$ fixing $o$, $\varrho\mathbf X$ has the law of $\mathbf X$ and $F(\varrho\mathbf X)=\varrho F(\mathbf X)$, since $\varrho$ preserves $J$ and the order and transports the direction. Hence $\E F=\varrho\,\E F$ for every $\varrho$, and $\E F=0$ since $m\ge2$. Also $|F|\le1$.

\emph{Covariance identity.} Every $G\in L^2(\P_{\mathbf X})$ satisfies
\[
\operatorname{Cov}(G,G')=\sum_{j\ge1}\frac1{j!}\langle T_jG,T_jG'\rangle_{L^2(\mathcal C^j)},
\]
with $T_jG=\E\,\mathcal D^jG$ and $\mathcal D$ the difference operator: this is the Fock space representation of Last and Penrose (Lemma~\ref{lem:fock}; \cite[Theorem~1.1, (1.5)]{LP11}); only this identity is used. For a measure-preserving bijection $\phi$ of $\mathcal C$, $T_j(G\circ\phi^{-1})(x_1,\dots,x_j)=T_jG(\phi^{-1}x_1,\dots,\phi^{-1}x_j)$, because $\mathcal D_x(G\circ\phi^{-1})(\mathbf X)=(\mathcal D_{\phi^{-1}x}G)(\phi^{-1}\mathbf X)$ and $\phi^{-1}\mathbf X$ has the law of $\mathbf X$. Applied coordinatewise to $F$, this gives vector kernels $F_j=T_jF/j!$ with $F_j(\varrho x_1,\dots,\varrho x_j)=\varrho F_j(x_1,\dots,x_j)$.

\emph{Majorant.} Put $M(x)^2=\sum_{j\ge1}j!\int_{\mathcal C^{j-1}}|F_j(x,x_2,\dots,x_j)|^2\,dx_2\cdots dx_j$. Then $\int M^2=\sum_jj!\|F_j\|^2=\E|F|^2\le1$ and, for each rotation $\varrho$, $M\circ\varrho=M$ almost everywhere (kernels are $L^2$ classes). Replace $M^2$ by its average $\int_{SO(m)}M^2\circ\varrho\,d\varrho$ over Haar measure: by Fubini's theorem on $SO(m)\times\mathcal C$ the new $M$ equals the old one almost everywhere, has the same integral, and is radial at every point, a function of $(R,d(o,y))$ only.

\emph{Covariance of two boosted observations.} For $e,f\in S^k$, $G_e=e\cdot F(g_e^{-1}\mathbf X)$ has kernels $e\cdot F_j(g_e^{-1}\cdot)$, of modulus at most $|F_j(g_e^{-1}\cdot)|$. By the symmetry of the kernels and the Cauchy--Schwarz inequality, on the last $j-1$ variables and then over $j$,
\begin{align*}
|\operatorname{Cov}(G_e,G_f)|&\le\sum_jj!\int dx_1\int|F_j(g_e^{-1}x_1,\dots)|\,|F_j(g_f^{-1}x_1,\dots)|\,dx_2\cdots dx_j\\
&\le\int M_e(x)M_f(x)\,dx,
\end{align*}
with $M_e=M\circ g_e^{-1}$ (after the Cauchy--Schwarz inequality in $(x_2,\dots,x_j)$, each factor reduces to $M$ by the change of variables $g_e$, resp.\ $g_f$, of Jacobian $1$, in these variables). At fixed $R$, $M_e$ is radial around $c=g_eo$ and $M_f$ around $c'=g_fo$. Let $H_{c'}$ be as above and $H_c$ the other half-space. In polar coordinates $(l,\omega)$ around $c$, at each radius $l$ the fraction of the sphere lying in $H_{c'}$ is $\sigma\{\tanh l\cos\omega\ge\tanh(r/2)\}\le\sigma\{U_1\ge\tanh(r/2)\}$, by the bisector criterion; hence $\int_{H_{c'}}M_e^2\le\sigma\{U_1\ge\tanh(r/2)\}$, and likewise $\int_{H_c}M_f^2\le\sigma\{U_1\ge\tanh(r/2)\}$. The Cauchy--Schwarz inequality on each half-space gives
\[\int M_eM_f\le\Bigl(\int_{H_{c'}}M_e^2\Bigr)^{1/2}+\Bigl(\int_{H_c}M_f^2\Bigr)^{1/2}\le2\sigma\{U_1\ge\tanh(r/2)\}^{1/2}.\]

\emph{Conclusion.} Since $\E G_e=0$, we have $\E Z^2=\iint\operatorname{Cov}(G_e,G_f)\,d\sigma(e)\,d\sigma(f)$, and $|\operatorname{Cov}|\le1$, which gives the bound. By Lemma~\ref{lem:cone-G0}(b), $r_{e,f}\to\infty$ for $e\ne f$ as $\xi\to\infty$, and $\sigma\{U_1\ge x\}\to0$ as $x\uparrow1$; the diagonal is $\sigma\otimes\sigma$-null, so $\varpi_k(\xi)\to0$ by dominated convergence.

(b) The same argument applies to $F^{(j)}$ and $Z^{(j)}$: rotations act orthogonally on tensors, the functional is centered and rotation equivariant, and $M$ is again radial; the factor $f(e)$ contributes $\|f\|_\infty^2$.
\end{proof}

\subsection{From sublevel sets to the diamond}\label{sec:cone-transfer}

\begin{lemma}[Transfer]\label{lem:cone-transfer}
For fixed $t\in(0,1)$ and $A_s:=\mathbf X\cap sL_t$, $\E\|p_{\mathbf X\cap s\diamond_0}-p_{A_s}\|\to0$ as $s\to\infty$.
\end{lemma}
\begin{proof}
The idea is that, by the concentration of the labels in the diamond, most points of $\mathbf X\cap s\diamond_0$ below the level $t$ of $\theta$ belong to the prefix of length $tN$ of the extension; the prefix and $A_s$ then share most of their points, and Corollary~\ref{cor:contraction} compares the laws of their first elements.

\emph{Inputs.} (i) Corollary~\ref{cor:diamondconc}, transported to $\diamond_0$ (it is Theorem~\ref{thm:N}(b) for this causally convex region with $\rho=1/|\diamond_0|$): for $N$ i.i.d.\ uniform points of $\diamond_0$ and every $\varkappa>0$ there is $c_\varkappa>0$ such that, almost surely for $N$ large, $\P[\|\tau_\lambda-\theta\|_{L^1(\diamond_0)}\ge\varkappa\mid X_N]\le e^{-c_\varkappa N}$, with $\lambda$ uniform labels on the order polytope; no regularity of the profile is required. (ii) The upper bound of Lemma~\ref{lem:Q}, which needs no set in the past of $x$: for $x\in X_N$ and a cube $B^+\subset J^+(x)\cap\diamond_0$ of volume $v$, $\lambda_x\le\sup_{B^+}\theta+\|\tau_\lambda-\theta\|_1/v$. (iii) The decomposition into ranks and labels (Lemma~\ref{lem:labels-ranks}) and the Dvoretzky--Kiefer--Wolfowitz inequality~\cite{Mas90}, to pass from labels to ranks. The $L^1$ norm is that of Lebesgue measure on $\diamond_0$, as in (ii).

Fix $0<s'<t$, $\alpha\in(0,\frac12)$ and the down-set $K=L_{s'}\cap\{v\le1-\alpha\}$. For $r>0$ let $Q_r(x)$ be the cube of side $r$ centered at $x+c_Qr\,e_0$, $c_Q=(1+\sqrt m)/2$, contained in $J^+(x)$ (as after Lemma~\ref{lem:Q}); for $r\le r_\alpha$, $Q_r(x)\subset\diamond_0$ for every $x\in K$, since $u$ and $v$ increase by $O(r)\le\alpha/2$. Put $\omega_r(x)=\sup_{\bar Q_r(x)}\theta$ and $G_r=\{x\in K:\omega_r(x)<(s'+t)/2\}$. The map $x\mapsto\omega_r(x)$ is upper semicontinuous on $\{v<1-\alpha/2\}\cap\diamond_0$ (a supremum of an upper semicontinuous function over the translates of a compact set), and $K$ is Borel ($L_{s'}$ is a $G_\delta$), so $G_r$ is Borel. As $r\downarrow0$ the cube shrinks to $x$, and since $\theta$ is the upper semicontinuous representative, $\limsup_{r\downarrow0}\omega_r(x)\le\theta(x)\le s'<(s'+t)/2$ for every $x\in K$. So $\one_{K\setminus G_r}\to0$ pointwise and $|K\setminus G_r|\to0$ by dominated convergence; no continuity of $\theta$ is needed.

Bring $\mathbf X\cap s\diamond_0$ back to $\diamond_0$ by the dilation of ratio $1/s$; given $N:=|\mathbf X\cap s\diamond_0|$, these are $N$ i.i.d.\ uniform points, and $N$ is Poisson of mean $n=s^D|\diamond_0|$. Take $\varkappa=r^D(t-s')/8$. On $\{\|\tau_\lambda-\theta\|_1<\varkappa\}$, each point $x$ of the sample in $G_r$ has $\lambda_x<(s'+t)/2+(t-s')/8$. On the event that the Dvoretzky--Kiefer--Wolfowitz deviation is less than $(t-s')/8$, $\mathrm{rank}(x)/N<t-(t-s')/4$, so $\mathrm{rank}(x)<\lfloor tN\rfloor$ as soon as $N\ge4/(t-s')$, and $x\in D_s$. Here $D_s$ is the prefix of length $d(N)=\max(1,\lfloor tN\rfloor)$ of a uniform linear extension of $\mathbf X\cap s\diamond_0$ if $N\ge1$, and $D_s=\varnothing$ if $N=0$ (Lemma~\ref{lem:prefixes} requires prefixes of length at least $1$). The probability of the complementary event is at most $\P(N<n/2)+\sup_{N'\ge n/2}b_{N'}+e^{-cn}$, where $b_{N'}=\P(\|\tau_\lambda-\theta\|_1\ge\varkappa$, $N'$ points$)\to0$ by dominated convergence from the almost sure statement (i).

Let $Y=D_s\cap A_s$, an intersection of two down-sets of $\mathbf X$ ($D_s$ is a prefix of an ideal), hence a down-set, possibly empty. Let $\Omega_s$ be the intersection of the good event above with $\{|A_s|\ge1,\ |D_s|\ge1\}$. On $\Omega_s$, $Y\supset\mathbf X\cap sG_r$, and Corollary~\ref{cor:contraction}, applied to the nested non-empty ideals $Y\subset D_s$ and $Y\subset A_s$ (if $Y=\varnothing$ the inequality is trivial, its right side being $2$), gives
\[\|p_{D_s}-p_{A_s}\|\le(1-|Y|/|D_s|)+(1-|Y|/|A_s|).\]
Off $\Omega_s$, bound the total variation by $1$; $\P(\Omega_s^c)\to0$, since $\P(A_s=\varnothing)=e^{-tn}$, $\P(N=0)=e^{-n}$ and the good event has probability tending to $1$. In probability (by the Poisson variance, without monotonicity in $s$), $|\mathbf X\cap sG_r|/n\to\mu(G_r)$, $|D_s|/n\to t$ and $|A_s|/n\to t$. By Lemma~\ref{lem:prefixes}, $p_{\mathbf X\cap s\diamond_0}=\E[p_{D_s}\mid\mathbf X]$ on $\{N\ge1\}$ (both sides vanish on $\{N=0\}$), and the total variation is convex; by boundedness,
\[\limsup_{s\to\infty}\E\|p_{\mathbf X\cap s\diamond_0}-p_{A_s}\|\le2\bigl(1-\mu(G_r)/t\bigr).\]
Finally $\mu(G_r)\ge\mu(K)-|K\setminus G_r|/|\diamond_0|\ge s'-\mu\{v>1-\alpha\}-|K\setminus G_r|/|\diamond_0|$. Let $r\downarrow0$, then $\alpha\downarrow0$, then $s'\uparrow t$.
\end{proof}

\begin{proposition}[A fixed fraction escapes every ball]\label{prop:cone-escape-ball}
(a) There is $c=c(D)>0$ (one may take $c=1/(64C_*)$) such that for every $H>0$,
\[\P\Bigl\{\sup_{i\in\mathbb H^m}p_{\mathbf X\cap s\diamond_0}(B_H(i))\ge1-c\Bigr\}\to0\qquad(s\to\infty,\ s\text{ real}).\]
(b) For $x\in\mathbb H^m$ let $A_x^{(\ell)}$ be the set of the first $\ell$ points of $\mathbf X$ entering the increasing diamonds $J^-(Sx)\cap\mathcal C$, $S\uparrow$ (an ideal; entry times are a.s.\ distinct for a.e.\ $x$). Then $\P\{\sup_ip_{A_o^{(\ell)}}(B_H(i))\ge1-c/2\}\to0$ as $\ell\to\infty$.
\end{proposition}
\begin{proof}
The idea is to compare $A$, for each direction $e$, with its boosted sub-ideal $A_e$: by Lemma~\ref{lem:monotone-mass} the mass of $A$ dominates that of $A_e$; the first element of $A_e$ falls in the set $C_e$ with a probability bounded below, by the decorrelation of Lemma~\ref{lem:cone-cov}; and few sets $C_e$ meet a given ball (Lemma~\ref{lem:cone-G0}(e)). Integrating over $e$ and using Lemma~\ref{lem:cone-transfer} gives~(a).

Fix $H$ and $\epsilon_0\in(0,1)$, and choose, in this order: $\xi\ge2$ with $C_He^{-k\xi}\le1/12$ (Lemma~\ref{lem:cone-G0}(e)) and $\varpi_k(\xi)\le\epsilon_0/64$, so that $\P(Z<-1/8)\le64\,\E Z^2\le\epsilon_0$ uniformly in $t$ and $s$ (Lemma~\ref{lem:cone-cov}); then $t\in(0,1)$ with $\varkappa=|J_{t,\xi}|/|L_t|\ge e^{-k\xi}/2$ (Lemma~\ref{lem:cone-J}); then $s$ large. Write $J=J_{t,\xi}$, $A=\mathbf X\cap sL_t$, $d_s=s^D|L_t|$, and, for $e\in S^k$, $A_e=\mathbf X\cap s\,g_eJ=g_e(g_e^{-1}\mathbf X\cap sJ)$, $F_e=F(g_e^{-1}\mathbf X)$ with $F(\mathbf X)=\int U\,dp_{\mathbf X\cap sJ}$ (Lemma~\ref{lem:cone-cov} for the rotation-invariant set $sJ$), and $b_e=(1+2e\cdot F_e)/3$.

\emph{Mass in $C_e$.} The first born of $A_e$ is the image under $g_e$ of that of $g_e^{-1}\mathbf X\cap sJ$; if its direction $U$ satisfies $U\cdot e\ge-\frac12$, it is sent into $C_e$ (Lemma~\ref{lem:cone-G0}(c)). With $x\le-\frac12+\frac32\one_{x\ge-1/2}$ on $[-1,1]$, $e\cdot F_e\le-\frac12+\frac32p_{A_e}(C_e)$ if $A_e\ne\varnothing$, whence $|A_e|\,p_{A_e}(C_e)\ge|A_e|\,b_e$ (trivially if $A_e=\varnothing$).

\emph{Monotone mass.} We have $g_eJ\subset L_t$, so $A_e\subset A$ are nested ideals and $r_{A_e}(S)\le r_A(S)$ for every $S$ (Lemma~\ref{lem:monotone-mass}). For $B=B_H(i)$ and $e\notin E_B:=\{e:C_e\cap B\ne\varnothing\}$, $C_e\subset B^c$, so $|A|\,p_A(C_e\cap B^c)\ge|A_e|\,b_e$.

\emph{Integration in $e$.} By Lemma~\ref{lem:cone-G0}(e) and Fubini's theorem, $\int_{E_B^c}p_A(C_e\cap B^c)\,d\sigma(e)\le C_*e^{-k\xi}p_A(B^c)$. On the other hand, with $|b_e|\le1$ and $\int b_e\,d\sigma=(1+2Z)/3$,
\[\int_{E_B^c}|A_e|\,b_e\,d\sigma\ge d_s\varkappa(1+2Z)/3-d_s\varkappa\,\sigma(E_B)-2\int\bigl||A_e|-d_s\varkappa\bigr|\,d\sigma(e).\]
Hence, simultaneously for all balls $B=B_H(i)$,
\begin{equation}\label{eq:cone-escape}
C_*e^{-k\xi}\frac{|A|}{d_s}\,p_A(B^c)\ge\varkappa\Bigl[\frac{1+2Z}3-C_He^{-k\xi}\Bigr]-2\Xi_s,
\end{equation}
where $\Xi_s:=\int\bigl||A_e|/d_s-\varkappa\bigr|\,d\sigma(e)$.

\emph{Errors.} The number $|A_e|$ is Poisson of mean $s^D|J|=d_s\varkappa$, so $\E\Xi_s\le(s^D|J|)^{1/2}/d_s\to0$, and $|A|/d_s\to1$ in probability, which suffices along real $s$. On $\{Z\ge-1/8,\ \Xi_s\le e^{-k\xi}/96,\ |A|/d_s\le2\}$, \eqref{eq:cone-escape} gives $2C_*e^{-k\xi}p_A(B^c)\ge(e^{-k\xi}/2)(1/4-1/12)-e^{-k\xi}/48=e^{-k\xi}/16$, that is $p_A(B_H(i))\le1-1/(32C_*)$ for every $i$. The complementary event has probability at most $\epsilon_0+o(1)$.

\emph{Transfer.} By Lemma~\ref{lem:cone-transfer}, $\|p_{\mathbf X\cap s\diamond_0}-p_A\|\to0$ in probability, and the total variation controls all balls at once. So $\limsup_s\P\{\sup_ip_{\mathbf X\cap s\diamond_0}(B_H(i))\ge1-1/(64C_*)\}\le\epsilon_0$; $\epsilon_0$ is arbitrary, and $c$ depends neither on $H$ nor on $\epsilon_0$.

(b) For $x\in\mathbb H^m$, $A_x^{(\ell)}=\mathbf X\cap\diamond(S_\ell x)$, with $\diamond(Sx)=J^-(Sx)\cap\mathcal C$ and $S_\ell$ the $\ell$-th entry time, is a down-set; for almost every $x$ the entry times are almost surely distinct, by Fubini's theorem. For $x=o$, $\diamond(So)$ is the closure of $S\diamond_0$. With $s$ such that $s^D|\diamond_0|=\ell$, the ideals $A_o^{(\ell)}$ and $\mathbf X\cap s\diamond_0$ are nested (diamonds with the same tip and axis), their sizes differ by $O_\P(\sqrt\ell)$, and Corollary~\ref{cor:contraction} gives a total variation tending to $0$ in probability; (a), which holds along real $s$, concludes.
\end{proof}

The only dependence on the ball is through $E_B$, of measure at most $C_He^{-k\xi}$ uniformly in the center, and $Z$ does not depend on $B$: the bound holds for all centers at once, including centers chosen after observing the sprinkling.

\subsection{The angular law}\label{sec:cone-angular}

\begin{proof}[Proof of Theorem~\ref{thm:cone-angular}]
The scheme is that of Proposition~\ref{prop:cone-escape-ball}, with the cap of angle $\varepsilon$ around $e$ in place of $C_e$: the average $V$ over $e$ has the right mean, and its variance is small by Lemma~\ref{lem:cone-cov}(b).

It suffices to treat $f\ge0$ continuous on $\overline{\mathbb B}$ (add a constant, then use $\|f\|_\infty-f$ for the other direction) and to show that, for every $\gamma>0$, $\P\{\int f(\mathrm{vel})\,dp_{\mathbf X\cap s\diamond_0}<\int f\,d\sigma-\gamma\}\to0$. Fix $\varepsilon\in(0,1)$ and $\xi\ge2$; $t$ and $s$ come later. Use the notation $J$, $A$, $A_e$, $d_s$, $\varkappa$, $\Xi_s$ of the proof of Proposition~\ref{prop:cone-escape-ball}, $E_e$, $b_\xi$ of \S\ref{sec:cone-geom}, and put $Y_e=p_{g_e^{-1}\mathbf X\cap sJ}\{\angle(U,e)\le\varepsilon\}$ and $V=\int f(e)Y_e\,d\sigma(e)$.

\emph{Inclusion.} By Lemma~\ref{lem:cone-G0}(d), the first born of $g_e^{-1}\mathbf X\cap sJ$, if at angle at most $\varepsilon$ from $e$, is sent by $g_e$ into $E_e$. So $p_{A_e}(E_e)\ge Y_e$ and, by Lemma~\ref{lem:monotone-mass}, $|A|\,p_A(E_e)\ge|A_e|\,Y_e$.

\emph{Continuity.} On $E_e$, $|\mathrm{vel}-e|\le(1-\tanh(\xi-\ln2))+b_\xi=:\beta_\xi\to0$, so $|f(\mathrm{vel})-f(e)|\le\delta_\xi:=\omega_f(\beta_\xi)\to0$, with $\omega_f$ the modulus of continuity of $f$. So $f(e)\one_{E_e}(z)\le(f(\mathrm{vel}(z))+\delta_\xi)\one_{E_e}(z)$ and, since each $z$ lies in $E_e$ for $e$ in a set of measure at most $s_k(b_\xi)$,
\begin{equation}\label{eq:cone-angular}
\begin{aligned}s_k(b_\xi)\,|A|\Bigl(\int f(\mathrm{vel})\,dp_A+\delta_\xi\Bigr)&\ge\int f(e)|A|\,p_A(E_e)\,d\sigma(e)\\&\ge\int f(e)|A_e|\,Y_e\,d\sigma(e)\ge d_s\bigl[\varkappa V-\|f\|_\infty\Xi_s\bigr].\end{aligned}
\end{equation}

\emph{Mean and variance of $V$.} By the rotation invariance of the law of $\mathbf X$, the averaged law of the direction of the first born of $\mathbf X\cap sJ$ is uniform given $\mathbf X\cap sJ\ne\varnothing$; so $\E Y_e=\pi_ss_k(\varepsilon)$, with $\pi_s=\P(\mathbf X\cap sJ\ne\varnothing)=1-e^{-s^D|J|}\to1$, and $\E V=\pi_ss_k(\varepsilon)\int f\,d\sigma$. For the variance, let $\nu$ be the law of $U\cdot e$ under $\sigma$, $\epsilon_1>0$, and $P_d$ a polynomial with $\|\one_{[\cos\varepsilon,1]}-P_d\|_{L^2(\nu)}\le\epsilon_1$ (approximate the indicator in $L^2$ by a continuous function, then use Weierstrass's theorem). Put $Y_e^{d}=\int P_d(U\cdot e)\,dp_{g_e^{-1}\mathbf X\cap sJ}$. For each $e$, by Jensen's inequality and the invariance of the law of $\mathbf X$ under $g_e$, $\E|Y_e-Y_e^{d}|^2\le\E\int|\one_{[\cos\varepsilon,1]}-P_d|^2(U\cdot e)\,dp_{\mathbf X\cap sJ}(U)$. Integrating in $e$ and using Fubini's theorem, with $\int g(U\cdot e)\,d\sigma(e)=\int g\,d\nu$ for fixed $U$, $\E\int|Y_e-Y_e^{d}|^2\,d\sigma(e)\le\epsilon_1^2$ (the interchange is made after the change of sprinkling, not at fixed $\mathbf X$). Expanding $P_d(U\cdot e)=\sum_jc_j\langle U^{\otimes j},e^{\otimes j}\rangle$, $V^{d}=\int f(e)Y^{d}_e\,d\sigma(e)$ is $\sum_jc_jZ^{(j)}$ plus a constant, and Lemma~\ref{lem:cone-cov}(b) gives $\operatorname{Var}V^{d}\le(\sum_j|c_j|)^2\|f\|_\infty^2\varpi_k(\xi)$. (The term $j=0$, $Z^{(0)}=\int f(e)(\one\{\mathbf X\cap g_esJ\ne\varnothing\}-\pi_s)\,d\sigma(e)$, is random and centered, and is covered by Lemma~\ref{lem:cone-cov}(b).) Hence $(\operatorname{Var}V)^{1/2}\le2\|f\|_\infty\epsilon_1+\sum_j|c_j|\,\|f\|_\infty\varpi_k(\xi)^{1/2}$, uniformly in $s$ and $t$.

\emph{Conclusion.} By~\eqref{eq:cone-angular}, on $\{A\ne\varnothing,\ |A|/d_s\le1+\gamma'\}$, if $\varkappa V-\|f\|_\infty\Xi_s\ge0$,
\[\int f(\mathrm{vel})\,dp_A\ge\frac{\varkappa}{s_k(b_\xi)}\,\frac V{1+\gamma'}-\delta_\xi-\frac{\|f\|_\infty\Xi_s}{s_k(b_\xi)(1+\gamma')},\]
and otherwise this inequality is trivial (its left side is non-negative and its right side negative); $\P(A=\varnothing)\to0$. As $t\downarrow0$, $\varkappa/s_k(b_\xi)\to e^{-k\xi}/s_k(b_\xi)$ (Lemma~\ref{lem:cone-J}); as $\xi\to\infty$, $e^{-k\xi}s_k(\varepsilon)/s_k(b_\xi)\to s_k(\varepsilon)/(c_k(2\tan(\varepsilon/2))^k)$, since $s_k(a)\sim c_ka^k$, and this tends to $1$ as $\varepsilon\downarrow0$. Moreover $\varkappa/s_k(b_\xi)\le e^{-k\xi}/s_k(b_\xi)\le C_\varepsilon$ for every $t$ and every $\xi\ge\xi_\varepsilon$.

\emph{Order of the choices.} Fix $\gamma>0$ (tolerance in value) and $\epsilon_0>0$ (tolerance in probability), and put $I_f=\int f\,d\sigma$, $M=\|f\|_\infty>0$. (1) Choose $\varepsilon$ and $\gamma'$ so that the geometric loss ($s_k(\varepsilon)/(c_k(2\tan(\varepsilon/2))^k)\ge1-\gamma/(8M)$) and the normalization loss (the factor $1/(1+\gamma')$) each cost less than $\gamma/8$. (2) Choose $\epsilon_1$, then the polynomial $P_d$, then $\xi\ge\xi_\varepsilon$ so large that $\delta_\xi<\gamma/8$, that $e^{-k\xi}s_k(\varepsilon)/s_k(b_\xi)$ is within $\gamma/(8M)$ of its limit, and that $(\operatorname{Var}V)^{1/2}\le\gamma\sqrt{\epsilon_0}/(8C_\varepsilon)$ (the terms $2M\epsilon_1$ and $\sum_j|c_j|M\varpi_k(\xi)^{1/2}$ are made small in this order). (3) Choose $t$ so small that $\varkappa/s_k(b_\xi)$ is within $\gamma/(8M)$ of $e^{-k\xi}/s_k(b_\xi)$. (4) Let $s\to\infty$: $\pi_s\to1$, $\Xi_s/s_k(b_\xi)\to0$ and $|A|/d_s\to1$ in probability. Chebyshev's inequality gives $\P\{|V-\E V|>\gamma/(8C_\varepsilon)\}\le\epsilon_0$, uniformly in $s$. Adding the margins (six fixed losses, at most $6\gamma/8$, and the errors due to $\pi_s$ and $\Xi_s$, at most $\gamma/8$ with probability tending to $1$), $\limsup_s\P\{J_s<I_f-7\gamma/8\}\le\epsilon_0$, with $J_s=\int f(\mathrm{vel})\,dp_A$.

\emph{Transfer with a shifted threshold.} Let $I_s=\int f(\mathrm{vel})\,dp_{\mathbf X\cap s\diamond_0}$. Since $0\le f\le M$, $|I_s-J_s|\le M\|p_{\mathbf X\cap s\diamond_0}-p_A\|$, which tends to $0$ in probability by Lemma~\ref{lem:cone-transfer} ($t$ being fixed at step (3)); so $\{I_s<I_f-\gamma\}\subset\{J_s<I_f-7\gamma/8\}\cup\{M\|p_{\mathbf X\cap s\diamond_0}-p_A\|>\gamma/8\}$ and $\limsup_s\P\{I_s<I_f-\gamma\}\le\epsilon_0$. The left side depends on no auxiliary parameter; let $\epsilon_0\downarrow0$. The other direction follows with $M-f$ on $\{\mathbf X\cap s\diamond_0\ne\varnothing\}$, the total mass being $1$.
\end{proof}

\begin{corollary}[The first few births]\label{cor:cone-first-r}
Fix an integer $r\ge1$ and let $Z_1,\dots,Z_r$ be the first $r$ elements of a uniform linear extension of $\mathbf X\cap s\diamond_0$.
\begin{enumerate}
\item[(a)] The conditional joint law of $(\mathrm{vel}(Z_1),\dots,\mathrm{vel}(Z_r))$ converges weakly to $\sigma^{\otimes r}$, in probability over $\mathbf X$, as $s\to\infty$.
\item[(b)] Almost surely, for every bounded $B\subset\mathcal C$, uniformly over ideals $A$ of $\mathbf X$ with $|A|\to\infty$, the probability that one of the first $r$ elements of a uniform linear extension of $A$ lies in $B$ tends to $0$. The same holds in the quadrant.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) Let $A$ be a finite poset with $n\ge r$ elements, $p=p_A$, and $(x_1,\dots,x_r)$ distinct minimal elements of $A$. With $S=\{x_1,\dots,x_{i-1}\}$, a lower ideal not containing the minimal element $x_i$, the inequality of Chan and Pak quoted after Lemma~\ref{lem:monotone-mass}, with $A'=S$, $B'=\{x_i\}$ and $C'=D'=\varnothing$ (so $V=\varnothing$, $W=S\cup\{x_i\}$), reads $f(A)f(A-S-x_i)\ge f(A-S)f(A-x_i)$, with $f(P)=e(P)/|P|!$ as there, that is $p_{A\setminus S}(x_i)\ge\frac n{n-i+1}\,p(x_i)\ge p(x_i)$. Given $Z_1,\dots,Z_{i-1}$, the rest of the extension is uniform on $A\setminus\{Z_1,\dots,Z_{i-1}\}$, so $\P(Z_1=x_1,\dots,Z_r=x_r)\ge\prod_ip(x_i)$. Since $p^{\otimes r}$ is carried by the tuples of minimal elements, the law of $(Z_1,\dots,Z_r)$ dominates $p^{\otimes r}$ on tuples with distinct entries, and
\[
\bigl\|\mathcal L(Z_1,\dots,Z_r)-p^{\otimes r}\bigr\|_{\mathrm{TV}}\le p^{\otimes r}(\text{some }x_i=x_j)\le\tbinom r2\sum_xp(x)^2 .
\]
Apply this to $A=\mathbf X\cap s\diamond_0$, on the event, of probability tending to one, that it has at least $r$ points (any convention may be used on the complement). Let $\nu_s$ be the conditional law of $\mathrm{vel}(Z_1)$, and for $\eta>0$ let $\phi_\eta$ be continuous on $\overline{\mathbb B}^2$ with $\mathbf 1_{\{|w-w'|\le\eta\}}\le\phi_\eta\le\mathbf 1_{\{|w-w'|\le2\eta\}}$. Then $\sum_xp(x)^2\le\int\phi_\eta\,d(\nu_s\otimes\nu_s)$. By Theorem~\ref{thm:cone-angular}, applied to continuous functions of one variable, whose products span a dense subspace of $C(\overline{\mathbb B}^2)$, $\int\phi_\eta\,d(\nu_s\otimes\nu_s)\to\int\phi_\eta\,d(\sigma\otimes\sigma)\le\sigma\otimes\sigma\{|w-w'|\le2\eta\}$ in probability, and the right side tends to $0$ as $\eta\to0$ since $\sigma$ has no atom. Hence $\sum_xp(x)^2\to0$ in probability, and the joint law of the velocities is within $o_{\P}(1)$ in total variation of $\nu_s^{\otimes r}$, which converges weakly to $\sigma^{\otimes r}$ in probability.

(b) Let $K\supset B$ be a bounded past set ($J^-(B)\cap\mathcal C$, or $[0,m]^2$ in the quadrant). In a linear extension of $A$, let $i$ be the first position with $Z_i\in K$. Every predecessor of $Z_i$ in $A$ lies in the past set $K$ and precedes $Z_i$, while no element before position $i$ lies in $K$; so $Z_i$ has no predecessor, it is minimal in $A$, and moving it to the front gives a linear extension of $A$; for each $i$ this map is injective. So the probability that the first visit to $K$ occurs at position $i$ is at most $p_A(K)$, and the probability that one of the first $r$ elements lies in $B$ is at most $rp_A(K)\le rF_{|A|}(K)$, which tends to $0$ by Theorem~\ref{thm:cone-noconc} (Theorem~\ref{thm:noconc2} in the quadrant).
\end{proof}

Theorem~\ref{thm:cone-angular} gives a second proof of Proposition~\ref{prop:cone-escape-ball}(a), with $1-c$ replaced by any positive threshold: $\sup_ip_{\mathbf X\cap s\diamond_0}(B_H(i))\to0$ in probability for every $H$. If $d(o,i)\le A_0+H$, the ball lies in $\{|\mathrm{vel}|\le\tanh(A_0+2H)\}$, of limit mass zero (dominate the indicator by a continuous function supported in the open ball). Otherwise $\zeta,\zeta'\ge A_0$ on the ball and $|\mathrm{vel}-\mathrm{vel}'|^2\le2(1-\mathrm{vel}\cdot\mathrm{vel}')=2\cosh d(y,y')/(\cosh\zeta\cosh\zeta')\le2\cosh2H/\cosh^2A_0$, so for $A_0$ large the ball lies in a ball of velocities of radius at most $2r_0$ centered at a point of a finite $r_0$-net of $\overline{\mathbb B}$; the limit mass of each of these balls is at most $\sup_e\sigma(B(e,3r_0))$, which tends to $0$ with $r_0$. We keep both proofs: the first does not depend on the angular law.

\subsection{All ideals}\label{sec:cone-ideals}

\emph{Thin points.} For $z=Ry$, its zone is $\mathcal Z(z)=\{Sx:d(x,y)<1,\ e^{-4}R<S<e^{-3}R\}$, of volume $bR^D$ with $b=\mathrm{vol}(B_1(o))(e^{-3D}-e^{-4D})/D$. For $\ell\ge1$, $z$ is \emph{$\ell$-thin} if $|\mathbf X\cap\mathcal Z(z)|<\ell$. By the Mecke formula (Lemma~\ref{lem:mecke-cone}; \cite[Theorem~4.1]{LP17}) ($z$ is not in its own zone), the mean number of $\ell$-thin points of $\mathbf X$ per unit hyperbolic volume of directions is
\[\int_0^\infty R^{D-1}\,\P\{\mathrm{Poisson}(bR^D)<\ell\}\,dR=\frac1{Db}\sum_{j<\ell}\int_0^\infty e^{-x}\frac{x^j}{j!}\,dx=\frac\ell{Db}.\]

\emph{Sources.} Fix integers $1\le L\le H$, $a\in(0,1)$, $K\ge\lceil1/a\rceil$, $\ell=\lfloor aK\rfloor\ge1$ and $\varepsilon=ca/16$, with $c$ of Proposition~\ref{prop:cone-escape-ball}. A center $i\in\mathbb H^m$ is a \emph{$(K,L,H,a)$-source} if there is an ideal $A_0$ with $|A_0|=K$ and
\begin{equation}\label{eq:cone-source}
p_{A_0}(B_L(i))\ge\tfrac12\qquad\text{and}\qquad p_{A_0}(B_H(i))\ge1-\varepsilon .
\end{equation}
The ideal $A_0$ is then a \emph{witness}; it is \emph{entirely thin} if all its points are $\ell$-thin. As in Section~\ref{sec:noconc}, the proof that there is no invariant history counts sources: thin witnesses are rare by a mass transport argument (Lemma~\ref{lem:cone-thin}), and a witness with a non-thin point would contain an early diamond of $\ell$ points whose first born stays in a ball, which Proposition~\ref{prop:cone-escape-ball}(b) excludes (Lemma~\ref{lem:cone-nonthin}).

\begin{lemma}[Thin witnesses]\label{lem:cone-thin}
\[\P(o\text{ is a source with an entirely thin witness})\le2a\,\mathrm{vol}(B_L(o))/(Db).\]
\end{lemma}
\begin{proof}
The idea is mass transport: a source with an entirely thin witness carries a mass at least $K/2$ near it, the total mass is at most the number of thin points, whose density is of order $\ell/(Db)$, and the count is made on a compact hyperbolic quotient to avoid losses at the boundary.

\emph{Localization.} For $j\in\mathbb N$ and $0<\delta<T$, let $S_{j,\delta,T}$ be the event that $o$ has an entirely thin witness contained in $B_j(o)\times[\delta,T]$ (directions in $B_j(o)$, proper time in $[\delta,T]$). Every witness being finite, the event of the lemma is the increasing union of the $S_{j,\delta,T}$ ($j,T\uparrow\infty$, $\delta\downarrow0$); it suffices to bound $\P(S_{j,\delta,T})$ uniformly.

\emph{Truncation.} Let $\mathbf X'=\mathbf X\cap\{\delta\le R\le T\}$. A witness of $S_{j,\delta,T}$ for $\mathbf X$ is an ideal of $\mathbf X'$, entirely thin for $\mathbf X'$ (the zones of $\mathbf X'$ contain fewer points), and~\eqref{eq:cone-source} depends only on the order induced on $A_0$ and on the positions of its points, which do not change. So $S_{j,\delta,T}\subset S'$, the event that $o$ has, in $\mathbf X'$, a localized witness that is an ideal of $\mathbf X'$ and entirely thin for $\mathbf X'$.

\emph{Locality.} The event $S'$ is determined by $\mathbf X'\cap(B_\varrho(o)\times[\delta,T])$, $\varrho=j+1+\ln(T/\delta)$: being an ideal of $\mathbf X'$ tests only predecessors in $\mathbf X'$, which lie, by Lemma~\ref{lem:cone-G0}(a), within distance $\ln(T/\delta)$ of the points of $A_0$; thinness tests the zones, within distance $1$; and~\eqref{eq:cone-source} depends only on the order induced on $A_0$, a function of the proper times and of the mutual distances (at most $2j$), and on the positions of its points.

\emph{Quotient.} Let $\mathcal M=\Gamma\backslash\mathbb H^m$ be a closed hyperbolic manifold with $d(x,\gamma x)>4(\varrho+H)$ for all $x\in\mathbb H^m$ and $\gamma\in\Gamma\setminus\{1\}$. It exists (Lemma~\ref{lem:quotient}): there is a cocompact lattice $\Gamma_0$ of $SO^+(1,m)$~\cite{Bor63}, torsion free after passing to a subgroup of finite index~\cite{Sel60}; $\Gamma_0$ is finitely generated (it has a compact fundamental domain), hence residually finite~\cite{Mal40}. Let $\mathcal F$ be a compact fundamental domain of $\Gamma_0$ and $\mathcal S=\{\gamma\in\Gamma_0\setminus\{1\}:d(x,\gamma x)\le4(\varrho+H)+1$ for some $x\in\mathcal F\}$, finite by discreteness. Residual finiteness gives, for each $\gamma\in\mathcal S$, a subgroup of finite index not containing $\gamma$, and its normal core (the intersection of its finitely many conjugates) is a normal subgroup of finite index not containing $\gamma$; their intersection $\Gamma$ is normal, of finite index, and $\Gamma\cap\mathcal S=\varnothing$. For $x=\gamma_0x_0$ with $x_0\in\mathcal F$ and $\gamma\in\Gamma\setminus\{1\}$, $d(x,\gamma x)=d(x_0,\gamma_0^{-1}\gamma\gamma_0x_0)$ with $\gamma_0^{-1}\gamma\gamma_0\in\Gamma\setminus\{1\}$, outside $\mathcal S$, so $d(x,\gamma x)>4(\varrho+H)+1$. On $\mathcal M_{\delta,T}=[\delta,T]\times\mathcal M$ with the measure $R^{D-1}dR\,dy$, let $\mathbf X_{\mathcal M}$ be a Poisson process of unit intensity, ordered by $(R,y)\preccurlyeq_{\mathcal M}(S,x)$ if and only if $S\ge Re^{d_{\mathcal M}(x,y)}$; this is a partial order (transitivity by the triangle inequality, antisymmetry since $S\ge Re^d$ and $R\ge Se^d$ force $d=0$, $R=S$), and $\mathbf X_{\mathcal M}$ is almost surely finite. Define thinness, ideals and localized witnesses in $\mathcal M$ in the same way, and let $S_{\mathcal M}(i)$ be the event that $i\in\mathcal M$ has, in $\mathbf X_{\mathcal M}$, a witness contained in $[\delta,T]\times B_j(i)$ that is an ideal of $\mathbf X_{\mathcal M}$ and entirely thin for $\mathbf X_{\mathcal M}$; such an $i$ is called a source of $\mathcal M$. For $i\in\mathcal M$, let $r=\varrho+H$, $\tilde\imath$ a lift of $i$ and $\pi:B_r(\tilde\imath)\to B_r(i)$ the covering map. For $\tilde x,\tilde y\in B_r(\tilde\imath)$ and $\gamma\in\Gamma\setminus\{1\}$, $d(\tilde x,\gamma\tilde y)\ge d(\tilde\imath,\gamma\tilde\imath)-d(\tilde\imath,\tilde x)-d(\gamma\tilde\imath,\gamma\tilde y)>4r-2r=2r>d(\tilde x,\tilde y)$, so $d_{\mathcal M}(\pi\tilde x,\pi\tilde y)=d(\tilde x,\tilde y)$: $\pi$ is a metric isometry of $B_r(\tilde\imath)$ onto $B_r(i)$, and $\preccurlyeq_{\mathcal M}$ restricted to $[\delta,T]\times B_r(i)$ is $\preccurlyeq$ restricted to $[\delta,T]\times B_r(\tilde\imath)$. As above, for a point $(S,x)$ with $x\in B_j(i)$, its predecessors in $\mathbf X_{\mathcal M}$ are within distance $\ln(T/\delta)$, and the zones within distance $1$. So $S_{\mathcal M}(i)$ is the same functional of $\mathbf X_{\mathcal M}\cap([\delta,T]\times B_\varrho(i))$ as $S'$ of $\mathbf X'\cap([\delta,T]\times B_\varrho(o))$, and the two restrictions are Poisson processes of intensity $R^{D-1}dR\,dy$, images of each other under $\pi$ and an isometry taking $\tilde\imath$ to $o$. Hence $\P(S_{\mathcal M}(i))=\P(S')$ for every $i\in\mathcal M$.

\emph{Counting.} Let $\mathcal V$ be the union of all localized entirely thin witnesses of sources of $\mathcal M$: a finite ideal of $\mathbf X_{\mathcal M}$ (a union of ideals) made of thin points. For each source $i$, its witness $A_i\subset\mathcal V$, and Lemma~\ref{lem:monotone-mass} gives $K/2\le r_{A_i}(B_L(i))\le r_{\mathcal V}(B_L(i))$. Integrating over $i\in\mathcal M$,
\begin{align*}
\frac K2\,\mathrm{vol}_{\mathcal M}\{i:S_{\mathcal M}(i)\}&\le\int_{\mathcal M}r_{\mathcal V}(B_L(i))\,di\\
&=\sum_{x\in\mathcal V}r_{\mathcal V}(x)\,\mathrm{vol}_{\mathcal M}\{i:x\in B_L(i)\}\le|\mathcal V|\,\mathrm{vol}(B_L(o)),
\end{align*}
since $\sum_xr_{\mathcal V}(x)=|\mathcal V|$. Taking expectations, $\frac K2\mathrm{vol}(\mathcal M)\P(S')\le\mathrm{vol}(B_L(o))\,\E|\mathcal V|$, and $\E|\mathcal V|\le\E\#\{\text{thin points of }\mathbf X_{\mathcal M}\}\le\mathrm{vol}(\mathcal M)(\ell/(Db)+e^{4D}\delta^D/D)$: for $R\ge e^4\delta$ the zone lies above $\delta$ and the count is that above; below, count all points. So $\P(S_{j,\delta,T})\le\P(S')\le2\,\mathrm{vol}(B_L(o))(\ell/(Db)+e^{4D}\delta^D/D)/K$; let $\delta\downarrow0$ and use $\ell/K\le a$. (Measurability: $\mathbf X_{\mathcal M}$ is finite and $S_{\mathcal M}(i)$ is a finite Boolean condition on the $d_{\mathcal M}(x,i)$, $x\in\mathbf X_{\mathcal M}$, and on the finite order, hence Borel in $(i,\mathbf X_{\mathcal M})$, and Fubini's theorem applies. For each candidate $A_0\subset\mathbf X_{\mathcal M}$ the set of admissible centers is open, so $\mathcal V$ is the union of the $A_0$ for which a center in a countable dense set is admissible, hence measurable.)
\end{proof}

Without the quotient, counting on a ball $B_{N_0}(o)$ of $\mathbb H^m$ loses the factor $\mathrm{vol}(B_{N_0+j})/\mathrm{vol}(B_{N_0})\asymp e^{kj}$, since $\mathbb H^m$ is not amenable, while $j$ must grow with the size of the witnesses; the compact quotient removes the boundary. Bogu\~n\'a and Krioukov~\cite[\S VII]{BK26} propose compact quotients of the hyperbolic Milne slices, with a finite interval of proper time and a growing injectivity radius, as a possible route for sprinklings; the quotient above is of this kind.

\begin{lemma}[Non-thin witnesses]\label{lem:cone-nonthin}
For $K\ge\lceil2/a\rceil$ (so $\ell=\lfloor aK\rfloor\ge1$),
\[\begin{aligned}&\P(o\text{ is a source with a witness containing a non-thin point})\\&\qquad\le\frac{\mathrm{vol}(B_{2H}(o))}{\mathrm{vol}(B_1(o))}\,\P\Bigl\{\sup_ip_{A_o^{(\ell)}}(B_H(i))\ge1-\frac c8\Bigr\},\end{aligned}\]
which tends to $0$ as $K\to\infty$, with $L,H,a$ fixed, by Proposition~\ref{prop:cone-escape-ball}(b).
\end{lemma}
\begin{proof}
Let $A_0$ be a witness containing a non-thin point $z=Ry$. For $x\in B_1(y)$, $\mathcal Z(z)\subset J^-(e^{-1}Rx)$: a point $Sx'$ of the zone has $d(x',x)<2$ and $Se^2<e^{-1}R$, so Lemma~\ref{lem:cone-G0}(a) applies. Hence $\diamond(e^{-1}Rx)$ contains at least $\ell$ points, $S_\ell(x)\le e^{-1}R$ and $A_x^{(\ell)}\subset J^-(e^{-1}Rx)\cap\mathbf X$. Moreover $e^{-1}Rx\preccurlyeq Ry$ since $d(x,y)<1$, so $A_x^{(\ell)}\subset J^-(z)\cap\mathbf X\subset A_0$, $A_0$ being an ideal. By Lemma~\ref{lem:monotone-mass}, $p_{A_x^{(\ell)}}(B_H(o)^c)\le(K/\ell)\,p_{A_0}(B_H(o)^c)\le K\varepsilon/\ell\le c/8$, since $\ell\ge aK/2$ for $K\ge\lceil2/a\rceil$ and $\varepsilon=ca/16$. Let $\varphi(i,x)=\one\{p_{A_x^{(\ell)}}(B_H(i))\ge1-c/8\}$ (measurable: a supremum over a countable dense set of centers, the balls being open). On the event of the lemma, $\int\varphi(o,x)\,dx\ge\mathrm{vol}(B_1(o))$. So
\[\mathrm{vol}(B_1(o))\,\P(\dots)\le\E\int\varphi(o,x)\,dx=\int\E\varphi(o,x)\,dx=\int\E\varphi(x,o)\,dx,\]
by an isometry $\gamma_x$ of $\mathbb H^m$ exchanging $o$ and $x$ (the half-turn about their midpoint), under which $\mathbf X$ has the same law and $\varphi(\gamma_xi,\gamma_xx')(\gamma_x\mathbf X)=\varphi(i,x')(\mathbf X)$. Finally $\int\varphi(x,o)\,dx=\mathrm{vol}\{x:p_{A_o^{(\ell)}}(B_H(x))\ge1-c/8\}$; two such $x$ are at distance less than $2H$ (two balls of mass larger than $\frac12$ meet), so this set has volume at most $\mathrm{vol}(B_{2H}(o))$, and it is non-empty only if $\sup_ip_{A_o^{(\ell)}}(B_H(i))\ge1-c/8$. Proposition~\ref{prop:cone-escape-ball}(b), with $1-c/8\ge1-c/2$, concludes.
\end{proof}

\begin{lemma}[Finitely many low successors]\label{lem:cone-finite}
Almost surely, for every $y\in\mathbf X$ and every $K$, the set $\{z\in\mathbf X:z\succcurlyeq y,\ |J^-(z)\cap\mathbf X|\le K\}$ is finite.
\end{lemma}
\begin{proof}
For $y\in\mathcal C$ let $N_y(\mathbf X)=\#\{z\in\mathbf X:z\succcurlyeq y,\ z\ne y,\ |\mathbf X\cap J^-(z)|\le K\}$. By the Mecke formula (Lemma~\ref{lem:mecke-cone}; \cite[Theorem~4.1]{LP17}), the probability that some $y\in\mathbf X$ has $N_y(\mathbf X)=\infty$ is at most $\int_{\mathcal C}\P(N_y(\mathbf X+\delta_y)=\infty)\,dy$, and it suffices that $\E N_y(\mathbf X+\delta_y)<\infty$ for every $y$. For $y=Ry_0$, by the Mecke formula again,
\[\begin{aligned}\E N_y(\mathbf X+\delta_y)&\le\int_{z\succcurlyeq y}\P\{\mathrm{Poisson}(|\diamond_0|S(z)^D)\le K\}\,dz\\&=\int_R^\infty S^{D-1}\,\mathrm{vol}(B_{\ln(S/R)}(o))\,\P\{\mathrm{Poisson}(|\diamond_0|S^D)\le K\}\,dS,\end{aligned}\]
since the successors of $Ry_0$ are the $Sx$ with $d(x,y_0)\le\ln(S/R)$ (Lemma~\ref{lem:cone-G0}(a)), $J^-(Sx)\cap\mathcal C$ has volume $|\diamond_0|S^D$, and adding $y$ and $z$ only increases the count. As $\mathrm{vol}(B_r(o))\le C_De^{kr}$, the integral is at most $C_DR^{-k}\int_0^\infty S^{D-1+k}\P\{\mathrm{Poisson}(|\diamond_0|S^D)\le K\}\,dS<\infty$. Take the countable intersection over $K$.
\end{proof}

\begin{proposition}[Sources are rare in the cone]\label{prop:cone-sources}
For integers $1\le L\le H$ and $a=1/r$, $r\ge2$, let $E_{L,H,a}=\bigcap_{K\ge\lceil2/a\rceil}\{o\text{ is a }(K,L,H,a)\text{-source}\}$ (measurable). Then $\P(\bigcup_HE_{L,H,a})\le2a\,\mathrm{vol}(B_L(o))/(Db)$, hence $\P\bigl(\bigcup_L\bigcap_r\bigcup_HE_{L,H,1/r}\bigr)=0$.
\end{proposition}
\begin{proof}
The events $E_{L,H,a}$ are measurable: enumerate the points of $\mathbf X$ measurably; the finite sets of indices form a countable family, $p_{A_0}$ is a measurable function of the finite poset, and centers may be taken in a countable dense set; the same enumeration makes the maps $(x,\mathbf X)\mapsto A_x^{(\ell)}$ and $(i,x)\mapsto\varphi(i,x)$ of Lemmas~\ref{lem:cone-thin} and~\ref{lem:cone-nonthin} jointly measurable, which their integrations in $x$ use. By Lemmas~\ref{lem:cone-thin} and~\ref{lem:cone-nonthin}, for every $K\ge\lceil2/a\rceil$, $\P(o\text{ is a }(K,L,H,a)\text{-source})\le2a\,\mathrm{vol}(B_L(o))/(Db)+o_K(1)$, so $\P(E_{L,H,a})\le2a\,\mathrm{vol}(B_L(o))/(Db)$. The event $E_{L,H,a}$ increases with $H$ (the second condition of~\eqref{eq:cone-source} weakens as $H$ grows, while the first and $\varepsilon=ca/16$ do not depend on $H$), so $\P(\bigcup_HE_{L,H,a})\le2a\,\mathrm{vol}(B_L(o))/(Db)$. Hence $\P(\bigcap_r\bigcup_HE_{L,H,1/r})\le\inf_r2\,\mathrm{vol}(B_L(o))/(rDb)=0$ for each $L$, and the union over $L$ is countable.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cone-nohistory}]
Suppose that $\mathbf X$ carries an invariant history $\mu_h$ in the broad sense. Choose an integer $L$ with $\mu_h(W_1\in B_L(o))\ge\frac34$ and, for $a=1/r$ ($r\ge2$ an integer), an integer $H\ge L$ with $\mu_h(W_1\in B_H(o))\ge1-\varepsilon/8$. By the definition of an invariant history (Section~\ref{sec:firstborn}), $\mu_h(W_1\in S)=\E_{\mu_h}[p_{D_K}(S)]$, with $D_K$ the set of the first $K$ points, an ideal. By Markov's inequality, $\P_{\mu_h}(p_{D_K}(B_L(o))<\frac12)\le\frac12$ and $\P_{\mu_h}(p_{D_K}(B_H(o)^c)>\varepsilon)\le\frac18$, so some ideal of size $K$ satisfies~\eqref{eq:cone-source} with $i=o$, for every $K$. Thus $\mathbf X\in\bigcup_L\bigcap_r\bigcup_HE_{L,H,1/r}$, an event of probability $0$ by Proposition~\ref{prop:cone-sources}. In particular there is no order-invariant measure in the sense of~\cite{BL12}, for which the history is the sequence of the points in their order of birth.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cone-noconc}]
Every bounded $B$ lies in some $B_j=\{z^0<j\}$, and $F_K(B)\le F_K(B_j)$; so it suffices to treat the Borel sets $B_j$. For them, $F_K(B_j)$ is measurable (enumerate the points of $\mathbf X$ measurably, as in the proof of Proposition~\ref{prop:cone-sources}), $\mathbf X\cap B_j$ is finite and $F_K(B_j)$ is non-increasing in $K$ (Lemma~\ref{lem:prefixes}), so $\lim_KF_K(B_j)$ is measurable. With $B=B_j$: if $\P(\lim_KF_K(B)>0)>0$, then on this event there are ideals $A_j$ with $|A_j|\to\infty$ and $\limsup_jp_{A_j}(\mathbf X\cap B)>0$, and Lemma~\ref{lem:compactification}, whose hypothesis holds almost surely by Lemma~\ref{lem:cone-finite}, gives an invariant history in the broad sense, contradicting Corollary~\ref{cor:cone-nohistory}. Intersect the events of probability one over $j$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cone-oldest}]
Almost surely $x_0$ exists and lies in $\{z^0\le T_0\}$ for some finite $T_0$, and $\mathbf X\cap s\diamond_0$ is an ideal ($\diamond_0$ is a down-set) whose size tends to infinity. So $p_{\mathbf X\cap s\diamond_0}(x_0)\le F_{|\mathbf X\cap s\diamond_0|}(\{z^0\le T_0\})\to0$ almost surely, and likewise $p_{\mathbf X\cap s\diamond_0}(B)\to0$ for every bounded $B$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cone-escape}]
The minimal elements of an ideal $A$ are minimal elements of $\mathbf X$, since $A$ is a down-set, and the first element of a linear extension of $A$ is minimal. By the Mecke formula (Lemma~\ref{lem:mecke-cone}), $\E\#\{x\text{ minimal in }\mathbf X:u(x)\ge\delta\}=\int_{\{u\ge\delta\}}\exp(-|\diamond_0|(uv)^{D/2})\,dz<\infty$, since $J^-(z)\cap\mathcal C$ has volume $|\diamond_0|R^D=|\diamond_0|(uv)^{D/2}$, $dz$ is proportional to $(v-u)^k\,du\,dv\,d\Omega$, and the integrand decays exponentially in $v^{D/2}$ for $u\ge\delta$. So this set is almost surely finite, contained in some $B_j$, and $p_A\{u\ge\delta\}\le F_{|A|}(B_j)\to0$ uniformly as $|A|\to\infty$ by Theorem~\ref{thm:cone-noconc}, which holds simultaneously for all $B_j$ (recall that $u=z^0-|\mathbf z|$). Likewise for $\{z^0\le T\}$, which is bounded. For the simultaneity, intersect the events of probability one for rational $\delta>0$ and integer $T$, and use the monotonicity of $\{u\ge\delta\}$ in $\delta$ and of $\{z^0\le T\}$ in $T$.
\end{proof}

\begin{remark}[Scope and limits]\label{rem:cone-credits}
Problem~3 of~\cite[\S11]{BL12} is posed for the quadrant (Section~\ref{sec:firstborn}); its motivation, in the same item, is whether sprinklings of $M^4$ with an origin almost surely admit an order-invariant measure, or whether a structural condition that no faithful embedding satisfies is needed. We know of no published answer; the survey~\cite[\S4]{BL16} recalls the question for the future light cone of $M^4$ as open. Corollary~\ref{cor:cone-nohistory} rules out the first alternative for the future light cone with an origin in every dimension $D\ge3$, hence for $D=4$, for almost every fixed sprinkling and with no assumption on a rule that would choose the measure; it does not identify the structural condition of the second alternative. The non-existence result of Bombelli, Henson and Sorkin~\cite[Theorem~1]{BHS09} concerns measurable equivariant maps; the non-existence for every choice, measurable or not, comes from the count of sources (Proposition~\ref{prop:cone-sources}).

This also excludes order-invariant processes in the sense of~\cite[\S4]{BL16} whose output has the law of the sprinkling: such a measure is a mixture of extremal ones~\cite[Corollary~7.6]{BL11}, and an extremal one generates almost surely a poset obtained from a poset $Q$ by replacing a set $M$ of marked maximal elements by countable antichains~\cite[Theorem~8.1]{BL11}. The sprinkling almost surely has no maximal element, every future having infinite volume, and having no maximal element and admitting no order-invariant measure (Corollary~\ref{cor:cone-nohistory}) are invariant under isomorphism; so almost every extremal component has $M=\varnothing$, is an order-invariant measure on a fixed sample, and is excluded.

Theorem~\ref{thm:cone-noconc} implies Corollary~\ref{cor:cone-nohistory} directly, since $\mu_h(W_1\in B)=\E_{\mu_h}[p_{D_K}(B)]\le F_K(B)$ (Lemma~\ref{lem:prefixes}); Brightwell and {\L}uczak~\cite[\S11, Problem~4]{BL12} call ``fairly easy'' an analogous implication in the quadrant, from the decay of $q_n$ alone, whereas the hypothesis used here, uniform over all ideals, is stronger. The proof goes the other way, from Corollary~\ref{cor:cone-nohistory} to Theorem~\ref{thm:cone-noconc}, through Lemmas~\ref{lem:compactification} and~\ref{lem:cone-finite}. The results are qualitative: no rate is given (Problem~\ref{prob:qs}), and the localization exponent $D/\alpha-1$ of Corollary~\ref{cor:cone-loc}(a) is small. They concern the cone with an origin, neither all faithful embeddings in $M^D$ nor the case without an origin. The profile $\theta$ of the diamond has no known closed form for $D\ge3$ (Problem~\ref{prob:diamondD}); the proofs do not need one.
\end{remark}

\section{Open problems}\label{sec:open}

The problems below are those that the methods of this paper reach but do not settle. Each is stated with what is proved here.

\begin{problem}[Fluctuations]\label{prob:fluct}
Prove parts~(b) and~(c) of Conjecture~7.1 of~\cite{AJ26} (pp.~30--31 there) in the settings of this paper, as $\nu\to\infty$ and $\varepsilon\to0$ with $\nu\varepsilon^D/\ln\nu\to\infty$, the regime of its part~(a). Let $\tau_{\nu,\varepsilon}$ be the kernel-smoothed rank profile of one extension (Section~\ref{sec:leaves}) and $\tau^*_\varepsilon$ the profile $\tau^*$ smoothed with the same kernel and the volume measure. Part~(b): conditionally on $P_\nu$, $\sqrt\nu(\tau_{\nu,\varepsilon}-\E[\tau_{\nu,\varepsilon}\,|\,P_\nu])$ converges in law, tested against smooth functions, to the centered Gaussian field with covariance $(-\delta^2\mathcal F[\tau^*])^{-1}$ on the perturbations compatible with the boundary conditions and the step constraint, where $\mathcal F[\tau]=\gamma\int\rho\ln q(\nabla\tau)\,d\mathrm{vol}_g$ for a constant $\gamma>0$ (for constant $\rho$ this is the functional $\gamma\int\sqrt{-g}\,\ln q$ of~\cite{AJ26}, and $q$ is that of \S\ref{sec:functional}). Part~(c): $\sqrt\nu(\E[\tau_{\nu,\varepsilon}\,|\,P_\nu]-\tau^*_\varepsilon)$ converges in law over sprinklings, in the same sense, to the Gaussian field obtained to first order from the Poisson fluctuations of the density; centering at $\tau^*$ instead of $\tau^*_\varepsilon$ requires in addition that $\sqrt\nu(\tau^*_\varepsilon-\tau^*)\to0$ in the same weak sense. Tested against a fixed smooth $h$, the smoothed field sees $K_\varepsilon^*h$, which tends to $h$ as $\varepsilon\to0$; identifying the limiting covariance with the unsmoothed one is part of the question, and fails for fixed $\varepsilon$. A further question, not part of the conjecture: for a test function $h$ whose projection on these perturbations is not zero, does the conditional variance of $\langle h,\sqrt\nu(\tau_{\nu,\varepsilon}-\E[\tau_{\nu,\varepsilon}\,|\,P_\nu])\rangle$ converge to the variance of the limit? The key difficulty is the uniform measure itself, without tilt. A related question: Lemma~\ref{lem:M} and the Efron--Stein inequality give $\Var\ln e(X_N)=O(N\ln^2N)$; is $\Var\ln e(X_N)$ of exact order $N$?
\end{problem}

Part~(a) of the same conjecture, the law of large numbers for the leaves, is proved here under the hypotheses of Theorem~\ref{thm:BD}, for the leaves of $\tau^*$ and without any existence hypothesis (Theorem~\ref{thm:KD}); in its original formulation, with a classical time function satisfying the local volume slicing, it is proved in the settings of Corollary~\ref{cor:AJclassical} (the flat case and its small perturbations). For smooth metrics and constant density, between two disjoint smooth spacelike Cauchy hypersurfaces with compact sections, it has since been proved in the companion paper~\cite[Corollary~17.9]{ArtC}, with the boundary relative to the region as in \S\ref{sec:ajstatement}. The large deviation principles of Section~\ref{sec:dev} and the exact stability profile of Section~\ref{sec:stab} control deviations at speed $N$, but say nothing at the scale $\nu^{-1/2}$ ($N^{-1/2}$ for $N$ points).

\begin{problem}[The causal diamond in dimension $D\ge3$]\label{prob:diamondD}
Find the maximizer in the causal diamond of $\R^{1,D-1}$, $D\ge3$, in closed form. In dimension $2$ it is $\tau^*$ (Theorem~\ref{thm:shape}). Numerical solutions with two independent solvers give numerical evidence (status N) against three natural closed forms, among them the Gaussian form $\Phi^{-1}(\theta)=a(u)+b(v)$ that holds for $D=2$ (the three forms, the resolutions, the compared criterion, the code and the outputs are in the deposit described in Section~\ref{sec:method}).
\end{problem}

Theorem~\ref{thm:diamondD} gives existence, uniqueness, radial symmetry and the boundary values; Corollary~\ref{cor:NW} excludes every form $G(a(u)+b(v))$ with $G\in C^3$, $a,b\in C^6$ and $G',a',b'>0$; Theorem~\ref{thm:G} identifies the limit $D\to\infty$; and Proposition~\ref{prop:Fbounds} brackets the maximal value $\max\bar\cS_D$ for $D=3,\dots,6$ (certified numerical bounds, status N). Whether the ranks converge uniformly in probability near the corner sphere for $D=2$ and $D=3$ is also open (after Proposition~\ref{prop:diamondranks}).

\begin{problem}[The rate of the first born]\label{prob:qs}
In the quadrant, $q_s\sqrt{\ln s}$ is tight (Corollary~\ref{cor:qs-tight}); is it bounded away from $0$ in probability, that is, $q_s\asymp(\ln s)^{-1/2}$ in probability? Does $q_s\sqrt{\ln s}$ have a limit law? In the light cone of $\R^{1,D-1}$, $D\ge3$, at which rate does the mean $\E\,p_{\mathbf X\cap s\diamond_0}(B)$, for a fixed bounded set $B$ of positive volume, tend to $0$?
\end{problem}

In the quadrant, Theorem~\ref{thm:qs-mean} gives $\E q_s\le C\ln\ln s/\sqrt{\ln s}$, Corollary~\ref{cor:qs-tight} gives $q_s=O_{\P}((\ln s)^{-1/2})$, and Theorem~\ref{thm:qs-as} gives $q_s=O((\ln\ln s)^{1+\varepsilon}/\sqrt{\ln s})$ almost surely; the only lower bound is $q_s\ge1/|\mathbf X\cap Q_s|$ when $x_0\in Q_s$ (Remark~\ref{rem:qs-heuristic}); in the cone the results of Section~\ref{sec:cone} are qualitative (Remark~\ref{rem:cone-credits}). The cone without an origin, and faithful embeddings in $\R^{1,D-1}$ in general, are not treated here.

\appendix
\section{The insertion cost}\label{app:insertion}

We work in Minkowski space $\R^{1,D-1}$ with $e_t=(1,0)$, so that $x\prec x+ae_t$ for $a>0$. For a finite set $P$, $h>0$ and $\lambda\in\cO_h(P)$, let
\[
\tau_\lambda(z)=\max(\{\lambda_y:y\in P,\ y\preccurlyeq z\}\cup\{0\}),\qquad\tau^\lambda(z)=\min(\{\lambda_y:y\in P,\ y\succcurlyeq z\}\cup\{h\}),
\]
two Borel functions with values in $[0,h]$, non-decreasing for the order. For $x\notin P$, $\ell_x(\lambda)=\tau^\lambda(x)-\tau_\lambda(x)\ge0$ is the length of the interval of values $\lambda_x$ that extend $\lambda$ to an element of $\cO_h(P\cup\{x\})$, and by Fubini $\vol_h(P\cup\{x\})=\vol_h(P)\,\E_\lambda[\ell_x]$ for $\lambda$ uniform on $\cO_h(P)$. The \emph{insertion cost} is
\[
\mathrm{cost}_P(x)=\ln\vol_h(P)-\ln\vol_h(P\cup\{x\})=-\ln\E_\lambda[\ell_x]\ \in[-\ln h,\infty).
\]

\begin{lemma}[Telescoping]\label{lem:I1}
Let $R$ be measurable with every section $R_x=\{t:(t,x)\in R\}$ an interval, and let $\Lambda$ be the measure of $\{x:|R_x|>0\}$ (measurable by Fubini). For every Borel $f:\R^D\to[0,h]$ non-decreasing for the order and every $a>0$, $\int_R[f(z+ae_t)-f(z)]\,dz\le ah\Lambda$, and likewise $\int_R[f(z)-f(z-ae_t)]\,dz\le ah\Lambda$.
\end{lemma}
\begin{proof}
The integrand lies in $[0,h]$. On a section $[t_1,t_2]$, if $t_2-t_1\ge a$ the integral telescopes to $\int_{t_2}^{t_2+a}f-\int_{t_1}^{t_1+a}f\le ah$, and otherwise it is at most $(t_2-t_1)h<ah$. Integrate over $x$.
\end{proof}

Let $R=\{t_0\le t<t_0+W,\ \alpha_j^-\le\alpha_j<\alpha_j^+\}$ be a long piece (\S\ref{sec:insertion}), so that $L_j=\alpha_j^+-\alpha_j^-\ge2W$, and $W/L_j\le\eta\le1$ as in Lemma~\ref{lem:DV}. By Lorentz invariance (volume, causal order and the Poisson law are preserved), we may assume that $R$ is not boosted. Then $|R|=W\prod_jL_j$, the sections are intervals, and $\Lambda\le\prod_j(L_j+W)\le2^{D-1}\prod_jL_j$, so $\Lambda/|R|\le2^{D-1}/W$. For $\nu>0$ put $r=\nu^{-1/D}$ and $T=W/r=W\nu^{1/D}$, assumed $\ge2$. Let $D_a^+(x)=\{z:x\prec z\preccurlyeq x+ae_t\}$ and $D_a^-(x)=\{z:x-ae_t\preccurlyeq z\prec x\}$, causal diamonds of volume $\kappa_Da^D$, $\kappa_D=\omega_{D-1}/(D2^{D-1})$.

\begin{lemma}[Insertion]\label{lem:ID}
Let $Y$ be a Poisson process on $R$ of intensity at least $\nu$, $x$ a random point of $R$ with density $g\le G/|R|$, and $P$ a random finite configuration with $Y\subset P\subset R$, $x\notin P$ almost surely, and $(P,Y)$ independent of $x$. Then
\[
\E[\mathrm{cost}_P(x)]\ \ge\ \ln(T/h)-\ln G-C_0(D)-\vartheta_T(G),
\]
with $\vartheta_T(G)=\min(1,C_DG\varepsilon_T)\ln T$ and $\varepsilon_T=e^{-a_DT^D}+C_D/T^2$, where $a_D>0$ and $C_D$ depend only on $D$.
\end{lemma}
\begin{proof}
\emph{Depth.} For $z\in D_a^+(x)$, $0\le\alpha_j(z)-\alpha_j(x)\le a$; so $D_a^+(x)\subset R$ as soon as $t_x+a<t_0+W$ and $\alpha_j(x)+a<\alpha_j^+$ for all $j$, and symmetrically for $D_a^-(x)$. Let $d^+(x)=\min(t_0+W-t_x,\min_j(\alpha_j^+-\alpha_j(x)))$, $d^-(x)=\min(t_x-t_0,\min_j(\alpha_j(x)-\alpha_j^-))$, $d=\max(d^+,d^-)$, and $\sigma(x)$ the sign achieving the maximum; then $D_a^{\sigma(x)}(x)\subset R$ for $a<d(x)$. For $a\le W/2$ the two conditions in $t$ cannot fail together, nor the two conditions in one $\alpha_j$, so $\{d<a\}$ lies in the corners $\{t>t_0+W-a,\ \alpha_k<\alpha_k^-+a\}$, the symmetric corners, and the edges $\{\alpha_j>\alpha_j^+-a,\ \alpha_k<\alpha_k^-+a\}$, $j\ne k$; hence $|\{d<a\}|\le C_Da^2|R|/(WL_{\min})\le C_Da^2|R|/W^2$.

\emph{Classes.} Let $a_j=2^jr$ and $J(x)=\min\{j:a_j<d(x),\ Y\cap D^{\sigma(x)}_{a_j}(x)\ne\emptyset\}$ ($\infty$ if there is none); the sets $A_j=\{J=j\}$ depend only on $Y$. For $x\in A_j$, $j<\infty$, and every $\lambda\in\cO_h(P)$: if $y\in Y$ with $x\prec y\preccurlyeq x+a_je_t$, then $\tau^\lambda(x)\le\lambda_y\le\tau_\lambda(x+a_je_t)$, so $\ell_x\le\tau_\lambda(x+a_je_t)-\tau_\lambda(x)$; symmetrically on the other side. By Lemma~\ref{lem:I1}, $\int_{A_j}\ell_x(\lambda)\,dx\le2a_jh\Lambda$ for every $\lambda$, hence $\int_{A_j}\bar\ell\le2a_jh\Lambda$ with $\bar\ell=\E_\lambda\ell_x$. On $A_\infty$, $\ell_x\le h$.

\emph{Jensen by class.} Given $(P,Y)$ let $q_j=\int_{A_j}g$. By convexity of $-\ln$,
\[
\int_{A_j}g(-\ln\bar\ell)\ge q_j\Bigl[\ln q_j-\ln\Bigl(\frac G{|R|}2a_jh\Lambda\Bigr)\Bigr]\ge q_j\Bigl[\ln q_j-\ln\frac{2^DG\,2^jh}{T}\Bigr],
\]
and $\int_{A_\infty}g(-\ln\bar\ell)\ge-q_\infty\ln h$. Summing, with $H(q_{<\infty})=-\sum_{j<\infty}q_j\ln q_j$ and $G\ge1$,
\[
\E_x[\mathrm{cost}\mid P,Y]\ge\ln\frac Th-\ln\bigl(2^DG\bigr)-q_\infty\ln T-\ln2\sum_jjq_j-H(q_{<\infty}).
\]
The linear terms pass to the expectation in $Y$, and $-H$ is convex, so $\E_Y[-H(q_{<\infty})]\ge-H(\bar q_{<\infty})$ with $\bar q_j=\E_Yq_j$.

\emph{Tails.} For fixed $x$ and $a_j<d(x)$ the diamonds $D^{\sigma(x)}_{a_k}(x)$, $k\le j$, are nested inside $R$, and $Y$ is independent of $x$, so $\P(J(x)>j\mid x)\le\exp(-\nu\kappa_Da_j^D)=\exp(-\kappa_D2^{jD})$. Hence $\bar q_j\le\exp(-\kappa_D2^{(j-1)D})$ for $j\ge1$, and $\sum_jj\bar q_j$ and $H(\bar q_{<\infty})$ are bounded by constants depending only on $D$. For $J=\infty$, $\P(J(x)=\infty\mid x)\le e\exp(-\nu\kappa_Dd(x)^D/2^D)$. On $\{d\ge W/2\}$ this is at most $e\exp(-\kappa_DT^D/4^D)$; on $\{d<W/2\}$, integration by parts against $F(a)=|\{d<a\}|\le C_Da^2|R|/(WL_{\min})$ gives at most $C_D|R|\nu^{-2/D}/(WL_{\min})\le C_D|R|/T^2$. So $\bar q_\infty\le\min(1,C_DG\varepsilon_T)$, and the lemma follows with $C_0(D)=C_D+\ln(2^D)$.
\end{proof}

The bound holds for every $\lambda$ in the second step, so no regularity of the typical labeling is used. We expect it to be sharp up to a constant, since the gap of labels around $x$ should be of order $h/T$, but we neither prove nor use a matching upper bound.

We now prove Lemma~\ref{lem:DV} of \S\ref{sec:insertion}.

\begin{proof}[Proof of Lemma~\ref{lem:DV}]
\emph{Upper side.} Write $X=Z^-\cup E$ with $Z^-$ and $E$ independent Poisson processes of intensities $N\rho^-$ and $N(\rho-\rho^-)$. Number the points of $E$ in a uniform order independent of everything else; given $|E|=k$ they are independent with density $(\rho-\rho^-)/\mu$, $\mu=\int_R(\rho-\rho^-)$, and independent of $Z^-$. Inserting them one by one and applying Lemma~\ref{lem:ID} with $Y=Z^-$ and $G=|R|\sup(\rho-\rho^-)/\mu$,
\begin{align*}
\E\ln\vol_h(X)&\le\E\ln\vol_h(Z^-)-\E|E|\bigl(\ln(T^-/h)-C_0\bigr)\\
&\quad+C_1N|R|\eta\rho^-\bigl(1+(\ln T^-)/(T^-)^2\bigr),
\end{align*}
where we used $N\mu\ln G\le N|R|\sup(\rho-\rho^-)/e$ (from $x\ln(A/x)\le A/e$). \emph{Lower side.} Write $Z^+=X\cup F$ with $F$ Poisson of intensity $N(\rho^+-\rho)$, independent of $X$, and remove the points of $F$ one at a time; Lemma~\ref{lem:ID} applies with $Y=X$, of intensity at least $N\rho^-$, since only void probabilities enter. This gives the same bound in the other direction, with $+\E|F|(\ln(T^-/h)-C_0)$.

\emph{Per-point form.} For a homogeneous Poisson process $Z$ of intensity $\nu$ on $R$, \eqref{eq:E1D} and Proposition~\ref{prop:cD}, after the dilation by $\nu^{1/D}$, give
\[
\E|Z|\bigl[\ln(h/T)+c_D-\varepsilon\bigr]\le\E\ln\vol_h(Z)\le\E|Z|\bigl[\ln(h/T)+c_D\bigr]+4\ln2\,T^2\Sigma(R'),
\]
the lower bound for $T\ge T_0(\varepsilon)$, and the boundary term is $\E|Z|\cdot4\ln2\sum_jW/L_j\le4(D-1)\ln2\,\eta\,\E|Z|$. Combining with the two sides above, $0\le\ln(\bar T/T^-)\le\ln(1+\eta)/D\le\eta/D$, $\E|E|\le\eta\E n$ and $\E|F|\le2\eta\E n$ gives the lemma, with $C$ depending only on $D$, $|c_D|$, $C_0$ and $C_1$.
\end{proof}

\begin{remark}[Arbitrary bounded factor]\label{rem:DVbounded}
The restriction $\eta\le1$ only simplifies the constants: for $\rho^+\le K\rho^-$, with $T^+=W(N\rho^+)^{1/D}$, the same proof gives the two bounds with $C\eta$ replaced by $C(1+K)(1+\ln K)$, the factor $\ln K$ coming from $\E|F|\ln(T^+/T^-)\le(K-1)\frac{\ln K}D\E n$ and from $\E n\ln(\bar T/T^-)\le\frac{\ln K}D\E n$ (the hypothesis $W/L_j\le\eta\le1$ on the geometry is kept, independently of $K$, for the boundary term): a loss $C(D,K)$ per point, without a factor $\ln N$. This is what is used for densities that are only continuous almost everywhere, in (Square) under $(H^\square_\rho)$ (\S\ref{sec:square}).
\end{remark}

\begin{lemma}[Global insertion bound]\label{lem:Ient}
Let $D=2$, $Q=(0,1)^2$ with the product order, labels in $[0,1]$, $Y$ a Poisson process on $Q$ of intensity at least $\nu\ge1$, $P$ a finite configuration with $Y\subset P$, and $x$ a point with density $g$ on $Q$, independent of $(P,Y)$. Then $\E[\mathrm{cost}_P(x)]\ge\frac12\ln\nu-\mathrm{KL}(g\,\|\,\mathrm{Leb}_Q)-C_0-C_1\nu^{-1/2}$ with absolute constants.
\end{lemma}
\begin{proof}
Follow the proof of Lemma~\ref{lem:ID} with $R=Q$, $h=1$. In null coordinates the diamonds are squares of side $a/\sqrt2$, the depth is defined with respect to the sides of $Q$, $|\{d<a\}|\le a^2$ for $a<1/\sqrt2$, and $\Lambda=\sqrt2$. Instead of $g\le G/|R|$, use the log-sum inequality:
\[
\int_Qg(-\ln\bar\ell)=-\int g\ln g+\sum_j\int_{A_j}g\ln\frac g{\bar\ell}\ge-\mathrm{KL}(g\|\mathrm{Leb}_Q)+\sum_jq_j\ln\frac{q_j}{\int_{A_j}\bar\ell},
\]
with $\int_{A_j}\bar\ell\le2\sqrt2\,2^jr$ for $j<\infty$ and $\int_{A_\infty}\bar\ell\le|A_\infty|$. The tail bounds for $\bar q_j$ hold without any hypothesis on $g$, and $H$ is concave. For the class $j=\infty$, $q_\infty\ln(q_\infty/|A_\infty|)\ge q_\infty\ln q_\infty+\frac12q_\infty\ln\nu-\ln(1+\sqrt\nu|A_\infty|)$ for $q_\infty\le1$ (with $u=\sqrt\nu|A_\infty|$: if $u>0$, then $q_\infty\ln u\le\max(0,\ln u)\le\ln(1+u)$ for $0\le q_\infty\le1$; if $u=0$, then $q_\infty=0$). The tail estimate of the proof of Lemma~\ref{lem:ID}, with $W=1$ and $T=\sqrt\nu$, gives $\E|A_\infty|\le C/\nu$, so $\E\ln(1+\sqrt\nu|A_\infty|)\le\ln(1+\sqrt\nu\,\E|A_\infty|)\le C_1\nu^{-1/2}$.
\end{proof}

\section{Proof of Theorem~\ref{thm:rate}}\label{app:rate}

Throughout, $P_T$ is a Poisson process of intensity $1$ on the cylinder $\mathbb T_L\times[0,T]$ of circumference $L$, with the order $q<q'$ if and only if $\tau'-\tau>d_L(z,z')$, which is transitive by the triangle inequality. For a finite order $P$ and $V>0$, $O_V(P)=\{x\in[0,V]^P\text{ non-decreasing}\}$, so $\operatorname{vol}O_V(P)=V^ne(P)/n!$ with $n=|P|$; we use $\operatorname{vol}O_V(\emptyset)=1$, $0\ln0=0$, and write $\ln(n\vee1)$ where needed. Put $H(T,V)=\E\ln\operatorname{vol}O_V(P_T)=G(T)+LT\ln(V/T)$, $G(T)=H(T,T)$, and $\delta(T)=\sigma_LLT-G(T)$. Constants $C,c$ are absolute and may change from line to line.

The proof has five steps: a net of cuts (\emph{The net}); counting and concentration of the entropy of the cuts of the net (Lemma~\ref{lem:rateC}); sorting of translates (Lemma~\ref{lem:rateS}); the balance inequality~\eqref{eq:ratebal}; and a dyadic recursion on the defect $\delta$, which gives the rate.

\emph{Super-additivity.} The function $G$ is super-additive, $G(T_1+T_2)\ge G(T_1)+G(T_2)$: restricting the labels of the points below the flat cut $\tau=T_1$ to $[0,T_1]$ and those above to $[T_1,T_1+T_2]$ gives a cell of $O_{T_1+T_2}(P_{T_1+T_2})$, and the two slabs have the laws of $P_{T_1}$ and $P_{T_2}$ by invariance in time (independence is not needed). By Fekete's lemma on $\R_+$, with the local lower bound below, $\sigma_L=\lim G/(LT)=\sup G/(LT)$, and $\delta\ge0$ is sub-additive. Finiteness of $\sigma_L$ is part~(U1) below.

\subsection*{Insertion and transfers}

\begin{lemma}\label{lem:rateI}
For a finite order $P$ with $n$ elements and $P+z$ an order on $P\cup\{z\}$ restricting to $P$, $t/(n+1)\le\operatorname{vol}O_t(P+z)/\operatorname{vol}O_t(P)\le t$. Consequently, if $F(A)=\ln\operatorname{vol}O_t(A)+\ln\operatorname{vol}O_{V-t}(P\setminus A)$ for $A\subseteq P$, transferring a set $S$ of points from one block to the other changes $F$ by at most $|S|\,(\ln n+|\ln(t/(V-t))|)$.
\end{lemma}
\begin{proof}
In a linear extension of $P$, $z$ can be inserted between its last predecessor and its first successor, in at least $1$ and at most $n+1$ positions, so $e(P)\le e(P+z)\le(n+1)e(P)$, and the volume ratio is $t\,e(P+z)/((n+1)e(P))$. For the second statement move one point at a time: removal from a block of size $k$ multiplies its volume by a factor in $[1/t,k/t]$, and addition to the other block, of size $n-k$, by a factor in $[(V-t)/(n-k+1),V-t]$.
\end{proof}

\subsection*{Uniform bounds}
\emph{(U1) $\sup_{L\ge1}\sigma_L\le C_1$.} Cut the slab into the slices $S_k=\mathbb T_L\times[kL/2,(k+1)L/2)$ with $m_k$ points. A point of $S_k$ and a point of $S_{k+2}$ are comparable, since $\tau'-\tau>L/2\ge d_L$ almost surely; so the word of slice labels of a linear extension is determined by its restrictions to pairs of consecutive slices, and $e(P)\le\prod_ke(S_k)\prod_k\binom{m_k+m_{k+1}}{m_k}$. If $S_k$ has width $w_k$, Dilworth's theorem partitions it into $w_k$ chains, so $e(S_k)\le w_k^{m_k}$. An antichain of the cylinder lifts to an antichain of the plane order in a fundamental domain, and the rectangle $L\times L/2$ fits, in light-cone coordinates, in a square of area $\mathcal A=9L^2/8$; the expected number of antichains with $j$ points is at most $\mathcal A^j/(j!)^2\le(e^2\mathcal A/j^2)^j$, so $\P(w_k\ge j)\le4^{-j}$ for $j\ge2e\sqrt{\mathcal A}$, and $w_k\le C_2L$ with exponential tails, uniformly in $L\ge1$. Then $\ln\operatorname{vol}O_T(P)\le n\ln(eT/n)+\sum_km_k\ln w_k+2n\ln2$. By concavity $\E\,n\ln(eT/n)\le LT(1-\ln L)$, and by Cauchy--Schwarz on $\{w_k>C_2L\}$, with $m_k$ Poisson of mean at most $L^2/2$, $\E\sum_km_k\ln w_k\le LT\ln(C_2L)+C(T/L+1)$, with no independence between $m_k$ and $w_k$ needed. Dividing by $LT$ and letting $T\to\infty$ gives $\sigma_L\le1+\ln C_2+2\ln2+C/L^2$.

\emph{(U2) $G(r)\ge-Lr(\frac32+\ln^+(1/r))$ for all $L\ge1$, $r>0$.} To each point $q$ of the slab of height $r$ associate $[\tau_q,\tau_q+b_q]$ with $b_q=\min(1,r-\tau_q,\inf_{q'>q}(\tau_{q'}-\tau_q))$. If $q<q'$ then $\tau_q+b_q\le\tau_{q'}$, so the product of these intervals lies in $O_r(P_r)$ and $-\ln\operatorname{vol}O_r(P_r)\le\sum_q-\ln b_q$. For $0<x<1$, the points within time $x$ of the upper boundary have mean number $L\min(r,x)$, and every other point with $b_q<x$ has a successor in its future cone truncated at height $x$, of area at most $x^2$; by the Mecke formula, $\E\sum_q\one\{b_q<x\}\le L\min(r,x)+Lrx^2$. Tonelli gives $-G(r)\le\int_0^1(L\min(r,x)+Lrx^2)\,dx/x\le Lr(\frac32+\ln^+(1/r))$. With (U1) and $\sup_{0<r<1}r\ln(1/r)=1/e$, this gives $\delta(r)\le C_UL\max(r,1)$ for all $r>0$.

\subsection*{Comparison of free and flat cuts}
Consider a slab of height $2T$, with $L\ge1$ and $T\ge2$, labels in $[0,V]$ and the cut value $t=V/2$. By the exact scaling $H(T,V)=G(T)+LT\ln(V/T)$, both sides of the balance~\eqref{eq:ratebal} below depend on $V$ through the same term $2LT\ln V$, so we take $V=2T$, $t=T$; then $\ell:=\ln(LT^2)+|\ln t|\le3\ln(LT)+C$. (We assume $T\ge2$, so that $\ln(LT)\ge\ln2$ and the error term below does not vanish. We also use $H(0,V)=0$, $\delta(0)=0$ and $\ln(w_k\vee1)$, which settle the end cuts, the empty remainder of the stacking and the empty slices.)

\emph{The net.} For an order ideal $I$ put $\gamma_I(z)=\max(0,\max_{q\in I}(\tau_q-d_L(z,z_q)))$, which is $1$-Lipschitz, and almost surely $I=\{q:\tau_q\le\gamma_I(z_q)\}$. Let $a=L/\lceil L\rceil\in(\frac12,1]$ and let $\mathcal N$ be the set of piecewise affine functions on the grid of step $a$ with nodal values in $a\mathbb Z\cap[0,2T]$ and increments in $\{-a,0,a\}$. Rounding down the nodal values of $\gamma_I$ gives $\gamma'\in\mathcal N$ with $-a/2\le\gamma_I-\gamma'<3a/2$, so $I_{\gamma'-2}\subset I\subset I_{\gamma'+2}$, and $\ln|\mathcal N|\le\lceil L\rceil\ln3+\ln(4T+1)$. For $g\in\mathcal N$ the band $B_g=\{(z,u):|u-g(z)|\le2\}$ has area at most $4L$; with $Z=\max_g|P\cap B_g|$, $\P(Z\ge x)\le|\mathcal N|\exp(4L(e-1)-x)$, so $\E Z\le C(L+\ln T)$ and $\E Z^2\le C(L+\ln T)^2$. Path by path, the number of ideals is at most $|\mathcal N|2^Z$, and by Lemma~\ref{lem:rateI} and Cauchy--Schwarz (with $\E\ln^2(N\vee1)\le C\ln^2(LT)$ for $N$ Poisson of mean $2LT$), replacing $I$ by the cut $I_{\gamma'}$ costs at most $C(L+\ln T)\ln(LT)$ in expectation.

\begin{lemma}\label{lem:rateC}
Let $\gamma'\in\mathcal N$ be deterministic, $R_1=\{\tau\le\gamma'\}$, $R_2$ its complement, of areas $\mu_1+\mu_2=2LT$, and $F=F_1+F_2$ with $F_1=\ln\operatorname{vol}O_t(P\cap R_1)$, $F_2=\ln\operatorname{vol}O_{V-t}(P\cap R_2)$. Then
\[
\E\max_{\gamma'\in\mathcal N}(F-\E F)\le C\ln(LT)\sqrt{LT(L+\ln T)}+C(L+\ln T)\ln^2(LT).
\]
\end{lemma}
\begin{proof}
Let $n_i=|P\cap R_i|$, Poisson of mean $\mu_i$, and $\ell_u=\ell+\ln(2+u)$. (a) Given $n_1=k\ge2$, the points of $R_1$ are i.i.d.\ uniform and moving one changes $F_1$ by at most $\ln k$ (Lemma~\ref{lem:rateI}), so McDiarmid's inequality gives $\P(|F_1-m_1(k)|\ge x\mid n_1=k)\le2\exp(-2x^2/(k\ln^2k))$ with $m_1(k)=\E[F_1\mid n_1=k]$; for $k\le1$, $F_1$ is determined by $k$. (b) By Lemma~\ref{lem:rateI} on average, $m_1(k+1)-m_1(k)\in[\ln t-\ln(k+1),\ln t]$, so $|m_1(k)-m_1(k')|\le|k-k'|(|\ln t|+\ln(\max(k,k')+1))$; the same holds for $F_2$. (c) Let $k_i=\lfloor\mu_i\rfloor$, $m_0=m_1(k_1)+m_2(k_2)$, $x=u/(16C\ell_u)$ and $B=\{|n_i-\mu_i|\le x,\ i=1,2\}$. Bernstein's inequality for the Poisson law gives $\P(B^c)\le4\exp(-c\min(u^2/(LT\ell_u^2),u/\ell_u))$. On $B$, $\ln(n_i+1)\le C\ell_u$, so by (b) $|m_i(n_i)-m_i(k_i)|\le u/8$ once $u\ge C\ell\sqrt{LT}$, and by (a) $\P(B\cap\{|F_i-m_i(n_i)|\ge u/8\})\le2\exp(-cu^2/((LT+u)\ell_u^2))$. Summing, for $u\ge C\ell\sqrt{LT}$,
\[
\P(|F-m_0|\ge u)\le8\exp\bigl(-\varphi(u)\bigr),\qquad\varphi(u)=c\min\bigl(u^2/(LT\ell_u^2),\,u/\ell_u^2\bigr).
\]
(d) Integrating, $|\E F-m_0|\le\E|F-m_0|\le C\ell\sqrt{LT}$. (e) Let $u_0=C(\ell\sqrt{LT\ln|\mathcal N|}+\ell^2\ln|\mathcal N|)$, so that $\ell_{u_0}\le C\ell$ and $\varphi(u_0)\ge2\ln(8|\mathcal N|)$. For $v=u/u_0\ge1$, $\ell_u\le v^{1/4}\ell_{u_0}$ (as $\ln v\le4(v^{1/4}-1)$ and $\ell_{u_0}\ge4$), so $\varphi(u)\ge\sqrt v\,\varphi(u_0)$, and $|\mathcal N|\int_{u_0}^\infty8e^{-\varphi(u)}du\le8|\mathcal N|u_0\int_1^\infty e^{-\varphi(u_0)\sqrt v}dv\le Cu_0$. Hence $\E\max_{\mathcal N}(F-\E F)\le C\ell\sqrt{LT}+Cu_0$, and $\ln|\mathcal N|\le C(L+\ln T)$, $\ell\le3\ln(LT)+C$ give the bound.
\end{proof}

\begin{lemma}[Sorting of translates]\label{lem:rateS}
Let $\gamma:\mathbb T_L\to[0,2T]$ be deterministic and $1$-Lipschitz, and $I_\gamma=\{q:\tau_q\le\gamma(z_q)\}$. Then $\E F(I_\gamma)\le\sup_h\E F(I_h)+C\ln(LT)$, where $I_h$ is the flat cut at height $h$.
\end{lemma}
\begin{proof}
Let $M=\lceil L^2\rceil$ and $\gamma_j(z)=\gamma(z+jL/M)$. Each $I_{\gamma_j}$ is an ideal (if $q'<q$ and $\tau_q\le\gamma(z_q)$, then $\tau_{q'}<\gamma(z_q)-d_L\le\gamma(z_{q'})$), and $\E F(I_{\gamma_j})=\E F(I_\gamma)$ by rotation invariance of the law of the slab. The functional $F$ is supermodular on ideals, by Fishburn's inequality~\cite{Fis84} and its dual, so sorting~\cite{Pin19} gives $\sum_jF(I_{\gamma_j})\le\sum_jF(I_{\gamma^{(j)}})$, where $\gamma^{(j)}$ is the $j$-th largest value of the translates. Each $\gamma^{(j)}$ is deterministic, $1$-Lipschitz, $L/M$-periodic, with oscillation at most $L/(2M)$; so $I_{\gamma^{(j)}}$ differs from the flat cut at the middle height $h_j$ by a band of area at most $L^2/(2M)\le\frac12$, which costs at most $C\ln(LT)$ in expectation by Lemma~\ref{lem:rateI} and Cauchy--Schwarz.
\end{proof}

\begin{lemma}[Balance of the slab entropy]\label{lem:ratebal}
With $H$ as in this appendix, for $L\ge1$, $T\ge2$ and $V>0$,
\begin{equation}\label{eq:ratebal}
H(2T,V)\le\sup_{0\le h\le2T}\bigl[H(h,V/2)+H(2T-h,V/2)\bigr]+\mathfrak E(T),
\end{equation}
where $\mathfrak E(T):=C\ln(LT)\sqrt{LT(L+\ln T)}+C(L+\ln T)\ln^2(LT)$ with an absolute constant $C$, and the supremum is attained. The term in the supremum is the entropy of the cell in which the flat cut at height $h$ gives the labels $[0,V/2]$ to the points below and $[V/2,V]$ to those above; at $h=0$ and $h=2T$ one block is empty and $H(0,\cdot)=0$, since $\operatorname{vol}O_V(\emptyset)=1$.
\end{lemma}
\begin{proof}
Combining the net, Lemma~\ref{lem:rateC} and Lemma~\ref{lem:rateS}, and the existence of a maximizing flat cut (realize all flat cuts on one slab: $h\mapsto\E F(I_h)$ is continuous by dominated convergence, with the integrable bound $n|\ln T|+\ln n!$, $n=|P_{2T}|$), we get~\eqref{eq:ratebal} (at the label value $t$, the labelings split at exact volume into cells indexed by the ideals $I$, of volumes $e^{F(I)}$, so $\ln\vol O_V\le\max_IF(I)+\ln\#\{\text{ideals}\}$, and the expectation of the second term is $O(L+\ln T)$ by the net).
\end{proof}

\subsection*{From the balance to the rate}
With $\Delta(h,v)=\delta(h)+Lh\,\Psi(v/h)$, $\Psi(r)=r-1-\ln r$, the identity $\Delta(s,s)-\Delta(h,s/2)-\Delta(s-h,s/2)=\delta(s)-\delta(h)-\delta(s-h)-Ls\,\mathrm{KL}(p\|\frac12)$ for $h=ps$ and~\eqref{eq:ratebal} give, at the maximizing cut, $\delta(s)\ge\delta(h)+\delta(s-h)+Ls\,\mathrm{KL}(p\|\frac12)-\mathfrak E(s/2)$; the maximizer does not depend on $V$, and $V$ no longer appears. With sub-additivity, $\mathrm{KL}(p\|\frac12)\le\mathfrak E(s/2)/(Ls)$, and since $p\ln(2p)+(1-p)\ln(2(1-p))\ge2(p-\frac12)^2$, for $s\ge X_0=A(\ln^2(2L)+1)$ with $A$ a large absolute constant, $p\in[\frac14,\frac34]$, uniformly in $L\ge1$: with $b_L(T)=\ln(LT)\sqrt{(L+\ln T)/(LT)}$, the ratio of the second error term of $\mathfrak E$ to the first is $b_L(T)$, and the terms of $b_L(T)^2$ are bounded by constants times $\ln^2L/T$, $\ln^2T/T$, $(\ln^2L/L)(\ln T/T)$ and $\ln^3T/(LT)$, which are uniformly small for $T\ge A(1+\ln^2(2L))$ and $A$ large; this also covers the half argument $T=s/2$ in each class of the tree after adjusting $A$.

\emph{Tree.} Start from $nX$ with $n\to\infty$ and split at the maximizing cut every piece of size $\ge2X$, iterating the scalar inequality $\delta(h)+\delta(s-h)\le\delta(s)+\mathfrak E(s/2)$. Nodes of the same dyadic class $j$ (sizes in $[2^jX,2^{j+1}X)$) are at most $3$ on a chain of ancestors, so by Mirsky's theorem the class is a union of $3$ antichains of the tree, each with at most $n/2^j$ nodes; with $\varepsilon(X)=A\ln(LX)\sqrt{LX(L+\ln X)}$ and $\mathfrak E(s/2)\le C\varepsilon(2^jX)\le C2^{j/2}(1+j)^{3/2}\varepsilon(X)$ in class $j$, the total error is at most $Cn\varepsilon(X)$. Since $\delta(nX)/n\to0$ at fixed $L,X$, the average of $\delta$ over the at least $n/2$ leaves, of sizes in $[X/2,2X]$, is at most $C\varepsilon(X)$: for every $X\ge X_0$ there is $h_X\in[X/2,2X]$ with $\delta(h_X)\le C\varepsilon(X)$. No prior rate is used.

\emph{Greedy stacking.} While $r_i\ge4X_0$, take $h=h_{r_i/4}\in[r_i/8,r_i/2]$ and $k_i=\lfloor r_i/h\rfloor\in[2,8]$ copies, leaving $0\le r_{i+1}<h\le r_i/2$. By sub-additivity, $\delta(T)\le8\sum_iC\varepsilon(T2^{-i-2})+\delta(r_\mathrm{final})\le C\ln(LT)\sqrt{LT(L+\ln T)}+4C_ULX_0$. Dividing by $LT$: for $T\ge X_0$, $X_0/T\le\sqrt{X_0/T}\le C\ln(LT)\sqrt{(L+\ln T)/(LT)}$; for $2\le T<X_0$ the right side of Theorem~\ref{thm:rate} is at least a positive absolute constant, and $\delta/(LT)\le C_U$ suffices. \qed

\section{Proof of the quantitative concentration}\label{app:QC}

This appendix proves the one-dimensional inequality behind the exact stability profile (Lemma~\ref{lem:L1d}), then Theorem~\ref{thm:QC}.

\subsection{The one-dimensional inequality}

Recall $c(a)=\ln(\sinh(a/2)/(a/2))$ for $a>0$, $c(0)=0$, the logarithmic Laplace transform of $Y-\frac12$ for $Y$ uniform on $[0,1]$, and $J_0(d)=\sup_{a\ge0}(ad-c(a))$; $g_a(x)=a^{-1}\ln(1+(e^a-1)x)$ is the quantile function of the law $\nu_a$ of density $ae^{ay}/(e^a-1)$ on $[0,1]$, and $\check g_a(x)=1-g_a(1-x)$.

\begin{lemma}[One-dimensional stability]\label{lem:L1d}
For every non-decreasing $g:(0,1)\to[0,1]$, $I_1(g):=-\int_0^1\ln g'\ge J_0(W(g))$ with $W(g)=\int_0^1|g(x)-x|\,dx$. Equality holds for $g=g_a$, and $W(g_a)=c'(a)$ ranges over $(0,\frac12)$. If equality holds with $W(g)=d\in(0,\frac12)$, then $g=g_a$ or $g=\check g_a$ a.e., $c'(a)=d$. Moreover
(e) for $a>0$, $-\int_0^1\ln g_a'=ac'(a)-c(a)=J_0(c'(a))$;
(f) the function $J_0$ is convex, strictly increasing and continuous on $[0,\frac12)$, $J_0=+\infty$ on $[\frac12,\infty)$, $J_0(d)\ge6d^2$ and $J_0(d)=6d^2+O(d^4)$.
\end{lemma}

The inequality is known in equivalent forms: Bobkov, Houdr\'e and Tetali~\cite[Prop.~4.1, p.~267]{BHT06} show, for a class of laws on $\R$ that contains the uniform law on $[0,1]$, that the centered Laplace transform $\E e^{t(f-\E f)}$ of $1$-Lipschitz functions $f$ is maximized by the identity, and with the duality of Gozlan and L\'eonard~\cite[Thm.~7.8(a,b)]{GL07} this gives $H(\nu\,|\,\mathrm{Leb})\ge J_0(W_1(\nu,\mathrm{Leb}))$ on $[0,1]$, which is the inequality for the quantile function $g$ of $\nu$. We give the proof for completeness, since its equality case is used in Section~\ref{sec:stab}.

\begin{proof}
A Donsker--Varadhan bound and a Kantorovich potential reduce the inequality to a comparison of Laplace transforms for $1$-Lipschitz functions of a uniform variable; the equality case follows equality through these steps.

\emph{(a) A Donsker--Varadhan lower bound.} Let $E=\{x:g'(x)\text{ exists, is finite and }>0\}$. If $|(0,1)\setminus E|>0$, then $g'=0$ on a set of positive measure ($g'$ exists almost everywhere and is $\ge0$), and $I_1(g)=+\infty$. Otherwise $|E|=1$. The measure $m(B)=\int_{g^{-1}(B)\cap E}g'\,dx$ satisfies $m\le\mathrm{Leb}$: for an interval $J$, $g^{-1}(J)$ is an interval $(x_1,x_2)$ up to its endpoints, and $\int_{x_1}^{x_2}g'\le g(x_2-)-g(x_1+)\le|J|$ by Lebesgue's inequality for monotone functions; this passes to open sets (countable disjoint unions of intervals), then to Borel sets by outer regularity of Lebesgue measure: $m(B)\le m(O)\le\mathrm{Leb}(O)$ for every open $O\supset B$, and one takes the infimum over $O$. Hence $\int_EF(g(x))g'(x)\,dx\le\int_0^1F(y)\,dy$ for every Borel $F\ge0$. For $f:[0,1]\to\R$ continuous, with $F=e^f$ and Jensen's inequality for the probability $dx|_E$,
\[
\ln\int_0^1e^f\ge\ln\int_Ee^{f(g(x))+\ln g'(x)}\,dx\ge\int_E\bigl[f(g(x))+\ln g'(x)\bigr]dx .
\]
(If $\int\ln^-g'=\infty$, then $I_1=\infty$; and $\int\ln^+g'\le\int g'\le1$.) Hence, for every continuous $f$,
\begin{equation}\label{eq:L1d-DV}
I_1(g)\ge\int_0^1f(g(x))\,dx-\ln\int_0^1e^{f(y)}\,dy .
\end{equation}

\emph{(b) The Kantorovich potential.} Let $U_+=\bigcup_{g(x)>x}(x,g(x))$ and $U_-=\bigcup_{g(x)<x}(g(x),x)$. They are disjoint: if $z\in(x_1,g(x_1))\cap(g(x_2),x_2)$, then $x_1<x_2$ gives $g(x_1)\le g(x_2)<z<g(x_1)$, and $x_2<x_1$ gives $z<x_2<x_1<z$. Put $\sigma=1$ on $U_+$, $\sigma=-1$ on $U_-$, $\sigma=0$ elsewhere, and $\phi(z)=\int_0^z\sigma$: $\phi$ is $1$-Lipschitz and $\phi(g(x))-\phi(x)=|g(x)-x|$ for every $x$. So $\int\phi(g)=\int\phi+W(g)$.

\emph{(c) A Laplace bound (the dispersive order implies the convex order).} For every $1$-Lipschitz $\phi$ on $[0,1]$ and $a\ge0$,
\begin{equation}\label{eq:L1d-Lap}
\int_0^1e^{a(\phi-\int\phi)}\le\int_0^1e^{a(y-\frac12)}\,dy=e^{c(a)} .
\end{equation}
Let $F_\phi$ be the distribution function of $\phi(Y)$, $Y$ uniform, and $[m,M]$ the range of $\phi$. For $m\le z_1<z_2\le M$, $F_\phi(z_2)-F_\phi(z_1)\ge z_2-z_1$: take $y_1,y_2$ with $\phi(y_i)=z_i$, say $y_1<y_2$, and let $y_1^*=\sup\{y\in[y_1,y_2]:\phi(y)\le z_1\}$, $y_2^*=\inf\{y\in[y_1^*,y_2]:\phi(y)\ge z_2\}$; on $(y_1^*,y_2^*)$, $z_1<\phi<z_2$, and $y_2^*-y_1^*\ge z_2-z_1$ since $\phi$ is $1$-Lipschitz. So the quantile function $Q$ of $\phi(Y)$ is non-decreasing and $1$-Lipschitz, and $\phi(Y)$ has the law of $Q(Y)$. Put $X'=Q(Y)-\E Q(Y)$, $Y'=Y-\frac12$ and $\Delta(y)=(Q(y)-\E Q)-(y-\frac12)$: $\Delta$ is non-increasing ($Q'\le1$ almost everywhere) with mean $0$. For $\psi$ convex and differentiable (here $\psi(x)=e^{ax}$), $\psi(Y')\ge\psi(X')-\psi'(X')\Delta(Y)$; $\psi'(X')$ is a non-decreasing function of $Y$ and $\Delta(Y)$ a non-increasing one, so $\E[\psi'(X')\Delta(Y)]\le\E\psi'(X')\,\E\Delta(Y)=0$ by Chebyshev's inequality for two monotone functions of the same variable. Hence $\E\psi(X')\le\E\psi(Y')$. This is the classical fact that the dispersive order implies the dilation order~\cite[Theorem~3.B.16]{SS07}.

\emph{(d) Conclusion.} By~\eqref{eq:L1d-DV} with $f=a\phi$, (b) and~\eqref{eq:L1d-Lap}, $I_1(g)\ge a\int\phi+aW-\ln\int e^{a\phi}\ge aW-c(a)$. Take the supremum over $a\ge0$.

\emph{(e) Equality for $g_a$.} The derivative is $g_a'(x)=(e^a-1)/(a(1+(e^a-1)x))$, and $\nu_a=(g_a)_\#\mathrm{Leb}$ has density $\rho_a(y)=ae^{ay}/(e^a-1)$. So $I_1(g_a)=\int\rho_a\ln\rho_a=a\E_{\nu_a}Y-\ln((e^a-1)/a)=a(c'(a)+\frac12)-c(a)-\frac a2=ac'(a)-c(a)$, and $W(g_a)=\int(g_a-x)\,dx=\E_{\nu_a}Y-\frac12=c'(a)$, since $g_a\ge\mathrm{id}$. Moreover $ac'(a)-c(a)=J_0(c'(a))$, since the supremum over $b$ of $bc'(a)-c(b)$ is attained at $b=a$, $c$ being convex. And $c'(a)=\frac12\coth(a/2)-\frac1a$ increases from $0$ to $\frac12$.

\emph{(f) Properties of $J_0$.} The function $J_0$ is a supremum of affine functions, hence convex; it is finite and continuous on $[0,\frac12)$, where it equals $ac'(a)-c(a)$ at $d=c'(a)$, strictly increasing since $J_0(0)=0$ and $J_0>0$ on $(0,\frac12)$ with $J_0$ convex; for $d\ge\frac12$, $ad-c(a)\ge a(d-\frac12)+\ln a-C\to\infty$ as $a\to\infty$, since $c(a)=\frac a2-\ln a+O(1)$. Next, $\sinh(x)/x=\sum_jx^{2j}/(2j+1)!\le\sum_j(x^2/6)^j/j!=e^{x^2/6}$, since $(2j+1)!\ge6^jj!$. So $c(a)\le a^2/24$ and $J_0(d)\ge\sup_a(ad-a^2/24)=6d^2$. Near $0$, $c(a)=a^2/24-a^4/2880+O(a^6)$, so $J_0(d)=6d^2+O(d^4)$, and $6$ is optimal.

\emph{Equality case.} Let $W(g)=d\in(0,\frac12)$, $I_1(g)=J_0(d)$, and $a>0$ with $c'(a)=d$, so that $J_0(d)=ad-c(a)$. With $\phi$ the potential of (b) and $f=a\phi$, the chain $I_1(g)\ge a\int\phi(g)-\ln\int e^{a\phi}\ge a(\int\phi+W)-(a\int\phi+c(a))=aW-c(a)$ consists of equalities. First,~\eqref{eq:L1d-Lap} is an equality. In its proof the convexity remainder $\Theta=\psi(Y')-\psi(X')+\psi'(X')\Delta(Y)$ is non-negative ($\psi(x)=e^{ax}$ is strictly convex) and $\E\psi(Y')-\E\psi(X')\ge\E\Theta\ge0$; so $\Theta=0$ almost surely, hence $\Delta(Y)=0$ almost surely by strict convexity, and $Q(y)=y+\text{const}$: $\phi(Y)$ is uniform on an interval of length $1$. Since $\phi$ is $1$-Lipschitz on $[0,1]$, its range has length at most $1$, with equality only if $|\phi(1)-\phi(0)|=1$, that is $\phi(y)=\phi(0)\pm y$; as $\phi(z)=\int_0^z\sigma$ with $\sigma\in\{-1,0,1\}$, $\sigma=1$ almost everywhere or $\sigma=-1$ almost everywhere. If $\sigma=1$, then $|U_-|=0$, $g\ge\mathrm{id}$ almost everywhere, and $f(y)=ay+\text{const}$. Equality in the Jensen step of (a) ($\ln$ strictly concave, $dx$ a probability on $E$, $|E|=1$) forces $ag(x)+\ln g'(x)=\text{const}$ almost everywhere, that is $g'=Ke^{-ag}$ almost everywhere; and the equality $\int_EF(g)g'=\int F$ with $F=e^f>0$ and $m\le\mathrm{Leb}$ forces $m=\mathrm{Leb}$, in particular $\int g'=1$, so $g$ is absolutely continuous with $g(0+)=0$, $g(1-)=1$ (since $\int g'\le g(1-)-g(0+)\le1$). Then $(e^{ag})'=aK$ almost everywhere, and $e^{ag}$ is absolutely continuous (a Lipschitz function on $[0,1]$ of an absolutely continuous function), so $e^{ag(x)}=1+aKx$, and $g(1-)=1$ gives $aK=e^a-1$: $g=g_a$. If $\sigma=-1$, the symmetry $x\mapsto1-g(1-x)$ gives $g=\check g_a$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:QC}}

The proof has six steps: regular profiles $\theta_g$ approximate every monotone profile; an exact formula gives the expected entropy of each piece~\eqref{eq:QCpiece}; Lemmas~\ref{lem:QCupper} and~\ref{lem:QClower} bound the entropy of a regular profile from above and below; a coding of the labelings and the Brunn--Minkowski inequality bound the entropy of each code; McDiarmid's inequality and a union bound over the codes give the concentration; and the stability theorem~\ref{thm:stab} turns an entropy deficit into an $L^1$ distance.

We first work with a Poisson sprinkling $\Pi$ of intensity $N$ on $Q$, and pass to $X_N$ at the end. Write $f(\nabla\theta)=\frac12\ln q(\nabla\theta)=\frac12\ln(2\theta_u\theta_v)$ for the integrand of \S\ref{sec:squaresetting} and $\cS_1[\theta]=\int_Qf(\nabla\theta)$ for the functional with $\rho=1$, so that $\cS_1=-I$, $\cS_1\le0$ on $\cA$ and $\cS_1[\tau^*]=0$. The scales are $b\asymp a^6$ (side of the squares), $h\asymp a^8$ (thickness of the slices) and $r\asymp a^{12}$ (mesh of the coding), inverses of integers up to constants. For a finite set $P$ and bounds $l\le s:P\to[0,1]$ put $Z_{l,s}(P)=\vol\{\lambda\in\mathcal O(P):l(x)\le\lambda_x\le s(x)\}$, so that $Z(P)=Z_{0,1}(P)$; and $A(T)=\psi_2(T)+\ln T$, as in the proof of Theorem~\ref{thm:c2rate}.

\emph{Regular profiles.} Let $\mathcal K_a$ be the class of $\theta:Q\to[0,1]$ of class $C^2$ with $\theta_u,\theta_v\in[a,C_0/a]$ and $|D^2\theta|\le C_0/a^2$, $C_0$ absolute. Fix once and for all $k\in C_c^\infty(B_1)$, $k\ge0$, $\int k=1$, and put $k_a(z)=a^{-2}k(z/a)$, so that $\|\nabla k_a\|_1\le C/a$, $\|D^2k_a\|_1\le C/a^2$ and $\|k_a\|_\infty\le C/a^2$ (the constants $C_0$, $C_1$ are chosen after $k$). For a non-decreasing $g:Q\to[0,1]$, extended to $\R^2$ by $g(z)=\sup\{g(x):x\in Q,\ x\le z\}$ ($\sup\emptyset=0$), put
\[
\theta_g=(1-2a)(k_a*g)+a(u+v).
\]
Then $\theta_g\in\mathcal K_a$ ($|\nabla(k_a*g)|\le\|\nabla k_a\|_1\le C/a$, $|D^2(k_a*g)|\le C/a^2$, values in $[0,1]$ since $u+v\le2$ and $k_a*g\in[0,1]$), and $\|\theta_g-g\|_{L^1(Q)}\le Ca$, since $\|g(\cdot-y)-g\|_{L^1(Q)}\le C|y|$ for bounded non-decreasing $g$, and the affine terms $-2a(k_a*g)+a(u+v)$ contribute at most $2a$.

\emph{The pieces: exact formula for the expectation.} Let $F(u,v)=c_0+p_1u+p_2v$ with $p_1,p_2>0$ and let $R=\{F\in[f_0,f_0+d),\ u\in[u_0,u_0+\ell)\}$ be a rectangle in the chart $(F,u)$. For a homogeneous Poisson process $\Pi_R$ of intensity $N$ on $R$ (equal to $\Pi\cap R$ if $R\subset Q$; otherwise obtained by completion, step (iv) of the proof of Lemma~\ref{lem:QClower}), $\Pi_R$ is, after the boost that straightens $F$ and the dilation by $\sqrt N$, a piece $M_T(R')$ of \S\ref{sec:local} of proper thickness $T=\sqrt N\,d/\sqrt{2p_1p_2}$, since $q(\nabla F)=2p_1p_2$. Its mean number of points is $N|R|$. For labels in an interval of length $w$,~\eqref{eq:E1D} (with $\Sigma=1$ for planar pieces) gives
\begin{equation}\label{eq:QCpiece}
\begin{gathered}
\E\ln\vol_w(\Pi_R)=N|R|\bigl[A(T)-\tfrac12\ln N+\tfrac12\ln(2p_1p_2)+\ln(w/d)\bigr]+E_R,\\
0\le E_R\le4\ln2\cdot T^2,
\end{gathered}
\end{equation}
because $\ln\vol_w=|P|\ln w+\ln\vol_1$, $\psi_2(T)=A(T)-\ln T$ and $-\ln T=-\frac12\ln N-\ln d+\frac12\ln(2p_1p_2)$.

\begin{lemma}[Upper bound for a regular profile]\label{lem:QCupper}
Let $\theta\in\mathcal K_a$, $\varepsilon\le C_1a^{10}$, and $Q'\subset Q$ a union of squares of the grid of side $b$ whose complement has area $O(a)$. Then
\[
\E\ln\vol\{\lambda\in\mathcal O(\Pi\cap Q'):|\lambda_x-\theta(x)|\le\varepsilon\ \forall x\}\le N\bigl[c_2-\tfrac12\ln N+\cS_1[\theta]+Ca\ln N\bigr].
\]
\end{lemma}
\begin{proof}
In a square $K$ of the grid (side $b$, center $z_K$), the tangent $F_K=c_0+p_1u+p_2v$ of $\theta$ at $z_K$ satisfies $|\theta-F_K|\le\zeta_b:=C_0b^2/a^2=O(a^{10})$ on $K$, and $|\frac12\ln(2p_1p_2)-f(\nabla\theta)|\le Cb/a^3=O(a^3)$ on $K$, since $|\nabla\ln\theta_u|\le(C_0/a^2)/a$. Cut $K$ by the levels $F_K\in[kh,(k+1)h)$; for each $k$ keep the rectangle of the chart $(F_K,u)$ formed by the $u$ for which the whole interval $F_K\in[kh,(k+1)h)$ is reached on the vertical segment $\{u\}\times[v_0,v_0+b]$ of $K$ (an interval of $u$; at fixed $u$ one loses a vertical length at most $2h/p_2\le2h/a$). The points of $\Pi\cap Q'$ outside these rectangles are forgotten, and so are all relations between different rectangles: neither operation decreases the volume (integrate a label over its window, of length at most $2\varepsilon\le1$; remove constraints). On a rectangle $R$ the labels lie in $[kh-\zeta_b-\varepsilon,(k+1)h+\zeta_b+\varepsilon]$, an interval of length $w=h+2\zeta_b+2\varepsilon$, and are ordered inside $R$. So the volume is at most $\prod_R\vol_w(\Pi\cap R)$, and by~\eqref{eq:QCpiece} with $d=h$, $A(T)\le c_2$ and $\ln(w/d)=O(a^{10}/a^8)=O(a^2)$,
\[
\E\ln\vol\le\sum_RN|R|\bigl[c_2-\tfrac12\ln N+\tfrac12\ln(2p_Kq_K)+Ca^2\bigr]+\sum_R4\ln2\cdot T_R^2 .
\]
(i) Error terms: in $K$ the number of rectangles is at most $(p_1+p_2)b/h+3$, and $T_R^2=Nh^2/(2p_1p_2)$, so $\sum_{R\subset K}T_R^2\le CN(hb(1/p_1+1/p_2)+h^2/(p_1p_2))\le CNb^2(h/(ab)+h^2/(a^2b^2))=O(Nb^2a)$; summed over the $O(1/b^2)$ squares, $O(Na)$.
(ii) Lost area: $\sum_R|R|\ge|Q'|-O(h/(ab))|Q'|=|Q'|-O(a)$. Since $|f(\nabla\theta)|=O(\ln(1/a))=O(\ln N)$ on $\mathcal K_a$, the difference between $\sum_RN|R|[c_2-\frac12\ln N+f(\nabla\theta)]$ and $N\int_{Q'}[c_2-\frac12\ln N+f(\nabla\theta)]$ is at most $N\int_{Q'\setminus\bigcup R}|c_2-\frac12\ln N+f(\nabla\theta)|\le CNa\ln N$.
(iii) Main term: $\sum_RN|R|\cdot\frac12\ln(2p_Kq_K)=N\int_{Q'}f(\nabla\theta)+O(Nb/a^3)+O(Na\ln N)$, and $\int_{Q'}f(\nabla\theta)=\cS_1[\theta]-\int_{Q\setminus Q'}f(\nabla\theta)\le\cS_1[\theta]+O(a\ln N)$, since $f(\nabla\theta)\ge\frac12\ln(2a^2)$ on $Q\setminus Q'$, of area $O(a)$.
(iv) Normalization: $-\frac12\ln N\cdot N\sum|R|\le-\frac12N\ln N+O(Na\ln N)$. In total, $N[c_2-\frac12\ln N+\cS_1[\theta]+Ca\ln N]$.
\end{proof}

\begin{lemma}[Lower bound for a regular profile]\label{lem:QClower}
For $\theta\in\mathcal K_a$, $\E\ln Z(\Pi)\ge N\bigl[c_2-\frac12\ln N+\cS_1[\theta]-Ca\ln N\bigr]$.
\end{lemma}
\begin{proof}
(i) \emph{Bands.} In each square $K$ of the grid of side $b$, remove the band of width $h/a$ along the four sides; let $B$ be the set of points of $\Pi$ removed ($\E|B|=O(Nh/(ab))=O(Na)$). By Lemma~\ref{lem:M}, $\ln Z(\Pi)\ge\ln Z(\Pi\setminus B)-|B|\ln(|\Pi|\vee1)$, at a mean cost $O(Na\ln N)$ (Cauchy--Schwarz for $\E[|B|\ln|\Pi|]$).
(ii) \emph{Slices} (Lemma~\ref{lem:S}): $\theta$ is strictly increasing along the order ($\theta_u,\theta_v\ge a$); with thresholds $kh$ and label cuts $kh$, $Z(\Pi\setminus B)\ge\prod_k\vol_h(S_k)$, $S_k=(\Pi\setminus B)\cap\{kh\le\theta<(k+1)h\}$.
(iii) \emph{Decoupling.} Two comparable points $x\le y$ of the same slice satisfy $h>\theta(y)-\theta(x)\ge a(\Delta u+\Delta v)$, so $\Delta u+\Delta v<h/a$; two points of $S_k$ in different squares are separated by a band of width at least $h/a$ (in $u$ or in $v$), hence incomparable. So $\vol_h(S_k)=\prod_K\vol_h(S_k\cap K)$.
(iv) \emph{Envelope.} In $K$, $S_k\cap K\subset R_{k,K}:=\{F_K\in[kh-\zeta_b,(k+1)h+\zeta_b],\ u\in U_{k,K}\}$, where $U_{k,K}$ is the set of $u$ of the square for which this interval of $F_K$ meets $F_K(u,[v_0,v_0+b])$ (a rectangle of the chart $(F_K,u)$, which may overflow $K$ and $Q$). Couple $\Pi\cap R_{k,K}\cap(\text{region of }S_k\cap K)$ with a Poisson process $\Pi'$ of intensity $N$ on $R_{k,K}$ by adding independent points; adding points can only decrease $\vol_h$ ($h\le1$, Lemma~\ref{lem:rateI}). So $\E\ln\vol_h(S_k\cap K)\ge\E\ln\vol_h(\Pi'\cap R_{k,K})$, given by~\eqref{eq:QCpiece} with $w=h$, $d=h+2\zeta_b$: $\ln(w/d)=-O(a^2)$. (The rectangles overlap, which does no harm: we add expectations.)
(v) \emph{Counts.} For each $u$ there are at most $p_2b/h+3$ indices $k$ (since $2\zeta_b<h$), so $\sum_k|R_{k,K}|\le b(p_2b/h+3)(h+2\zeta_b)/p_2\le b^2(1+Ca)$: the excess area $O(ab^2)$ per square is paid at the rate $O(N\ln N)$ (the bracket of~\eqref{eq:QCpiece} is at least $-\frac12\ln N-O(\ln N)$), $O(Na\ln N)$ in total. The term $E_R\ge0$ is discarded. The thickness $T_R=\sqrt N\,d/\sqrt{2p_1p_2}\ge c\sqrt N\,ha\ge cN^{0.32}$, so $A(T_R)\ge c_2-CN^{-0.16}\ln N\ge c_2-a$ by Theorem~\ref{thm:c2rate}. The rest is as in step (iii) of the proof of Lemma~\ref{lem:QCupper}: $\sum N|R|\cdot\frac12\ln(2p_1p_2)\ge N\cS_1[\theta]-CNa\ln N$.
\end{proof}

\emph{The profile $\tau^*$ is approximated.} For $g=\tau^*$, $\cS_1[\theta_{\tau^*}]\ge-Ca\ln N$. Indeed, on $Q_a=\{z:\operatorname{dist}(z,\partial Q)>a\}$, $(k_a*g)_u=k_a*\tau^*_u$ ($\tau^*$ is smooth, and the extension contributes no singular part at distance greater than $a$ from the boundary), and by Jensen's inequality ($\ln$ concave, $k_a$ a probability density) $\ln(k_a*\tau^*_u)\ge k_a*\ln\tau^*_u$; the factor $1-2a$ costs $-\ln(1-2a)=O(a)$ per unit area for $f(\nabla\theta)$, and adding $a(u+v)$ does not decrease the slopes. So $\int_{Q_a}f(\nabla\theta)\ge\int_{Q_a}k_a*f(\nabla\tau^*)-O(a)\ge\int_Qf(\nabla\tau^*)-\int_{\text{band of width }2a}|f(\nabla\tau^*)|-O(a)$. Now $2f(\nabla\tau^*)=\ln(2\tau^*_u\tau^*_v)=-\alpha\beta$ in the probit coordinates of \S\ref{sec:shape} ($\ln p^*+\ln q^*=-\ln2-\alpha\beta$), and $\int_{u<2a}|\alpha\beta|\,du\,dv=\E|\beta|\cdot\int_0^{2a}|\Phi^{-1}(u)|\,du=O(a\sqrt{\ln(1/a)})$. On $Q\setminus Q_a$, $\theta_u,\theta_v\ge a$, so $f(\nabla\theta)\ge\frac12\ln(2a^2)=-O(\ln N)$ on an area $O(a)$. In total $\cS_1[\theta_{\tau^*}]\ge\cS_1[\tau^*]-O(a\ln N)=-O(a\ln N)$.

\emph{Codes.} Take the grid of mesh $r$ on $Q$; extend $\tau$ to the closed square by the monotone extension above, $\tau(z)=\sup\{\tau(x):x\in Q,\ x\le z\}$ ($\sup\emptyset=0$), which is non-decreasing and coincides with $\tau$ on $Q$ (a limit along the boundary would not do: for $\tau=u/(u+1-v)$, two paths to $(0,1)$ give $\frac12$ and $\frac13$); the cells are half-open, $[u_i,u_{i+1})\times[v_j,v_{j+1})$. For $\tau\in\cA$ record its values at the nodes, rounded down to multiples of $r$. On each cell let $l$ be the coded value at the lower corner, capped at $1-r$, and $s$ the coded value at the upper corner plus $r$, capped at $1$. Then $l,s$ are non-decreasing multiples of $r$, $l\le\tau\le s$ on the cell, $s-l\ge r$, and $\int_Q(s-l)\le Cr$ (telescoping along rows and columns: the sum of the jumps of $\tau$ along a row of cells is at most $1$). The number of codes is at most $(1/r+1)^{(1/r+1)^2}=\exp(Cr^{-2}\ln(1/r))=\exp(CN^{0.48}\ln N)$.

\emph{Insertion (bounded differences).} For a code $(l,s)$ and a finite $P$ with $m$ points, $Z_{l,s}(P)\le Z_{l,s}(P-x)$ (integrate $\lambda_x$ over a window of length at most $1$), and $Z_{l,s}(P+x)\ge(r/(m+1))Z_{l,s}(P)$. For the second, write $Z_{l,s}(P)=\sum_c\prod_k\vol_r(P\cap c^{-1}(k))$, a sum over the assignments $c:P\to\{0,\dots,1/r-1\}$ of label cells, non-decreasing for the order, with $l(y)/r\le c_y\le s(y)/r-1$ ($l$, $s$ are multiples of $r$). To each $c$ valid for $P$ associate $c_x=\max(l(x)/r,\max_{y<x}c_y)$, which is valid ($c_x\le s(x)/r-1$ since $l(x)\le s(x)-r$ and $c_y\le s(y)/r-1\le s(x)/r-1$; $c_x\le c_z$ for $z>x$ since $l(x)\le l(z)\le rc_z$), injectively; the cell of $x$ gains one point, a factor $r\,e(P_k+x)/((n_k+1)e(P_k))\ge r/(m+1)$. So moving one point changes $\ln Z_{l,s}$ by at most $\ln((m+1)/r)$.

\emph{Upper bound for a code.} Let $Q'$ be the union of the squares of the grid of side $b$ at distance at least $a$ from $\partial Q$. For $|y|\le a$, forget the points outside $Q'-y$ (which does not decrease $Z_{l,s}$), then translate by $y$ (which preserves the product order and the Poisson law):
\[
\E\ln Z_{l,s}(\Pi)\le\E\ln Z_{l(\cdot-y),s(\cdot-y)}(\Pi\cap Q').
\]
Average in $y$ against $k_a(y)\,dy$. For a fixed realization $P'=\Pi\cap Q'$, $(l',s')\mapsto\ln Z_{l',s'}(P')$ is concave where the polytope is non-empty: the Minkowski combination $(1-\mu)\mathcal P(l_0,s_0)+\mu\mathcal P(l_1,s_1)$ lies in $\mathcal P((1-\mu)l_0+\mu l_1,(1-\mu)s_0+\mu s_1)$, and the Brunn--Minkowski inequality~\cite[eq.~(2)]{Gar02} (with $\vol=1$ for $P'=\emptyset$) gives the concavity of $\vol^{1/n}$, hence of $\ln\vol$. The translates of $(l,s)$ are step functions; $y\mapsto\ln Z_{l(\cdot-y),s(\cdot-y)}(P')$ takes finitely many values (so it is measurable), all finite by the insertion bound ($Z\ge(r/(m+1))^m>0$). Jensen's inequality gives
\[
\E\ln Z_{l,s}(\Pi)\le\E\ln Z_{k_a*l,\,k_a*s}(\Pi\cap Q').
\]
On $Q'$, $0\le k_a*s-k_a*l\le\|k_a\|_\infty\int(s-l)\le Cr/a^2=O(a^{10})$. The map $\lambda_x\mapsto(1-2a)\lambda_x+a(u_x+v_x)$ preserves the order, has Jacobian $(1-2a)^{|P'|}$, and sends the labels bounded by $k_a*l$ and $k_a*s$ into the window $\{|\lambda'_x-\theta_l(x)|\le Cr/a^2\}$, with $\theta_l:=(1-2a)\,k_a*l+a(u+v)\in\mathcal K_a$. With Lemma~\ref{lem:QCupper} ($\varepsilon=Cr/a^2\le C_1a^{10}$) and $\E|P'|\cdot2a(1+o(1))=O(Na)$,
\begin{equation}\label{eq:QCcode}
\E\ln Z_{l,s}(\Pi)\le N\bigl[c_2-\tfrac12\ln N+\cS_1[\theta_l]+Ca\ln N\bigr].
\end{equation}
Every $\tau$ with code $(l,s)$ satisfies $\|\tau-\theta_l\|_1\le\|\tau-l\|_1+\|l-\theta_l\|_1\le Cr+Ca$.

\emph{From $\Pi$ to $X_N$.} Couple $\Pi$ and $X_N$ through one sequence of i.i.d.\ points; by the insertion bounds, $|\ln Z_{l,s}(X_N)-\ln Z_{l,s}(\Pi)|\le||\Pi|-N|\cdot\ln((|\Pi|+N+1)/r)$, of expectation $O(\sqrt N\ln N)$ (Cauchy--Schwarz). So Lemma~\ref{lem:QClower} and~\eqref{eq:QCcode} hold for $\E\ln Z(X_N)$ and $\E\ln Z_{l,s}(X_N)$ with an error $O(\sqrt N\ln N)=o(Na)$.

\emph{McDiarmid's inequality.} On $X_N$, moving one point changes $\ln Z_{l,s}$ (and $\ln Z$) by at most $2\ln(N/r)\le C\ln N$. So, for each code,
\begin{align*}
\P\bigl(|\ln Z_{l,s}(X_N)-\E\ln Z_{l,s}(X_N)|\ge Na\ln N\bigr)&\le2\exp\Bigl(-\frac{2N^2a^2\ln^2N}{NC^2\ln^2N}\Bigr)\\
&=2\exp(-cN^{0.96}).
\end{align*} By a union bound over the $\exp(CN^{0.48}\ln N)$ codes and over $Z$: outside an event $\mathcal E$ of probability at most $\exp(-c'N^{0.96})$, all these quantities are within $Na\ln N$ of their expectations.

\emph{Entropy.} Every $\lambda\in\mathcal O(X_N)$ has a profile $\tau_\lambda\in\cA$ (Lemma~\ref{lem:prof}) with $\tau_\lambda(x)=\lambda_x$; if $(l,s)$ is the code of $\tau_\lambda$, then $l(x)\le\lambda_x\le s(x)$. So $Z(X_N)\le\sum_{\text{codes}}Z_{l,s}(X_N)$, and outside $\mathcal E$, by~\eqref{eq:QCcode} and $\cS_1\le0$,
\[
\ln Z(X_N)\le CN^{0.48}\ln N+N\bigl[c_2-\tfrac12\ln N+Ca\ln N\bigr].
\]
For the lower bound, Lemma~\ref{lem:QClower} with $\theta=\theta_{\tau^*}$, the approximation of $\tau^*$ above and $\mathcal E$ give $\ln Z(X_N)\ge N[c_2-\frac12\ln N-Ca\ln N]$.

\emph{Profile.} If $\|\tau_\lambda-\tau^*\|_1>K\sqrt{a\ln N}$, its code satisfies $\|\theta_l-\tau^*\|_1\ge K\sqrt{a\ln N}-Ca$, so $\cS_1[\theta_l]\le-6(K\sqrt{a\ln N}-Ca)^2$ by Theorem~\ref{thm:stab} and Lemma~\ref{lem:L1d}(f). Outside $\mathcal E$,
\begin{align*}
&\P\bigl[\|\tau_\lambda-\tau^*\|_1>K\sqrt{a\ln N}\bigm|X_N\bigr]\le\sum_{\text{bad codes}}\frac{Z_{l,s}(X_N)}{Z(X_N)}\\&\quad\le\exp\bigl(CN^{0.48}\ln N+N[-6K^2a\ln N(1-o(1))+Ca\ln N]\bigr)\\&\quad\le\exp(-Na\ln N)
\end{align*}
for $K$ large enough (absolute). The joint exceptional probability is at most $\exp(-c'N^{0.96})+\exp(-Na\ln N)\le\exp(-N^{0.9})$.

\emph{Poisson sprinklings.} Let $X_N$ be the first $N$ points of an i.i.d.\ uniform sequence in $Q$ and $\Pi$ the first $M$, with $M$ Poisson of mean $N$ and independent. Keep the parameters, codes and windows built for $N$. Let $\mathcal H_N=\{|M-N|\le N^{0.96}\}$; by Chernoff's bound, $\P(\mathcal H_N^c)\le2\exp(-cN^{0.92})$. On $\mathcal H_N$ the insertion bounds give, simultaneously for all codes and for $Z$, $|\ln Z_{l,s}(\Pi)-\ln Z_{l,s}(X_N)|\le CN^{0.96}\ln N=o(Na\ln N)$, and the expectations differ by $O(\sqrt N\ln N)$. The event of simultaneous concentration at fixed size therefore transfers to $\Pi$, with tolerance at most $2Na\ln N$ and exceptional probability at most $\exp(-c'N^{0.96})+2\exp(-cN^{0.92})$. The entropy and profile estimates are redone word for word with the Poisson expectations (absolute constants adjusted), and the conditional bound keeps exactly $N$ in its exponent. Finally $\exp(-c'N^{0.96})+2\exp(-cN^{0.92})+\exp(-Na\ln N)\le\exp(-N^{0.9})$ for $N$ large. This is the statement for $\Pi_n$ with $n=N$. \qed

The exponent $a=N^{-1/50}$ leaves room: the constraints $b/a^3\le a$, $h/(ab)\le a$, $\zeta_b/h\le a$, $r/a^2\le ah$, $r^{-2}\ll Na^2$ and $\sqrt N\,ha\ge a^{-2-}$ allow $a=N^{-\gamma}$ for every $\gamma<1/22$ (with $b=a^5$, $h=a^7$, $r=a^{10}$), and the fixed window $N^{0.96}$ of the Poisson step requires $\gamma<1/25$; we do not use this.

\section{Tools for the cone}\label{app:cone}

These facts are classical; we state them in the form used in Section~\ref{sec:cone} and give their sources.

\begin{lemma}[Fock-space covariance identity; Last--Penrose]\label{lem:fock}
For a Poisson process with $\sigma$-finite intensity measure $\lambda$ and square-integrable functionals $G,G'$ of it, $\mathrm{Cov}(G,G')=\sum_{j\ge1}\frac1{j!}\langle T_jG,T_jG'\rangle$, where $T_jG=\E\,\mathcal D^jG$, $\mathcal D_yG(\mu)=G(\mu+\delta_y)-G(\mu)$, $\mathcal D^j$ is its iterate and $\langle\cdot,\cdot\rangle$ is the scalar product of $L^2(\lambda^j)$.
\end{lemma}
This is~\cite[Theorem~1.1 and (1.5)]{LP11}.

\begin{lemma}[Closed hyperbolic manifolds with large injectivity radius]\label{lem:quotient}
For every $r>0$ and $m\ge2$ there is a closed hyperbolic manifold $\Gamma\backslash\mathbb H^m$ with $d(x,\gamma x)>r$ for all $x$ and $\gamma\in\Gamma\setminus\{1\}$.
\end{lemma}
By Borel~\cite{Bor63} the group of isometries of $\mathbb H^m$ has a cocompact lattice $\Gamma_0$, finitely generated (it has a compact fundamental domain $\mathcal F$) and linear ($\Gamma_0\subset SO^+(1,m)\subset GL_{m+1}(\R)$); by Selberg~\cite{Sel60} it may be taken torsion free, and by Mal'cev~\cite{Mal40} it is residually finite. The elements $\gamma\ne1$ that move some point of $\mathcal F$ by at most $r$ are finitely many, by discreteness; residual finiteness gives, for each of them, a subgroup of finite index that avoids it, whose normal core (the intersection of its finitely many conjugates) is normal, of finite index, and still avoids it; the intersection of these finitely many cores is a normal subgroup $\Gamma$ of finite index that avoids them. Then $d(x,\gamma x)>r$ for all $x$ and $\gamma\in\Gamma\setminus\{1\}$: for $x=gy$ with $y\in\mathcal F$ and $g\in\Gamma_0$, $d(x,\gamma x)=d(y,g^{-1}\gamma g\,y)$ and $g^{-1}\gamma g\in\Gamma\setminus\{1\}$.

\begin{lemma}[Mecke formula; Last--Penrose, Thm 4.1]\label{lem:mecke-cone}
Let $\mathbf X$ be a Poisson process on a measurable space $\mathbb Y$ with $s$-finite intensity measure $\lambda$ (a countable sum of finite measures), let $\mathbf N$ be the space of counting measures on $\mathbb Y$ with its usual $\sigma$-field, and let $f\ge0$ be measurable on $\mathbb Y\times\mathbf N$. Then $\E\int f(x,\mathbf X)\,\mathbf X(dx)=\int\E f(x,\mathbf X+\delta_x)\,\lambda(dx)$. When $\mathbb Y$ is a standard Borel space and $\lambda$ is diffuse, as in every use here, $\mathbf X$ is almost surely simple and the left side is $\E\sum_{x\in\mathbf X}f(x,\mathbf X)$.
\end{lemma}
This is~\cite[Theorem~4.1]{LP17}.

\section*{Changes in version 2}
Version~1 is dated 18 December 2026 (Zenodo, \href{https://doi.org/10.5281/zenodo.25382130}{doi:10.5281/zenodo.25382130}; Hexagon 2612.03908v1). It announced the companion paper~\cite{ArtC}, which has appeared since. The passages that mention it (\S\S\ref{sec:intro}, \ref{sec:max}, \ref{sec:aj}, \ref{sec:diamond} and~\ref{sec:open}) now say which questions, left open in version~1, it answers. The announcement of a second companion paper has been removed. The proof of Proposition~\ref{prop:Cal} now justifies a step that version~1 only asserted: for a field that is merely continuous, the normal traces in the Gauss--Green formula are the ordinary normal components. The abstract, the statements of all theorems, propositions, lemmas and corollaries, and all other proofs are unchanged. Sections, statements and equations keep their numbers; the references after~[7] are renumbered. No proof uses~\cite{ArtC}. These changes were made with Claude Opus~5.6 (Anthropic).


\begin{thebibliography}{99}
\bibitem{ADH15} A.~Auffinger, M.~Damron and J.~Hanson, \emph{50 years of first-passage percolation}, Univ. Lecture Ser. \textbf{68}, Amer. Math. Soc., 2017; doi:10.1090/ulect/068; arXiv:1511.03262v2.
\bibitem{AFP00} L.~Ambrosio, N.~Fusco and D.~Pallara, \emph{Functions of Bounded Variation and Free Discontinuity Problems}, Oxford University Press (2000); doi:10.1093/oso/9780198502456.001.0001.
\bibitem{AJ26} N.~N.~Al-Jiddah, Counting causal orderings and volume time: typical linear extensions of sprinkled causal sets, Zenodo, version 1.0 (2026), doi:10.5281/zenodo.23841776.
\bibitem{AK17} A.~Abrams and R.~Kenyon, Fixed-energy harmonic functions, \emph{Discrete Analysis} 2017:18; doi:10.19086/da.2730; arXiv:1505.05785v3.
\bibitem{Ale94} K.~S. Alexander, \emph{The rate of convergence of the mean length of the longest common subsequence}, Ann. Appl. Probab. \textbf{4} (1994), 1074--1082, doi:10.1214/aoap/1177004903; correction, ibid. \textbf{5} (1995), 327, doi:10.1214/aoap/1177004844.
\bibitem{Ale97} K.~S. Alexander, \emph{Approximation of subadditive functions and convergence rates in limiting-shape results}, Ann. Probab. \textbf{25} (1997), 30--55, doi:10.1214/aop/1024404277.
\bibitem{Anz83} G.~Anzellotti, Pairings between measures and bounded functions and compensated compactness, Ann.\ Mat.\ Pura Appl.\ 135 (1983) 293--318; doi:10.1007/BF01781073.
\bibitem{ArtC} B.~Vignali, Entropic time in Lorentzian geometry: regularity and discontinuities, Zenodo, version~2 (23 December 2026), \href{https://doi.org/10.5281/zenodo.25558008}{doi:10.5281/zenodo.25558008}; version~1 (22 December 2026), \href{https://doi.org/10.5281/zenodo.25544633}{doi:10.5281/zenodo.25544633}. Theorem numbers are those of version~2.
\bibitem{Ban89} V.~Bangert, On minimal laminations of the torus, Ann.\ Inst.\ H.\ Poincar\'e Anal.\ Non Lin\'eaire 6 (1989) 95--138; doi:10.1016/S0294-1449(16)30328-6.
\bibitem{BB91} B.~Bollob\'as and G.~Brightwell, Box-spaces and random partial orders, \emph{Trans. Amer. Math. Soc.} \textbf{324} (1991), 59--72, doi:10.2307/2001495; doi:10.1090/S0002-9947-1991-0986685-9.
\bibitem{BBCGMORS24} T.~Beran, M.~Braun, M.~Calisti, N.~Gigli, R.~J.~McCann, A.~Ohanyan, F.~Rott and C.~S\"amann, A nonlinear d'Alembert comparison theorem and causal differential calculus on metric measure spacetimes, arXiv:2408.15968v2 (2024; revised v2, 20 March 2025).
\bibitem{BDMW22} J.~Borga, S.~Das, S.~Mukherjee and P.~Winkler, Large deviation principle for random permutations, \emph{Int. Math. Res. Not. IMRN} \textbf{2024} (2024), no.~3, 2138--2191; doi:10.1093/imrn/rnad096; arXiv:2206.04660v2.
\bibitem{BeSa06} A.~N.~Bernal and M.~S\'anchez, Further results on the smoothability of Cauchy hypersurfaces and Cauchy time functions, Lett.\ Math.\ Phys.\ 77 (2006) 183--197; doi:10.1007/s11005-006-0091-5.
\bibitem{BGMOS24} M.~Braun, N.~Gigli, R.~J.~McCann, A.~Ohanyan and C.~S\"amann, An elliptic proof of the splitting theorems from Lorentzian geometry, \emph{Comm. Amer. Math. Soc.} \textbf{6} (2026), 1087--1112; doi:10.1090/cams/77; arXiv:2410.12632v2.
\bibitem{BGMV26} M.~Braun, N.~Gigli, R.~J.~McCann and S.~Vincini, Causal Sobolev spaces and gradient flows, arXiv:2610.21775v1 (2026).
\bibitem{BHS09} L.~Bombelli, J.~Henson and R.~D.~Sorkin, Discreteness without symmetry breaking: a theorem, \emph{Modern Phys. Lett. A} \textbf{24} (2009), 2579--2587; doi:10.1142/S0217732309031958.
\bibitem{BHT06} S.~G.~Bobkov, C.~Houdr\'e and P.~Tetali, The subgaussian constant and concentration inequalities, \emph{Israel J. Math.} \textbf{156} (2006), 255--283; doi:10.1007/BF02773835.
\bibitem{BK26} M.~Bogu\~n\'a and D.~Krioukov, Sampling biases in sprinkled causal sets, arXiv:2610.03247v1 (2026).
\bibitem{BL11} G.~Brightwell and M.~Luczak, Order-invariant measures on causal sets, \emph{Ann. Appl. Probab.} \textbf{21} (2011), 1493--1536; doi:10.1214/10-AAP736.
\bibitem{BL12} G.~Brightwell and M.~Luczak, Order-invariant measures on fixed causal sets, \emph{Combin. Probab. Comput.} \textbf{21} (2012), 330--357; doi:10.1017/S0963548311000721; arXiv:0901.0242v2.
\bibitem{BL16} G.~Brightwell and M.~Luczak, The mathematics of causal sets, in \emph{Recent Trends in Combinatorics}, IMA Vol. Math. Appl. \textbf{159}, Springer (2016), 339--365; doi:10.1007/978-3-319-24298-9\_15; arXiv:1510.05612v1.
\bibitem{BN97} O.~E.~Barndorff-Nielsen, Normal inverse Gaussian distributions and stochastic volatility modelling, \emph{Scand. J. Statist.} \textbf{24} (1997), 1--13; doi:10.1111/1467-9469.00045.
\bibitem{Bog98} V.~I.~Bogachev, \emph{Gaussian Measures}, Mathematical Surveys and Monographs \textbf{62}, American Mathematical Society (1998); doi:10.1090/surv/062.
\bibitem{Bor63} A.~Borel, Compact Clifford--Klein forms of symmetric spaces, \emph{Topology} \textbf{2} (1963), 111--122; doi:10.1016/0040-9383(63)90026-0.
\bibitem{Bor85} C.~Borell, Geometric bounds on the Ornstein--Uhlenbeck velocity process, \emph{Z. Wahrsch. Verw. Gebiete} \textbf{70} (1985), 1--13; doi:10.1007/BF00532234.
\bibitem{Bra26} M.~Braun, $p$-Harmonic gauge and the regularity of spacetime isometries, arXiv:2611.29643v1 (2026).
\bibitem{Bri92} G.~Brightwell, Random $k$-dimensional orders: width and number of linear extensions, \emph{Order} \textbf{9} (1992), 333--342; doi:10.1007/BF00420352.
\bibitem{BS82} R.~Bartnik and L.~Simon, Spacelike hypersurfaces with prescribed boundary values and mean curvature, Comm.\ Math.\ Phys.\ 87 (1982) 131--152; doi:10.1007/BF01211061.
\bibitem{BW88} B.~Bollob\'as and P.~Winkler, The longest chain among random points in Euclidean space, \emph{Proc. Amer. Math. Soc.} \textbf{103} (1988), 347--353, doi:10.2307/2047138; doi:10.1090/S0002-9939-1988-0943043-6.
\bibitem{CC87} Y.~Chabrillac and J.-P.~Crouzeix, Continuity and differentiability properties of monotone real functions of several real variables, \emph{Math. Programming Stud.} \textbf{30} (1987), 1--16; doi:10.1007/BFb0121151.
\bibitem{CdlL01} L.~A.~Caffarelli and R.~de la Llave, Planelike minimizers in periodic media, Comm.\ Pure Appl.\ Math.\ 54 (2001) 1403--1441; doi:10.1002/cpa.10008.
\bibitem{CG12} P.~T.~Chru\'sciel and J.~D.~E.~Grant, On Lorentzian causality with continuous metrics, \emph{Class. Quantum Grav.} \textbf{29} (2012), 145001, doi:10.1088/0264-9381/29/14/145001.
\bibitem{CGM16} P.~T.~Chru\'sciel, J.~D.~E.~Grant and E.~Minguzzi, On differentiability of volume time functions, \emph{Ann. Henri Poincar\'e} \textbf{17} (2016), 2801--2824; doi:10.1007/s00023-015-0448-3.
\bibitem{ChP23} S.~H.~Chan and I.~Pak, Multivariate correlation inequalities for $P$-partitions, \emph{Pacific J. Math.} \textbf{323} (2023), 223--252; doi:10.2140/pjm.2023.323.223; arXiv:2212.11954v1.
\bibitem{CKLMS90} I.~Csisz\'ar, J.~K\"orner, L.~Lov\'asz, K.~Marton and G.~Simonyi, Entropy splitting for antiblocking corners and perfect graphs, \emph{Combinatorica} \textbf{10} (1990), 27--40; doi:10.1007/BF02122693.
\bibitem{CKP01} H.~Cohn, R.~Kenyon and J.~Propp, A variational principle for domino tilings, \emph{J. Amer. Math. Soc.} \textbf{14} (2001), 297--346, doi:10.1090/S0894-0347-00-00355-6.
\bibitem{DG77} P.~Diaconis and R.~L.~Graham, Spearman's footrule as a measure of disarray, \emph{J. Roy. Statist. Soc. Ser. B} \textbf{39} (1977), 262--268; doi:10.1111/j.2517-6161.1977.tb01624.x.
\bibitem{Dil50} R.~P.~Dilworth, A decomposition theorem for partially ordered sets, \emph{Ann. of Math.} \textbf{51} (1950), 161--166; doi:10.2307/1969503.
\bibitem{DPGMOPZ} G.~De Philippis, N.~Gigli, R.~J.~McCann, A.~Ohanyan, M.~Picerni and M.~Zanardini, Regularity of Lorentz $p$-harmonic functions, in preparation (2026), cited as [13] in~\cite{Oha26}.
\bibitem{Dud99} R.~M.~Dudley, \emph{Uniform Central Limit Theorems}, Cambridge University Press (1999); doi:10.1017/CBO9780511665622.
\bibitem{DZ98} A.~Dembo and O.~Zeitouni, \emph{Large Deviations Techniques and Applications}, 2nd ed., Springer, New York (1998); doi:10.1007/978-1-4612-5320-4.
\bibitem{EPP26} A.~Elvey Price and M.~Park, The limit shape of uniform random antichains in $[0,1]^d$, arXiv:2611.30371v1 (2026).
\bibitem{Fed69} H.~Federer, \emph{Geometric Measure Theory}, Springer (1969); reprinted in Classics in Mathematics, Springer (1996), doi:10.1007/978-3-642-62010-2.
\bibitem{Fis84} P.~C. Fishburn, \emph{A correlational inequality for linear extensions of a poset}, Order \textbf{1} (1984), 127--137, doi:10.1007/BF00565648.
\bibitem{FK94} J.~Faraut and A.~Kor\'anyi, \emph{Analysis on Symmetric Cones}, Oxford University Press (1994); doi:10.1093/oso/9780198534778.001.0001.
\bibitem{FKG71} C.~M.~Fortuin, P.~W.~Kasteleyn and J.~Ginibre, Correlation inequalities on some partially ordered sets, \emph{Comm. Math. Phys.} \textbf{22} (1971), 89--103; doi:10.1007/BF01651330.
\bibitem{Gar02} R.~J.~Gardner, The Brunn--Minkowski inequality, \emph{Bull. Amer. Math. Soc. (N.S.)} \textbf{39} (2002), 355--405; doi:10.1090/S0273-0979-02-00941-2.
\bibitem{GG83} M.~Giaquinta and E.~Giusti, Differentiability of minima of non-differentiable functionals, Invent.\ Math.\ 72 (1983) 285--298; doi:10.1007/BF01389324.
\bibitem{Giu03} E.~Giusti, Direct Methods in the Calculus of Variations, World Scientific, 2003; doi:10.1142/9789812795557.
\bibitem{GKSS20} J.~D.~E.~Grant, M.~Kunzinger, C.~S\"amann and R.~Steinbauer, The future is not always open, \emph{Lett. Math. Phys.} \textbf{110} (2020), 83--103; doi:10.1007/s11005-019-01213-8.
\bibitem{GL07} N.~Gozlan and C.~L\'eonard, A large deviation approach to some transportation cost inequalities, \emph{Probab. Theory Related Fields} \textbf{139} (2007), 235--283; doi:10.1007/s00440-006-0045-y; arXiv:math/0510601v1 (numbering of statements as in arXiv:math/0510601v1).
\bibitem{GRZ26} N.~Gigli, F.~Rott and M.~Zanardini, PDE aspects of the dynamical optimal transport in the Lorentzian setting, arXiv:2601.13167v1 (2026).
\bibitem{GS64} C.~Goffman and J.~Serrin, Sublinear functions of measures and variational integrals, \emph{Duke Math. J.} \textbf{31} (1964), 159--178; doi:10.1215/S0012-7094-64-03115-1.
\bibitem{GT01} D.~Gilbarg and N.~S.~Trudinger, Elliptic Partial Differential Equations of Second Order, reprint of the 1998 edition, Classics in Mathematics, Springer, 2001; doi:10.1007/978-3-642-61798-0.
\bibitem{Haj93} P.~Haj\l{}asz, Change of variables formula under minimal assumptions, \emph{Colloq. Math.} \textbf{64} (1993), 93--101; doi:10.4064/cm-64-1-93-101.
\bibitem{HL82} R.~Harvey and H.~B.~Lawson, Calibrated geometries, Acta Math.\ 148 (1982) 47--157; doi:10.1007/BF02392726.
\bibitem{HOH10} H.~Hanche-Olsen and H.~Holden, The Kolmogorov--Riesz compactness theorem, \emph{Expo. Math.} \textbf{28} (2010), 385--394; doi:10.1016/j.exmath.2010.03.001.
\bibitem{Hub06} M.~Huber, Fast perfect sampling from linear extensions, \emph{Discrete Math.} \textbf{306} (2006), 420--428; doi:10.1016/j.disc.2006.01.003.
\bibitem{Hub25} M.~Huber, Generating uniform linear extensions using few random bits, arXiv:2506.14725v1 (2025).
\bibitem{KK95} J.~Kahn and J.~H.~Kim, Entropy and sorting, \emph{J. Comput. System Sci.} \textbf{51} (1995), 390--399; doi:10.1006/jcss.1995.1077.
\bibitem{KP22} R.~Kenyon and I.~Prause, Gradient variational problems in $\mathbb R^2$, \emph{Duke Math. J.} \textbf{171} (2022), 3003--3022; doi:10.1215/00127094-2022-0036.
\bibitem{KS80} D.~Kinderlehrer and G.~Stampacchia, An Introduction to Variational Inequalities and their Applications, Academic Press, 1980; reissued by SIAM, Classics in Applied Mathematics (2000), doi:10.1137/1.9780898719451.
\bibitem{LMT12} J.~Lember, H.~Matzinger and F.~Torres, \emph{The rate of the convergence of the mean score in random sequence comparison}, Ann. Appl. Probab. \textbf{22} (2012), 1046--1058, doi:10.1214/11-AAP778.
\bibitem{LP11} G.~Last and M.~D.~Penrose, Poisson process Fock space representation, chaos expansion and covariance inequalities, \emph{Probab. Theory Related Fields} \textbf{150} (2011), 663--690; doi:10.1007/s00440-010-0288-5.
\bibitem{LP17} G.~Last and M.~Penrose, \emph{Lectures on the Poisson Process}, Cambridge University Press (2017); doi:10.1017/9781316104477.
\bibitem{Mal40} A.~I.~Mal'cev, On isomorphic matrix representations of infinite groups, \emph{Mat. Sb.} \textbf{8(50)} (1940), 405--422 (in Russian).
\bibitem{Mas90} P.~Massart, The tight constant in the Dvoretzky--Kiefer--Wolfowitz inequality, \emph{Ann. Probab.} \textbf{18} (1990), 1269--1283; doi:10.1214/aop/1176990746.
\bibitem{McD89} C.~McDiarmid, On the method of bounded differences, in \emph{Surveys in Combinatorics, 1989}, London Math. Soc. Lecture Note Ser. \textbf{141}, Cambridge University Press (1989), 148--188; doi:10.1017/CBO9781107359949.008.
\bibitem{Min19} E.~Minguzzi, Causality theory for closed cone structures with applications, \emph{Rev. Math. Phys.} \textbf{31} (2019), 1930001; doi:10.1142/S0129055X19300012.
\bibitem{Min20} E.~Minguzzi, On the regularity of Cauchy hypersurfaces and temporal functions in closed cone structures, \emph{Rev. Math. Phys.} \textbf{32} (2020), 2050033; doi:10.1142/S0129055X20500336.
\bibitem{MN15} E.~Mossel and J.~Neeman, Robust optimality of Gaussian noise stability, \emph{J. Eur. Math. Soc.} \textbf{17} (2015), 433--482; doi:10.4171/JEMS/507.
\bibitem{Mos86} J.~Moser, Minimal solutions of variational problems on a torus, Ann.\ Inst.\ H.\ Poincar\'e Anal.\ Non Lin\'eaire 3 (1986) 229--272; doi:10.1016/S0294-1449(16)30387-0.
\bibitem{MOT26} E.~Minguzzi, A.~Ohanyan and K.~Takahashi, Proof of Bartnik's cosmological splitting conjecture, arXiv:2612.21104v1 (2026).
\bibitem{ODo14} R.~O'Donnell, \emph{Analysis of Boolean Functions}, Cambridge University Press (2014); doi:10.1017/CBO9781139814782.
\bibitem{Oha26} A.~Ohanyan, Cosmological rigidity via $p$-harmonic temporal functions, arXiv:2611.01456v1 (2026).
\bibitem{Pen03} M.~Penrose, \emph{Random Geometric Graphs}, Oxford University Press (2003); doi:10.1093/acprof:oso/9780198506263.001.0001.
\bibitem{Pin19} I.~Pinelis, \emph{Generalized semimodularity: order statistics}, in \emph{High Dimensional Probability VIII}, Progr. Probab. \textbf{74}, Birkh\"auser, Cham (2019), 99--119; doi:10.1007/978-3-030-26391-1\_8; arXiv:1902.05520v1.
\bibitem{Pla54} R.~L.~Plackett, A reduction formula for normal multivariate integrals, \emph{Biometrika} \textbf{41} (1954), 351--360; doi:10.1093/biomet/41.3-4.351.
\bibitem{PR07} B.~Pittel and D.~Romik, Limit shapes for random square Young tableaux, \emph{Adv. in Appl. Math.} \textbf{38} (2007), 164--209; doi:10.1016/j.aam.2005.12.005; longer arXiv version: Limit shapes for random square Young tableaux and plane partitions, arXiv:math/0405190v1.
\bibitem{PW96} J.~G.~Propp and D.~B.~Wilson, Exact sampling with coupled Markov chains and applications to statistical mechanics, \emph{Random Structures Algorithms} \textbf{9} (1996), 223--252; doi:10.1002/(SICI)1098-2418(199608/09)9:1/2\textless223::AID-RSA14\textgreater3.0.CO;2-O.
\bibitem{Sel60} A.~Selberg, On discontinuous groups in higher-dimensional symmetric spaces, in \emph{Contributions to Function Theory} (Bombay, 1960), Tata Institute of Fundamental Research (1960), 147--164.
\bibitem{Sjo22} J.~Sj\"ostrand, Monotone subsequences in locally uniform random permutations, \emph{Ann. Probab.} \textbf{51} (2023), 1502--1547; doi:10.1214/23-AOP1624; arXiv:2207.11505v2 (numbering of statements as in arXiv:2207.11505v2).
\bibitem{SS07} M.~Shaked and J.~G.~Shanthikumar, \emph{Stochastic Orders}, Springer Ser. Statist., Springer, New York (2007); doi:10.1007/978-0-387-34675-5.
\bibitem{Sta86} R.~P.~Stanley, Two poset polytopes, \emph{Discrete Comput. Geom.} \textbf{1} (1986), 9--23; doi:10.1007/BF02187680.
\bibitem{vdB26} F.~G.~A.~van den Berg, Width scaling with maximal spatial volume in sprinkled causal diamonds: pre-registered tests in de Sitter and gravitational plane-wave spacetimes, Zenodo, version 3.3 (2026), doi:10.5281/zenodo.24408035 (all versions: doi:10.5281/zenodo.24408034).
\bibitem{Vig26code} B.~Vignali, Code, certificates and outputs for ``Who is born first?'', Zenodo (2026), \href{https://doi.org/10.5281/zenodo.25382129}{doi:10.5281/zenodo.25382129} (this identifier leads to the latest version).
\bibitem{Whi51} H.~Whitney, On totally differentiable and smooth functions, \emph{Pacific J. Math.} \textbf{1} (1951), 143--159; doi:10.2140/pjm.1951.1.143.
\bibitem{Whit05} M.~C.~Whitlock, Combining probability from independent tests: the weighted $Z$-method is superior to Fisher's approach, \emph{J. Evol. Biol.} \textbf{18} (2005), 1368--1373; doi:10.1111/j.1420-9101.2005.00917.x.
\bibitem{Win85} P.~Winkler, Random orders, \emph{Order} \textbf{1} (1985), 317--331; doi:10.1007/BF00582738.
\bibitem{Wri81} F.~T.~Wright, The empirical discrepancy over lower layers and a related law of large numbers, \emph{Ann. Probab.} \textbf{9} (1981), 323--329; doi:10.1214/aop/1176994475.
\end{thebibliography}
\end{document}